\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{longtable,booktabs}
\usepackage[margin=2.4cm]{geometry}
\usepackage{graphicx}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newenvironment{subnumbered}[1]{\addtocounter{theorem}{-1}\def\thetheorem{\thesection.\arabic{theorem}.#1}\def\theHtheorem{\thesection.\arabic{theorem}.#1}}{}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Bt}{\mathcal{B}}           %
\newcommand{\D}{\mathcal{D}}            %
\newcommand{\Cc}{C_{\mathrm c}}
\newcommand{\G}{\mathcal{G}}             %
\newcommand{\Kf}{\mathcal{K}}           %
\newcommand{\Kst}{K^{*}}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\mathrm 1}
\newcommand{\free}{\mathrm{free}}
\space%
\title{\Large Rotation invariance of planar two-point functions from reflection positivity: scaling limits, and from the axis to the plane}
\author{Leon Hostetler\\[2pt]{\normalsize Department of Physics, Indiana University Bloomington}}
\date{22 December 2026 (version 4.11)}
\begin{document}
\maketitle
\begin{abstract}
We prove two theorems on two-point functions $g$ on $\Z^2$ that are non-negative, positive definite, invariant under the symmetries of the square, and reflection positive in the coordinate lines and in the diagonal lines.
\emph{Scaling limits:} every subsequential scaling limit of $g$, normalised by its sum over a box, is invariant under all rotations and reflections of the plane; it is $c_0\delta_0+F(\abs x)\,dx$ with a completely monotone profile $F$.
\emph{From the axis to the plane:} let $A(n)=g(n,0)>0$. If $g$ is reflection positive in the coordinate lines through sites and through midpoints of bonds, it suffices that $\liminf_{n\to\infty}A(mn)/A(n)>m^{-8}$ for one integer $m\ge2$: then $g(x)/A(\lfloor\abs x\rfloor)\to1$ uniformly in all directions. If $A(n)=n^{-a}L(n)(1+o(1))$ with $0\le a<8$ and $L$ slowly varying, one of the two kinds is enough. Neither statement needs $g\ge0$, and for every $a\ge8$ the conclusion can fail. In the second statement, neither the diagonal lines nor, with positivity required for real coefficients only, the full symmetry of the square can be dropped. No integrability is used.
For functions on $\Z^3$ the first theorem is due to Qiu (arXiv:2611.35889, a preprint), who asks whether his proof extends to $\Z^d$ and singles out $d=2$; the first theorem answers the question for $d=2$ under the hypotheses stated. We follow his strategy; the step that uses a
third, spectator frequency is replaced by a Gaussian average in the logarithm of the frequency.
We verify the hypotheses at every coupling $K$ for the XY model and the $q$-state clock models ($q\ge2$), with cosine and with Villain weights, in the free state and in the state with boundary spins fixed to $0$; other Gibbs states are not treated.
The first theorem says nothing of interest when the limit is $\delta_0$ or a combination of $\delta_0$ and the uniform measure. For $\av{\cos(\theta_0-\theta_x)}$ in the XY model with cosine weight, in these two states and at every $K$ at or above the critical coupling, we find scales along which every scaling limit is of neither kind: for a suitable $\lambda$ and all large $n$ there is a scale $R=2^i$ with $n\le i\le\lambda n$ at which the sum of $g$ over the sites with $R<\max_j\abs{x_j}\le2R$ exceeds one quarter of the sum over those with $2R<\max_j\abs{x_j}\le4R$ by at least $\eta$ times the sum over those with $\max_j\abs{x_j}\le R$,
where $\eta>0$ does not depend on $n$ (for a constant profile the difference, divided by the last sum, tends to $0$), and all scaling limits along such scales have a strictly decreasing $F$. In the same windows there are scales, in general different ones, along which every scaling limit has moreover no atom at the origin, $c_0=0$, and gives $[-t,t]^2$ at most the mass $t^\gamma$ for all $t>0$, with some $\gamma\in(0,2)$. For the clock models with $q\ge17$ in an explicit range of couplings we exclude only the limit $\delta_0$, along a set of scales of positive lower density.
We do not prove that the profile is non-constant at every scale, or on a set of scales of positive density, or that no limit has an atom; nor do we prove, for any of these models in a massless phase, asymptotics on the axis, a rate, an exponent, or uniqueness of the limit; an example shows that uniqueness does not follow from the hypotheses.
The work was produced with extensive use of AI systems; Appendix~\ref{sec:howchecked} describes how. Supplementary material: \href{https://doi.org/10.5281/zenodo.25546626}{doi:10.5281/zenodo.25546626}.
\end{abstract}
\space%
\tableofcontents
\section{Introduction and results}\label{sec:intro}

\subsection{The question}
The two-point function of a nearest-neighbour model on $\Z^2$ has the symmetries of the square. At large distances, in a massless
phase or at a critical point, it is expected to depend on the Euclidean distance only. For a few models this is a theorem,
by methods tied to their solvability; in several perturbative regimes it is a theorem by renormalisation-group analysis; and for the height function of the six-vertex model a recent preprint
obtains it, at the level of the covariance, from reflection positivity \cite[Section~4]{OAI-AT} (Section~\ref{sec:related}). The planar XY model and the $q$-state clock models with $q\ge5$ are not known to be solvable in this sense, and over most of their
expected massless phases we have found no printed statement on rotation invariance (Appendix~\ref{sec:searches} lists what was searched).

For functions on $\Z^3$, Qiu~\cite{Qiu26a} has recently shown that rotation invariance of the scaling limits of a two-point function follows from
\emph{reflection positivity in two inequivalent families of lattice planes}, the coordinate planes and the diagonal planes, together with positivity and cubic symmetry.
He lists as an open problem~\cite[Section~7, problem~(6), p.~23]{Qiu26a}:
\begin{quote}
``Dimension. The angular argument works in coordinate planes, with the remaining frequencies as spectators, and the Fourier estimates
of Proposition~3.3 have analogues in every dimension. Does the proof extend to $\Z^d$? For $d=2$ this would give rotational invariance of
planar two-point tangents without integrability.''
\end{quote}
Theorem~\ref{thm:main} below answers this question for $d=2$ under the hypotheses (K1)--(K4) of Definition~\ref{def:kernel}, which are Qiu's with $3$ replaced by $2$.

A scaling limit is a statement about averages, taken along a subsequence. The second question of this paper is pointwise: \emph{if the decay of a two-point function is known along one lattice axis, what is it in the other directions?} Explicit asymptotics are sometimes accessible along special directions only, as for the determinants of the Ising model (see the introduction of~\cite{Pin12}). Theorem~\ref{thm:axis} says that, for
decay of power type with an exponent below $4$ (below $8$ by Theorem~\ref{thm:axis-ext-intro}) and under the same hypotheses, the asymptotics on the axis hold in every direction, with the Euclidean distance.

Theorem~\ref{thm:models} says for which planar spin systems we have verified the hypotheses, and Section~\ref{sec:content-intro} says what we can show about the limits themselves: when they are not merely a point mass at the origin, when their profile is not constant, and when they have no point mass at the origin at all.

\subsection{The two theorems on kernels}
Write $e_1,e_2$ for the unit vectors, $x=(x_1,x_2)$, $\abs x$ for the Euclidean norm and $\nrm x=\max_i\abs{x_i}$ for the maximum norm. Let $\Bt$ be the group of the $8$ signed permutation matrices acting on $\Z^2$ and
$\R^2$. For $v\in\{e_1,\,e_1-e_2\}$ let $\vartheta_v$ be the reflection in the line $v^\perp$ and $H_v=\{x\in\Z^2:x\cdot v\ge0\}$; thus
\[
\vartheta_{e_1}(x)=(-x_1,x_2),\qquad \vartheta_{e_1-e_2}(x)=(x_2,x_1),\qquad\text{and let}\qquad \vartheta_{\mathrm b}(x)=(1-x_1,x_2).
\]
The first two mirrors pass through lattice sites, the third through midpoints of bonds. For a family of sites $x_i$ we write $x_{i,1}$ for the first coordinate of $x_i$.

\begin{definition}[Reflection-positive kernel; {\cite[Definition~1.1]{Qiu26a}} with $3$ replaced by $2$]\label{def:kernel}
A function $g:\Z^2\to\R$ is a \emph{reflection-positive kernel} if
\begin{itemize}
\item[(K1)] $g\ge0$ and $g(0)=1$;
\item[(K2)] $g\circ P=g$ for every $P\in\Bt$;
\item[(K3)] $\sum_{i,j}c_ic_j\,g(x_i-x_j)\ge0$ for all finite families $x_i\in\Z^2$, $c_i\in\R$;
\item[(K4)] for $v=e_1$ and for $v=e_1-e_2$: $\sum_{i,j}c_ic_j\,g(x_i-\vartheta_vx_j)\ge0$ for all finite families $x_i\in H_v$, $c_i\in\R$.
\end{itemize}
It is a \emph{strongly} reflection-positive kernel if in addition
\begin{itemize}
\item[(K5)] $\sum_{i,j}c_ic_j\,g(x_i-\vartheta_{\mathrm b}x_j)\ge0$ for all finite families with $x_{i,1}\ge1$, $c_i\in\R$.
\end{itemize}
\end{definition}
Condition (K3) follows from (K2) and (K4) (Lemma~\ref{lem:redundant}); it is listed for convenience.

For an integer $R\ge1$ let $\Lambda_R=[-R,R]^2\cap\Z^2$ and
\begin{equation}\label{eq:muR}
\chi_R=\sum_{x\in\Lambda_R}g(x),\qquad \mu_R=\frac1{\chi_R}\sum_{x\in\Z^2}g(x)\,\delta_{x/R}.
\end{equation}
So $\mu_R$ is the two-point function seen at scale $R$, as a measure on $\R^2$ with $\mu_R([-1,1]^2)=1$. A \emph{tangent} of $g$ is a vague limit of $\mu_{R_j}$ along a sequence of integers $R_j\to\infty$, that is, a measure $\mu$ with $\int\psi\,d\mu_{R_j}\to\int\psi\,d\mu$ for every $\psi$ in the space $\Cc(\R^2)$ of continuous functions with compact support. For $O\in O(2)$ let $O_\#\mu$ be the image of $\mu$ under $O$. A function $F$ on $(0,\infty)$ is \emph{completely monotone} if it is smooth and $(-1)^jF^{(j)}\ge0$ for all $j\ge0$. An \emph{atom} is a point of positive mass.

\begin{theorem}[Rotation invariance of tangents]\label{thm:main}
Let $g:\Z^2\to\R$ satisfy \textup{(K1)--(K4)}.
\begin{itemize}
\item[(a)] Every sequence of integers tending to infinity has a subsequence along which $\mu_R$ converges vaguely.
\item[(b)] Every tangent $\mu$ satisfies $\mu([-1,1]^2)=1$ and $O_\#\mu=\mu$ for every $O\in O(2)$. It has the form
\[
\mu=c_0\delta_0+F(\abs x)\,dx,\qquad c_0\ge0,
\]
with $F:(0,\infty)\to[0,\infty)$ completely monotone and $\int_0^1F(r)\,r\,dr<\infty$. In particular either $\mu=\delta_0$, or $F(r)>0$ for every $r>0$.
\item[(c)] For every $\psi\in\Cc(\R^2)$ and $O\in O(2)$, $\int(\psi\circ O-\psi)\,d\mu_R\to0$ as $R\to\infty$ through all integers.
\item[(d)] If $\mu_{R_j}\to\mu$ vaguely, then $\mu=\delta_0$ if and only if $\chi_{sR_j}/\chi_{R_j}\to1$ for one integer $s\ge2$, and then this holds for every integer $s\ge2$.
\end{itemize}
\end{theorem}

With the bond mirror the statement passes to lattice points.

\begin{theorem}[Lattice points]\label{thm:points}
Let $g$ satisfy \textup{(K1)--(K5)}.
\begin{itemize}
\item[(a)] There is $C<\infty$ with $\sup_{\nrm x\ge r}g(x)\le C\chi_{\lfloor r\rfloor}/r^2$ for all real $r\ge1$. For this part \textup{(K1)--(K4)} are enough.
\item[(b)] Let $R_j\to\infty$ be integers, $O\in O(2)$, $x\ne0$, and $k_j,l_j\in\Z^2$ with $k_j/R_j\to x$, $l_j/R_j\to Ox$. Then
$R_j^2\,(g(k_j)-g(l_j))/\chi_{R_j}\to0$.
\item[(c)] If moreover $\liminf_j\chi_{sR_j}/\chi_{R_j}>1$ for one integer $s\ge2$, then $g(k_j)/g(l_j)\to1$.
\item[(d)] If $\liminf_{R\to\infty}\chi_{sR}/\chi_R>1$ for one integer $s\ge2$, then $g(k)/g(l)\to1$ whenever $k,l\in\Z^2$, $\abs k\to\infty$ and $\abs k/\abs l\to1$.
\end{itemize}
\end{theorem}

The second main result does not normalise by box sums. Its strongest form is Theorem~\ref{thm:axis-ext-intro}; Theorems~\ref{thm:axis} and~\ref{thm:axisD} are its cases with (K1) and exponents below $4$, which have a shorter proof. Let
\[
A(n)=g(ne_1),\qquad n\ge0,
\]
be the values on the axis. A positive measurable function $L$ on some $[n_0,\infty)$ is slowly varying if $L(tr)/L(r)\to1$ as $r\to\infty$ for every $t>0$.

\begin{theorem}[From the axis to the plane]\label{thm:axis}
Let $g$ satisfy \textup{(K1)--(K4)} and let $A(n)=n^{-a}L(n)(1+o(1))$ as $n\to\infty$, with $0\le a<4$ and $L>0$ slowly varying. Then, for $x=\abs x(\cos\theta,\sin\theta)\in\Z^2$,
\[
\sup_\theta\,\Bigl|\frac{g(x)}{\abs x^{-a}L(\abs x)}-1\Bigr|\longrightarrow0\qquad(\abs x\to\infty).
\]
That is, for every $\epsilon>0$ there is $r$ such that $\abs{g(x)/(\abs x^{-a}L(\abs x))-1}\le\epsilon$ for all $x\in\Z^2$ with $\abs x\ge r$.
\end{theorem}

The proof in Section~\ref{sec:axis-end} uses (K5); that (K5) is not needed is Proposition~\ref{prop:onemirror}(i). If (K5) holds, regular variation is not needed either, provided that one compares with the axis itself.

\begin{theorem}[Comparison with the axis]\label{thm:axisD}
Let $g$ satisfy \textup{(K1)--(K5)} and $A(n)>0$ for all $n$. Suppose there are $0\le a_1\le a_2<4$ with $a_2-a_1<2$, and constants $C_0,n_0\ge1$, with
\begin{equation}\label{eq:doubling}
C_0^{-1}\Bigl(\frac mn\Bigr)^{-a_2}\le\frac{A(m)}{A(n)}\le C_0\Bigl(\frac mn\Bigr)^{-a_1}\qquad\text{for all integers }m\ge n\ge n_0 .
\end{equation}
Then $g(x)/A(\lfloor\abs x\rfloor)\to1$ as $\abs x\to\infty$, uniformly in the direction.
\end{theorem}
The right half of \eqref{eq:doubling} always holds with $a_1=0$, because $A$ is non-increasing (Lemma~\ref{lem:axis-dom}). So the left half alone, with some $a_2<2$, is enough. By Theorem~\ref{thm:axis-ext-intro}(a) below the left half alone is enough for every $a_2<8$; the condition $a_2-a_1<2$ is needed for the shorter proof of Theorem~\ref{thm:axisD} only. In particular it is enough that $cn^{-a}\le A(n)\le Cn^{-a}$ for large $n$, with constants $0<c\le C$ and one $a\in[0,4)$; by Theorem~\ref{thm:axis-ext-intro} below, one $a\in[0,8)$ is enough. Without (K5) Theorem~\ref{thm:axisD} is false (Example~\ref{ex:noK5}).

Both theorems hold for all exponents below $8$, of (K1) only $g(0)=1$ is needed, and of \eqref{eq:doubling} only the left half.

\begin{theorem}[From the axis to the plane, exponents below $8$, without a sign condition]\label{thm:axis-ext-intro}
Let $g:\Z^2\to\R$ satisfy $g(0)=1$, and let $A(n)=g(ne_1)$.
\begin{itemize}
\item[(a)] Let \textup{(K2)--(K5)} hold and let $A(n)>0$ for all $n$. If there are $0\le a_2<8$ and constants $C_0,n_0\ge1$ with
\[
A(m)\ge C_0^{-1}\Bigl(\frac mn\Bigr)^{-a_2}A(n)\qquad\text{for all integers }m\ge n\ge n_0,
\]
which is the left half of \eqref{eq:doubling}, then $g(x)/A(\lfloor\abs x\rfloor)\to1$ as $\abs x\to\infty$, uniformly in the direction.
\item[(b)] Let \textup{(K2)--(K4)} hold. If $A(n)=n^{-a}L(n)(1+o(1))$ with $0\le a<8$ and $L>0$ slowly varying, then $g(x)=\abs x^{-a}L(\abs x)(1+o(1))$ as $\abs x\to\infty$, uniformly in the direction.
\end{itemize}
In both cases $g(x)>0$ for all but finitely many $x\in\Z^2$.
\end{theorem}
This is Theorem~\ref{thm:axis-ext}, proved in Section~\ref{sec:axis-ext}. The proof there uses (K5) for both parts; that (K5) is not needed for (b) is Proposition~\ref{prop:onemirror}(i), by which (b) holds also with (K5) in place of (K4) for $v=e_1$. The reason for the difference between the two parts is parity: with the site mirror alone $g$ may have different sizes on the even and on the odd sites. Regular variation on the axis excludes this, a comparison \eqref{eq:doubling} does not (Example~\ref{ex:noK5}). Under the other hypotheses of (a), the condition on the axis values holds with some $a_2<8$ if and only if $\liminf_{n\to\infty}A(Ln)/A(n)>L^{-8}$ for one integer $L\ge2$ (Remark~\ref{rem:ext-onestep}). The theorem contains Theorems~\ref{thm:axis} and~\ref{thm:axisD}. For exponents below $4$, that is, with $a_2<4$ in (a) and $a<4$ in (b), and in (a) under the full condition \eqref{eq:doubling} with $a_2-a_1<2$, it is Theorem~\ref{thm:axis-signed}, proved in Section~\ref{sec:axis-signed} by a shorter argument.
That the hypothesis of (a) can be one-sided was proposed to us after the earlier form of the theorem, with both halves of \eqref{eq:doubling} and $a_2-a_1<2$, had been written (Appendix~\ref{sec:howchecked}). Comparisons between directions are classical for ferromagnetic models: for nearest-neighbour ferromagnetic models with real spins of sub-Gaussian growth the Messager--Miracle-Sol\'e inequalities give $g((\abs{x_1}+\abs{x_2})e_1)\le g(x)\le g(\nrm x\,e_1)$~\cite[Proposition~5.1]{ADC21}, hence comparisons up to constants if the axis values at distances in a bounded ratio are comparable. In the works we read and in the searches described in Appendix~\ref{sec:howchecked} we did not find a statement that derives the limit $1$ of $g(x)/A(\lfloor\abs x\rfloor)$ from a one-sided condition on the axis.

\paragraph{What the first theorem does and does not say.} Theorem~\ref{thm:main} concerns the two-point function only, normalised by its own box sums, and in the sense of
vague limits. (i) It gives no rate, and under (K1)--(K4) alone it gives no comparison of $g$ at individual lattice points; Example~\ref{ex:checker} shows that such a comparison can fail.
(ii) Different sequences of scales may have different tangents; each of them is rotation invariant, but uniqueness is not
addressed, and no exponent is identified; if the tangent is unique and is not $\delta_0$, it is a power (Proposition~\ref{prop:power}). (iii) The statement can be true and say nothing of interest. We call the conclusion \emph{void} for the tangent
$\delta_0$, which is the only one if $g$ is summable, and \emph{trivial} for the tangents $c\,\delta_0+(1-c)\frac14dx$ with $0\le c<1$, whose profile is constant; the only tangent is $\frac14dx$ if $g$ tends to a positive constant. It has \emph{content} for all other tangents, those with a non-constant profile $F$. Section~\ref{sec:content-intro} gives conditions for this.
(iv) Nothing is said about $n$-point functions with $n\ge3$.

\paragraph{What the second theorem does and does not say.} (i) It is a transfer of information, not a source of it: the asymptotics on the axis are a hypothesis, and for the models of this paper they are known in few cases (Corollary~\ref{cor:axis}). (ii) It gives no rate. (iii) For $a<2$, if (K5) holds, it can also be derived from Theorems~\ref{thm:main} and~\ref{thm:points} (Proposition~\ref{prop:axis-second}). For $2\le a<4$ this way is closed: every tangent is then $\delta_0$, and Theorem~\ref{thm:main} is void. (iv) Some hypothesis of power type is needed: for exponentially decaying kernels with (K1)--(K5) the conclusion can fail (Example~\ref{ex:massive}). The diagonal mirror cannot be omitted either
(Example~\ref{ex:l1}); Section~\ref{sec:axis-nec} goes through all the hypotheses. (v) If (K5) holds, one may start from the diagonal instead of the axis (Proposition~\ref{prop:axis-diag}). (vi) The condition $g\ge0$ is not needed: Theorems~\ref{thm:axis} and~\ref{thm:axisD} hold with (K1) replaced by $g(0)=1$ (Theorem~\ref{thm:axis-ext-intro}; for exponents below $4$ also Theorem~\ref{thm:axis-signed}, with a shorter proof). (vii) The range of the exponent cannot be extended to all $a$: by a longer proof Theorems~\ref{thm:axis} and~\ref{thm:axisD} hold with $8$ in place of $4$, the second also without the right half of \eqref{eq:doubling} (Theorem~\ref{thm:axis-ext-intro}), and for every $a\ge8$ the conclusion is false, also under (K1) (Proposition~\ref{prop:axis-eight}, Corollary~\ref{cor:axis-above}).

\subsection{The models}\label{sec:models-intro}
Let $\mathbb G$ be the group of angles $\Z_q=(2\pi/q)\Z/2\pi\Z$ with the uniform measure ($q\ge2$), or $U(1)=\R/2\pi\Z$ with Haar measure. For a coupling $0<K<\infty$ the edge weight is
\begin{equation}\label{eq:weights}
W(\phi)=e^{K\cos\phi}\ \ \text{(cosine)}\qquad\text{or}\qquad W(\phi)=V_K(\phi):=\sum_{m\in\Z}e^{-K(\phi-2\pi m)^2/2}\ \ \text{(Villain)}.
\end{equation}
The second weight is that of~\cite{Vil75}. With $\mathbb G=\Z_q$ these are the $q$-state clock models, with $\mathbb G=U(1)$ the XY model (plane rotator). For finite $D\subset\Z^2$ with its nearest-neighbour edges the
\emph{free} law $P_D^{\free}$ has density proportional to $\prod_{xy}W(\theta_x-\theta_y)$; the \emph{$0$-boundary} law $P_D^0$ has the additional factors
$\prod_{x\in D}W(\theta_x)^{k_x}$, where $k_x$ is the number of neighbours of $x$ outside $D$. For $l\in\Z$ let $Y_l(\theta)=(\cos l\theta,\sin l\theta)$ and
\begin{equation}\label{eq:gl}
g(x-y)=\lim_{D\uparrow\Z^2}\E_D\bigl[Y_l(\theta_x)\cdot Y_l(\theta_y)\bigr]=\av{\cos l(\theta_x-\theta_y)} ,\qquad m_l=\av{\cos l\theta_0}^0 . \end{equation} Here $\E_D$ is the expectation in the free or in the $0$-boundary law on $D$, $\av\cdot$ is the limit in the state considered, and $\av\cdot^0$ the limit in the $0$-boundary state.
The limits exist and are translation invariant (Lemma~\ref{lem:limits}). If $\mathbb G=\Z_q$ and $q\mid l$ then $g\equiv1$, and nothing is said.
In the $0$-boundary state the kernel tends to $m_l^2$ at infinity (Lemma~\ref{lem:cluster}); when $m_l>0$ the interesting object is the truncated kernel
\begin{equation}\label{eq:gT}
g^{T}=\frac{g-m_l^2}{1-m_l^2}\qquad(0\text{-boundary state},\ q\nmid l\text{ if }\mathbb G=\Z_q).
\end{equation}

\begin{theorem}[Hypotheses for clock and XY models]\label{thm:models}
Let $0<K<\infty$. The kernels in the rows of Table~\ref{tab:models} satisfy on $\Z^2$ the conditions marked ``yes''. In particular $g$ satisfies \textup{(K1)--(K5)} for the clock model with every $q\ge2$ and for the XY model, with cosine
and with Villain weight, in the free and in the $0$-boundary state, and for every $l\in\Z$. So Theorems~\ref{thm:main} and~\ref{thm:points} apply to these $g$ at every coupling.
\end{theorem}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4.5pt}\begin{tabular}{p{4.3cm}p{1.0cm}p{3.6cm}ccl}
\toprule
model and kernel & state & $l$ & (K1) & (K2)--(K5) & proof\\
\midrule
clock $\Z_q$, $q\ge2$, cosine; $g$ & free, $0$ & all & yes & yes & Section~\ref{sec:models}\\
clock $\Z_q$, $q\ge2$, Villain; $g$ & free, $0$ & all & yes & yes & Section~\ref{sec:models}\\
XY, cosine; $g$ & free, $0$ & all & yes & yes & Section~\ref{sec:models}\\
XY, Villain; $g$ & free, $0$ & all & yes & yes & Section~\ref{sec:models}\\
\midrule
all of the above; $g^T$ & $0$ & $l=\pm1$ (XY); $l\equiv\pm1$ mod $q$ ($\Z_q$); $l\equiv q/2$ mod $q$ ($\Z_q$, $q$ even) & yes & yes & Section~\ref{sec:trunc}\\
clock $\Z_q$, $q\ge6$ even, either weight; $g^T$ & $0$ & $l\equiv\pm2$ mod $q$ & yes & yes & Proposition~\ref{prop:second}\\
all of the above, where $m_l=0$; $g^T=g$ & $0$ & $q\nmid l$, resp.\ $l\neq0$ & yes & yes & Section~\ref{sec:trunc}\\
clock $\Z_q$, where $m_l>0$; $g^T$ & $0$ & all other $l$ with $q\nmid l$ & \textbf{not proved} & yes & Section~\ref{sec:trunc}\\
\midrule
any; $g$ & other Gibbs states & -- & \multicolumn{2}{c}{not claimed} & Remark~\ref{rem:states}\\
\bottomrule
\end{tabular}
\caption{The kernels for which the hypotheses are verified, for every coupling $0<K<\infty$. ``Free, $0$'': the free and the $0$-boundary state. The case $m_l=0$ includes the XY model with
either weight, every $l\ne0$ and every $K$ (Lemma~\ref{lem:noorder}), and the cosine clock model with $q\ge17$, $q\nmid l$ and $0<K\le\Kst(q)$, where $\Kst(q)>3.2175354$ is the explicit coupling of~\cite[Theorem~1.2(i$'$)]{Hos26}, a preprint of the author.
The row marked ``not proved'' consists of $q\ge5$ odd with $l\not\equiv0,\pm1$, and $q\ge8$ even with $l\not\equiv0,\pm1,\pm2,q/2$ modulo $q$; there we do not know whether $g^T\ge0$, and Theorem~\ref{thm:main} is not claimed. The case $q=2$ is the Ising model, and $q=3$ the three-state Potts model.}\label{tab:models}
\end{table}

For the Ising, Potts and XY models in the free state on $\Z^3$ (the latter with $l=1$ and cosine weight) the verification is in~\cite[Theorems~A, C, D(i)]{Qiu26a}, and its reflection-positivity lemma \cite[Lemma~6.1]{Qiu26a}
does not depend on the dimension. Clock models with $q\ge4$, the Villain weight and the $0$-boundary state are not named there.

\paragraph{From the axis to the plane in the models.} Theorem~\ref{thm:axis} turns every asymptotic statement on the axis into one in the plane. All statements refer to the free or to the $0$-boundary state, the two states of Theorem~\ref{thm:models}, and $g$ is normalised by $g(0)=1$ as in \eqref{eq:gl}. We write $\beta_c\in(0,\infty)$ for the critical coupling of the XY model with cosine weight in the sense of~\cite[Theorem~1]{vEL}: the free two-point function decays exponentially if and only if $K<\beta_c$.

\begin{corollary}\label{cor:axis}
\begin{itemize}
\item[(a)] \emph{Critical Ising model, free state} ($q=2$, $l=1$). If $g(ne_1)=Bn^{-1/4}(1+o(1))$ with $B>0$, then $g(x)=B\abs x^{-1/4}(1+o(1))$ uniformly in the direction.
\item[(b)] \emph{Critical XY model, cosine weight, free state} ($l=1$, $K=\beta_c$). If $g(re_1)=B\,r^{-1/4}(\log r)^{1/8}(1+o(1))$ with $B>0$, then $g(x)=B\abs x^{-1/4}(\log\abs x)^{1/8}(1+o(1))$ uniformly in the direction.
\item[(c)] \emph{Clock and XY models, either weight, free or $0$-boundary state, any $l$ and $K$.} If $cn^{-a}\le g(ne_1)\le Cn^{-a}$ for large $n$, with one $a\in[0,8)$ and $0<c\le C$; or if only, for some $a_2<8$, $c>0$ and $n_0$, $g(me_1)\ge c\,(m/n)^{-a_2}g(ne_1)>0$ for all $m\ge n\ge n_0$; then $g(x)/g(\lfloor\abs x\rfloor e_1)\to1$ as $\abs x\to\infty$, uniformly in the direction.
\item[(d)] \emph{Truncated kernel, $0$-boundary state.} The statement (c) holds for $g^T$ in place of $g$ in all rows of Table~\ref{tab:models} that concern $g^T$, also in the row where \textup{(K1)} is not proved.
\end{itemize}
\end{corollary}
In (a) the hypothesis is the classical asymptotics on the axis, which Pinson~\cite[(20)]{Pin12} quotes from the book of McCoy and Wu~\cite{MW73} (we could not obtain the book; the leading term is also~\cite[(7.2)]{Wu66}); the conclusion is known by other methods (Section~\ref{sec:related}), so (a) is a consistency check. In (b) the hypothesis is the theorem stated in the preprint~\cite[Theorem~1.1]{OAI-log} for the limit of free boxes, at the threshold below which the decay is exponential; (b) rests on that theorem, which we use as it is stated. For the $0$-boundary state the same axis statement would be a separate input. For $q\ge5$, and for the cosine XY model, we know of no case in which $g\to0$ and the hypothesis of (c) is proved: where we know an upper and a lower bound of power type, their exponents are different, and we do not know how to derive the second condition from them. (In the $0$-boundary state of a clock model with $m_l>0$ and $q\nmid l$ it holds with $a=0$, by Lemma~\ref{lem:cluster}, and the conclusion is trivial.) For the Villain XY model at low temperature the theorem of Park and Wu quoted as \eqref{eq:PW} in Section~\ref{sec:related} already contains the isotropic
asymptotics. In (d) an asymptotic statement for the covariance $g-m_l^2$ carries the additional factor $1-m_l^2$; the ratio statement does not change. For the clock models with $m_l>0$ and the harmonics $l$ of the row of Table~\ref{tab:models} marked ``not proved'', (K1) is open for $g^T$; (d) does not need it, because Theorem~\ref{thm:axis-ext-intro} does not. The hypothesis on the axis is verified for no $g^T$ with $m_l>0$ (Remark~\ref{rem:signed-clock}).

\subsection{When the first theorem has content}\label{sec:content-intro}
\begin{proposition}\label{prop:content}
Let $g$ satisfy \textup{(K1)--(K3)}.
\begin{itemize}
\item[(a)] If $\sum_xg(x)<\infty$, the only tangent is $\delta_0$. If $g(x)\to c>0$ as $\abs x\to\infty$, the only tangent is $\tfrac14dx$.
\item[(b)] Suppose $C_1^{-1}\abs x^{-a}\le g(x)\le C_1\abs x^{-a}$ for all $x\ne0$, with $a>0$. If $a<2$, no tangent has an atom, and each tangent has a density between two positive constant multiples of $\abs x^{-a}$. If
$a\ge2$ the only tangent is $\delta_0$.
\item[(c)] Suppose only $\chi_R\ge c'R^\delta$ for all $R\ge1$, with $\delta\in(0,2]$ and $c'>0$. For $1<c<2^\delta$ the set of $i\in\mathbb N$ with $\chi_{2^{i+1}}\ge c\,\chi_{2^i}$ has lower density at least
\begin{equation}\label{eq:density}
\frac{\delta\log2-\log c}{\log64-\log c}>0 ,
\end{equation}
and every tangent $\mu$ along a sequence of scales $R=2^i$ with $i$ in this set has $\mu([-2,2]^2\setminus(-1,1)^2)\ge c-1>0$; in particular $\mu\ne\delta_0$.
\end{itemize}
\end{proposition}

The \emph{lower density} of a set $I\subset\mathbb N$ is the lower limit of $\#(I\cap[1,J])/J$ as $J\to\infty$. Part (c) needs only a lower bound on the box sums. It follows, for instance, if $g(x)\ge c\abs x^{-a}$ with $0\le a<2$ and $c>0$ on a set of sites that contains a fixed fraction of the sites of every large box $\Lambda_R$. It excludes the tangent $\delta_0$ along many scales, not along all; along the remaining scales
the tangent could be $\delta_0$. It does not exclude the tangent $\frac14dx$ at any scale. Part (b) with $a<2$ gives content at every scale, but needs upper and lower bounds with the same exponent.

\begin{corollary}[Cosine models at explicit couplings; uses~\cite{Hos26}]\label{cor:content}
Let $l=1$, let the weight be the cosine weight, and let $K\ge b_1:=3.2175354$. For the clock model with any $q\ge2$ and for the XY model, in the free and in the $0$-boundary state:
\begin{itemize}
\item[(a)] $\chi_R\ge1+R/2$ for every $R\ge1$. So Proposition~\ref{prop:content}(c) applies with $\delta=1$. For example, the scales $R=2^i$ with $\chi_{2R}\ge\sqrt2\,\chi_R$ have lower density at least $1/11$ among all dyadic scales.
\item[(b)] Along every sequence of such scales, every tangent is $c_0\delta_0+F(\abs x)\,dx$ with $F>0$ on $(0,\infty)$, and $g(k_j)/g(l_j)\to1$ for $k_j/R_j\to x\neq0$, $l_j/R_j\to Ox$, $O\in O(2)$.
\item[(c)] For the XY model at every $K\ge b_1$, and for the clock model with $q\ge17$ and $b_1\le K\le\Kst(q)$, $g(x)\to0$ as $\abs x\to\infty$, in both states.
\end{itemize}
\end{corollary}
The input is the lower bound $g(x)\ge1/(8\nrm x)$ for $x_1+x_2$ even, which is \cite[Theorem~1.2(ii)]{Hos26} for the clock models and \cite[Theorem~3.19(a)]{Hos26} for the XY model; \cite{Hos26} is a preprint that has been refereed by AI systems only. It is not peer-reviewed, and the corollary is conditional on it: (a) and (b) on this lower bound, and (c), for the clock models, on \cite[Theorem~1.2(i)]{Hos26}. Section~\ref{sec:content} states what is
known for other couplings and weights.

\paragraph{Where the corollary is informative.} Parts (a) and (b) hold for every $q\ge2$, but they are of interest only where there is no order. If $m_1>0$, as in the Ising model ($q=2$) at these couplings, then in the $0$-boundary state $g\to m_1^2>0$ (Lemma~\ref{lem:cluster}), and by Proposition~\ref{prop:content}(a)
the only tangent is $\frac14dx$, so that the conclusion is trivial. At the couplings of the corollary, the cases in which we know both that tangents different from $\delta_0$ occur and that $g\to0$ are those of part (c): the XY model at every $K\ge b_1$, and the clock models with $q\ge17$ at $b_1\le K\le\Kst(q)$.

The same two facts hold at smaller couplings, again for $l=1$, the cosine weight and both states. We have $\beta_c\le b_1$, since by \cite[Theorem~3.19(a)]{Hos26} the decay at $b_1$ is not exponential. For every $K\ge\beta_c$ the stronger bound $\chi_R\ge1+R$ holds for the XY model and for all clock models (Lemma~\ref{lem:shell}), so that Proposition~\ref{prop:content}(c) applies with $\delta=1$; Corollary~\ref{cor:content}(a) is stated with the explicit threshold $b_1$.
Moreover $g(x)\to0$ for the XY model at every $K$ and for the clock models with $q\ge17$ at every $0<K\le\Kst(q)$, by the proof of part (c). So the XY model at every $K\ge\beta_c$, and the clock models with $q\ge17$ at every $\beta_c\le K\le\Kst(q)$, have tangents different from $\delta_0$, along the scales of Proposition~\ref{prop:content}(c), and for them $g\to0$. That $g\to0$ does not exclude the tangent $\frac14dx$, which would be the tangent if $g$ were slowly varying. An upper bound with a power does, along some scales.

\paragraph{A non-constant profile.} To measure how far a profile is from being constant, compare the masses of two successive dyadic shells: for an integer $R\ge1$ let
\begin{equation}\label{eq:defect}
\mathrm D_R=\frac{\chi_{2R}-\chi_R}{\chi_R}-\frac14\,\frac{\chi_{4R}-\chi_{2R}}{\chi_R} .
\end{equation}
If $\mu_{R_j}$ converges to a tangent with profile $F$ then $\mathrm D_{R_j}\to\int_{[-2,2]^2\setminus[-1,1]^2}\bigl(F(\abs x)-F(2\abs x)\bigr)dx\ge0$, and this is $0$ only if $F$ is constant (Lemma~\ref{lem:affine}).

\begin{theorem}[A non-constant profile in every window of scales]\label{thm:window}
Let $g$ satisfy \textup{(K1)--(K4)}, and suppose that with $0<s\le b<2$ and $0<c\le C$
\begin{equation}\label{eq:LU}
cR^s\le\chi_R\le CR^b\qquad\text{for all }R\ge1 .
\end{equation}
Let $\lambda^*=\frac{(2-s)\,b}{s\,(2-b)}\ge1$. For every $\lambda>\lambda^*$ there are $\eta>0$ and $n_0$ such that for every integer $n\ge n_0$ there is an integer $i$ with $n\le i\le\lambda n$ and $\mathrm D_{2^i}\ge\eta$. Let $I_\eta=\{i\in\mathbb N:\mathrm D_{2^i}\ge\eta\}$.
\begin{itemize}
\item[(a)] $I_\eta$ is infinite, and $\#(I_\eta\cap[1,J])\ge\log J/\log\lambda-O(1)$.
\item[(b)] Every tangent along a sequence of scales $2^i$ with $i\in I_\eta$, $i\to\infty$, is $c_0\delta_0+F(\abs x)\,dx$ with $c_0<1$ and $F$ positive and strictly decreasing. In particular it is not of the form $c\,\delta_0+(1-c)\frac14dx$, $0\le c\le1$.
\item[(c)] If \textup{(K5)} holds as well, then $g(k_j)/g(l_j)\to1$ along these scales $R_j$, for $k_j/R_j\to x\ne0$, $l_j/R_j\to Ox$, $O\in O(2)$.
\end{itemize}
\end{theorem}

\begin{corollary}[XY model at and above its critical coupling]\label{cor:profile}
Consider the XY model on $\Z^2$ with the cosine weight, $l=1$, in the free or in the $0$-boundary state, let $K\ge\beta_c$ and $a_K=\frac12\min\bigl(1,\frac1{16K}\bigr)$. For every $\lambda>2/a_K-1$ there are $\eta>0$ and $n_0$, depending on $K$, $\lambda$ and the state, such that the conclusions of Theorem~\ref{thm:window}, with \textup{(a)}--\textup{(c)}, hold.
In the free state some tangent of $g$ is different from $\delta_0$ if and only if $K\ge\beta_c$.
\end{corollary}
For $K\ge\frac1{16}$ the number $2/a_K-1$ is $64K-1$. The input is the lower bound $\chi_R\ge1+R$, from~\cite{vEL}, and the upper bound $g(x)\le e^{1/2}(1+\nrm x)^{-a_K}$, by the method of McBryan and Spencer~\cite{MS77}. The corollary does not say that every tangent has a non-constant profile, and it does not give a positive density of such scales; it gives no value of $\eta$ or $n_0$ (the proof of Theorem~\ref{thm:window} is by compactness; Proposition~\ref{prop:sharp} gives explicit values, and Remark~\ref{rem:sharp} the numbers for $K=5$), no uniqueness, no power law, and nothing for $l\ge2$, for the Villain weight or for other Gibbs states. It does not exclude an atom ($c_0>0$) in the tangents found; for other scales in the same windows Theorem~\ref{thm:noatom} does.

One part of Theorem~\ref{thm:window} is elementary: that infinitely many scales have $\mathrm D_{2^i}$ bounded below, so that \emph{some} tangent has a non-constant profile, follows in a few lines from \eqref{eq:LU} (Remark~\ref{rem:elementary}). What the theorem adds is the localisation: such a scale lies in every window $[n,\lambda n]$ of exponents with $\lambda>\lambda^*$ and $n$ large. This too has an elementary proof, with explicit constants (Proposition~\ref{prop:sharp}).

The limitations are in part intrinsic. Proposition~\ref{prop:lacunary} gives, for all $0<s<b<2$, kernels with (K1)--(K5) and \eqref{eq:LU} for which, for every $\epsilon>0$, the scales $2^i$ with $\mathrm D_{2^i}\ge\epsilon$ have density zero, and shows that the constant $\lambda^*$ is optimal for the class of kernels with $s<b$; this is not a statement about any of the models. Example~\ref{ex:Y} is a kernel with (K1)--(K5) and with upper and lower bounds $\abs x^{-a}$ with the \emph{same} exponent that has several tangents. So positive density, or
uniqueness, needs more information on the model.

\begin{remark}[Clock models]\label{rem:clock}
Let $l=1$, take the cosine weight, the free or the $0$-boundary state, and $K\ge\beta_c$. The lower bound $\chi_R\ge1+R$ holds for every $q\ge2$ (Lemma~\ref{lem:shell}). So \emph{if} $g(x)\le C\nrm x^{-a}$ for $x\neq0$ with some $0<a\le1$, the conclusions of Theorem~\ref{thm:window} hold for every $\lambda>2/a-1$. This is a conditional statement: for $l=1$, the cosine weight and general $q$ we know of no printed upper bound of this kind
(Section~\ref{sec:content}), and the convergence $g\to0$ of Corollary~\ref{cor:content}(c), which comes without a rate, is not enough. For the clock models with cosine weight we therefore exclude only the tangent $\delta_0$.
\end{remark}

\paragraph{Limits without an atom.} Theorem~\ref{thm:window} leaves open whether the limits it finds have an atom at $0$, that is, whether a fixed part of the mass of $\mu_R$ stays at distances much shorter than $R$. By Example~\ref{ex:atom} such an atom can occur along scales with $\mathrm D_{2^i}\ge\eta$. A different choice of the scales, in the same windows, excludes it.

Two definitions make the statements shorter. For a tangent $\mu$ let
\[
\mathrm D(\mu)=\bigl[\mu([-2,2]^2)-1\bigr]-\tfrac14\bigl[\mu([-4,4]^2)-\mu([-2,2]^2)\bigr],\qquad\text{where }1=\mu([-1,1]^2).
\]
This is the limit of $\mathrm D_{R_j}$ in \eqref{eq:defect} if $\mu_{R_j}\to\mu$; it is never negative, and it is $0$ only if the profile of $\mu$ is constant (Lemma~\ref{lem:affine}). Let $\mu'$ be the same tangent seen at half the scale: the image of $\mu/\mu([-\frac12,\frac12]^2)$ under $x\mapsto2x$. If $\mu_{R_j}\to\mu$, then $\mu'$ is the tangent along the scales $\lfloor R_j/2\rfloor$. For $0<\gamma<2$ let
\begin{equation}\label{eq:kappa}
\kappa(\gamma)=\tfrac14(2^\gamma-1)(4-2^\gamma)>0 . \end{equation} (This function has nothing to do with the frequency $\kappa$ of Section~\ref{sec:overview}.)

\begin{theorem}[No atom, in every window of scales]\label{thm:noatom}
Let $g$ satisfy \textup{(K1)--(K4)} and \eqref{eq:LU} with $0<s\le b<2$, let $\lambda^*=\frac{(2-s)\,b}{s\,(2-b)}$ as in Theorem~\ref{thm:window}, and let $\lambda>\lambda^*$. There are $0<\gamma_1<\gamma_2<2$, depending on $s,b,\lambda$ only, with the following properties.
\begin{itemize}
\item[(a)] For all integers $n_j\to\infty$ there are, for $j$ large, real numbers $x_j\in[n_j,\lambda n_j]$ such that every limit point $\mu$ of $\mu_{R_j}$, $R_j=\lfloor2^{x_j}\rfloor$, has no atom: $\mu=F(\abs x)\,dx$, with $F$ positive, strictly decreasing and completely monotone. Moreover there is $\gamma\in[\gamma_1,\gamma_2]$, which depends on $\mu$, with
\begin{equation}\label{eq:noatom}
\begin{gathered}
\mu([-t,t]^2)\le t^\gamma\ \text{ for all }t>0,\ \text{ with equality at }t=1;\\
F(r)\le2^{-1-\gamma/2}\,r^{-(2-\gamma)}\ \text{ for all }r>0;\qquad 8\int_0^1F\bigl(\sqrt{1+u^2}\bigr)\,du=\gamma .
\end{gathered}
\end{equation}
So $F(r)\to0$ as $r\to\infty$. All of Proposition~\ref{prop:peaklimit}(a)--(f) holds for $\mu$; what this adds is written out after the theorem.
\item[(b)] For every integer $M\ge0$ and every $\eta'<\min(\kappa(\gamma_1),\kappa(\gamma_2))$ there is $n_0$ such that for every integer $n\ge n_0$ there is an integer $i$ with $n\le i\le\lambda n$, $\mathrm D_{2^i}\ge\eta'$ and
\[
\chi_{2^{i-j}}\le200\cdot2^{-\gamma_1j}\,\chi_{2^i}\qquad(j=0,\dots,M).
\]
\item[(c)] The number of such $i\le J$ is at least $\log J/\log\lambda-O(1)$.
\item[(d)] For this class of kernels the constant $\lambda^*$ cannot be lowered: if $s<b$ and $1\le\lambda<\lambda^*$, there are a kernel $g$ with \textup{(K1)--(K5)} and \eqref{eq:LU} and integers $n_j\to\infty$ such that every tangent along any integers $R_j$ with $2^{n_j}\le R_j\le2^{\lambda n_j}$ is of the form $c\,\delta_0+(1-c)\frac14dx$, $0\le c\le1$.
\end{itemize}
\end{theorem}

\paragraph{What the last sentence of (a) adds.} Proposition~\ref{prop:peaklimit} contains the statements displayed in (a), and in addition the following, for each such $\mu$ and its $\gamma$. The profile is not constant, $\mathrm D(\mu)>0$. The function $t\mapsto\mu([-t,t]^2)$ is differentiable, and its derivative at $t=1$ is $\gamma$; this is the last formula in \eqref{eq:noatom}, and it gives $F(\sqrt2)<\gamma/8<F(1)$. The profile has the form $F(r)=\frac1{2\pi}\int\xi(ds)\,K_0(\sqrt s\,r)$, with a positive measure $\xi\ne0$ and the modified Bessel function $K_0$. And the tangent $\mu'$ at half the scale has no atom either and satisfies
\[
\mathrm D(\mu')\ge\kappa(\gamma)\ge\min(\kappa(\gamma_1),\kappa(\gamma_2)) .
\]

\paragraph{How the two window theorems are related.} The window constant $\lambda^*$ is the same. For the limits it finds, Theorem~\ref{thm:noatom} has the stronger conclusion: the atom is exactly $0$, where Theorem~\ref{thm:window} gives $c_0<1$, and the mass is bounded at all distances. Its part (b) contains again the first statement of Theorem~\ref{thm:window}. The proof of Theorem~\ref{thm:noatom}, in Section~\ref{sec:noatom}, does not use Theorem~\ref{thm:window}. It shares with the proof of that theorem the counting argument for part (c); part (d) uses the kernels of Proposition~\ref{prop:lacunary}. Theorem~\ref{thm:window} on its side speaks of \emph{all} tangents along the scales with $\mathrm D_{2^i}\ge\eta$, and Proposition~\ref{prop:sharp} gives $\eta$ and $n_0$ explicitly for it.
Neither theorem implies that the tangent is unique, that every tangent is without atom, that the scales found have positive density, or a power law. The number $\gamma$ is not a decay exponent of $g$: only $\gamma_1\le\gamma\le\gamma_2$ and $\rho_*\le\gamma\le\rho^*$, with the indices of Proposition~\ref{prop:orders}, is known, and from below nothing beyond $\mu([-t,t]^2)\ge t^2$ for $t\le1$ and $\ge1$ for $t\ge1$. The optimality in (d) concerns the class of kernels; it is not proved for any of the models.

\begin{corollary}[XY model: limits without an atom]\label{cor:noatom}
Consider the XY model on $\Z^2$ with the cosine weight, $l=1$, in the free or in the $0$-boundary state, let $K\ge\beta_c$, and let $a_K=\frac12\min\bigl(1,\frac1{16K}\bigr)$. Let $\sigma_-\le\sigma_+$ be the lower and the upper limit of $\log\chi_R/\log R$ as $R\to\infty$. Then $1\le\sigma_-\le\sigma_+\le2-a_K$.
\begin{itemize}
\item[(a)] For \emph{every} $\gamma\in[\sigma_-,\sigma_+]$ there are integers $R_k\to\infty$ such that every limit point of $\mu_{R_k}$ is of the form $\mu=F(\abs x)\,dx$, without atom, with $F$ positive, strictly decreasing and completely monotone, and satisfies \eqref{eq:noatom} with this $\gamma$. In particular $\mu([-t,t]^2)\le t$ for $t\le1$ and $\mu([-t,t]^2)\le t^{2-a_K}$ for $t\ge1$, for these $\mu$.
\item[(b)] Let $\lambda>2/a_K-1$, and let $(\gamma_1,\gamma_2)$ be \emph{admissible}, that is,
\begin{equation}\label{eq:admissible}
0<\gamma_1<1,\qquad 2-a_K<\gamma_2<2,\qquad \frac{(\gamma_2-1)(2-a_K-\gamma_1)}{(1-\gamma_1)(\gamma_2-2+a_K)}<\lambda ;
\end{equation}
such pairs exist if and only if $\lambda>2/a_K-1$. For all integers $n_j\to\infty$ there are, for $j$ large, real $x_j\in[n_j,\lambda n_j]$ such that every limit point $\mu$ of $\mu_{R_j}$, $R_j=\lfloor2^{x_j}\rfloor$, is as in Theorem~\ref{thm:noatom}\textup{(a)} with some $\gamma\in[\gamma_1,\gamma_2]$, which depends on $\mu$. So $\mu=F(\abs x)\,dx$ has no atom and is not constant, and
\begin{align*}
\mu([-t,t]^2)&\le t^{\gamma_1}\ (t\le1),& \mu([-t,t]^2)&\le t^{\gamma_2}\ (t\ge1),\\
F(r)&\le\tfrac14(r/\sqrt2)^{-(2-\gamma_1)}\ (r\le\sqrt2),& F(r)&\le\tfrac14(r/\sqrt2)^{-(2-\gamma_2)}\ (r\ge\sqrt2),
\end{align*}
and $\mathrm D(\mu')\ge\min(\kappa(\gamma_1),\kappa(\gamma_2))$ for the tangent $\mu'$ at half the scale; $\mu'$ and $\mathrm D(\cdot)$ are defined before Theorem~\ref{thm:noatom} (see also Proposition~\ref{prop:peaklimit}\textup{(f)} and Section~\ref{sec:window}).
\item[(c)] Along the scales of \textup{(a)} and of \textup{(b)}, $g(y_j)/g(z_j)\to1$ if $\abs{y_j}/R_j$ and $\abs{z_j}/R_j$ tend to the same $r\in(0,\infty)$, and $\liminf_jR_j^2\,g(R_je_1)/\chi_{R_j}\ge\gamma/8$, with $\gamma_1$ in place of $\gamma$ for the scales of \textup{(b)}.
\item[(d)] In the free state a tangent without atom exists if and only if $K\ge\beta_c$.
\end{itemize}
\end{corollary}
The last condition in \eqref{eq:admissible} says that the window is long enough for the pair: the closer $\gamma_1$ is to $1$ and $\gamma_2$ to $2-a_K$, the larger $\lambda$ has to be. The interval $[\sigma_-,\sigma_+]$ is a non-empty set of unknown numbers in $[1,2-a_K]$, possibly a single one. In (b) it is \emph{not} claimed that $\gamma$ lies in it; since $\gamma_1<1\le\sigma_-$ and $\gamma_2>2-a_K\ge\sigma_+$, the bounds $t$ and $t^{2-a_K}$ of (a) are not claimed for the limits in (b). What (b) gives in numbers is modest: at $K=5$ and $\lambda=638$, twice the threshold, admissible pairs close to the balanced one, that is, among the pairs with a given value of $\lambda(\gamma_1,\gamma_2)$ the one with $2^{\gamma_1}+2^{\gamma_2}=5$ and so $\kappa(\gamma_1)=\kappa(\gamma_2)$, which is the best for the bound on $\mathrm D(\mu')$, give $\mu([-t,t]^2)\le t^{0.0123}$ for $t\le1$ and $\mathrm D(\mu')\ge0.0064$; other admissible pairs have $\gamma_1$ up to $0.667$, with a weaker bound for $\mathrm D(\mu')$ (Section~\ref{sec:noatom}).
Not shown for the XY model: that every tangent is without atom, that the tangent is unique, that the good scales have positive density, a power law, and anything for $l\ge2$, for the Villain weight or for other Gibbs states.

\begin{remark}[Clock models: a limit without an atom]\label{rem:clockatom}
Let $l=1$, $q\ge2$, take the cosine weight, the free or the $0$-boundary state, and $K\ge\beta_c$.

\emph{Unconditional part.} This part has content only where $\sigma_-<2$ is known. Without any upper bound on $g$ we have $1\le\sigma_-\le2$, by Lemma~\ref{lem:shell} and $\chi_R\le(2R+1)^2$, and Lemma~\ref{lem:peaks} with Proposition~\ref{prop:peaklimit} for $\gamma=\sigma_-$ gives tangents without atom and with $\mu([-t,t]^2)\le t^{\sigma_-}$ for all $t>0$. If $\sigma_-<2$ they have a non-constant profile and \eqref{eq:noatom} holds with $\gamma=\sigma_-$. If $\sigma_-=2$, that is, where $\chi_R$ grows quadratically up to factors $R^{o(1)}$, they are $\frac14dx$, and the statement is empty; this is so for the $0$-boundary state in the ordered phase, where $g\to m_1^2>0$.
The condition $\sigma_-<2$ follows from a power-law decay rate of $g$; that $g\to0$ is not enough.

\emph{Conditional part.} \emph{If} $g(x)\le C\nrm x^{-a}$ for $x\ne0$ with some $0<a\le1$, then Corollary~\ref{cor:noatom}(a)--(c) holds for the clock model with $a$ in place of $a_K$ and $\lambda>2/a-1$. As in Remark~\ref{rem:clock}, this is conditional: we know of no printed upper bound of this kind for the cosine weight and general $q$.
\end{remark}
\space%
\subsection{Related work}\label{sec:related}
We record what is printed near these statements, as we read it.

\paragraph{Lattice kernels.} Qiu~\cite[Theorem~B(i)]{Qiu26a}: for a reflection-positive kernel on $\Z^3$, every tangent $\mu$ ``satisfies $\mu([-1,1]^3)=1$ and $O_\#\mu=\mu$ for every $O\in O(3)$'', and $\mu=c_0\delta_0+f\,dx$. The paper is a preprint; it reports a
formal verification of its main results in the Lean proof assistant, stated for $\R^3$ (its Appendix~C), which we have not inspected. Table~\ref{tab:qiu} lists what we take from it.

\paragraph{From one direction to all directions.} \emph{The inequality $g(x)\le g(\nrm x\,e_1)$}, which we use as Lemma~\ref{lem:axis-dom}(ii), is in print and is not claimed here. For the Ising ferromagnet it follows from the monotonicity of the two-point function in each coordinate, proved for the nearest-neighbour Ising model in an external field, and for lattice $P(\phi)$ models, by R.~Schrader~\cite[Corollaries~3.3 and~3.6, p.~2801]{Sch77}, to whom the later papers attribute it, and by Messager and
Miracle-Sol\'e~\cite[Corollary~1, (10)]{MMS77}; see also Hegerfeldt~\cite[Theorem~3.1]{Heg77} for even Ising ferromagnets with symmetric interactions, and Aizenman~\cite[Theorem~E.1]{Aiz25}. As stated it is in Sokal~\cite[(2.29)]{Sok82} for lattice $\varphi^4$ models and in Aizenman and Duminil-Copin~\cite[Proposition~5.1, (5.3)]{ADC21} for nearest-neighbour ferromagnetic models with
real spins under a growth condition. For the plane rotator Messager and Miracle-Sol\'e print coordinate monotonicity~\cite[Corollary~2]{MMS77}. Lees and Taggi~\cite[Theorem~2.1, (2.6)]{LT20}, extending~\cite{LT19}, prove it on the torus for a general reflection-positive functional with a translation-invariant two-point function, for odd $\nrm x$ from the mirrors through edges and for even $\nrm x$ if there are
also mirrors through vertices. Lemma~\ref{lem:axis-dom} uses the mirrors in the same way; it differs in the setting only, an abstract kernel on $\Z^2$ without a torus or a model.

\emph{The statement of Theorems~\ref{thm:axis} and~\ref{thm:axisD}} we did not find in what we read (Appendix~\ref{sec:searches} has the list). The nearest statements are these. (i) \emph{Orders of magnitude, critical Ising model, $d=2$:} Messager and Miracle-Sol\'e~\cite[Corollary~3]{MMS77} deduce $g(x)=O(\abs x^{-1/4})$ in every fixed direction from the known decay on the diagonal and monotonicity. No constant is
identified. (ii) \emph{Up to a bounded error, critical Ising model, $d=2$:} Pinson~\cite[(33)]{Pin12} obtains $\log g(x)=-\frac14\log\abs x+O(1)$ from the asymptotics on the axis and on the diagonal and Schrader's inequality~\cite{Sch77}; the error $o(1)$ of his theorem uses a Hirota difference equation, for which he credits Perk~\cite{Per80}, where it is the form that the identities~\cite[(10a), (10b)]{Per80} take at the critical temperature. (iii) \emph{$d=3$:} Qiu~\cite[Theorem~B(ii)]{Qiu26a} proves $(R_j^3/\chi_{R_j})(g(k_j)-g(l_j))\to0$ when
$k_j/R_j$, $l_j/R_j$ stay in a compact subset of $\R^3\setminus\{0\}$ and $\abs{k_j}/R_j-\abs{l_j}/R_j\to0$, and $g(k_j)/g(l_j)\to1$ for the Ising model along suitable scales~\cite[Proposition~6.6]{Qiu26a}. The analogue of Theorem~\ref{thm:axis} in $d=3$, for $0\le a<3$, follows from this in two lines (Remark~\ref{rem:d3}) and should be seen as a corollary of his theorem.
(iv) \emph{$d=3$, in frequency space, one exponent:} Lemma~4.1 of the preprint~\cite{Wan26}, headed ``A Coulomb limit from one axis'', concerns the Ising model on $\Z^3$: if the Fourier transform of the two-point function, suitably rescaled, tends to $t^{-2}$ along one axis, then it tends to $\abs p^{-2}$ for every $p\ne0$. The mechanism is close to that of Section~\ref{sec:axis}: one axis, coordinate and
diagonal mirrors, and the reciprocal of the transform. By its own statement the preprint was generated by OpenAI Codex, is unrefereed, and no part of it has been checked by a human.

\paragraph{Scales with a non-constant profile.} That some scales have a non-constant profile is elementary once $\chi_R$ lies between two powers with exponents strictly between $0$ and $2$ (Remark~\ref{rem:elementary}). The argument is a discrete analogue of a classical device of growth theory, P\'olya peaks of the first kind, a notion that~\cite[p.~403]{DS72} ascribes to Edrei, and characterised by Drasin and Shea~\cite{DS72}, that is, scales $2^x$ at which $\log_2\chi_{2^x}-\gamma x$ is, up to a small error, maximal over a long range of $x$ (see also \cite[p.~6]{BEH18} and~\cite[Section~5.1]{EZ26}). Theorem~\ref{thm:window} adds that such scales occur in every window of exponents
$[n,\lambda n]$, $\lambda>\lambda^*$, and Proposition~\ref{prop:lacunary} that $\lambda^*$ is optimal for the class of kernels, if $s<b$. We did not find these two statements in what we read (Appendix~\ref{sec:searches}). For the definition Bingham, Goldie and Teugels~\cite[p.~88]{BGT87} name, after P\'olya~\cite{Pol23}, the papers~\cite{Edr64,Edr65,She66}. The origin is in P\'olya~\cite[Theorems~III and~IV, pp.~170--172]{Pol23}, for sequences and without the word: if $0<r_1\le r_2\le\cdots\to\infty$ has exponent of convergence $\lambda>0$ and $0<\alpha<\lambda<\beta$, then for infinitely many $n$ one has $r_m/r_n>(m/n)^{1/\alpha}$ for all $m<n$ and $r_m/r_n>(m/n)^{1/\beta}$ for all $m>n$. Edrei~\cite[Lemma~1, p.~6]{Edr64}, who calls it a complement of a lemma of P\'olya, proves for a continuous, non-decreasing $G$ and $0<\sigma<\tau$ with $\limsup G(t)/t^\tau=\infty$ and $\liminf G(t)/t^\sigma=0$ that $G(t)/t^\tau\le G(r)/r^\tau$ for $t_0\le t\le r^{\tau/\sigma}$, for arbitrarily large $r$; this gives peaks on both sides of every order strictly between the lower order and the order, though the name does not occur there. In~\cite[pp.~81--82, 85--86]{Edr65} he defines the peaks under this name, with exponents that tend to the lower order, and proves that every continuous, non-decreasing, unbounded function of finite lower order has a sequence of them. Shea~\cite[Definition and Lemma~1, p.~208]{She66} defines the peaks of the second kind, with the reverse inequality, and proves that such a function has them of every finite order from the lower order to the order. Silverman~\cite[pp.~650--651]{Sil71} shows for such functions that peaks of orders outside this interval can occur (Theorem~1), that the orders of the peaks of one kind form an interval (Theorem~2), and that they obey bounds given by the growth ratios $G(\sigma t)/G(t)$ (Theorem~3). Theorem~\ref{thm:noatom} rests on the peak theorem itself. That theorem is printed (it is also~\cite[Theorem~2.5.2]{BGT87}): there are peaks of every finite order $\gamma$ between two indices of Drasin and Shea (defined in Section~\ref{sec:noatom}), and the interval between these contains that between the lower and the upper limit $\sigma_-,\sigma_+$ of $\log\chi_R/\log R$; Lemma~\ref{lem:peaks} is a special case of it, for non-decreasing functions and peaks of the first kind, with a proof that we include for completeness; we claim no novelty for it. For its form with windows, Proposition~\ref{prop:peakwindow}, we know of no printed statement with a peak on both sides in every window (for points of one-sided maximality see the theorem of Edrei and Fuchs quoted below), but we have made no search for it beyond the third search and the citation audit described in Appendix~\ref{sec:searches}, and it can be obtained from the printed proofs, up to the value of $N$, as follows. Drasin and Shea construct \emph{one-sided} peaks inside a given interval (proof of~\cite[Theorem~1a]{DS72}) and, in an application, find a point with a one-sided inequality in every interval $[x,Ax]$ with a fixed $A$~\cite[p.~410]{DS72}; neither is a peak on both sides in a window. The second is, as they say, essentially part~II of Theorem~5 of Edrei and Fuchs~\cite[p.~297]{EF59}. That theorem concerns the characteristic $T(r)$ of a meromorphic function for which the upper limit of $(N(r,0)+N(r,\infty))/T(r)$ is less than $\beta/(5\mathrm e(q+1))$, with an integer $q\ge0$ and $0<\beta\le\frac12$: if the order exceeds $q+1-\beta$, every interval $[x,35^{1/\beta}x]$, $x$ large, contains a point $s$ with $T(u)u^{-q-1+\beta}\le T(s)s^{-q-1+\beta}$ for all $u\in[x_0,s]$; if the lower order is less than $q+\beta$, every such interval contains a point $t$ with $T(v)v^{-q-\beta}\le T(t)t^{-q-\beta}$ for all $v\ge t$. So one-sided points in every interval of a fixed ratio are printed, under that hypothesis. The two parts exclude each other for the same $q$ and $\beta$~\cite[Corollary~5.1, pp.~297--298]{EF59}, so that a peak on both sides cannot be obtained by joining their points. Under the hypothesis of that theorem, for $q+\beta\le c\le q+1-\beta$, no large $r$ maximises $T(u)/u^c$ over $[35^{-1/\beta}r,35^{1/\beta}r]$~\cite[Lemma~3, pp.~318--319]{EF59}. Bingham, Goldie and Teugels, who follow the method of Drasin and Shea, likewise find one-sided peaks at distance at most $1$ from a given interval $[x_n,x_n+u_n]$ with $u_n\to\infty$, in the logarithmic variable (the location is in the proof of~\cite[Lemma~2.5.3, pp.~90--92]{BGT87}, not in the statement). Both works then obtain a peak on both sides from a left-sided peak and a right-sided peak of the same order further to the right, by taking a maximum between them (\cite[(2.4), p.~409]{DS72}, \cite[pp.~93--94]{BGT87}; the same step is in~\cite[pp.~654--655]{Sil71}, and a step of the same kind, with a range on the right in which the bound holds in place of a right-sided peak, in~\cite[p.~7]{Edr64}). They do this along sequences and state nothing about windows. If one cuts a window into intervals of a fixed length and applies these two steps to them, one obtains a peak on both sides in the window, of an order $\gamma\in[\gamma_1,\gamma_2]$, as soon as an interval on which $\log_2\chi_{2^x}$ has mean slope at least $\gamma$ is followed, at any distance, by one with mean slope at most $\gamma$ plus a small tolerance. If there is no such pair, the mean slopes are first below $\gamma_1$, then increase from $\gamma_1$ to $\gamma_2$ in a bounded number of intervals, and then stay above $\gamma_2$, and the two bounds \eqref{eq:LU} exclude this when $\lambda>\lambda(\gamma_1,\gamma_2)$ and $n$ is large. So for every $\lambda>\lambda^*$ every window $[n,\lambda n]$ with $n$ large contains a peak on both sides, of an order in a fixed interval $[\gamma_1,\gamma_2]\subset(0,2)$; with \eqref{eq:identity} this gives also the first statement of Theorem~\ref{thm:window}. No compactness argument is needed, and the bound that results has the form \eqref{eq:peakN}, with another $N$ of the same order $A^3/\epsilon^2$. (One AI system sketched this derivation, and a second one wrote it out in full and tested it numerically on an example; it is not reproduced here.) So these statements are within reach of the method of Drasin and Shea. What we did not find in these two works, nor in~\cite{Pol23,EF59,Edr64,Edr65,She66,Sil71} as far as we read them, is the statement for every window with a peak on both sides, the constant $\lambda^*$ and its optimality, and the explicit bounds of Propositions~\ref{prop:sharp} and~\ref{prop:peakwindow}. The printed statements nearest to Theorem~\ref{thm:window} that we know are two. One is a theorem of Aizenman and Duminil-Copin~\cite[Theorem~5.12]{ADC21} for a class of nearest-neighbour ferromagnetic models on $\Z^d$, $d>2$: for $\alpha>2$ and $n^\alpha\le N\le\xi$, with $\xi$ the correlation length, at least $c\log_2(N/n)$ of the scales $k$ with $n\le2^k\le N$ are regular in the sense defined there, which includes $\chi_{2m}\ge(1+c)\chi_m$ for $m=2^k$. The other, which includes the plane, is due to Panis~\cite[Proposition~7.5]{Pan23}: for Ising models on $\Z^d$ with reflection-positive couplings between $c\abs x^{-d-\alpha}$ and $C\abs x^{-d-\alpha}$, with $\alpha>0$ if $d\ge3$, $0<\alpha\le1$ if $d=2$ and $0<\alpha<1$ if $d=1$, for $\gamma>2$ and $1\le n^\gamma\le N\le L(\beta)$, with the sharp length $L(\beta)$ defined there and $\beta\le\beta_c$, at least $c_1\log_2(N/n)$ scales between $n$ and $N$ are regular in a weaker sense, which again includes $\chi_{2m}\ge(1+c)\chi_m$; the nearest-neighbour models of this paper are not among his models. In both statements the windows have the same shape as here, and a positive fraction of the scales is obtained; the conclusion on $\chi$ is that it grows, and nothing is said that excludes a constant profile. That the tangents of a measure need not be unique is known for general measures: tangent measures were introduced by Preiss~\cite{Pre87}, as credited in~\cite[p.~2217]{ONe95}, and O'Neil~\cite{ONe95} constructed a measure on $\R^d$ for which, at almost every point, every non-zero locally finite Borel regular measure is a tangent measure; this is so for a typical Radon measure, as O'Neil showed in his thesis (see~\cite[Theorem~1.1]{Sah14}, which gives another proof); Example~\ref{ex:Y} is a case with (K1)--(K5) and one exponent.

\paragraph{Continuum fields.} The idea of combining the coordinate and the diagonal mirrors goes back at least to Sokal~\cite{Sok82}, who worked with lattice approximations of $\varphi^4$ theories. He called the Euclidean invariance of the continuum limit
``an open question within the present approach'' (p.~319), noted that a spectral representation can also be derived from diagonal reflection positivity (p.~330), and wrote (pp.~374--375): ``Perhaps the method of
Streater [\dots] can be of some use. A first step might be to prove a Lorentz-invariant spectral condition for the 2-point function, by first proving a lattice analogue''. This is a suggestion, not a theorem. Streater~\cite{Str72} had proved
that for $P(\varphi)_2$ ``the Wightman functions are Lorentz invariant if the energy-momentum spectrum lies in the forward light-cone''. The manuscript~\cite{RPM1}, a ``hybrid of AI and human writing'' in a public repository, proves for every $d\ge2$ that a random distribution on $\R^d$ which is translation invariant, reflection positive in the coordinate and
diagonal hyperplanes, and satisfies $\int e^{F(\chi)}d\mu(F)\le e^{C(\nrm{\chi}_{L^1}+\nrm{\chi}^2_{L^2})}$ has $O(d)$-invariant correlations away from coincidences (in this formula $\mu$ is the law of the random distribution $F$, and $\chi$ is a test function). As its authors remark, for a centred Gaussian law the last condition forces the covariance form to be bounded on $L^2$; so power laws $\abs x^{-a}$, $0<a<2$, in $d=2$
are not covered, and these are the case of interest here. Qiu~\cite[Theorem~1.1]{Qiu26b} treats random fields on $\R^3$ under a local moment bound, for correlations of every order. Duch~\cite[Theorem~1]{Duc26} proves Euclidean
invariance of translation-invariant measures on $\mathcal S'(\R^2)$ that are reflection positive in both coordinate lines and satisfy the integration-by-parts identity of the $\Phi^4_2$ model, with regularity and integrability assumptions.
These are preprints or manuscripts, not peer-reviewed as far as we know. None of them states a result for tangents of lattice kernels on $\Z^2$.

\paragraph{Reflection positivity for planar heights.} The closest work in method on $\Z^2$ is Section~4 of the preprint~\cite{OAI-AT} (author given as OpenAI, 6 October 2026). It precedes~\cite{Qiu26a} and is not peer-reviewed as far as we know. For the height function of the six-vertex model
with weights $(1,1,c)$, $1<c\le2$, it uses reflection positivity in axial and in diagonal lines of sites, and states that every subsequential scaling limit of the covariance, on test functions of integral zero, is a positive multiple of
$\log(1/\abs{x-y})$ \cite[Proposition~4.6]{OAI-AT}. The two mirror families enter as here, through one spectral representation for each. The angular step is different: the fourth harmonic $\cos4\theta$ has, up to a controlled error, a non-negative average
against each Cauchy kernel of the representation, it changes sign between the two frames, and a bound on the height fluctuations uniform in the scale makes these averages, called the angular defect there, summable over scales. This forces the density $\abs p^{-2}$. The argument uses the
logarithmic size of the covariance; it is not stated for two-point functions with power-law decay, and our theorems do not apply to height functions, whose covariance is not a kernel satisfying (K1). For heights on the triangular lattice, with sixfold symmetry in place of a second family of mirrors, the
same defect is used in~\cite[Section~4.3]{OAI-Lip}.

\paragraph{Solvable models.} For the symmetric Ising model at the critical temperature, asymptotic isotropy of the two-point function was conjectured by Cheng and Wu~\cite[Appendix~A, p.~732]{CW67}, who compare its asymptotics on the diagonal~\cite[(A47)]{CW67} with that on an axis~\cite[(7.2)]{Wu66}; they add that most results of that appendix, the conjecture included, were known to Onsager. For the critical Ising model on $\Z^2$, Pinson~\cite{Pin12} deduces $\log\av{\sigma_{(0,0)}\sigma_{(m,n)}}=-\frac14\log(m^2+n^2)^{1/2}+\mathrm{const}+o(1)$ from asymptotics along two directions and a Hirota equation (he credits Perk~\cite[(10a), (10b), pp.~4--5]{Per80} for it), and Chelkak, Hongler and Izyurov~\cite[Theorems~1.1, 1.2, Remark~2.26]{CHI} prove
conformal invariance of spin correlations. Duminil-Copin, Kozlowski, Krachun, Manolescu and Oulamara~\cite[Theorem~1.2]{DKKMO} prove asymptotic rotation invariance of the critical random-cluster model on $\Z^2$ for $1\le q\le4$, and deduce it for the correlations of the critical Potts models with $q\in\{2,3,4\}$ colours. For dimers,
Kenyon~\cite{Ken00,Ken01} proves conformal invariance of height fluctuations and convergence to the Gaussian free field. For the critical Ising and Potts two-point functions the results quoted are stronger than Theorem~\ref{thm:main}, and for the Ising model they contain Corollary~\ref{cor:axis}(a); those on dimers concern heights and are not comparable with ours. All of them use integrable structure.

\paragraph{Renormalisation group.} Rotation-invariant leading asymptotics are proved, without solvability, perturbatively around Gaussian or free-fermion points: Giuliani, Mastropietro and Toninelli~\cite[Theorem~1]{GMT} for the height variance of weakly interacting dimers;
Bauerschmidt, Park and Rodriguez~\cite[Theorem~1.1]{BPR} for the discrete Gaussian model at high temperature, whose scaling limit is a multiple of the Gaussian free field; Falco~\cite[Theorem~2.1]{Fal13} for fractional-charge correlations of the lattice Coulomb gas of small activity on its transition line. Closest to the models of this paper is the theorem of
Park and Wu~\cite[Theorem~1.1]{PW26} (preprint): for the Villain model on $\Z^2$ and $n\in\Z\setminus\{0\}$ there is $\beta_0(n)$ such that for $\beta\ge\beta_0(n)$
\begin{equation}\label{eq:PW}
\av{e^{in(\theta_x-\theta_y)}}=C\abs{x-y}^{-n^2/(2\pi\beta_{\mathrm{eff}})}\bigl(1+O(1/\log\abs{x-y})\bigr). \end{equation}
\emph{For that model and that range of temperatures, Theorem~\ref{thm:main} gives less}: invariance of tangents and no asymptotics. What it adds lies outside: the cosine weight and the clock models with either weight. Theorem~\ref{thm:main} applies to the Villain model at the other couplings as well, but there we know a lower bound that excludes the tangent $\delta_0$ only for large $K$ (Section~\ref{sec:content}).

\paragraph{Preprints on the XY model.} Three preprints whose author is given as OpenAI, not peer-reviewed as far as we know, bear on the XY model. \cite[Theorem~1.2]{OAI-BKT}: for the Villain and XY models at sufficiently low temperature on a square with zero boundary angles, the normalised spin field converges to an imaginary exponential of the
Dirichlet Gaussian free field. \cite[Theorem~1.1]{OAI-field}: the same type of limit for the XY model at the critical temperature. \cite[Theorem~1.1]{OAI-log}: at the critical temperature the infinite-volume two-point function along a coordinate axis is $B\,r^{-1/4}(\log r)^{1/8}(1+o(1))$; the statement is for sites separated along a coordinate axis.
The first two concern the scaling limit of the field in a finite domain, to which Theorem~\ref{thm:main} does not apply. The third, if confirmed, gives precise asymptotics at one coupling, along the axis, and Theorem~\ref{thm:axis} then extends them to all directions (Corollary~\ref{cor:axis}(b)). None of them concerns clock models. Apart from that conditional corollary we do not use them.

\paragraph{Before, here, after.} Before the present work, as far as the searches of Appendix~\ref{sec:searches} show, rotation invariance of two-point scaling limits on $\Z^2$ was available through solvability, through perturbative renormalisation-group analysis, and, for the logarithmic covariance of
a height function, through reflection positivity in two families of mirrors~\cite{OAI-AT}; Qiu's non-perturbative mechanism, which needs no information on the size of the two-point function, was available on $\Z^3$. For the critical Ising model monotonicity gives the upper order $O(\abs x^{-1/4})$ in every fixed direction from the decay on the diagonal~\cite[Corollary~3]{MMS77}, and $\log g$ up to a bounded error from the asymptotics on the axis and on the diagonal together~\cite[(33)]{Pin12}; the exact asymptotics in all directions were available, as far as we found, only with the help of integrability.

What is shown here is, first, that Qiu's mechanism works in the plane, where the frequency that keeps the three-dimensional argument away from the singularity at $p=0$ is missing, and that its hypotheses hold for clock and XY models at every coupling. Second, the same angular argument, applied to the reciprocal of a L\'evy symbol instead of a Fourier density, gives a pointwise statement: for a kernel with the hypotheses of Theorem~\ref{thm:axisD}, among them (K1)--(K5) and decay of power type on the axis, the axis determines the plane to leading order.
Third, for the XY model at and above its critical coupling the first theorem is not empty: scaling limits with a non-constant, strictly decreasing profile exist, and among them limits without an atom at the origin, along scales found in every window $[R,R^\lambda]$ with $R$ large, for a fixed $\lambda$. Together these supply one ingredient, the angular one, of a description of massless phases, and, under the hypotheses of Theorem~\ref{thm:axis} or of Theorem~\ref{thm:axisD}, they reduce the leading asymptotics of the two-point function in the plane to those on a line.

What is missing for the rest is listed in Section~\ref{sec:open}. The most useful next input would be a regularity statement on the axis alone, for example two-sided bounds with one exponent, or the left half of \eqref{eq:doubling} with some $a_2<8$, for the XY model or for a clock model with $q\ge5$: by Corollary~\ref{cor:axis}(c) it would imply pointwise isotropy at large distance.

\subsection{Overview of the proofs}\label{sec:overview}
\begin{figure}[t]
\centering\includegraphics[width=0.98\textwidth]{fig_chain.pdf}
\caption{The proof of Theorem~\ref{thm:main}. Each family of mirrors gives its own spectral representation of the \emph{same} tangent; the two are compatible only if the tangent is rotation invariant. In the first box $h$ is a local average of $g$, over the $5\times5$ block around a site (Lemma~\ref{lem:smooth}).}\label{fig:chain}
\end{figure}

This subsection explains the arguments without proofs; Figure~\ref{fig:chain} shows the architecture for Theorem~\ref{thm:main}. The other theorems follow after it, each in a paragraph of its own.

\emph{Two spectral representations of one object.} Reflection positivity in the lines orthogonal to a direction $n$ makes the translation along $n$ a self-adjoint contraction on a Hilbert space built from $g$. Put real weights on finitely many sites of a line orthogonal to $n$, and the same weights on a parallel line. The correlation of the two, as a function of the distance of the lines, is therefore a sequence of moments of a positive measure, the spectral measure of the translation (on the lattice this is used at even distances and for a local average of $g$). The construction is that of Osterwalder and Schrader~\cite[Section~4.1]{OS73}, \cite{OS75}; for lattice kernels compare~\cite[Proposition~3.2]{FILS1}, and at fixed transverse momentum~\cite[Proposition~5.3]{ADC21}. In the scaling limit it becomes a Laplace transform $\int e^{-tE}\rho(dE)$, where $t$ is the distance, $E\ge0$, and the positive measure $\rho$ depends on the weights. We have this for $n=e_1$ and for $n=(e_1-e_2)/\sqrt2$, for the same function. In frequency space it says: if
$\G$ is the Fourier transform of a tangent (off $p=0$), then for each of the two directions $n$, with $e\perp n$ a unit vector, each $\kappa\ne0$ and each $\omega\ne0$,
\begin{equation}\label{eq:ov-stieltjes}
\G(\omega n+\kappa e)=b+\int_{[0,\infty)}\frac{\xi(ds)}{\omega^2+s},\qquad b\ge0,\ \xi\ge0 , \end{equation} where the number $b$ and the measure $\xi$ depend on $n$ and $\kappa$.
Such a function of $Z=\omega^2$ extends holomorphically to the complement of the negative real axis, with a bound that depends only on its value at one point.

\emph{An entire function of the angle.} Put $p=e^{\tau}(\cos\theta,\sin\theta)$ and average $\G(p)$ over $\tau$ with a Gaussian weight centred at $a$; call the result $\Psi(\theta)$. Let $\alpha\in\{0,-\pi/4\}$ be the angle of $n$. The point $p$ has the coordinates $\omega=e^\tau\cos(\theta-\alpha)$ and $\kappa=e^\tau\sin(\theta-\alpha)$, so that $Z=\omega^2=\kappa^2\cot^2(\theta-\alpha)$. Take $\log\abs\kappa$ in place of $\tau$ as the variable of integration. At fixed $\kappa\ne0$ the angle then enters only through the ratio $z:=Z/\kappa^2=\cot^2(\theta-\alpha)$ and through the centre of the Gaussian weight, and in both places $\theta$ can be made complex. As a function of $z$, \eqref{eq:ov-stieltjes} has the same form as in $Z$, with $\xi$ rescaled. So the representation continues $\Psi$ to complex $\theta$ in the vertical strips between the lines $\re\theta\in\alpha+\frac\pi2\Z$. The lines for the two values of $\alpha$ interlace (Figure~\ref{fig:strips}), so the strips cover the plane and the pieces glue to an
entire function. It has period $\pi/2$, by the symmetry of the square, and it grows at most like $e^{2\abs{\im\theta}}$: as $\abs{\im\theta}$ grows, $z=\cot^2(\theta-\alpha)$ tends to $-1$, a point of the singular half-line, near which the right side of \eqref{eq:ov-stieltjes} is at most of order $1/\abs{\im z}$; and in the shaded bands of Figure~\ref{fig:strips} $\abs{\im z}$ is of order $e^{-2\abs{\im\theta}}$. An entire function of period $\pi/2$ has only the harmonics $e^{im\theta}$ with $4\mid m$, and
a bound of order $e^{2\abs{\im\theta}}$, with $2<4$, kills all of them but $m=0$. So $\Psi$ is constant, for every centre $a$ and every width of the Gaussian; when the width tends to $0$, $\Psi(\theta)$ tends to $\G(e^a\cos\theta,e^a\sin\theta)$, and so $\G$ is radial.

\emph{Why the three-dimensional argument does not apply as it stands.} In~\cite{Qiu26a} the angular step is carried out in a plane of $\R^3$ at a fixed non-zero value $z_0$ of the third frequency. The points $(e^\tau\cos\theta,e^\tau\sin\theta,z_0)$ stay at distance at least
$\abs{z_0}$ from the origin, where the Fourier transform is bounded, and all estimates are uniform in $\tau$; the case $z_0=0$ is reached at the end by continuity. In the plane there is no such spectator. The path of integration comes arbitrarily close to $p=0$, where only
\begin{equation}\label{eq:ov-bound}
\abs{\G(p)}\le A\max(1,\abs p^{-2})
\end{equation}
is available, and where $\G$ is unbounded in the cases of interest: a tangent proportional to $\abs x^{-a}$ with $0<a<2$ has $\G$ proportional to $\abs p^{a-2}$.

\emph{What replaces it.} The average is Gaussian in $\tau=\log\abs p$, and a Gaussian integrates $e^{-2\tau}$. Let $\sigma$ be its width. In the variable $w=\log\abs\kappa=\tau+\log\abs{\sin(\theta-\alpha)}$ the weight is centred at $a+\log\abs{\sin(\theta-\alpha)}$, and
\begin{equation}\label{eq:ov-gauss}
\int\frac{e^{-(w-a-\log\abs{\sin(\theta-\alpha)})^2/(2\sigma^2)}}{\sqrt{2\pi\sigma^2}}\;e^{-2w}\,dw=e^{2\sigma^2-2a}\,\abs{\sin(\theta-\alpha)}^{-2}. \end{equation} For complex $\theta$ the logarithm of $\pm\sin(\theta-\alpha)$ in the weight is continued analytically; its imaginary part is less than $\frac\pi2$ in modulus and costs a factor that depends on $\sigma$ only, so that \eqref{eq:ov-gauss} remains the relevant integral. The singularity costs the factor $\abs{\sin(\theta-\alpha)}^{-2}$. This factor is bounded on compact subsets of each strip, which is what holomorphy needs, and it is at most $8$ on the part of each strip that is used for the growth bound. So the exponent $2$ in the growth bound is unchanged, and the harmonic gap $4$ still wins.
The Fourier estimates have to be redone with the powers of $d=2$; there $\abs p^{-2}$ is not locally integrable, just as $\abs p^{-3}$ is not in $d=3$, but it is only tested against functions vanishing at $0$, and $\abs p\,\abs p^{-2}$ is integrable in the plane.

\emph{A worked case.} Let the tangent be $c\abs x^{-a}dx$, $0<a<2$, so that $\G(p)=c'\abs p^{-2\nu}$ with $\nu=1-a/2\in(0,1)$. On the line $\{\omega n+\kappa e\}$, $\kappa\neq0$, for \emph{any} direction $n$,
\[
\G=c'(Z+\kappa^2)^{-\nu}=c'\,\frac{\sin\pi\nu}{\pi}\int_0^\infty\frac{t^{-\nu}\,dt}{Z+\kappa^2+t},\qquad Z=\omega^2,
\]
which is \eqref{eq:ov-stieltjes} with $b=0$. At fixed $Z=1$ and $\kappa=e^w$ the value is $c'(1+e^{2w})^{-\nu}$, which is bounded in $w$. But what is fixed in the strip coordinates is the ratio $z=Z/\kappa^2$; at $z=1$, that is, at $p=e^w(n+e)$ with $Z=e^{2w}$, the value is $c'2^{-\nu}e^{-2\nu w}$, unbounded as $w\to-\infty$. This is the loss of uniformity that \eqref{eq:ov-gauss} absorbs.
In the other direction, the two families of conditions are restrictive:

\begin{example}\label{ex:Qc}
Let $\G_c(p)=(p_1^4+c\,p_1^2p_2^2+p_2^4)^{-s}$ with $c>-2$ and $0<s\le\frac12$. It is $\Bt$-invariant, positive and homogeneous of degree $-4s\ge-2$, and it is radial if and only if $c=2$. On an axial line $p=(\omega,\kappa)$ it equals $(Z^2+c\kappa^2Z+\kappa^4)^{-s}$. If $-2<c<2$ the quadratic has a pair of non-real zeros,
at which $\G_c$ has branch points; so \eqref{eq:ov-stieltjes}, which implies holomorphy off the negative axis, fails. On a diagonal line $p=(\omega+\kappa,\,\kappa-\omega)/\sqrt2$ one finds $\G_c=\text{const}\cdot(Z^2+c'\kappa^2Z+\kappa^4)^{-s}$ with $c'-2=-4(c-2)/(c+2)$, so
\eqref{eq:ov-stieltjes} fails if $c>2$. Both representations can hold only at the isotropic point $c=2$.
\end{example}

\begin{figure}[t]
\centering\includegraphics[width=0.92\textwidth]{fig_strips.pdf}
\caption{The complex $\theta$-plane. Dashed lines bound the strips of the axial representation, dotted lines those of the diagonal one; they interlace. Shaded: the bands in which the respective representation is used for the growth bound; there $\abs{\sin(\theta-\alpha)}^{-2}\le8$. The rectangle is the contour that eliminates the harmonic $e^{im\theta}$, $m\in4\Z\setminus\{0\}$ (drawn for $m>0$).
After Figure~1 of~\cite{Qiu26a}.}\label{fig:strips}
\end{figure}

\emph{Lattice points.} For Theorem~\ref{thm:points} the convergence of measures has to be improved to a convergence of functions. The site mirrors bound differences of $g$ along lattice vectors, but in the axial directions only for steps of even length, and Example~\ref{ex:checker} shows that $g$ may then oscillate between the two sublattices. The bond mirror makes the axial translation a non-negative operator and gives the bound for all steps.
So the change of $g$ over a distance that is small compared with $\abs x$ is a small fraction of the largest value of $g$ outside a box whose size is of the order of $\abs x$. Together with a bound for the sum of $g$ over a block, which follows from positive definiteness, this gives part (a) (for (a) the site mirrors suffice, since the same argument applies to a local average of $g$), and it shows that the functions $R^2g(R\,\cdot)/\chi_R$ converge, along the subsequence of a tangent, uniformly on compact sets off the origin, to $F(\abs x)$. Two sites at the same rescaled distance therefore have the same limit, which is (b). For the ratio in (c) and (d) one needs $F>0$, that is, a tangent other than $\delta_0$, and this is what the growth of the box sums provides.

\emph{From the axis to the plane.} For Theorem~\ref{thm:axisD} the obvious route is to combine rotation invariance of the tangents with the values on the axis. This works for $a<2$ (Section~\ref{sec:axis-second}), but for $a\ge2$ the only tangent is $\delta_0$ and the box sum forgets the tail. So we normalise by the axis: the functions $y\mapsto g(Ry)/A(R)$ have limits $f$, uniformly on compact sets off the origin,
because the axis dominates, $g(x)\le A(\nrm x)$. One has $f(e_1)=1$, and it remains to show that $f$ is radial. The table lists the steps.
\begin{center}\small
\begin{tabular}{p{5.1cm}p{9.9cm}}
\toprule
step & purpose\\
\midrule
$f$ inherits both positivities (Lemma~\ref{lem:axis-pos}) & for each family of lines, with $t$ the distance from the mirror and $u$ the position along it: the differences of $f$ in $t$, of every order and with alternating signs, are positive definite functions of $u$\\
multiply by $\abs x^{-\delta}$ (Lemmas~\ref{lem:axis-pow}, \ref{lem:axis-schur}) & $\abs x^{-\delta}$ has the same positivity and Schur's theorem preserves it; the new decay exponents lie strictly between $2$ and $4$\\
symbol $\Theta(p)=\int\abs x^{-\delta}f(x)(1-\cos p\cdot x)\,dx$ (Lemma~\ref{lem:axis-symbol}) & exponents between $2$ and $4$ make it finite; on each line with $\kappa\ne0$ it is a positive constant plus $\int\frac Z{Z+s}\eta(ds)$ with a positive measure $\eta$, $Z=\omega^2$\\
reciprocal $1/\Theta$ (Lemma~\ref{lem:axis-recip}) & it has the form \eqref{eq:ov-stieltjes} on both families of lines, and is at most $C\max(1,\abs p^{-2})$\\
rigidity (Proposition~\ref{prop:rigidity}) & $1/\Theta$ is radial\\
uniqueness (Lemma~\ref{lem:axis-back}) & the symbol determines $\abs x^{-\delta}f$, so $f$ is radial\\
\bottomrule
\end{tabular}
\end{center}
The conditions $a_2<4$ and $a_2-a_1<2$ in Theorem~\ref{thm:axisD} are what is needed to choose $\delta>0$ with $a_1+\delta>2$ and $a_2+\delta<4$. In the pure case $f=\abs x^{-a}$ one has $\Theta=C\abs p^{a+\delta-2}$, with exponent in $(0,2)$. If (K5) holds, Theorem~\ref{thm:axis} is a corollary of Theorem~\ref{thm:axisD}: if $A(n)=n^{-a}L(n)(1+o(1))$ with $L$ slowly varying, then \eqref{eq:doubling} holds with $a_1=\max(0,a-\epsilon)$ and $a_2=a+\epsilon$ for every $\epsilon>0$, and a small $\epsilon$ will do because $a<4$. Without (K5) the even and the odd sites have to be treated separately; each class has its own limit, and regular variation on the axis makes the two limits equal (Proposition~\ref{prop:onemirror}).

The condition $g\ge0$ enters this argument only through $\Theta>0$ off the origin. It can be avoided (Section~\ref{sec:axis-signed}; Theorem~\ref{thm:axis-ext-intro} is stated without it): by the third step $\Theta$ is non-decreasing in the modulus of each coordinate, in the axial and in the diagonal frame, and if it vanished at one point $p\ne0$, the integral that represents it on the axis would vanish identically, and the monotonicities would then make it vanish everywhere. The condition $a<4$ can be replaced by $a<8$, as in Theorem~\ref{thm:axis-ext-intro}, if two more Taylor terms are subtracted in the symbol and the argument of Proposition~\ref{prop:rigidity} is applied to the symbol itself; the harmonic $\cos4\theta$, which this leaves, has opposite signs in the two frames and is excluded by comparing them (Section~\ref{sec:axis-ext}). There $f$ is multiplied by the Bessel function $K_0(\abs x)$ and not by a power. It has the same positivity, is only logarithmically singular at the origin and decays exponentially, so that one exponent serves at the origin and at infinity; therefore no condition on $a_2-a_1$ is needed. The condition $a<8$ cannot be replaced by $a\le8$. The harmonic $\cos8\theta$ has the same sign on the axes and on the diagonals, and
Section~\ref{sec:axis-range} constructs a kernel with (K2)--(K5) that is asymptotic to a positive multiple of $\cos8\theta\,\abs x^{-8}$; adding a multiple of a positive, asymptotically radial kernel gives a counterexample with (K1). Multiplication by a radially asymptotic kernel with the exponent $a-8$ gives counterexamples for every $a>8$ (Corollary~\ref{cor:axis-above}).

\emph{A non-constant profile.} For Theorem~\ref{thm:window} suppose that along a long window of scales all profiles are nearly constant. A tangent with constant profile is $c\,\delta_0+(1-c)\frac14dx$, and under a doubling of the scale it moves to one with a smaller atom: the flat part gains weight. So within the window the measures $\mu_R$ are first close to $\delta_0$, where $\chi_R$ hardly grows, and then,
after a bounded number of doublings, close to $\frac14dx$, where $\chi_R$ grows like $R^2$. The bounds \eqref{eq:LU} limit the length of both stretches, and together the length of the window.

\emph{No atom.} For Theorem~\ref{thm:noatom} the scale is chosen by a maximum. Fix $\gamma$ and let $R=2^x$, where $x$ nearly maximises $\log_2\chi_{2^y}-\gamma y$ over a long interval of $y$ around $x$. Then $\chi_{tR}$ is at most about $t^\gamma\chi_R$ for all $t$ in a long range, and in the limit $\mu([-t,t]^2)\le t^\gamma$ for all $t>0$. As $t\to0$ this excludes an atom, and for $t>1$ it excludes the growth $t^2$ of the uniform measure. If a window contained no such $x$ for any $\gamma$ in $[\gamma_1,\gamma_2]$, then $\log_2\chi_{2^y}$ would have to grow in it first with a slope
below $\gamma_1$ and then with a slope above $\gamma_2$, and the two bounds \eqref{eq:LU} again limit the length. This is why the window constant $\lambda^*$ is the same.

\emph{The models.} For Theorem~\ref{thm:models} one works in finite boxes that are symmetric under a mirror. A site mirror cuts no bond: given the spins on the mirror, the spins on its two sides are independent and are exchanged by the reflection, so that the form in (K4) is the mean of a square. A bond mirror cuts the bonds that it bisects, and the sum in (K5) is non-negative because the edge weight has positive Fourier coefficients.
Correlation inequalities of Ginibre's type give (K1), and they show that the boxes adapted to the different mirrors have the same infinite-volume limit; so all conditions hold for one and the same $g$. For the truncated kernel $g^T$ the conditions (K2)--(K5) follow in the same way, and only (K1) needs a further argument.

\paragraph{Four complements.} The following statements complete the results above; they are stated and proved in the body of the paper.
\begin{itemize}
\item \emph{Which orders occur.} For a kernel with (K1)--(K4), Proposition~\ref{prop:orders} says for which $\gamma\in[0,2]$ there is a tangent $\mu$ with $\mu([-t,t]^2)\le t^\gamma$ for all $t>0$: for those between two indices $\rho_*\le\rho^*$ of the growth of $\chi_R$, defined in Section~\ref{sec:noatom}. No tangent has an atom if and only if $\rho_*>0$. For the XY model at $K\ge\beta_c$ we do not know whether $\rho_*>0$ (Section~\ref{sec:open}, question~1).
\item \emph{Explicit windows.} Proposition~\ref{prop:sharp} gives the first statement of Theorem~\ref{thm:window} with explicit $\eta$ and $n_0$. Its proof is elementary and uses only (K1) and \eqref{eq:LU}.
\item \emph{Clock harmonics.} For the truncated kernels $g^T$ of Table~\ref{tab:models}, also where (K1) is not proved, the passage from the axis to the plane holds for exponents below $8$ \emph{if} the axis values satisfy the hypothesis of Theorem~\ref{thm:axis-ext-intro}(a). This is conditional: we have verified that hypothesis for no $g^T$ with $m_l>0$ (Remark~\ref{rem:signed-clock}).
\item \emph{The hypotheses.} Section~\ref{sec:axis-nec} asks which hypotheses of Theorem~\ref{thm:axis-ext-intro} can be omitted. (K3) is redundant. In part (b) one of the two conditions (K5) and (K4) for $e_1$ is enough. In part (a) (K5) is needed, and (K4) for $e_1$ is needed only if $a_2\ge4$. In both parts the diagonal mirror cannot be omitted, and examples in which the axis values vary regularly with exponent $a$, for every $a\in[0,8)$, show that (K2) cannot be omitted if, as in Definition~\ref{def:kernel}, positivity is required for real coefficients only.
\end{itemize}

\paragraph{Organisation, and how to read the paper.} The introduction gives the results and the reasons. Section~\ref{sec:defs} discusses the hypotheses and shows by two examples that they cannot simply be dropped. Section~\ref{sec:proof} contains the complete proof of Theorems~\ref{thm:main} and~\ref{thm:points}; Table~\ref{tab:qiu} compares it lemma by lemma with~\cite{Qiu26a}. Section~\ref{sec:axis} proves
Theorems~\ref{thm:axis} and~\ref{thm:axisD}, the first of them at this place with the additional assumption (K5); the proof is in Sections~\ref{sec:axis-lim}--\ref{sec:axis-end}, which use from Section~\ref{sec:proof} only Lemmas~\ref{lem:transfer}, \ref{lem:diff} and~\ref{lem:O1g} and Proposition~\ref{prop:rigidity} (Lemma~\ref{lem:O1g}(ii) also uses the lattice walk in the proof of Lemma~\ref{lem:reg}). Section~\ref{sec:axis-signed} removes the condition $g\ge0$ from these two theorems, and Section~\ref{sec:axis-range} shows that their conclusion can fail for every exponent from $8$ on. Section~\ref{sec:axis-ext} extends them to every exponent below $8$, again without the condition $g\ge0$, and the second also without the right half of \eqref{eq:doubling}, and so proves Theorem~\ref{thm:axis-ext-intro}, part (b) again with (K5). Section~\ref{sec:axis-nec} shows that (K5) can be omitted in Theorem~\ref{thm:axis} and in part (b), and examines the other hypotheses. Section~\ref{sec:models} proves
Theorem~\ref{thm:models}, and Section~\ref{sec:content} the statements on content. Section~\ref{sec:open} contains a summary and open questions. The proofs were checked by AI systems acting as referees, in part on copies with a deliberately planted error, and not by peer review; the last changes of the text have not been refereed. Appendix~\ref{sec:howchecked} says how the work was produced, what was checked and what was not, Appendix~\ref{app:dep} has a table of dependencies, Appendix~\ref{app:kl} a complement on the form of the tangents, and Appendix~\ref{app:examples} the proofs for the examples of Section~\ref{sec:content}.
\space%
\section{The hypotheses}\label{sec:defs}

\paragraph{All mirrors.} Let $\D=\Bt e_1\cup\Bt(e_1-e_2)$, the $4$ axial and $4$ diagonal lattice vectors, and define $\vartheta_v$, $H_v$ for $v\in\D$ as for $e_1$ and $e_1-e_2$. If $v=Pv_0$ with $P\in\Bt$ then $\vartheta_v=P\vartheta_{v_0}P^{-1}$ and $H_v=PH_{v_0}$, so by (K2) the inequality in (K4) holds for every $v\in\D$,
and (K5) holds for the images of the bond mirror under $\Bt$. As only differences of sites enter, the same holds for the lattice translates of the mirrors. Sites on a site mirror are allowed in (K4). By (K3) and $g(0)=1$, and since $g$ is even by (K2), $\abs g\le1$.

\paragraph{Where the hypotheses come from.} If $g(x-y)=\av{Y(\theta_x)\cdot Y(\theta_y)}$ is the two-point function of a translation-invariant state, (K3) is automatic, and (K4), (K5) are the statements $\av{\mathcal F\cdot\vartheta\mathcal F}\ge0$ for linear combinations $\mathcal F$ of the $Y(\theta_x)$ with $x$ on one side of the mirror. This is
reflection positivity as in the work of Fr\"ohlich, Israel, Lieb and Simon~\cite{FILS1,FILS2}, for two inequivalent families of lines. Reflection positivity was introduced in quantum field theory by Osterwalder and Schrader~\cite[condition (E2), p.~88]{OS73}, \cite{OS75}; it has been a basic tool for lattice systems since the work of Fr\"ohlich, Simon and Spencer~\cite{FSS76} and~\cite{FILS1}, see~\cite[p.~4]{FILS1} and~\cite[Section~1.3]{Qiu26a}.

\paragraph{What each hypothesis does.} (K3) enters through a bound on box sums (Lemma~\ref{lem:block}). The two site mirrors (K4) give the two spectral representations, and already on the lattice neither can be omitted from (K1)--(K4) in the pointwise bound of Lemma~\ref{lem:pointwise} (Example~\ref{ex:axes}).
(K2) gives the period $\pi/2$ of the angular function, hence the gap $4$ between harmonics; it cannot be omitted (Example~\ref{ex:noK2} and the remark after it). (K1) makes $\mu_R$ a positive measure, and in the proof of Theorem~\ref{thm:axisD} it makes the symbol of a limit positive; there it can be replaced by $g(0)=1$ (Theorem~\ref{thm:axis-signed}). (K5) is a hypothesis of Theorems~\ref{thm:points}, \ref{thm:axisD}, \ref{thm:axis-signed}(a) and~\ref{thm:axis-ext}(a), and of the other statements that name it. Our first proofs of Theorems~\ref{thm:axis}, \ref{thm:axis-signed}(b) and~\ref{thm:axis-ext}(b) use it as well, but these statements hold without it (Proposition~\ref{prop:onemirror}(i)). Two examples show that the hypotheses are not decorative; for Theorem~\ref{thm:axis} see also Section~\ref{sec:axis-hyp}. Not all of them are independent: (K3) follows from (K2) and either half of (K4) (Lemma~\ref{lem:redundant}), and Section~\ref{sec:axis-nec} shows where (K5) or the axial half of (K4) can be omitted in the passage from the axis to the plane. We keep (K3) in the lists for convenience.

\begin{example}[Checkerboard: \textup{(K5)} is needed for lattice points]\label{ex:checker}
Let $g(x)=1$ if $x_1+x_2$ is even and $g(x)=0$ otherwise. With $\epsilon(x)=(-1)^{x_1+x_2}$ we have $g(x-y)=\frac12(1+\epsilon(x)\epsilon(y))$, and $\epsilon(\vartheta_vy)=\epsilon(y)$ for every $v\in\D$, so also $g(x-\vartheta_vy)=\frac12(1+\epsilon(x)\epsilon(y))$. Both are positive semidefinite, and (K1)--(K4) hold.
(K5) fails: for the points $(1,0),(2,0)$ the matrix is $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$. The only tangent is $\frac14dx$, in agreement with Theorem~\ref{thm:main}, and $\chi_{2R}/\chi_R\to4$; but $g(k)-g(l)=\pm1$ for $k,l$ of opposite parity, however far away. So parts (b)--(d) of Theorem~\ref{thm:points} are false without (K5).
\end{example}

\begin{example}[Axes and diagonals: neither site mirror suffices alone]\label{ex:axes}
Let $g(x)=\frac12(\ind\{x_1=0\}+\ind\{x_2=0\})$. (K1) and (K2) are clear, and (K3) holds since $\ind\{x_i=y_i\}$ is positive semidefinite. For $x_1,y_1\ge0$ we have $\ind\{x_1+y_1=0\}=\ind\{x_1=0\}\ind\{y_1=0\}$, so (K4) holds for $v=e_1$; if $x_1,y_1\ge1$ then $x_1+y_1-1\ge1$, and (K5) holds.
(K4) fails for $v=e_1-e_2$: for the points $(0,0),(1,0)$ the matrix is $\bigl(\begin{smallmatrix}1&1/2\\1/2&0\end{smallmatrix}\bigr)$, with determinant $-\frac14$. Here $\chi_R=2R+1$, and the tangent is $\frac14(\delta_0(dx_1)dx_2+dx_1\delta_0(dx_2))$, which has the symmetry of the square and is not rotation invariant.
So (K1)--(K3), (K5) and the axial half of (K4) do not suffice. The bound of Lemma~\ref{lem:pointwise} fails as well. It concerns the average $h$ of $g$ over the $5\times5$ block around a site, with the weights given in Lemma~\ref{lem:smooth}, for which $h\ge(3/8)^2g$ and $\sum_{\Lambda_R}h\le\chi_{R+2}$, because $g\ge0$. Here $\sup_{\nrm x\ge r}g(x)=\frac12$, so $\sup_{\nrm x\ge r}h(x)\ge\frac9{128}$, for every $r\ge1$, while $\chi_{\lfloor r\rfloor+2}/r^2\to0$.

The kernel $\tilde g(x)=\frac12(\ind\{x_1=x_2\}+\ind\{x_1=-x_2\})$ has the other half of (K4) only. (K1)--(K3) hold as before. In the coordinates $x_1-x_2$ and $x_1+x_2$ the mirror $\vartheta_{e_1-e_2}$ changes the sign of the first, so (K4) holds for $v=e_1-e_2$ by the argument just given. It fails for $v=e_1$: for the points
$(0,0),(1,1)$ the matrix is again $\bigl(\begin{smallmatrix}1&1/2\\1/2&0\end{smallmatrix}\bigr)$. (K5) fails as well: for the points $(1,0),(1,1)$ the matrix is $\bigl(\begin{smallmatrix}0&1/2\\1/2&0\end{smallmatrix}\bigr)$. Again $\chi_R=2R+1$ and $\sup_{\nrm x\ge r}\tilde g(x)=\frac12$, so that the bound of Lemma~\ref{lem:pointwise} fails, and the tangent, carried by the two diagonals, is not rotation invariant.
So (K1)--(K3) and the diagonal half of (K4) do not suffice. The example does not show that the axial half of (K4) is needed once (K5) is assumed; for this see Example~\ref{ex:noaxial}.
\end{example}
\space%
\section{Proof of the kernel theorems}\label{sec:proof}
Throughout this section $g$ satisfies (K1)--(K4). Letters $C,C',c$ denote constants that may change from line to line and depend only on $g$ unless indicated.
The strategy, the order of the steps and most of the lemmas are Qiu's~\cite{Qiu26a}. We give complete proofs because the constants and powers depend on the dimension, and because his text is
a preprint. Table~\ref{tab:qiu} says what corresponds to what.

\begin{table}[ht]
\centering\small
\begin{tabular}{p{4.6cm}p{4.3cm}p{6.1cm}}
\toprule
here & in~\cite{Qiu26a} ($\Z^3$) & what changes\\
\midrule
Lemma~\ref{lem:transfer} & Lemma~2.1, Corollary~2.2 & nothing\\
Lemma~\ref{lem:diff} & Lemma~2.4 & nothing\\
Lemma~\ref{lem:block} & Lemma~2.5 & constant $8\to4$\\
Lemma~\ref{lem:smooth}, \ref{lem:reg} & Lemmas~5.1, 5.2, Propositions~2.7, 5.3 & one tensor factor and one generator fewer\\
Lemma~\ref{lem:pointwise} & Lemma~2.8 & $r^{-3}\to r^{-2}$\\
Lemma~\ref{lem:same} & Lemma~5.4 & nothing\\
Proposition~\ref{prop:density} & Proposition~3.1 & nothing\\
Proposition~\ref{prop:laplace} & Proposition~3.2 & transverse line instead of plane\\
Proposition~\ref{prop:fourier} & Proposition~3.3 & $\abs p^{-3}\to\abs p^{-2}$\\
Lemmas~\ref{lem:line}, \ref{lem:stieltjes}, \ref{lem:M} & Lemmas~4.1, 4.2, eq.~(4.3) & nothing\\
Proposition~\ref{prop:rigidity} & Theorem~4.3 & \textbf{no spectator frequency}: domination by \eqref{eq:G2} replaces the uniform bounds\\
Section~\ref{sec:conclusion} & Theorem~4.3 (end), Theorem~B(i) & plane rotations directly\\
Lemma~\ref{lem:cm} & (not stated) & complete monotonicity\\
Theorem~\ref{thm:points}(b), (c), (d) & Corollary~4.4; Proposition~6.6 & positivity of $F$ from Lemma~\ref{lem:cm}, for every kernel; there from the Messager--Miracle-Sol\'e inequalities~\cite{MMS77}, for the Ising model\\
\bottomrule
\end{tabular}
\caption{Correspondence with the three-dimensional proof.}\label{tab:qiu}
\end{table}

\subsection{Lattice estimates}\label{sec:lattice}
Reflection positivity turns the translation by $v$ into a contraction; this gives derivative bounds for $g$ in the directions $v\in\D$ in terms of the size of $g$ at a comparable distance.

\begin{lemma}[Transfer operator]\label{lem:transfer}
Fix $v\in\D$. For finitely supported $a,b:H_v\to\R$ put $\ip ab_v=\sum_{x,y\in H_v}a(x)b(y)g(x-\vartheta_vy)$ and $(T_va)(x)=a(x-v)$, so that $T_v[x]=[x+v]$ for unit masses.
\begin{itemize}
\item[(i)] $\ip\cdot\cdot_v$ is positive semidefinite, $T_v$ is symmetric and $\ip{T_va}{T_va}_v\le\ip aa_v$. So $T_v$ induces a self-adjoint contraction on the Hilbert space obtained by quotient and completion.
\item[(ii)] If $v$ is diagonal, the spectrum of $T_v$ is contained in $[0,1]$.
\item[(iii)] For finitely supported $a$ on $H_v$ and $n\ge0$, $\sum_{x,y}a(x)a(y)g(x-\vartheta_vy+2nv)=\ip a{T_v^{2n}a}_v=\int_{[0,1]}\lambda^n\,\nu_a(d\lambda)$ with a positive measure $\nu_a$ of mass at most $(\sum\abs a)^2$.
\end{itemize}
\end{lemma}
This is Lemma~2.1(i), (ii) and Corollary~2.2 of~\cite{Qiu26a}, in the plane. The construction, and the argument for (i), by which the Schwarz inequality is iterated against a growth bound, are those of Osterwalder and Schrader~\cite[Section~4.1, (4.6)--(4.9), pp.~91--92]{OS73} for the time translations of a Euclidean field theory. Their second paper corrects a later step of the first and uses this construction again~\cite[pp.~282, 291]{OS75}. In one dimension, on the lattice, the argument is in~\cite[Proposition~3.2, pp.~10--11]{FILS1}; see also the book~\cite{GJ87}, which we could not obtain and to which~\cite[Section~1.7]{Qiu26a} refers. We include a proof in the form we use.
\begin{proof}
Note $H_v+v\subset H_v$. Since $\vartheta_vv=-v$, $\ip{[x]}{T_v[y]}_v=g(x-\vartheta_vy+v)=\ip{T_v[x]}{[y]}_v$: symmetry. Positivity is (K4). Let $m_j=\ip{T_v^ja}{T_v^ja}_v$. Then $0\le m_j\le(\sum\abs a)^2$ since $\abs g\le1$, and
$m_j^2=\ip{T_v^{j-1}a}{T_v^{j+1}a}_v^2\le m_{j-1}m_{j+1}$. If $m_0=0$ then $m_1=0$. If $m_1>m_0>0$, the ratios $m_{j+1}/m_j$ are non-decreasing and larger than a number exceeding $1$, so $m_j$ grows geometrically, which contradicts boundedness. So $m_1\le m_0$, which is (i).
For (ii) take $v=e_1-e_2$, by (K2). As $\vartheta_ve_1=e_2$, $x-\vartheta_vy+v=(x+e_1)-\vartheta_v(y+e_1)$, and $x+e_1,y+e_1\in H_v$. So $\ip a{T_va}_v$ is again a form as in (K4), hence $\ge0$ on a dense set. (iii) is the spectral theorem for $T_v^2\ge0$ at the vector $a$, with $\vartheta_v(2nv)=-2nv$.
\end{proof}

For a function $k$ on $\Z^2$ let $\Delta_wk(x)=k(x+w)-k(x)$ and $U_k(r)=\sup_{\nrm x\ge r}\abs{k(x)}$.

\begin{lemma}[Difference bound]\label{lem:diff}
Let $v\in\D$, $x\in H_v$, $k=\lfloor x\cdot v/\abs v^2\rfloor\ge6$, and let $l,j\ge1$ be integers; assume that $l$ is even or $v$ is diagonal. Then $\abs{\Delta^j_{lv}g(x)}\le(3jl/k)^j\,U_g(2\lfloor k/3\rfloor)$.
\end{lemma}
\begin{proof}
Put $y=x-kv$, so $0\le y\cdot v<\abs v^2$, and $a=\lfloor k/3\rfloor$. Since $\ip{[y]}{T_v^n[0]}_v=g(y+nv)$,
\[
\Delta^j_{lv}g(x)=\ip{[y]}{T_v^k(T_v^l-1)^j[0]}_v=\ip{T_v^a[y]}{T_v^{k-2a}(T_v^l-1)^jT_v^a[0]}_v .
\]
Here $\ip{T_v^a[y]}{T_v^a[y]}_v=g(y-\vartheta_vy+2av)$, and $y-\vartheta_vy=cv$ with $c\in[0,2)$, so the argument has $\nrm\cdot\ge2a$; similarly $\ip{T_v^a[0]}{T_v^a[0]}_v=g(2av)$. Both are at most $U_g(2a)$. For $t$ in the spectrum of $T_v$, either
proviso gives $\abs{1-t^l}=1-\abs t^l\le l(1-\abs t)$. With $n=k-2a\ge k/3$ the operator norm of the middle factor is at most $\sup_{0\le s\le1}s^nl^j(1-s)^j\le l^j\bigl(\tfrac j{n+j}\bigr)^j\le(3jl/k)^j$.
\end{proof}

\begin{lemma}[Block bound]\label{lem:block}
Let $k:\Z^2\to[0,\infty)$ be even and positive definite, and $\chi^k_m=\sum_{\Lambda_m}k$. For integers $m\ge1$ and $b\in\Z^2$, $\sum_{\nrm{x-b}\le m/2}k(x)\le4\chi^k_m$. Hence $\chi^k_{AR}\le4(2A+1)^2\chi^k_R$ for integers $A,R\ge1$, and
$\chi^k_{2R}\le64\,\chi^k_R$ for even $R$.
\end{lemma}
This is Lemma~2.5 of~\cite{Qiu26a} in the plane. Estimates of this kind for non-negative positive definite functions are known. Efimov, Ga\'al and R\'ev\'esz~\cite[Theorem~2, Lemma~2 and its proof]{EGR17} have one on $\R$ for translated intervals, by the same argument, positive definiteness applied to the difference of an indicator function and its translate; Gorbachev and Tikhonov~\cite[Theorem~1]{GoT18} treat convex bodies in $\R^n$ centred at the origin (the doubling condition at the origin), and quote an earlier discrete version, on $\Z_q$, due to Gorbachev.
\begin{proof}
Let $B=[0,m)^2\cap\Z^2$. Positive definiteness applied to $\ind_B-\ind_{B+b}$, and evenness, give
\[
\sum_{u\in B,\,u'\in B+b}k(u'-u)\le\sum_{u,u'\in B}k(u-u')\le m^2\chi^k_m .
\]
The left side is $\sum_xk(x)\prod_{i}(m-\abs{x_i-b_i})_+\ge(m/2)^2\sum_{\nrm{x-b}\le m/2}k(x)$. For the consequences cover $\Lambda_{AR}$ by $(2A+1)^2$ sets $\{\nrm{x-b}\le R/2\}$; for even $R$, $\Lambda_{2R}$ is covered by $16$ of them, with $b\in\{\pm\frac R2,\pm\frac{3R}2\}^2$.
\end{proof}

So the measures $\mu_R$ are bounded on compact sets, uniformly in $R$. The kernel $g$ itself may oscillate between sublattices (Example~\ref{ex:checker}), because $T_v$ can have negative spectrum for axial $v$. The next lemma removes the oscillation by averaging, and keeps the moment property that is needed later.

\begin{lemma}[Smoothing]\label{lem:smooth}
Let $\nu_1=(1,4,6,4,1)/16$ on $\{-2,\dots,2\}$, $\nu=\nu_1\otimes\nu_1$, $\omega_1=(1,2,1)/4$ on $\{-1,0,1\}$, $\omega=\omega_1\otimes\omega_1$, so that $\nu=\omega*\omega$, and
\[
h(z)=\sum_c\nu(c)g(z+c)=\sum_{b,b'}\omega(b)\omega(b')g(z+b-b').
\]
\begin{itemize}
\item[(a)] $h$ takes values in $[0,1]$, is $\Bt$-invariant and positive definite, and $(3/8)^2g\le h$. So $U_g\le(8/3)^2U_h$ and $h(0)\ge9/64$.
\item[(b)] Let $v\in\{e_1,e_1-e_2\}$ and let $a$ be real and finitely supported on $\Gamma_v=v^\perp\cap\Z^2$. Then $n\mapsto\sum_{x,y}a(x)a(y)h(x-y+2(n+1)v)$, $n\ge0$, is the moment sequence of a finite positive measure on $[0,1]$.
\item[(c)] $\Delta_{e_1}h(x)=\sum_c\kappa(c)\Delta_{2e_1}g(x+c)$ with $\kappa=\kappa_1\otimes\nu_1$, $\kappa_1=(1,3,3,1)/16$ on $\{-2,-1,0,1\}$; $\sum\kappa=\frac12$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) $\nu$ is a probability with $\nu(0)=(3/8)^2$, and $\sum_{i,j}c_ic_jh(x_i-x_j)$ is the form (K3) for the points $x_i+b$ with weights $c_i\omega(b)$. (b) Let $x,y\in\Gamma_v$, which are fixed by $\vartheta_v$. As $\omega\circ\vartheta_v=\omega$,
\[
h(x-y+2(n+1)v)=\sum_{b,b'}\omega(b)\omega(b')\,g\bigl((x+v+b)-\vartheta_v(y+v+b')+2nv\bigr).
\]
The points $x+v+b$ lie in $H_v$, since $\abs{b\cdot v}\le\abs v^2$ for $b\in\{-1,0,1\}^2$. So the sum in (b) is $\ip{\mathcal A}{T_v^{2n}\mathcal A}_v$ with $\mathcal A=\sum_{x,b}a(x)\omega(b)[x+v+b]$, and Lemma~\ref{lem:transfer}(iii) applies.
(c) Summation by parts: the coefficient of $g(x+c)$ on the left is $(\nu_1(c_1-1)-\nu_1(c_1))\nu_1(c_2)$, and $16(\nu_1(c-1)-\nu_1(c))=(-1,-3,-2,2,3,1)=16(\kappa_1(c-2)-\kappa_1(c))$ for $c=-2,\dots,3$.
\end{proof}

From here on $U=U_h$, $\chi_R=\chi^h_R=\sum_{\Lambda_R}h$, and $\chi^g_R$ denotes the box sum of $g$ (called $\chi_R$ in Section~\ref{sec:intro}).

\begin{lemma}[Regularity of $h$]\label{lem:reg}
Let $A_0=72^4\cdot\frac{64}9=191102976$ and $r\ge48$.
\begin{itemize}
\item[(O1)] If $\nrm x\ge r$ and $\nrm z\le r/A_0$, then $\abs{h(x+z)-h(x)}\le A_0\,(\nrm z/r)\,U(r/A_0)$.
\item[(O2)] If $v\in\D$, $x\cdot v\ge r$, $1\le j\le4$ and $1\le l\le r/A_0$, then $\abs{\Delta^j_{2lv}h(x)}\le A_0\,(l/r)^j\,U(r/A_0)$.
\end{itemize}
\end{lemma}
\begin{proof}
(O2): $\Delta^j_{2lv}h(x)=\sum_c\nu(c)\Delta^j_{2lv}g(x+c)$ with $(x+c)\cdot v\ge r-4$, so $k=\lfloor(x+c)\cdot v/\abs v^2\rfloor\ge r/3\ge6$ and $2\lfloor k/3\rfloor\ge r/6$. Lemma~\ref{lem:diff} with the even step $2l$ gives the bound $(18jl/r)^jU_g(r/6)\le72^4(l/r)^j(8/3)^2U(r/6)$.

(O1): By (K2) let $x_1=\nrm x$, $x_2\ge0$. Write $z=a_1e_1+a_2(e_1+e_2)$ with $a_2=z_2$, $a_1=z_1-z_2$, so $\abs{a_1}+\abs{a_2}\le3\nrm z\le r/8$ for $\nrm z\le r/24$. Walk from $x$ to $x+z$ by unit steps $\pm e_1$, then $\pm(e_1+e_2)$. Every visited site $w$ has $\nrm{w-x}\le r/8$, so
$w\cdot e_1\ge7r/8$ and $w\cdot(e_1+e_2)\ge3r/4$. A diagonal step is $\sum_c\nu(c)\Delta_{e_1+e_2}g(w+c)$; Lemma~\ref{lem:diff} with $l=j=1$ applies with $k\ge(\frac{3r}4-4)/2-1\ge r/4$ and $2\lfloor k/3\rfloor\ge r/9$, and bounds it by $(12/r)U_g(r/9)$. An axial step is, by
Lemma~\ref{lem:smooth}(c), $\sum_c\kappa(c)\Delta_{2e_1}g(w+c)$; Lemma~\ref{lem:diff} with $l=2$, $j=1$ and $k\ge\frac{7r}8-4\ge r/2$ bounds it by $\frac12\cdot(12/r)U_g(r/9)$. Adding at most $3\nrm z$ steps, $\abs{h(x+z)-h(x)}\le36(\nrm z/r)(8/3)^2U(r/9)=256(\nrm z/r)U(r/9)$. Finally $U$ is non-increasing and $A_0\ge256$.
\end{proof}

The next lemma is where the power $2$ of the dimension enters. It is a Harnack-type argument: where $h$ is large it is large on a whole block, and blocks are controlled by Lemma~\ref{lem:block}.

\begin{lemma}[Pointwise bound]\label{lem:pointwise}
$U(r)\le C\,\chi_{\lfloor r\rfloor}/r^2$ for all real $r\ge1$. In particular $\sup_{\nrm x\ge\alpha R}h(x)\le C\alpha^{-2}\chi_R/R^2$ for $0<\alpha\le1$, $\alpha R\ge1$.
\end{lemma}
\begin{proof}
Let $V(r)=r^2U(r)/\chi_{\lfloor r\rfloor}$, $M=2A_0^2$ and $\delta=1/(4A_0M)$. Let $r\ge r_1:=\max(48A_0,1/\delta)$ and $U(r)>0$.
If $U(r/A_0)\le M\,U(r)$, pick $\nrm x\ge r$ with $h(x)\ge\frac34U(r)$. By (O1), $\abs{h(x+z)-h(x)}\le A_0\delta\,U(r/A_0)\le\frac14U(r)$ for $\nrm z\le\delta r$, so $h\ge\frac12U(r)$ on at least $(\delta r)^2$ sites within distance $\lfloor r\rfloor/2$ of $x$. Lemma~\ref{lem:block} with $m=\lfloor r\rfloor$ gives
$\frac12(\delta r)^2U(r)\le4\chi_{\lfloor r\rfloor}$, that is $V(r)\le8\delta^{-2}$. If $U(r/A_0)>M\,U(r)$ then $V(r)\le(A_0^2/M)V(r/A_0)=\frac12V(r/A_0)$, as $\chi$ is non-decreasing. Iterating until the argument is below $r_1$, where $V\le r_1^2/h(0)$, we get $V\le\max(8\delta^{-2},r_1^2/h(0))$.
\end{proof}

\begin{lemma}\label{lem:same}
$\chi_R/\chi^g_R\to1$, and $\int\psi\,d\mu^h_R-\int\psi\,d\mu^g_R\to0$ for $\psi\in\Cc(\R^2)$, where $\mu^h_R=\chi_R^{-1}\sum_xh(x)\delta_{x/R}$ and $\mu_R^g$ is \eqref{eq:muR}.
\end{lemma}
\begin{proof}
$\chi_R=\sum_yg(y)(\nu*\ind_{\Lambda_R})(y)$, and $\nu*\ind_{\Lambda_R}$ has values in $[0,1]$, is $1$ on $\Lambda_{R-2}$ and $0$ off $\Lambda_{R+2}$. The layer between has $O(R)$ sites, so by Lemmas~\ref{lem:smooth}(a) and~\ref{lem:pointwise}
$\abs{\chi_R-\chi^g_R}\le CR\,U_g(R-2)\le CR\,U(R-2)\le C\chi_R/R$. Next, $\sum_xh(x)\psi(x/R)=\sum_yg(y)\sum_c\nu(c)\psi((y-c)/R)$ differs from $\sum_yg(y)\psi(y/R)$ by at most the modulus of continuity of $\psi$ at $2\sqrt2/R$ times the $g$-sum over a box of side $O(R)$, which is $O(\chi^g_R)$ by Lemma~\ref{lem:block}.
\end{proof}

So $g$ and $h$ have the same tangents, along the same sequences, and we work with $h$.

\subsection{Tangents and their two spectral representations}\label{sec:tangents}
Let $F_R(x)=R^2h(x)/\chi_R$, so that $\mu_R:=\mu_R^h=R^{-2}\sum_xF_R(x)\delta_{x/R}$.

\begin{proposition}[Compactness and density]\label{prop:density}
Every sequence $R_j\to\infty$ has a subsequence, still denoted $R_j$, and a continuous $f:\R^2\setminus\{0\}\to[0,\infty)$ with:
\begin{itemize}
\item[(a)] $\sup\{\abs{F_{R_j}(x)-f(x/R_j)}:x\in\Z^2,\ x/R_j\in Q\}\to0$ for each compact $Q\subset\R^2\setminus\{0\}$;
\item[(b)] $\mu_{R_j}\to\mu=c_0\delta_0+f\,dx$ vaguely, with $c_0\ge0$, $f\in L^1_{\mathrm{loc}}(\R^2)$ and $\mu([-1,1]^2)=1$; every tangent arises in this way;
\item[(c)] $f\circ P=f$ for $P\in\Bt$; $f(x)\le C$ for $\nrm x\ge1$; and for $L\ge1$, $v\in\D$, $x\cdot v\ge L$, $1\le m\le4$ and $0<t\le L/C$, $\abs{\Delta^m_{tv}f(x)}\le C(t/L)^m$.
\end{itemize}
\end{proposition}
\begin{proof}
Fix $\alpha\in(0,1]$. By Lemma~\ref{lem:pointwise}, $F_R(x)\le C\alpha^{-2}$ for $\nrm x\ge\alpha R$. By (O1) with $r=\alpha R$ and Lemma~\ref{lem:pointwise} at the radius $\alpha R/A_0$, $\abs{F_R(x+z)-F_R(x)}\le C_\alpha\nrm z/R$ for $\nrm x\ge\alpha R$, $\nrm z\le\alpha R/A_0$ and $R$ large. So the piecewise linear
interpolations of $x\mapsto F_R(Rx)$ are bounded and Lipschitz on $\{\nrm x\ge\alpha\}$, uniformly in $R$. The Arzel\`a--Ascoli theorem and a diagonal argument over $\alpha=2^{-m}$ give $f$ and (a). As the masses $\mu_R([-L,L]^2)$ are bounded for each $L$, a further subsequence converges vaguely to a Radon measure $\mu$. For
$\psi\in\Cc(\R^2\setminus\{0\})$, $\int\psi\,d\mu_{R_j}\to\int\psi f\,dx$ by (a) and Riemann sums, so $\mu=f\,dx$ off $0$, and $c_0:=\mu(\{0\})$. The boundary of $[-1,1]^2$ is compact, avoids $0$ and is Lebesgue-null, so $\mu([-1,1]^2)=\lim\mu_{R_j}([-1,1]^2)=1$. If a sequence already converges vaguely to a tangent, the construction applied to it represents that tangent.

(c) The symmetry comes from $h$; the bound from Lemma~\ref{lem:pointwise} with $\alpha=1$. For the differences fix the order $m\in\{1,2,3,4\}$, and let $x_j\in\Z^2$, $x_j/R_j\to x$ as $j\to\infty$, chosen with $x_j\cdot v\ge r:=LR_j/2$, and let $l_j$ be the positive integer nearest to $tR_j/2$; then $l_j\le r/A_0$ eventually if $t<L/(2A_0)$. By (O2) for differences of order $m$ and Lemma~\ref{lem:pointwise},
\[
\abs{\Delta^m_{2l_jv}F_{R_j}(x_j)}\le A_0(l_j/r)^mR_j^2\,U(R_j/(2A_0))/\chi_{R_j}\le C(t/L)^m .
\]
The points $(x_j+2il_jv)/R_j\to x+itv$ stay in a compact set avoiding $0$; pass to the limit by (a).
\end{proof}

Fix from now on a tangent $\mu=c_0\delta_0+f\,dx$ and the sequence $R_j$. For $v\in\{e_1,e_1-e_2\}$ let $n=v/\abs v$ and let $e$ be a unit vector orthogonal to $n$. The reflections $n\mapsto-n$ and $e\mapsto-e$ belong to $\Bt$, so $f(tn+ue)$ is even in $t$ and in $u$. For $\phi\in C_c^\infty(\R;\C)$ let
\[
A_\phi(u)=\int\phi(w+u)\overline{\phi(w)}\,dw,\qquad \Kf_\phi(t)=\int f(tn+ue)A_\phi(u)\,du\quad(t>0).
\]
$\Kf_\phi$ is the correlation, at distance $t$ along $n$, of a wave packet $\phi$ on the line $\R e$ with itself.

\begin{proposition}[Laplace representation]\label{prop:laplace}
There is a positive Borel measure $\rho_\phi$ on $[0,\infty)$ with $\int(1+E)^{-1}\rho_\phi(dE)<\infty$ and $\Kf_\phi(t)=\int_{[0,\infty)}e^{-tE}\rho_\phi(dE)$ for all $t>0$.
\end{proposition}
\begin{proof}
Let $b_v$ generate $\Gamma_v=v^\perp\cap\Z^2$ with $b_v=\abs v\,e$ up to sign (so $b_{e_1}=\pm e_2$, $b_{e_1-e_2}=\pm(e_1+e_2)$). Put $c_R(i)=\frac{\abs v}R\phi(i\abs v/R)$ for $i\in\Z$ and
\[
\Kf_R(m)=\frac{R^2}{\chi_R}\sum_{i,i'}c_R(i)\overline{c_R(i')}\,h\bigl(2mv+(i-i')b_v\bigr),\qquad m\ge1 .
\]
The kernel $(i,i')\mapsto h(2mv+(i-i')b_v)$ is real and symmetric, so $\Kf_R(m)$ is the sum of the forms at $\re c_R$ and $\im c_R$, and Lemma~\ref{lem:smooth}(b) gives $\Kf_R(m)=\int_{[0,1]}\lambda^{m-1}\nu_R(d\lambda)$ with $\nu_R\ge0$ finite. Let $t_m=2m\abs v/R$ and $\tau_m=t_m-t_1$, and let $\rho_R$ be the image of
$\nu_R|_{(0,1]}$ under $\lambda\mapsto-\frac R{2\abs v}\log\lambda$. Then $\Kf_R(m)=\int e^{-\tau_mE}\rho_R(dE)$ for $m\ge2$.

If $m=m(R_j)$ with $t_m\to t>0$, then $\Kf_{R_j}(m)\to\Kf_\phi(t)$: by Proposition~\ref{prop:density}(a) this is the convergence of a double Riemann sum, whose points $t_mn\pm(i-i')\frac{\abs v}{R_j}e$ stay in a compact set avoiding $0$.

Fix $\gamma>0$ and choose $m(R)$ with $\tau_{m(R)}\to\gamma/2$. The measures $e^{-\gamma E}\rho_{R_j}$ have mass at most $\Kf_{R_j}(m(R_j))$ eventually, which is bounded, and mass at most $e^{-\gamma M/4}\Kf_{R_j}(m(R_j))$ on $[M,\infty)$. So they are tight. Extract weak limits $\rho^{(\gamma)}$ simultaneously for $\gamma=2^{-k}$, $k\in\mathbb N$. For $\gamma<\gamma'$,
$\rho^{(\gamma')}=e^{-(\gamma'-\gamma)E}\rho^{(\gamma)}$, so $\rho_\phi:=e^{\gamma E}\rho^{(\gamma)}$ does not depend on $\gamma$. Given $t>0$ take $\gamma=2^{-k}<t$ and $m$ with $t_m\to t$. Then $e^{-(\tau_m-\gamma)E}\to e^{-(t-\gamma)E}$ uniformly on $[0,\infty)$, hence $\Kf_{R_j}(m)\to\int e^{-tE}\rho_\phi(dE)$, and the representation follows. Finally
$\int_0^1\Kf_\phi\,dt\le\nrm{A_\phi}_\infty\int_{\abs x\le c}f\,dx<\infty$ for a suitable $c$, which says $\int E^{-1}(1-e^{-E})\rho_\phi(dE)<\infty$.
\end{proof}

We use $\hat\phi(x)=\int e^{-ix\cdot p}\phi(p)\,dp$. As $\mu$ may have a non-integrable tail, its Fourier transform is a distribution. The next proposition says that off $p=0$ it is a continuous function with a bound that reflects the dimension.

\begin{proposition}[Fourier density]\label{prop:fourier}
There is a real, continuous, $\Bt$-invariant function $\G$ on $\R^2\setminus\{0\}$ with $\abs{\G(p)}\le A\max(1,\abs p^{-2})$ and
\begin{equation}\label{eq:33}
\int\hat\phi\,d\mu=\int\G(p)\phi(p)\,dp\qquad\text{for every Schwartz function }\phi\text{ with }\phi(0)=0 .
\end{equation}
\end{proposition}
\begin{proof}
The idea is to cut $f$ into dyadic shells and use the fourth differences of Proposition~\ref{prop:density}(c) to bound the transform of each.

\emph{Cut-offs.} Let $\theta:\R^2\to[0,1]$ be smooth, radial and non-decreasing in $\abs x$, $\theta=0$ for $\abs x\le1$, $\theta=1$ for $\abs x\ge2$, and $\zeta_0(x)=\theta(x)-\theta(x/2)\ge0$, supported in $1\le\abs x\le4$. With $L$ running over the powers of $2$ that are at least $4$, $\sum_L\zeta_0(x/L)=\theta(x/4)$. Let $S_1,\dots,S_8$ be the closed sectors
$[k\pi/4,(k+1)\pi/4]$ enlarged by $\pi/24$ on both sides, and $S_i'$ the same with $\pi/12$. Let $(\eta_i)$ be a smooth partition of unity on $\R^2\setminus\{0\}$, homogeneous of degree $0$, with $\eta_i\ge0$ supported in $S_i$.
After a signed permutation, $S_i$ comes from $0\le\arg x\le\pi/4$. With $b_1=e_1$ and $b_2=e_1+e_2$, both in $\D$, we have $x\cdot b_1=\abs x\cos(\arg x)$ and $x\cdot b_2=\sqrt2\abs x\cos(\arg x-\frac\pi4)$, so $x\cdot b_1,x\cdot b_2\ge\abs x\cos\frac\pi3=\frac12\abs x$ on $S_i'$.

\emph{Decomposition.} $f=f\,(1-\theta(\cdot/4))+\sum_{L,i}f_{L,i}$ with $f_{L,i}(x)=\zeta_0(x/L)\eta_i(x)f(x)$, supported in $S_i\cap\{L\le\abs x\le4L\}$. The first term is supported in $\abs x\le8$ and integrable, so its transform is bounded and continuous. The atom contributes the constant $c_0$.

\emph{Fourth differences.} Let $D=S_i'\cap\{L/2\le\abs x\le8L\}$. For $x\in D$ and $b\in\{b_1,b_2\}$, $x\cdot b\ge L/4\ge1$, so Proposition~\ref{prop:density}(c) gives $\abs{\Delta^j_{tb}f(x)}\le C(t/L)^j$ for $1\le j\le4$ and $0<t\le L/(4C)$, and $0\le f\le C$ on $D$. Let $0<t\le c'L$ with $c'=\min(\frac1{50},\frac1{4C})$. The points $x+itb$, $0\le i\le4$, span a set of diameter at most
$4\sqrt2c'L<0.12L$, while $\supp f_{L,i}$ has distance at least $L\sin\frac\pi{24}>0.13L$ from the complement of $D$. So either all these points miss $\supp f_{L,i}$, or all lie in $D$, and then
\[
\Delta^4_{tb}f_{L,i}(x)=\sum_{j=0}^4\binom4j\Delta^j_{tb}f(x)\;\Delta^{4-j}_{tb}\bigl[\zeta_0(\cdot/L)\eta_i\bigr](x+jtb),\qquad\bigl|\Delta^{4-j}_{tb}[\zeta_0(\cdot/L)\eta_i]\bigr|\le C(t/L)^{4-j}.
\]
Hence $\abs{\Delta^4_{tb}f_{L,i}}\le C(t/L)^4$, on a set of area $O(L^2)$.

\emph{Transform of a shell.} Let $p\neq0$. Since $\max(\abs{p_1},\abs{p_1+p_2})\ge\abs p/\sqrt5$, some $b\in\{b_1,b_2\}$ (transported by the signed permutation) has $\abs{p\cdot b}\ge\abs p/\sqrt5$. If $L\abs p\ge\sqrt5\pi/c'$ take $t=\pi/\abs{p\cdot b}\le c'L$. The Fourier multiplier of $\Delta^4_{tb}$ at $p$ is $(-1-1)^4=16$, so
$\abs{\hat f_{L,i}(p)}\le\frac1{16}\nrm{\Delta^4_{tb}f_{L,i}}_{L^1}\le CL^2(t/L)^4\le CL^{-2}\abs p^{-4}$. If $L\abs p$ is smaller, $\abs{\hat f_{L,i}(p)}\le CL^2$. In all cases
\[
\abs{\hat f_{L,i}(p)}\le C\min\bigl(L^2,\,L^{-2}\abs p^{-4}\bigr).
\]
\emph{Sum.} Summing geometric series over $L\le1/\abs p$ and $L>1/\abs p$, $\sum_{L,i}\abs{\hat f_{L,i}(p)}\le C\abs p^{-2}$, and the tail over $L\ge M$ is at most $CM^{-2}\abs p^{-4}$, uniformly small on $\{\abs p\ge\epsilon\}$. So $\G:=c_0+(f(1-\theta(\cdot/4)))^\wedge+\sum_{L,i}\hat f_{L,i}$ is continuous off $0$ with the stated bound.

\emph{Identity.} \eqref{eq:33} holds for each piece by Fubini. The spatial sum converges because $\hat\phi$ decays rapidly and $\mu([-L,L]^2)$ grows at most polynomially, by Lemma~\ref{lem:block}. On the other side $\abs{\phi(p)}\le C\abs p$ near $0$, so $\abs{\phi}\sum\abs{\hat f_{L,i}}\le C\abs p^{-1}$ there, which is integrable in $\R^2$. As $\mu$ is even and $\Bt$-invariant, $\G$ is real and $\Bt$-invariant.
\end{proof}

\begin{lemma}\label{lem:line}
For $\phi\in C_c^\infty(\R;\C)$, with $\hat\phi(k)=\int e^{-ikw}\phi(w)\,dw$, and every $\omega\ne0$,
\begin{equation}\label{eq:41}
\int\abs{\hat\phi(k)}^2\,\G(\omega n+ke)\,\frac{dk}{2\pi}=c_0\nrm\phi_2^2+\int_{(0,\infty)}\frac{2E}{\omega^2+E^2}\,\rho_\phi(dE).
\end{equation}
\end{lemma}
\begin{proof}
Let $\psi\in C_c^\infty(\R\setminus\{0\})$ be real. The function $\Phi(\omega n+ke)=\psi(\omega)\abs{\hat\phi(k)}^2/2\pi$ is Schwartz and vanishes at $0$, and $\hat\Phi(tn+ue)=\hat\psi(t)A_\phi(-u)$. By evenness of $f$ in $t$ and $u$, the left side of \eqref{eq:33} for $\Phi$ is $c_0\hat\psi(0)\nrm\phi_2^2+\int\hat\psi(t)\Kf_\phi(\abs t)\,dt$. Insert Proposition~\ref{prop:laplace}. For $E>0$,
$\int\hat\psi(t)e^{-E\abs t}dt=\int\psi(\omega)\frac{2E}{\omega^2+E^2}d\omega$, and for $E=0$, $\int\hat\psi=2\pi\psi(0)=0$. The exchange of integrals is allowed because $\int e^{-E\abs t}\abs{\hat\psi(t)}dt\le C_\psi/(1+E)$. So the two sides of \eqref{eq:41} have the same integral against every $\psi$. Both are continuous in $\omega\neq0$, since
$\G$ is bounded and continuous on $\{\abs p\ge\abs\omega/2\}$ and $\frac{2E}{\omega^2+E^2}\le C_\omega/(1+E)$ locally uniformly.
\end{proof}

The next lemma is Lemma~4.2 of~\cite{Qiu26a}. On the lattice, such representations at fixed transverse momentum are known for nearest-neighbour ferromagnetic models below the critical inverse temperature: Aizenman and Duminil-Copin~\cite[Proposition~5.3, (5.18)]{ADC21} print one for the axial direction, call it well known and refer to Glimm and Jaffe~\cite{GJ73} (a paper on the positivity of the $\varphi^4_3$ Hamiltonian, in which we did not find such a representation), and use the diagonal transfer matrix in the proof of their Proposition~5.4; Sokal~\cite[(2.37), p.~329, and Remark~2, p.~330]{Sok82} has the axial form for lattice $\varphi^4$ models with a mass gap and notes that an analogous one follows from diagonal reflection positivity.
\begin{lemma}[Stieltjes form on lines]\label{lem:stieltjes}
Let $\kappa\in\R$. For $Z>0$,
\begin{equation}\label{eq:42}
\G(\sqrt Z\,n+\kappa e)=b+\int_{[0,\infty)}\frac{\xi(ds)}{Z+s},\qquad b\ge0,\quad\xi\ge0,\quad\int\frac{\xi(ds)}{1+s}<\infty .
\end{equation}
In particular $\G\ge0$.
\end{lemma}
\begin{proof}
Let $\phi\in C_c^\infty(\R)$ with $\nrm\phi_2=1$ and $\phi_\ell(u)=\ell^{-1/2}e^{i\kappa u}\phi(u/\ell)$. The probability measures $\abs{\hat\phi_\ell(k)}^2dk/2\pi$ concentrate at $\kappa$ as $\ell\to\infty$. For $Z=\omega^2>0$ the points $\omega n+ke$ stay at distance at least $\omega$ from $0$, where $\G$ is bounded and continuous, so the left side of \eqref{eq:41} for $\phi_\ell$ tends to
$\G(\omega n+\kappa e)$. The right side is $\int_{[0,\infty]}k_Z\,d\zeta_\ell$ with $k_Z(s)=\frac{1+s}{Z+s}$, $k_Z(\infty)=1$, and $\zeta_\ell\ge0$ the sum of $c_0\delta_\infty$ and the image of $\frac{2E}{1+E^2}\ind_{E>0}\,\rho_{\phi_\ell}(dE)$ under $E\mapsto E^2$. As $k_1=1$, the masses of $\zeta_\ell$ converge to $\G(n+\kappa e)$. Let $\zeta$ be a weak limit point on
the compact space $[0,\infty]$. Every $k_Z$ with $Z>0$ is continuous there, so $\G(\sqrt Zn+\kappa e)=\int k_Z\,d\zeta$; put $b=\zeta(\{\infty\})$ and $\xi=(1+s)\zeta|_{[0,\infty)}$. Taking $n=e_1$ gives $\G\ge0$ where $p_1\ne0$, hence everywhere by continuity.
\end{proof}

\begin{lemma}\label{lem:M}
Let $\Omega=\C\setminus(-\infty,0]$ and $M(Z)=\max\bigl(1,\sup_{s\ge0}\frac{1+s}{\abs{Z+s}}\bigr)$.
\begin{itemize}
\item[(a)] A function $S$ of the form \eqref{eq:42} extends holomorphically to $\Omega$ with $\abs{S(Z)}\le S(1)M(Z)$. $M$ is bounded on compact subsets of $\Omega$, and $M(Z)\le3+4/\abs{\im Z}$ if $\abs{Z+1}\le\frac12$.
\item[(b)] Let $S_w$, $w\in\R$, be of this form, with $w\mapsto S_w(Z)$ continuous for each $Z>0$. Then $(w,Z)\mapsto S_w(Z)$ is continuous on $\R\times\Omega$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) $\abs{S(Z)}\le b+\int\frac{\xi(ds)}{\abs{Z+s}}\le M(Z)\bigl(b+\int\frac{\xi(ds)}{1+s}\bigr)$. If $\abs Z\le\rho$ and $\dist(Z,(-\infty,0])\ge d$ then $\abs{Z+s}\ge\max(d,s-\rho)$, so $\frac{1+s}{\abs{Z+s}}\le\frac{2\rho+2}d$ for $s\le2\rho+1$ and $\le2$ for $s>2\rho+1$. Let $\abs{Z+1}\le\frac12$: for $s\le3$ the ratio is at most $4/\abs{\im Z}$, and for $s>3$,
$\abs{Z+s}\ge s-\frac32\ge\frac s2$ and the ratio is at most $2+\frac2s\le3$. (b) By (a) the family is locally uniformly bounded on $W\times\Omega$ for compact $W$, because $S_w(1)$ is continuous in $w$. Let $w_j\to w$. Every subsequence of $S_{w_j}$ has a further one converging locally uniformly on $\Omega$ (Montel); the limit is holomorphic and equals $S_w$ on $(0,\infty)$, hence on $\Omega$. So $S_{w_j}\to S_w$ locally uniformly.
\end{proof}

\subsection{Angular rigidity in the plane}\label{sec:rigidity}
This is the step in which the plane differs from $\R^3$.

\begin{proposition}[Angular rigidity]\label{prop:rigidity}
Let $\G:\R^2\setminus\{0\}\to\R$ be continuous with
\begin{itemize}
\item[(C1)] $\G\circ P=\G$ for $P\in\Bt$;
\item[(C2)] $\abs{\G(p)}\le A\max(1,\abs p^{-2})$;
\item[(C3)] for $(n,e)=(e_1,e_2)$ and for $(n,e)=\bigl(\frac{e_1-e_2}{\sqrt2},\frac{e_1+e_2}{\sqrt2}\bigr)$ and every $\kappa\ne0$, the function $Z\mapsto\G(\sqrt Zn+\kappa e)$, $Z>0$, has the form \eqref{eq:42}.
\end{itemize}
Then $\G\circ O=\G$ for every $O\in O(2)$.
\end{proposition}
\begin{proof}
Fix $a\in\R$ and $\sigma>0$, and let $\gamma(\zeta)=(2\pi\sigma^2)^{-1/2}e^{-\zeta^2/(2\sigma^2)}$, an entire function. For real $x,\lambda,\mu$,
\begin{gather}
\abs{\gamma(x-\lambda-i\mu)}=e^{\mu^2/(2\sigma^2)}\gamma(x-\lambda),\label{eq:G1}\\
\int\gamma(x-\lambda)e^{-2x}dx=e^{2\sigma^2-2\lambda},\quad\text{hence}\quad\int\gamma(x-\lambda)\max(1,e^{-2x})\,dx\le1+e^{2\sigma^2-2\lambda}.\label{eq:G2}
\end{gather}

\emph{Step 1: the averaged profile.} For real $\theta$ let
\begin{equation}\label{eq:Psi}
\Psi(\theta)=\int_\R\gamma(\tau-a)\,\G(e^\tau\cos\theta,e^\tau\sin\theta)\,d\tau .
\end{equation}
By (C2) the integrand is dominated by $A\gamma(\tau-a)\max(1,e^{-2\tau})$, which does not depend on $\theta$ and is integrable by \eqref{eq:G2}. (In $\R^3$, at fixed $z_0\neq0$, the integrand is bounded; here it need not be bounded as $\tau\to-\infty$.) So $\Psi$ is continuous, and $\Psi(\theta+\frac\pi2)=\Psi(\theta)$ by (C1).

\emph{Step 2: strip coordinates.} Let $\alpha\in\{0,-\frac\pi4\}$, $n=(\cos\alpha,\sin\alpha)$, $e=(-\sin\alpha,\cos\alpha)$; these are the two pairs of (C3). Let $u=\theta-\alpha$ be real and in $I_k=(\frac{k\pi}2,\frac{(k+1)\pi}2)$, let $\epsilon=\sgn(\sin u)$, which is constant on $I_k$, and $s=\epsilon\sin u\in(0,1)$. Substitute $w=\tau+\log s$. Then
$e^\tau\cos u=\epsilon e^w\cot u$ and $e^\tau\sin u=\epsilon e^w$. The reflection $n\mapsto-n$ is in $\Bt$, so
\begin{equation}\label{eq:44}
\Psi(\theta)=\int_\R\gamma(w-a-\log s)\,S_w(\cot^2u)\,dw,\qquad S_w(Z):=\G\bigl(e^w\sqrt Z\,n+\epsilon e^we\bigr).
\end{equation}
By (C3) with $\kappa=\epsilon e^w$, $S_w(Z)=b+\int\frac{\xi(ds)}{e^{2w}Z+s}$, and after rescaling $s$ by $e^{-2w}$ this is again of the form \eqref{eq:42} in $Z$. By (C2),
$0\le S_w(1)=\G(e^w(n+\epsilon e))\le A\max(1,\frac12e^{-2w})$. (In $\R^3$ this quantity is bounded uniformly in $w$; here it is not.) Since $w\mapsto S_w(Z)$ is continuous for $Z>0$, Lemma~\ref{lem:M} shows that $(w,Z)\mapsto S_w(Z)$ is continuous on $\R\times\Omega$ and
\begin{equation}\label{eq:Sbound}
\abs{S_w(Z)}\le A\max(1,e^{-2w})\,M(Z),\qquad Z\in\Omega .
\end{equation}

\emph{Step 3: continuation inside one strip.} Let $\Sigma_k=\{u=x+iy:x\in I_k\}$. On $\Sigma_k$ the function $s(u)=\epsilon\sin u$ has $\re s=\epsilon\sin x\cosh y>0$. So the principal branch $\log s(u)$ is holomorphic, $\abs{\im\log s}<\frac\pi2$, $\re\log s=\log\abs{\sin u}$, and $\abs{\sin u}^2=\sin^2x+\sinh^2y>0$. Moreover
\[
\cot(x+iy)=\frac{\sin2x-i\sinh2y}{\cosh2y-\cos2x}
\]
has non-zero real part, so $u\mapsto\cot^2u$ maps $\Sigma_k$ holomorphically into $\Omega$. Define $\Phi_{\alpha,k}(u)$ for $u\in\Sigma_k$ by the integral \eqref{eq:44} with $s=s(u)$. By \eqref{eq:G1} and \eqref{eq:Sbound},
\begin{equation}\label{eq:integrand}
\abs{\text{integrand}}\le e^{\pi^2/(8\sigma^2)}\,\gamma\bigl(w-a-\log\abs{\sin u}\bigr)\,A\max(1,e^{-2w})\,M(\cot^2u).
\end{equation}
Let $Q\subset\Sigma_k$ be compact. There $\log\abs{\sin u}$ stays in a compact interval $[\lambda_-,\lambda_+]$ and $\cot^2u$ in a compact subset of $\Omega$, where $M$ is bounded. Since $\gamma$ is unimodal, $\gamma(w-a-\lambda)\le\gamma(w-a-\lambda_-)+\gamma(w-a-\lambda_+)+\gamma(0)\ind_{[a+\lambda_-,a+\lambda_+]}(w)$ for $\lambda\in[\lambda_-,\lambda_+]$. So the integrand is dominated on
$Q$ by one integrable function of $w$, by \eqref{eq:G2}. For fixed $w$ it is holomorphic in $u$, and it is jointly continuous. By dominated convergence $\Phi_{\alpha,k}$ is continuous, and by Fubini and Morera it is holomorphic on $\Sigma_k$. By \eqref{eq:44}, $\Phi_{\alpha,k}(u)=\Psi(u+\alpha)$ on $I_k$. Integrating \eqref{eq:integrand} with \eqref{eq:G2},
\begin{equation}\label{eq:Phibound}
\abs{\Phi_{\alpha,k}(u)}\le A\,e^{\pi^2/(8\sigma^2)}\bigl(1+e^{2\sigma^2-2a}\abs{\sin u}^{-2}\bigr)M(\cot^2u),\qquad u\in\Sigma_k .
\end{equation}
This is the replacement for the uniform bounds of the three-dimensional proof: the singularity of $\G$ at $0$ costs a factor $\abs{\sin u}^{-2}$.

\emph{Step 4: gluing.} $\theta\mapsto\Phi_{\alpha,k}(\theta-\alpha)$ is holomorphic on the strip $\Sigma_k+\alpha$ and equals $\Psi$ on its real interval. The strips with $\alpha=0$ omit exactly the lines $\re\theta\in\frac\pi2\Z$, those with $\alpha=-\frac\pi4$ the lines $\re\theta\in-\frac\pi4+\frac\pi2\Z$. These sets of lines are disjoint, so the strips cover $\C$. Two strips that meet intersect in a vertical strip, which is connected and contains a
real interval on which both functions equal $\Psi$; so they agree on the intersection. Hence $\Psi$ extends to an entire function, still called $\Psi$, and $\Psi(\theta+\frac\pi2)=\Psi(\theta)$ on $\C$.

\emph{Step 5: growth.} Let $\theta=x'+iy$ with $\abs y\ge1.2$. Since $\sin2(x'+\frac\pi4)=\cos2x'$, for one $\alpha\in\{0,-\frac\pi4\}$ the number $x=x'-\alpha$ satisfies $\abs{\sin2x}\ge1/\sqrt2$. Then $u=\theta-\alpha$ lies in some $\Sigma_k$. We estimate \eqref{eq:Phibound}.
\begin{itemize}
\item $\frac1{\sqrt2}\le\abs{\sin2x}\le2\abs{\sin x}$, so $\abs{\sin u}^{-2}\le(\sin x)^{-2}\le8$.
\item $\cot^2u+1=1/\sin^2u$, so $\abs{\cot^2u+1}\le1/\sinh^2y\le\frac12$, as $\sinh^2(1.2)>2.2$.
\item $\im\cot^2u=-\dfrac{2\sin2x\sinh2y}{(\cosh2y-\cos2x)^2}$, and $\sinh2\abs y\ge0.49\,e^{2\abs y}$, $\cosh2y+1\le0.6\,e^{2\abs y}$ for $\abs y\ge1.2$, so $\abs{\im\cot^2u}\ge\sqrt2\cdot0.49\cdot0.6^{-2}e^{-2\abs y}\ge1.9\,e^{-2\abs y}$.
\item By Lemma~\ref{lem:M}(a), $M(\cot^2u)\le3+\frac4{1.9}e^{2\abs y}\le6e^{2\abs y}$.
\end{itemize}
So $\abs{\Psi(\theta)}\le6A\,e^{\pi^2/(8\sigma^2)}(1+8e^{2\sigma^2-2a})\,e^{2\abs{\im\theta}}$ for $\abs{\im\theta}\ge1.2$. On $\abs{\im\theta}\le1.2$ the function $\Psi$ is bounded, being continuous and periodic. Altogether, with a constant depending on $a$ and $\sigma$,
\begin{equation}\label{eq:growth}
\abs{\Psi(\theta)}\le C_{a,\sigma}\,e^{2\abs{\im\theta}},\qquad\theta\in\C .
\end{equation}

\emph{Step 6: harmonics.} Let $m\in4\Z\setminus\{0\}$ and $a_m=\frac2\pi\int_0^{\pi/2}\Psi(\theta)e^{-im\theta}d\theta$. The integrand is entire with period $\frac\pi2$. Apply Cauchy's theorem to the rectangle with vertices $0,\frac\pi2,\frac\pi2-i\sgn(m)Y,-i\sgn(m)Y$. The vertical sides cancel, and on the side at height $-\sgn(m)Y$ we have $\abs{e^{-im\theta}}=e^{-\abs mY}$. So $\abs{a_m}\le C_{a,\sigma}e^{(2-\abs m)Y}\to0$ as
$Y\to\infty$, because $\abs m\ge4$. A continuous function of period $\frac\pi2$ all of whose Fourier coefficients with $m\neq0$ vanish is constant. So $\Psi$ is constant on $\R$, for every $a$ and $\sigma$.

\emph{Step 7: removing the average.} Fix $a,\theta$ and let $p_\tau=e^\tau(\cos\theta,\sin\theta)$. For $d>0$,
\[
\abs{\Psi(\theta)-\G(p_a)}\le\sup_{\abs{\tau-a}\le d}\abs{\G(p_\tau)-\G(p_a)}+\int_{\abs{\tau-a}>d}\gamma(\tau-a)\bigl(A\max(1,e^{-2\tau})+\abs{\G(p_a)}\bigr)d\tau .
\]
As $\sigma\to0$ the last integral tends to $0$, by Cauchy--Schwarz and $\int\gamma(\tau-a)e^{-4\tau}d\tau=e^{8\sigma^2-4a}$. Then let $d\to0$, using the continuity of $\G$ at $p_a\ne0$. So $\theta\mapsto\G(e^a\cos\theta,e^a\sin\theta)$ is a limit of constants, for every $a$. With (C1) this gives invariance under $O(2)$.
\end{proof}

\subsection{Conclusion: Theorem~\ref{thm:main}}\label{sec:conclusion}
\begin{proof}[Proof of invariance, \textup{(a)} and \textup{(c)}]
By Proposition~\ref{prop:density} and Lemma~\ref{lem:same}, every sequence $R_j\to\infty$ has a subsequence along which $\mu^g_{R_j}$ and $\mu^h_{R_j}$ converge vaguely to the same limit, and every tangent of $g$ is a tangent of $h$. This is (a). Let $\mu=c_0\delta_0+f\,dx$ be a tangent and $\G$ its Fourier density. It satisfies (C1)--(C3) by Proposition~\ref{prop:fourier} and
Lemma~\ref{lem:stieltjes}; so $\G\circ O=\G$ for $O\in O(2)$ by Proposition~\ref{prop:rigidity}. Let $\phi$ be a Schwartz function and $\beta$ a radial one with $\beta(0)=1$. Then $\phi-\phi(0)\beta$ and $\phi\circ O-\phi(0)\beta$ vanish at $0$, their products with $\G$ are integrable, and the two integrals agree by the substitution $p\mapsto Op$. By \eqref{eq:33}, and since $\hat\beta$ is radial,
$\int\hat\phi\circ O\,d\mu=\int\hat\phi\,d\mu$. The Fourier transform is a bijection of the Schwartz space and $\mu$ grows polynomially, so $O_\#\mu=\mu$. As $f$ is continuous off $0$, $f(x)=F(\abs x)$ with $F$ continuous. If (c) failed for some $\psi$ and $O$, some sequence $R_j$ would satisfy $\abs{\int(\psi\circ O-\psi)d\mu_{R_j}}\ge\epsilon$, and a tangent along a subsequence would not be invariant.
\end{proof}

\begin{lemma}[Complete monotonicity]\label{lem:cm}
$F(t)=\int_{[0,\infty)}e^{-tE}\rho(dE)$ for $t>0$, with a positive measure $\rho$. Hence $F$ is completely monotone, and either $F\equiv0$ and $\mu=\delta_0$, or $F(t)>0$ for all $t>0$.
\end{lemma}
\begin{proof}
Let $\phi\ge0$ be smooth with compact support and $\int\phi=1$, and $\phi_d(w)=d^{-1}\phi(w/d)$. Then $A_{\phi_d}(u)=d^{-1}A_\phi(u/d)$ is an approximate identity, so $\Kf_{\phi_d}(t)\to f(tn)=F(t)$ as $d\to0$, for each $t>0$. By Proposition~\ref{prop:laplace} each $\Kf_{\phi_d}$ is the Laplace transform of a positive measure, so $(-1)^j\Delta_s^j\Kf_{\phi_d}(t)\ge0$ for all $j\ge0$, $s,t>0$. These inequalities pass to the pointwise limit, and
Bernstein's theorem gives $\rho$. If $F$ vanishes at one point then $\rho=0$ and $F\equiv0$; then $\mu=c_0\delta_0$, and $\mu([-1,1]^2)=1$ gives $c_0=1$.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:cm} and $f\in L^1_{\mathrm{loc}}$ complete (b). For (d): boundaries of boxes $[-s,s]^2$ are $\mu$-null, so $\chi^g_{sR_j}/\chi^g_{R_j}=\mu^g_{R_j}([-s,s]^2)\to\mu([-s,s]^2)$. If $\mu=\delta_0$ the limit is $1$ for every $s$. If $\mu\ne\delta_0$ then $F>0$, and $\mu([-s,s]^2)>\mu([-1,1]^2)=1$ for every integer $s\ge2$.
\end{proof}

\subsection{Lattice points: Theorem~\ref{thm:points}}\label{sec:points}
Assume (K1)--(K5). The bond mirror removes the possible negative spectrum of the axial transfer operators, so that no smoothing is needed.

\begin{lemma}\label{lem:O1g}
\textup{(i)} The spectrum of $T_v$ is contained in $[0,1]$ for all $v\in\D$, and Lemma~\ref{lem:diff} holds for all $l,j\ge1$ without its proviso.
\textup{(ii)} For $r\ge48$, $\nrm x\ge r$, $\nrm z\le r/24$: $\abs{g(x+z)-g(x)}\le36\,(\nrm z/r)\,U_g(r/9)$.
\end{lemma}
\begin{proof}
(i) Let $v=e_1$. Then $\vartheta_{\mathrm b}(y+e_1)=\vartheta_{e_1}y$, so $x-\vartheta_{e_1}y+e_1=(x+e_1)-\vartheta_{\mathrm b}(y+e_1)$, and $x+e_1$, $y+e_1$ have first coordinate at least $1$ for $x,y\in H_{e_1}$. So $\ip a{T_{e_1}a}_{e_1}$ is a form as in (K5), hence $\ge0$. The proviso in Lemma~\ref{lem:diff} was used only for $\abs{1-t^l}\le l(1-\abs t)$, which holds for $t\in[0,1]$ and every $l$.
(ii) Take the walk of the proof of Lemma~\ref{lem:reg}(O1). A step along $\pm v$, $v\in\{e_1,e_1+e_2\}$, changes $g$ by $\abs{\Delta_vg(w)}$, where $w$ is a visited site. Here $k=\lfloor w\cdot v/\abs v^2\rfloor\ge\frac{3r}8-1\ge\frac r4\ge12$ and $2\lfloor k/3\rfloor\ge r/9$, so (i) with $l=j=1$ bounds the change by $(12/r)U_g(r/9)$. There are at most $3\nrm z$ steps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:points}]
(a) Here only (K1)--(K4) are used. Let $r\ge1$ and $m=\lfloor r\rfloor\ge1$. By Lemmas~\ref{lem:smooth}(a) and~\ref{lem:pointwise}, $U_g(r)\le\frac{64}9U(r)\le C\chi^h_m/r^2$. As $g\ge0$, and as $\nu*\ind_{\Lambda_m}$ has values in $[0,1]$ and vanishes off $\Lambda_{m+2}$, we have $\chi^h_m\le\chi^g_{m+2}\le\chi^g_{3m}$, and $\chi^g_{3m}\le196\,\chi^g_m$ by Lemma~\ref{lem:block} with $A=3$.

\emph{Uniform convergence.} By Lemma~\ref{lem:O1g}(ii), $g$ satisfies (O1) of Lemma~\ref{lem:reg}, with $A_0$ and $U$ replaced by $36$ and $U_g$. The proofs of Proposition~\ref{prop:density}(a), (b) use only (O1), the bound of Lemma~\ref{lem:pointwise}, which for $g$ is (a), and Lemma~\ref{lem:block}, so they apply to $g$. Hence, if $\mu^g_{R_j}\to c_0\delta_0+F(\abs x)dx$, then every subsequence has a further one along which $R_j^2g(x)/\chi^g_{R_j}$ converges, uniformly for $x/R_j$ in compact subsets of $\R^2\setminus\{0\}$, to a continuous density of the same measure, that is, to $F(\abs x/R_j)$.
As the limit does not depend on the subsequence,
\begin{equation}\label{eq:unif}
R_j^2\,g(x)/\chi^g_{R_j}-F(\abs x/R_j)\to0\qquad\text{uniformly for }x/R_j\in Q,\quad Q\subset\R^2\setminus\{0\}\text{ compact}.
\end{equation}

(b) Every subsequence has a further one along which $\mu^g_{R_j}$ converges to a tangent $c_0\delta_0+F(\abs x)dx$, by Theorem~\ref{thm:main}. By \eqref{eq:unif} the difference in question tends to $F(\abs x)-F(\abs{Ox})=0$.
(c) Along such a further subsequence $\mu([-s,s]^2)=\lim\chi^g_{sR_j}/\chi^g_{R_j}>1$, so $\mu\ne\delta_0$ and $F(\abs x)>0$. Both $R_j^2g(k_j)/\chi^g_{R_j}$ and $R_j^2g(l_j)/\chi^g_{R_j}$ tend to $F(\abs x)$, so their ratio tends to $1$.
(d) Otherwise there are $\epsilon>0$ and $k_j,l_j$ with $\abs{k_j}\to\infty$, $\abs{k_j}/\abs{l_j}\to1$ and $g(l_j)=0$ or $\abs{g(k_j)/g(l_j)-1}\ge\epsilon$. Let $R_j=\lfloor\abs{k_j}\rfloor$ and pass to a subsequence with $k_j/R_j\to x$, $l_j/R_j\to y$. Then $\abs x=\abs y=1$, so $y=Ox$ with $O\in O(2)$, and (c) gives a contradiction.
\end{proof}
\space%
\section{From the axis to the plane}\label{sec:axis}
This section proves Theorems~\ref{thm:axis} and~\ref{thm:axisD}. Then Section~\ref{sec:axis-signed} shows that the condition $g\ge0$ can be dropped, Section~\ref{sec:axis-range} that the conclusion is false for every exponent $a\ge8$, and Section~\ref{sec:axis-ext} that it holds for every exponent below $8$. Section~\ref{sec:axis-nec} asks which hypotheses can be omitted. Throughout, except in these four subsections, $g$ satisfies (K1)--(K5), also in the proof of Theorem~\ref{thm:axis}, which does not assume (K5); that (K5) is not needed there is Proposition~\ref{prop:onemirror}(i). As before, $A(n)=g(ne_1)$, $n\ge0$. We use the transfer operators $T_v$ of Lemma~\ref{lem:transfer}, whose spectrum lies in $[0,1]$ for every $v\in\D$ by Lemma~\ref{lem:O1g}(i), the Lipschitz bound of Lemma~\ref{lem:O1g}(ii), and
Proposition~\ref{prop:rigidity}. In Sections~\ref{sec:axis-lim}--\ref{sec:axis-end}, which contain the proof, nothing else is taken from Section~\ref{sec:proof}, and tangents of measures do not occur there. The second proof in Section~\ref{sec:axis-second} uses Theorems~\ref{thm:main} and~\ref{thm:points} and \eqref{eq:unif} as well, and Remark~\ref{rem:d3} rests on a theorem of~\cite{Qiu26a}.

\paragraph{The idea.} The function is normalised by its value on the axis, $g(Ry)/A(R)$, and not by a box sum. The limits $f$ of these functions exist off the origin and are again positive in both families of lines; one has to show that they are radial. In the model case $f=\abs x^{-a}$ they are not integrable at the origin if $a\ge2$, and not at infinity if $a\le2$, because $\int r^{-a}\,r\,dr$ diverges there; so a Fourier transform is not
directly available. We multiply $f$ by a power $\abs x^{-\delta}$. By Schur's product theorem this respects the positivity, because $\abs x^{-\delta}$ has the same positivity, and $\delta$ can be chosen so that $\abs x^{-\delta}f$ is the density of a L\'evy measure. Its symbol $\Theta$ is an honest function, $1/\Theta$ has the form \eqref{eq:42} on both families
of lines, and Proposition~\ref{prop:rigidity} applies to $1/\Theta$. A L\'evy density is determined by its symbol, so $f$ is radial.

\subsection{Limits normalised on the axis}\label{sec:axis-lim}
\begin{lemma}[The axis dominates]\label{lem:axis-dom}
\textup{(i)} $A(n)=\int_{[0,1]}\lambda^n\,\nu(d\lambda)$ with a finite measure $\nu\ge0$. So $A$ is non-increasing, and if $A(n)>0$ for one $n\ge1$ then $A(n)>0$ for all $n$.
\textup{(ii)} $g(x)\le A(\nrm x)$ for every $x\in\Z^2$.
\end{lemma}
Part (ii) is a printed inequality for ferromagnetic models and for torus states of reflection-positive models; the sources are listed in Section~\ref{sec:related}, and (i) is, in $\Z^3$, \cite[Lemma~2.1(iii), Corollary~2.2]{Qiu26a}. We include the proof for abstract kernels.
\begin{proof}
(i) $A(n)=\ip{[0]}{T_{e_1}^n[0]}_{e_1}$, and the spectrum of $T_{e_1}$ is contained in $[0,1]$; take for $\nu$ the spectral measure of $[0]$. If $A(n)=0$ with $n\ge1$, then $\nu$ is carried by $\{0\}$ and $A(m)=0$ for all $m\ge1$.
(ii) By (K2) let $x_1=\nrm x$. If $x_1=2m$, then $p=(m,x_2)$ and $r=(m,0)$ lie in $H_{e_1}$, $p-\vartheta_{e_1}r=x$ and $p-\vartheta_{e_1}p=r-\vartheta_{e_1}r=(2m,0)$. The Cauchy--Schwarz inequality for the form (K4) gives $g(x)^2\le A(2m)^2$. If $x_1=2m+1$, then $p=(m+1,x_2)$ and $r=(m+1,0)$ have first coordinate at least $1$, and
$p-\vartheta_{\mathrm b}r=(2m+1,x_2)=x$, $p-\vartheta_{\mathrm b}p=r-\vartheta_{\mathrm b}r=(2m+1,0)$. The Cauchy--Schwarz inequality for the form (K5) gives $g(x)^2\le A(2m+1)^2$.
\end{proof}

\begin{lemma}\label{lem:axis-lip}
For $r\ge48$, $\nrm x\ge r$ and $\nrm z\le r/24$: $\abs{g(x+z)-g(x)}\le36\,(\nrm z/r)\,A(\lceil r/9\rceil)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:O1g}(ii), with $U_g(r/9)\le A(\lceil r/9\rceil)$ by Lemma~\ref{lem:axis-dom}.
\end{proof}

From here to the end of Section~\ref{sec:axis-end} we assume the hypotheses of Theorem~\ref{thm:axisD}: $A(n)>0$ for all $n$, and \eqref{eq:doubling} with $0\le a_1\le a_2<4$, $a_2-a_1<2$.

\begin{lemma}[Limits exist off the origin]\label{lem:axis-lim}
Let $R_j\to\infty$ be integers. After passing to a subsequence there is a continuous $f:\R^2\setminus\{0\}\to[0,\infty)$ with
\[
\sup\bigl\{\abs{g(x)/A(R_j)-f(x/R_j)}:x\in\Z^2,\ x/R_j\in Q\bigr\}\to0\qquad\text{for every compact }Q\subset\R^2\setminus\{0\}.
\]
Moreover $f\circ P=f$ for $P\in\Bt$, $f(e_1)=1$, $f(te_1)=\ell(t):=\lim_jA(\lfloor tR_j\rfloor)/A(R_j)$ for $t>0$, and
\begin{equation}\label{eq:axis-fbound}
f(y)\le C\abs y^{-a_2}\ \ (0<\abs y\le1),\qquad f(y)\le C\abs y^{-a_1}\ \ (\abs y\ge1).
\end{equation}
\end{lemma}
\begin{proof}
Let $0<\alpha\le1$ and let $R=R_j$ be large. For $\nrm x\ge\alpha R$, Lemma~\ref{lem:axis-dom} and \eqref{eq:doubling} give $g(x)/A(R)\le A(\lceil\alpha R\rceil)/A(R)\le C_0\alpha^{-a_2}$. For $\nrm z\le\alpha R/24$, Lemma~\ref{lem:axis-lip} with $r=\alpha R$ gives
\[
\abs{g(x+z)-g(x)}/A(R)\le36\,\frac{\nrm z}{\alpha R}\,\frac{A(\lceil\alpha R/9\rceil)}{A(R)}\le C_\alpha\,\nrm z/R .
\]
So the piecewise linear interpolations of $y\mapsto g(Ry)/A(R)$ on $R^{-1}\Z^2$ are, on $\{\nrm y\ge\alpha\}$, bounded and locally Lipschitz, uniformly in $R$. The Arzel\`a--Ascoli theorem and a diagonal argument over $\alpha=2^{-m}$ give $f$. The symmetry passes to the limit, and the value at $te_1$ is read off at the points $\lfloor tR\rfloor e_1$. The bounds follow from
$g(x)/A(R)\le A(\nrm x)/A(R)$ and \eqref{eq:doubling}, since $\nrm y$ and $\abs y$ are comparable.
\end{proof}
The convergence is that of functions, uniformly on compact sets off the origin. This is why the axis, a null set for every measure with a density, is seen by the limit.

Fix such an $f$. We have to prove that $f$ is radial. In what follows $(n,e)$ is one of the two orthonormal pairs $(n,e)=(v/\abs v,e)$ with $v\in\{e_1,e_1-e_2\}$ and $e\perp v$. The reflections $n\mapsto-n$ and $e\mapsto-e$ belong to $\Bt$, so $f(tn+ue)$ is even in $t$ and in $u$ for both pairs.

\subsection{Positivity of the limit, and a change of the exponent}\label{sec:axis-pos}
For a function $F$ of $t$ and $h>0$ let $\Delta_hF(t)=F(t+h)-F(t)$.

\begin{lemma}[Positivity in both families of lines]\label{lem:axis-pos}
For both pairs $(n,e)$, every integer $j\ge0$, $t>0$ and $h>0$, the function $u\mapsto(-1)^j(\Delta_h^jf)(tn+ue)$, with differences in $t$, is continuous, even and positive definite on $\R$.
\end{lemma}
\begin{proof}
It is even because $x\mapsto x-2(x\cdot e)e$ is in $\Bt$. Let $b_v=e_2$ if $v=e_1$ and $b_v=e_1+e_2$ if $v=e_1-e_2$; choose the sign of $e$ so that $b_v=\abs{b_v}e$. Let $u_1,\dots,u_N$ and $c_1,\dots,c_N$ be real. For $R$ in the subsequence of Lemma~\ref{lem:axis-lim} let $k_i,m,l$ be integers nearest to $u_iR/\abs{b_v}$, $tR/\abs v$, $hR/\abs v$.
The sites $x_i=k_ib_v$ lie on the mirror, so $x_i\in H_v$ and $\vartheta_vx_i=x_i$. With $\mathbf a=\sum_ic_i[x_i]$ and $\ip{[x]}{T_v^s[y]}_v=g(x-\vartheta_vy+sv)$,
\[
0\le\ip{\mathbf a}{T_v^m(1-T_v^l)^j\mathbf a}_v=\sum_{i,i'}c_ic_{i'}\sum_{p=0}^j\binom jp(-1)^p\,g\bigl((k_i-k_{i'})b_v+(m+pl)v\bigr),
\]
because the spectrum of $T_v$ is contained in $[0,1]$. Divide by $A(R)$ and let $R\to\infty$ along the subsequence. The arguments divided by $R$ tend to $(u_i-u_{i'})e+(t+ph)n\ne0$, so Lemma~\ref{lem:axis-lim} gives $\sum_{i,i'}c_ic_{i'}(-1)^j(\Delta_h^jf)(tn+(u_i-u_{i'})e)\ge0$. For an even function real coefficients suffice.
\end{proof}

\begin{lemma}[Powers of the distance]\label{lem:axis-pow}
Let $\delta>0$. For $t>0$ and real $u$,
\[
(t^2+u^2)^{-\delta/2}=c_\delta\int_\R\cos(ku)\,W(t,k)\,dk,\qquad W(t,k)=\int_{\abs k}^\infty e^{-tE}(E^2-k^2)^{\delta/2-1}\,dE,\qquad c_\delta>0 .
\]
Hence $u\mapsto(-1)^j\Delta_h^j(t^2+u^2)^{-\delta/2}$ is positive definite for all $j\ge0$, $h>0$.
\end{lemma}
The formula is of a known type, with a Bessel function; we give a direct proof. That $\abs n^{-\delta}$ is reflection positive on $\Z^2$ for every $\delta>0$, with respect to the axial mirrors through bond midpoints, is~\cite[p.~32, Remark~A]{FILS1}; the one-dimensional case, by a Laplace integral, is~\cite[Proposition~5.4]{FILS1}.
\begin{proof}
Everything converges absolutely. Put $k=E\cos\phi$:
\[
\int\cos(ku)\,W(t,k)\,dk=\int_0^\pi\!\sin^{\delta-1}\!\phi\int_0^\infty\! E^{\delta-1}e^{-tE}\cos(Eu\cos\phi)\,dE\,d\phi=\Gamma(\delta)\,J(iu),
\]
with $J(s)=\int_0^\pi\sin^{\delta-1}\phi\,(t+s\cos\phi)^{-\delta}d\phi$, where the imaginary part cancels under $\phi\mapsto\pi-\phi$. For real $\abs s<t$ substitute $\cos\phi=\frac{t\cos\psi-s}{t-s\cos\psi}$. Then $\sin\phi=\frac{(t^2-s^2)^{1/2}\sin\psi}{t-s\cos\psi}$, $t+s\cos\phi=\frac{t^2-s^2}{t-s\cos\psi}$ and $d\phi=\frac{(t^2-s^2)^{1/2}}{t-s\cos\psi}d\psi$. The powers of
$t-s\cos\psi$ cancel, and $J(s)=(t^2-s^2)^{-\delta/2}\int_0^\pi\sin^{\delta-1}\psi\,d\psi$. Both sides are analytic in $s$ on $\abs{\re s}<t$, where $t^2-s^2\notin(-\infty,0]$, so $s=iu$ is allowed. For the last claim, $(-1)^j\Delta_h^je^{-tE}=e^{-tE}(1-e^{-hE})^j\ge0$.
\end{proof}

Choose $\delta>0$ with
\begin{equation}\label{eq:delta}
2-a_1<\delta<4-a_2 ,
\end{equation}
which is possible because $a_2<4$ and $a_2-a_1<2$. Let $f_\delta(x)=f(x)\abs x^{-\delta}$, $a_1'=a_1+\delta>2$ and $a_2'=a_2+\delta<4$.

The next lemma multiplies two functions with the positivity of Lemma~\ref{lem:axis-pos}. That products of reflection-positive functions are reflection positive, by Schur's theorem, is~\cite[Theorem~5.3(b)]{FILS1}.
\begin{lemma}[Change of the exponent]\label{lem:axis-schur}
\textup{(i)} $f_\delta\ge0$ is continuous off $0$ and $\Bt$-invariant, $f_\delta(e_1)=1$, $f_\delta\le C\abs x^{-a_2'}$ for $0<\abs x\le1$ and $f_\delta\le C\abs x^{-a_1'}$ for $\abs x\ge1$.
\textup{(ii)} For both pairs $(n,e)$, real $\kappa$ and $t>0$ let $H(t,\kappa)=\int_\R f_\delta(tn+ue)\cos(\kappa u)\,du$. Then $H(t,\kappa)=\int_{(0,\infty)}e^{-tE}\rho_\kappa(dE)$ with a measure $\rho_\kappa\ge0$.
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{lem:axis-lim}. (ii) The integral converges absolutely, as $a_1'>1$, and locally uniformly in $t$, so $H$ is continuous in $t$. Let $F(t)=f(tn+ue)$ and $G(t)=\abs{tn+ue}^{-\delta}=(t^2+u^2)^{-\delta/2}$. Then
\[
(-1)^j\Delta_h^j(FG)(t)=\sum_{i=0}^j\binom ji\bigl[(-1)^i\Delta_h^iF(t)\bigr]\bigl[(-1)^{j-i}\Delta_h^{j-i}G(t+ih)\bigr].
\]
As functions of $u$ all brackets are positive definite, by Lemmas~\ref{lem:axis-pos} and~\ref{lem:axis-pow}; so are the products, by Schur's theorem, and the sum. A continuous integrable positive definite function has a non-negative Fourier transform. Hence $(-1)^j\Delta_h^jH(t,\kappa)\ge0$ for all $j,h,t$, that is, $H(\cdot,\kappa)$ is completely monotone, and
Bernstein's theorem gives $\rho_\kappa$ on $[0,\infty)$. There is no atom at $0$, since $\abs{H(t,\kappa)}\le\int f_\delta(tn+ue)\,du\to0$ as $t\to\infty$, because $a_1'>1$.
\end{proof}

\subsection{The symbol and its reciprocal}\label{sec:axis-symbol}
To pass to the reciprocal of a rescaled Fourier transform and to compare it along coordinate and diagonal directions is also the method of~\cite[Lemma~4.1]{Wan26} for the Ising model on $\Z^3$; see (iv) in Section~\ref{sec:related}.
\begin{lemma}[Symbol]\label{lem:axis-symbol}
Let $\Theta(p)=\int_{\R^2}f_\delta(x)(1-\cos p\cdot x)\,dx$.
\begin{itemize}
\item[(i)] $\Theta$ is finite, continuous and $\Bt$-invariant, $\Theta(0)=0$, and $\Theta(p)\ge c\min(1,\abs p^2)$ with $c>0$.
\item[(ii)] For both pairs $(n,e)$, every $\kappa\ne0$ and $Z>0$,
\begin{equation}\label{eq:axis-bernstein}
\Theta(\sqrt Z\,n+\kappa e)=\beta+\int_{(0,\infty)}\frac{Z}{Z+s}\,\eta(ds),\qquad\beta=\Theta(\kappa e)>0,\quad\eta\ge0,\quad\int\frac{\eta(ds)}{1+s}<\infty .
\end{equation}
\end{itemize}
\end{lemma}
\begin{proof}
(i) $1-\cos p\cdot x\le\min(2,\frac12\abs p^2\abs x^2)$; $\abs x^2f_\delta$ is integrable near $0$ since $a_2'<4$, and $f_\delta$ near infinity since $a_1'>2$. Dominated convergence gives finiteness and continuity. For the lower bound let $S=\{\frac12\le\abs x\le2\}$; then $\int_Sf_\delta>0$, as $f_\delta$ is continuous and $f_\delta(e_1)=1$. If
$\abs p\le\frac\pi2$ use $1-\cos y\ge2y^2/\pi^2$ for $\abs y\le\pi$ and $\int_Sf_\delta(x)(p\cdot x)^2dx=\frac12\abs p^2\int_Sf_\delta\abs x^2dx$, which holds by the $\Bt$-symmetry. For $\abs p\ge\frac\pi2$ note that $\Theta$ is continuous and positive, since $p\cdot x\in2\pi\Z$ only on a null set, and $\liminf_{\abs p\to\infty}\Theta(p)\ge\int_Sf_\delta$ by the Riemann--Lebesgue lemma.

(ii) Write $x=tn+ue$ and $p=\omega n+\kappa e$ with $\omega=\sqrt Z$, so $\cos p\cdot x=\cos\omega t\cos\kappa u-\sin\omega t\sin\kappa u$. The product of sines is bounded by $\min(1,\frac12\abs{\omega\kappa}\abs x^2)\le C\min(1,\abs x^2)$, so it is integrable against $f_\delta$; it is odd in $u$ and $f_\delta$ is even in $u$, so its integral is $0$. Hence $\cos p\cdot x$ may be
replaced by $\cos\kappa u-\cos\kappa u\,(1-\cos\omega t)$, where $1-\cos\kappa u$ and $1-\cos\omega t$ are both integrable against $f_\delta$. With the evenness in $t$, Lemma~\ref{lem:axis-schur} and Tonelli's theorem,
\[
\Theta(p)-\Theta(\kappa e)=2\int_0^\infty(1-\cos\omega t)H(t,\kappa)\,dt=2\int\rho_\kappa(dE)\Bigl[\frac1E-\frac E{E^2+\omega^2}\Bigr]=\int\rho_\kappa(dE)\,\frac2E\,\frac{\omega^2}{\omega^2+E^2}.
\]
Let $\eta$ be the image of $\frac2E\rho_\kappa(dE)$ under $E\mapsto s=E^2$. The case $Z=1$ gives $\int\frac{\eta(ds)}{1+s}=\Theta(n+\kappa e)-\Theta(\kappa e)<\infty$.
\end{proof}

The next lemma is standard: a non-zero function is a complete Bernstein function if and only if its reciprocal is a Stieltjes function~\cite[Theorem~7.3, p.~93]{SSV12}, as credited in~\cite[Section~6]{GT23}; we include a proof.
\begin{lemma}[Reciprocal]\label{lem:axis-recip}
Let $B(Z)=\beta+\int_{(0,\infty)}\frac Z{Z+s}\eta(ds)$ with $\beta>0$, $\eta\ge0$ and $\int\frac{\eta(ds)}{1+s}<\infty$. Then $1/B$ has the form \eqref{eq:42} on $Z>0$.
\end{lemma}
\begin{proof}
First let $\eta$ be a finite sum of atoms $\eta_i>0$ at $0<s_1<\dots<s_N$. Then $B$ is rational with a numerator of degree $N$, and $B'=\sum\eta_is_i/(Z+s_i)^2>0$. Between two consecutive poles $B$ increases from $-\infty$ to $+\infty$ and has one zero; on $(-s_1,0)$ it increases from $-\infty$ to $B(0)=\beta>0$ and has one zero. These are $N$ zeros, so all zeros of the numerator are
simple and of the form $-z_i<0$. Hence $1/B(Z)=1/B(\infty)+\sum_ir_i/(Z+z_i)$ with $r_i=1/B'(-z_i)>0$ and $1/B(\infty)>0$.

In general the finite measure $\eta/(1+s)$ on $[0,\infty]$ is a weak limit of finite atomic measures on $(0,\infty)$, and $s\mapsto Z(1+s)/(Z+s)$ is continuous on $[0,\infty]$; so there are $B_N$ of the first kind, with the same $\beta$, and $B_N(Z)\to B(Z)$ for each $Z>0$. Write $1/B_N(Z)=\int_{[0,\infty]}k_Z\,d\zeta_N$ with $k_Z(s)=\frac{1+s}{Z+s}$, $k_Z(\infty)=1$, where
$\zeta_N$ has the mass $1/B_N(1)\le1/\beta$. For a weak limit point $\zeta$ on $[0,\infty]$ we get $1/B(Z)=\int k_Z\,d\zeta$; put $b=\zeta(\{\infty\})$ and $\xi=(1+s)\zeta|_{[0,\infty)}$.
\end{proof}

\subsection{End of the proof}\label{sec:axis-end}
\begin{lemma}\label{lem:axis-rot}
$\Theta\circ O=\Theta$ for every $O\in O(2)$.
\end{lemma}
\begin{proof}
Let $\mathcal R=1/\Theta$ on $\R^2\setminus\{0\}$. It is real, continuous and positive by Lemma~\ref{lem:axis-symbol}(i). We check the hypotheses of Proposition~\ref{prop:rigidity} for $\mathcal R$ in place of $\G$. (C1) is the $\Bt$-invariance of $\Theta$. (C2): $\mathcal R(p)\le c^{-1}\max(1,\abs p^{-2})$. (C3): for both pairs and every $\kappa\ne0$, $Z\mapsto\mathcal R(\sqrt Zn+\kappa e)$ has the form
\eqref{eq:42} by Lemmas~\ref{lem:axis-symbol}(ii) and~\ref{lem:axis-recip}. So $\mathcal R\circ O=\mathcal R$.
\end{proof}
Proposition~\ref{prop:rigidity} is stated for functions $\G$ with (C1)--(C3), and its proof uses nothing else; $\mathcal R$ is not the Fourier density of a tangent.

\begin{lemma}\label{lem:axis-back}
$f(y)=\ell(\abs y)$ for every $y\ne0$.
\end{lemma}
\begin{proof}
For $O\in O(2)$ let $\sigma=f_\delta\circ O-f_\delta$. It is even, and $\abs\sigma$ is bounded by $C\abs x^{-a_2'}$ near $0$ and by $C\abs x^{-a_1'}$ near infinity. For $z,p\in\R^2$,
\[
\tfrac12\bigl(\Theta(p+z)+\Theta(p-z)\bigr)-\Theta(p)=\int f_\delta(x)\cos(p\cdot x)\,(1-\cos z\cdot x)\,dx,
\]
and the same holds with $f_\delta\circ O$, whose symbol is $\Theta\circ O=\Theta$. So the function $\sigma(x)(1-\cos z\cdot x)$, which is integrable, has Fourier transform $0$ and vanishes almost everywhere. As $\cos z\cdot x=1$ only on a null set if $z\ne0$, $\sigma=0$ almost everywhere, hence everywhere off $0$ by continuity. So $f_\delta$, and with it $f=f_\delta\abs x^\delta$, is radial, and $f(te_1)=\ell(t)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:axisD}]
If the conclusion fails, there are $\epsilon>0$ and $x_j\in\Z^2$ with $\abs{x_j}\to\infty$ and $\abs{g(x_j)/A(R_j)-1}\ge\epsilon$, where $R_j=\lfloor\abs{x_j}\rfloor$. Pass to a subsequence as in Lemma~\ref{lem:axis-lim} along which also $x_j/R_j\to y$; then $\abs y=1$. The convergence is uniform near $y$ and $f$ is continuous, so $g(x_j)/A(R_j)\to f(y)=\ell(1)=1$, a contradiction.
\end{proof}
No direction is fixed in this argument; uniformity, also for directions that tend to an axis or to a diagonal, comes from compactness.

\begin{proof}[Proof of Theorem~\ref{thm:axis}]
Let $A(n)=n^{-a}L(n)(1+o(1))$. Then $A(n)>0$ for large $n$, so for all $n$ by Lemma~\ref{lem:axis-dom}(i). (For regular variation see the book~\cite{BGT87}.) By Potter's bounds~\cite[Theorem~1.5.6, p.~25]{BGT87} for the slowly varying function $L$, \eqref{eq:doubling} holds with $a_1=\max(0,a-\epsilon)$ and $a_2=a+\epsilon$ for every $\epsilon>0$; take $\epsilon<1$ with $a+\epsilon<4$. By Theorem~\ref{thm:axisD}, $g(x)=A(\lfloor\abs x\rfloor)(1+o(1))$ uniformly in the direction, and since
$\lfloor\abs x\rfloor/\abs x\to1$, the uniform convergence theorem for $L$ (\cite[Theorem~1.2.1, p.~6]{BGT87}; quoted as well known in~\cite[p.~275]{Mat64}) gives $A(\lfloor\abs x\rfloor)=\abs x^{-a}L(\abs x)(1+o(1))$.

This proof uses (K5), through Lemma~\ref{lem:axis-dom} and Theorem~\ref{thm:axisD}. That (K5) is not needed is Proposition~\ref{prop:onemirror}(i), whose proof does not use Theorem~\ref{thm:axis}.
\end{proof}

\subsection{A second proof for \texorpdfstring{$a<2$}{a<2}, and the box sums}\label{sec:axis-second}
For $a<2$ the result also follows from Theorem~\ref{thm:main} and the uniform convergence \eqref{eq:unif}, and one learns more: the tangent is unique and the box sums vary regularly.

\begin{proposition}\label{prop:axis-second}
Let $g$ satisfy \textup{(K1)--(K5)}, let $A(n)>0$ for all $n$, and suppose
\begin{equation}\label{eq:karamata}
\sum_{k=1}^Rk\,A(k)\le C\,R^2A(R)\qquad\text{for all }R\ge1 .
\end{equation}
Then $g(x)/A(\lfloor\abs x\rfloor)\to1$ as $\abs x\to\infty$, uniformly in the direction. If $A(n)=n^{-a}L(n)(1+o(1))$ with $0\le a<2$ and $L>0$ slowly varying, then \eqref{eq:karamata} holds, the only tangent of $g$ is $I_a^{-1}\abs x^{-a}dx$ with $I_a=\int_{[-1,1]^2}\abs x^{-a}dx$, and $\chi_R=I_aR^{2-a}L(R)(1+o(1))$.
\end{proposition}
\begin{proof}
\emph{1.} There are $8k$ sites with $\nrm x=k$, so $\chi_R\le1+8\sum_{k\le R}kA(k)\le C'R^2A(R)$ by Lemma~\ref{lem:axis-dom}(ii), where $A(1)>0$ absorbs the $1$. Hence $R^2A(R)/\chi_R\ge c>0$ for all $R$.

\emph{2.} Let $\mu_{R_j}\to\mu=c_0\delta_0+F(\abs x)dx$. By \eqref{eq:unif} at the points $R_je_1$, $R_j^2A(R_j)/\chi_{R_j}\to F(1)$. So $F(1)\ge c>0$, and no tangent is $\delta_0$.

\emph{3.} If $g(x_j)/A(\lfloor\abs{x_j}\rfloor)$ does not tend to $1$ for some $\abs{x_j}\to\infty$, let $R_j=\lfloor\abs{x_j}\rfloor$ and pass to a subsequence that has a tangent and along which $x_j/R_j\to y$, $\abs y=1$. By \eqref{eq:unif} both $R_j^2g(x_j)/\chi_{R_j}$ and $R_j^2A(R_j)/\chi_{R_j}$ tend to $F(1)>0$, so the quotient tends to $1$, a contradiction.

\emph{4.} Let $A$ vary regularly with $a<2$. Then \eqref{eq:karamata} is Karamata's theorem~\cite[Theorem~1.5.11]{BGT87}, because the index $1-a$ of $kA(k)$ exceeds $-1$. As in 2, at the points $\lfloor tR_j\rfloor e_1$, $F(t)=t^{-a}F(1)$. Moreover $\mu([-\epsilon,\epsilon]^2)=\lim\chi_{\lfloor\epsilon R_j\rfloor}/\chi_{R_j}\le C\epsilon^{2-a}$, by 1 for the numerator and Theorem~\ref{thm:points}(a) for the denominator. So $c_0=0$, and
$\mu([-1,1]^2)=1$ gives $F(1)=1/I_a$, the same number for every sequence. Hence $\chi_R\sim I_aR^2A(R)$.
\end{proof}
At $a=2$ the condition \eqref{eq:karamata} fails for every slowly varying $L$, because $L(R)^{-1}\sum_{k\le R}L(k)/k\to\infty$ (for $L=1$ this is a logarithm). For $a\ge2$ every tangent is $\delta_0$: if $a>2$ then $g$ is summable; if $a=2$ then $\chi_{2R}-\chi_R\le CL(R)$ by Lemma~\ref{lem:axis-dom}(ii), while $\chi_R\ge c\sum_{k\le R}L(k)/k$ for large $R$ by Theorem~\ref{thm:axis}, so $\chi_{2R}/\chi_R\to1$ and Theorem~\ref{thm:main}(d) applies. So this route stops at $a=2$. In the range $2\le a<4$ Theorem~\ref{thm:main} is void, and Theorem~\ref{thm:axis} is not, because it normalises by $A(R)$.

\subsection{Input on the diagonal}\label{sec:axis-diag}
\begin{proposition}\label{prop:axis-diag}
Let $g$ satisfy \textup{(K1)--(K5)} and let $A^{\mathrm d}(n)=g(n(e_1+e_2))$. If $A^{\mathrm d}(n)=n^{-a}L(n)(1+o(1))$ with $0\le a<4$ and $L>0$ slowly varying, then
$g(x)=(\abs x/\sqrt2)^{-a}L(\abs x/\sqrt2)(1+o(1))$ as $\abs x\to\infty$, uniformly in the direction.
\end{proposition}
\begin{proof}
Let $v=e_1+e_2$. As $A^{\mathrm d}(n)=\ip{[0]}{T_v^n[0]}_v$ is a moment sequence on $[0,1]$, it is non-increasing. Let $x_1=\nrm x$, $x_2\ge0$, $k=\lfloor(x_1+x_2)/2\rfloor\ge\lfloor\nrm x/2\rfloor$, $y=x-kv$, $c=y\cdot v\in\{0,1\}$ and $a'=\lfloor k/2\rfloor$. Since $y-\vartheta_vy=cv$,
\[
g(x)=\ip{T_v^{a'}[y]}{T_v^{k-a'}[0]}_v\le A^{\mathrm d}(2a'+c)^{1/2}A^{\mathrm d}(2(k-a'))^{1/2}\le A^{\mathrm d}(k-1)\qquad(k\ge2).
\]
This replaces Lemma~\ref{lem:axis-dom}(ii) up to a fixed dilation. As in the proof of Theorem~\ref{thm:axis}, $A^{\mathrm d}>0$ and Potter's bounds~\cite[Theorem~1.5.6]{BGT87} give \eqref{eq:doubling} for $A^{\mathrm d}$. So Lemmas~\ref{lem:axis-lip} and~\ref{lem:axis-lim} hold with $A(\lceil r\rceil)$ replaced by $A^{\mathrm d}(\lfloor r/2\rfloor-1)$, the normalisation $A^{\mathrm d}(R_j)$, and $f(e_1+e_2)=1$ in place of $f(e_1)=1$.
As $e_1+e_2$ is an interior point of the set $S$ in the proof of Lemma~\ref{lem:axis-symbol}, the lemmas of Sections~\ref{sec:axis-pos} and~\ref{sec:axis-symbol} and Lemma~\ref{lem:axis-rot} hold as before, and the proof of Lemma~\ref{lem:axis-back} shows that $f$ is radial.

It remains to repeat the end of the proof with another normalisation. If $g(x)/A^{\mathrm d}(\lfloor\abs x/\sqrt2\rfloor)$ does not tend to $1$, there are $\epsilon>0$ and $x_j$ with $\abs{x_j}\to\infty$ and $\abs{g(x_j)/A^{\mathrm d}(R_j)-1}\ge\epsilon$, where $R_j=\lfloor\abs{x_j}/\sqrt2\rfloor$. Along a subsequence there is a limit $f$ as above and $x_j/R_j\to y$, now with $\abs y=\sqrt2=\abs{e_1+e_2}$. So $g(x_j)/A^{\mathrm d}(R_j)\to f(y)=f(e_1+e_2)=1$, a contradiction.
Hence $g(x)=A^{\mathrm d}(\lfloor\abs x/\sqrt2\rfloor)(1+o(1))$ uniformly in the direction, and the uniform convergence theorem for $L$~\cite[Theorem~1.2.1]{BGT87} gives the claim.
\end{proof}
In the same way the axis values in Theorem~\ref{thm:axisD} may be replaced by the diagonal ones.

\subsection{Which hypotheses matter}\label{sec:axis-hyp}
\begin{example}[The diagonal mirror]\label{ex:l1}
For $a>0$ let
\[
g(x)=(1+\abs{x_1}+\abs{x_2})^{-a}=\frac1{\Gamma(a)}\int_0^\infty s^{a-1}e^{-s}\,e^{-s\abs{x_1}}e^{-s\abs{x_2}}\,ds .
\]
Each $e^{-s\abs k}$ is positive definite, and $e^{-s(m+m')}$ and $e^{-s(m+m'-1)}$ are positive multiples of $\varphi(m)\varphi(m')$. So (K1)--(K3), (K5) and (K4) for $e_1$ hold. The axis values are $\sim n^{-a}$, but $g(n,n)/A(\lfloor\sqrt2\,n\rfloor)\to2^{-a/2}\ne1$. Accordingly (K4) fails for $e_1-e_2$: for $a=1$ and the points $(0,0),(1,0),(1,1)$ the matrix is
$\Bigl(\begin{smallmatrix}1&1/2&1/3\\1/2&1/3&1/2\\1/3&1/2&1\end{smallmatrix}\Bigr)$, with determinant $-\frac1{27}$.
\end{example}

\paragraph{Decay of power type.} (K1)--(K5) alone do not give the conclusion: for exponential decay asymptotic isotropy can fail, and \eqref{eq:doubling} cannot simply be omitted.

\begin{example}[Exponential decay]\label{ex:massive}
Let $0<m\le1$ and let $g=G_m/G_m(0)$ be the normalised massive lattice Green function, whose Fourier transform is proportional to $(m^2+4-2\cos p_1-2\cos p_2)^{-1}$. It satisfies (K1)--(K5) by Lemma~\ref{lem:Gm}(a). Define $w_0,w_1>0$ by $\cosh w_0=1+\frac{m^2}2$ and $\cosh w_1=1+\frac{m^2}4$. Then, as $n\to\infty$,
\[
g(ne_1)=e^{-w_0n+o(n)},\qquad g(n(e_1+e_2))=e^{-2w_1n+o(n)},\qquad \sqrt2\,w_1>w_0 .
\]
So $g(n,n)/A(\lfloor\sqrt2\,n\rfloor)=e^{-(2w_1-\sqrt2w_0)n+o(n)}\to0$, and the conclusion of Theorem~\ref{thm:axisD} fails. Per unit of Euclidean length the decay rates are $w_0$ on the axis and $\sqrt2\,w_1$ on the diagonal; for $m^2=\frac12$ they are $0.6931\dots$ and $0.6999\dots$.
\end{example}
\begin{proof}
We use two formulas from the proof of Lemma~\ref{lem:Gm}(a). First,
\[
G_m(ne_1)=\int_{-\pi}^\pi\frac{e^{-nw(k)}}{2\sinh w(k)}\,\frac{dk}{2\pi},
\]
where $w$ is continuous and $\min w=w(0)=w_0$. The $n$-th root of $\int h^n\,d\nu$, for $h\ge0$ continuous and a finite measure $\nu$ with a positive continuous density, tends to $\max h$; with $h=e^{-w}$ this is the first claim.
Second, by (K2) and with $x=n(e_1-e_2)$, $G_m(n(e_1+e_2))=\int_{-\pi}^\pi r(u)^{2n}(M^2-16\cos^2u)^{-1/2}\frac{du}{2\pi}$, $M=4+m^2$. Here $\abs{r(u)}$ increases with $\abs{\cos u}$, so its maximum is $4/(M+(M^2-16)^{1/2})=1/(\cosh w_1+\sinh w_1)=e^{-w_1}$, since $\cosh w_1=M/4$; with $h=r^2$ this is the second claim.
Finally $\cosh w=1+2\sinh^2\frac w2$ gives $\sinh\frac{w_0}2=\frac m2=\sqrt2\,\sinh\frac{w_1}2$. As $\sinh$ is strictly convex on $[0,\infty)$ and $\sinh0=0$, $\sqrt2\,\sinh\frac{w_1}2<\sinh\frac{\sqrt2\,w_1}2$. So $w_0<\sqrt2\,w_1$.
\end{proof}
For the two-dimensional nearest-neighbour Ising model above the critical temperature the same phenomenon is recorded by Hegerfeldt~\cite[p.~265]{Heg77}, with a reference to the book of McCoy and Wu~\cite{MW73}, which we could not obtain: the two-point function ``is not an (isotropic) function of the distance'', ``not even asymptotically''. The asymptotics off the axes for temperatures other than the critical one, with its dependence on the direction, is in Cheng and Wu~\cite[(5.1), (5.2), p.~727]{CW67}. At criticality and in massless phases one expects powers.

\paragraph{The other hypotheses.} (K5) is used in Lemmas~\ref{lem:axis-dom}, \ref{lem:axis-lip} and~\ref{lem:axis-pos}. It is a hypothesis of Theorem~\ref{thm:axisD} and not of Theorem~\ref{thm:axis}: under regular variation along all $n$ it is not needed, and with the doubling condition in place of regular variation it is (Section~\ref{sec:axis-nec}, Proposition~\ref{prop:onemirror} and Example~\ref{ex:noK5}; earlier versions of this paper called the first point open and assumed (K5) in both theorems). (K1) is used in Lemma~\ref{lem:axis-symbol}, where it gives $f_\delta\ge0$ and
$\Theta>0$ off $0$. It is not needed for the statements: $\Theta>0$ off $0$ also follows from the positivity along both families of lines, and Theorems~\ref{thm:axis} and~\ref{thm:axisD} hold with $g(0)=1$ in place of (K1) (Theorem~\ref{thm:axis-signed}).

\paragraph{Exponents $a\ge4$.} The proof above stops there, because it needs $\delta>0$ and $a_2+\delta<4$. For $a\ge4$ the symbol has to be defined with the second-order Taylor term subtracted, and Proposition~\ref{prop:rigidity} does not apply as stated, since the growth exponent then competes with the gap $4$. The statement is not true for every $a$: it is false for every $a\ge8$ (Proposition~\ref{prop:axis-eight} and Corollary~\ref{cor:axis-above}). For $4\le a<8$ it is true: Section~\ref{sec:axis-ext} replaces $\abs x^{-\delta}$ by another factor, subtracts two further Taylor terms, adapts the argument of Proposition~\ref{prop:rigidity} to the new symbol, and adds a comparison of the two frames.

\subsection{Numerical evidence}\label{sec:axis-num}
No part of the proof rests on this subsection. Mixtures $\int_0^1s^{a/2-1}G_s\,ds$ of massive lattice propagators satisfy (K1)--(K5) up to normalisation and show the conclusion, but they are isotropic for an elementary reason: at distance $\abs x$ masses squared of order $\abs x^{-2}$ dominate, where the symbol of the lattice Laplacian is that of the continuum. The following test does not have this defect, and does not use
the theorem.

Suppose that $g$ satisfies (K4) and $g(x)=c\,N(x)^{-a}(1+o(1))$ uniformly in the direction, with $c>0$ and $N$ continuous, positive off $0$ and homogeneous of degree $1$. Then for $v\in\{e_1,e_1-e_2\}$ and every finite family $x_i$ in the \emph{open} half-plane $\{x\cdot v>0\}$ the matrix $\bigl(N(x_i-\vartheta_vx_j)^{-a}\bigr)_{i,j}$ is positive semidefinite: scale the points by $R$, divide by $cR^{-a}$, and note that
no argument is $0$. So one negative value of the quadratic form excludes $N$ for every kernel with (K4). On a window of $72$ points ($x=(d,j)$ for $v=e_1$ and $x=(j+d,j)$ for $v=e_1-e_2$, with $1\le d\le6$ and $0\le j<12$), with negative values certified in ball arithmetic, for $a\in\{\frac14,1,3\}$:
\begin{itemize}
\item the Euclidean norm passes for both mirrors, as it must by Lemma~\ref{lem:axis-pow};
\item the $\ell^p$ norms with $p\in\{1,\frac32,\frac52,3,4,\infty\}$ are excluded;
\item $N=\abs x(1+\epsilon\cos4\phi)$, $\phi$ the polar angle, is excluded for $\epsilon\in\{\pm0.3,\pm0.1,\pm0.01,\pm0.001\}$, and is not excluded for $\epsilon=\pm10^{-6}$.
\end{itemize}
For the family $\abs x^{-a}(1+\epsilon\cos4\phi)$ the values of $\epsilon$ that both mirrors admit form an interval around $0$, which shrinks when the window (number of values of $d$ times number of values of $j$) grows:
\begin{center}\small
\begin{tabular}{lccc}
\toprule
$a$ & $2\times4$ & $4\times8$ & $8\times16$\\
\midrule
$1/4$ & $[-4.1\cdot10^{-4},\,1.8\cdot10^{-3}]$ & $[-1.7\cdot10^{-5},\,4.2\cdot10^{-5}]$ & $[-9.6\cdot10^{-7},\,2.7\cdot10^{-6}]$\\
$1$ & $[-4.8\cdot10^{-3},\,1.1\cdot10^{-2}]$ & $[-2.9\cdot10^{-4},\,7.0\cdot10^{-4}]$ & $[-1.8\cdot10^{-5},\,5.1\cdot10^{-5}]$\\
$3$ & $[-3.2\cdot10^{-2},\,6.6\cdot10^{-2}]$ & $[-3.0\cdot10^{-3},\,7.2\cdot10^{-3}]$ & $[-2.3\cdot10^{-4},\,6.4\cdot10^{-4}]$\\
\bottomrule
\end{tabular}
\end{center}
These end points are high-precision floating-point values rounded to two digits; they are not certified. Every fixed window leaves an interval of $\epsilon$; that the intervals shrink to $\{0\}$ is not proved, and only the families named were tried. So this is evidence for Theorem~\ref{thm:axis}, not a proof of any case of it.

\subsection{The models, and dimension three}\label{sec:axis-models}
\begin{proof}[Proof of Corollary~\ref{cor:axis}]
(K1)--(K5) hold by Theorem~\ref{thm:models}, for the two states named there. (a) and (b) are Theorem~\ref{thm:axis}, with $a=\frac14$ and $L$ constant, respectively $L(r)=B(\log r)^{1/8}$. For (c), either condition gives $A(n)>0$ for large $n$, hence for all $n$ by Lemma~\ref{lem:axis-dom}(i). Either of them gives the left half of \eqref{eq:doubling} with an exponent less than $8$: the first one with $a_2=a$, since $A(m)\ge cm^{-a}\ge\frac cC(\frac mn)^{-a}A(n)$, the second one as it stands. So Theorem~\ref{thm:axis-ext}(a) applies. (For $a<4$, and under the second condition with $a_2<2$, Theorem~\ref{thm:axisD} is enough.) (d) is the same for $g^T$. By Theorem~\ref{thm:models}, $g^T(0)=1$ and (K2)--(K5) hold in every row of Table~\ref{tab:models} that concerns $g^T$. Theorem~\ref{thm:axis-ext} needs no more, and Lemma~\ref{lem:axis-dom}(i), which gives $A>0$ and the monotonicity of $A$, does not use (K1) either (see the table in Section~\ref{sec:axis-signed}).
\end{proof}

\begin{remark}[Dimension three]\label{rem:d3}
For $\Z^3$ the analogue with $0\le a<3$ is a short consequence of Qiu's theorem; we did not find it stated in~\cite{Qiu26a}. Let $g$ on $\Z^3$ satisfy the hypotheses (K1)--(K5) of~\cite{Qiu26a} and $A(n)=g(ne_1)=n^{-a}L(n)(1+o(1))$ with $0\le a<3$ and $L>0$ slowly varying. The proof of Lemma~\ref{lem:axis-dom}(ii) applies in $\Z^3$ and gives $g(x)\le A(\nrm x)$. There are $24k^2+2$ sites
with $\nrm x=k$, so $\chi_R\le1+26\sum_{k\le R}k^2A(k)\le CR^3A(R)$; the last step is Karamata's theorem~\cite[Theorem~1.5.11]{BGT87} and needs $a<3$. If $\abs{x_j}\to\infty$, \cite[Theorem~B(ii)]{Qiu26a} for the points $x_j$ and $\lfloor\abs{x_j}\rfloor e_1$ at the scale $R_j=\lfloor\abs{x_j}\rfloor$ gives $g(x_j)-A(R_j)=o(\chi_{R_j}/R_j^3)=o(A(R_j))$. So $g(x)/A(\lfloor\abs x\rfloor)\to1$ uniformly in the direction. In $d=2$ the same two steps are
Proposition~\ref{prop:axis-second}. We have not examined whether the proof of Theorem~\ref{thm:axisD} has an analogue in $d=3$ beyond $a=3$.
\end{remark}

\subsection{Without the sign condition}\label{sec:axis-signed}
The condition $g\ge0$ in Theorems~\ref{thm:axis} and~\ref{thm:axisD} can be dropped. In this subsection (K1) is \emph{not} assumed; only its second half, $g(0)=1$, is kept.

\begin{theorem}[From the axis to the plane, without a sign condition]\label{thm:axis-signed}
Let $g:\Z^2\to\R$ satisfy $g(0)=1$, and let $A(n)=g(ne_1)$.
\begin{itemize}
\item[(a)] Let \textup{(K2)--(K5)} hold. If $A(n)>0$ for all $n$ and \eqref{eq:doubling} holds with $0\le a_1\le a_2<4$ and $a_2-a_1<2$, then $g(x)/A(\lfloor\abs x\rfloor)\to1$ as $\abs x\to\infty$, uniformly in the direction.
\item[(b)] Let \textup{(K2)--(K4)} hold. If $A(n)=n^{-a}L(n)(1+o(1))$ with $0\le a<4$ and $L>0$ slowly varying, then $g(x)=\abs x^{-a}L(\abs x)(1+o(1))$ as $\abs x\to\infty$, uniformly in the direction.
\end{itemize}
In both cases $g(x)>0$ for all but finitely many $x\in\Z^2$.
\end{theorem}

\paragraph{The idea.} In the proof of Theorem~\ref{thm:axisD} the sign of $g$ is needed at one place only: it makes the L\'evy density $f_\delta$ non-negative, hence its symbol $\Theta$ positive off the origin, so that $1/\Theta$ is defined and bounded by $C\max(1,\abs p^{-2})$. But positivity of $\Theta$ already follows from reflection positivity. On every line of the two families $\Theta$ is a constant plus an integral of the non-decreasing functions $Z/(Z+s)$ of
$Z=\omega^2$ with a positive measure. So $\Theta$ is non-decreasing in the modulus of each coordinate, in the axial frame and in the frame turned by $\pi/4$. If it vanished at one point $p\ne0$, it would vanish on an axis, and then, by the monotonicity in the other frame, everywhere.

\paragraph{What is taken over.} The following list was made by reading each proof for a use of $g\ge0$.
\begin{center}\small
\begin{tabular}{p{4.3cm}p{10.7cm}}
\toprule
statement & use of $g\ge0$ in its proof\\
\midrule
Lemma~\ref{lem:transfer} & none: it uses (K4) and $\abs g\le1$, and the latter follows from (K3), $g(-x)=g(x)$ and $g(0)=1$\\
Lemma~\ref{lem:diff} & none: the two squared norms in the proof are values of $g$ at sites with $\nrm\cdot\ge2a$, and $U_g$ is defined with $\abs g$\\
Lemma~\ref{lem:O1g}, with the walk in the proof of Lemma~\ref{lem:reg}(O1) & none: (i) is (K5) and Lemma~\ref{lem:diff}; of the proof of Lemma~\ref{lem:reg} only the path and the position of the visited sites are used, not the kernel $h$ and not Lemma~\ref{lem:smooth}\\
Lemma~\ref{lem:axis-dom}(i) & none: $A(n)$ is a moment of a spectral measure, so $A\ge0$\\
Lemma~\ref{lem:axis-dom}(ii), Lemma~\ref{lem:axis-lip} & none: the proof of (ii) bounds $g(x)^2$, so that it gives $\abs{g(x)}\le A(\nrm x)$, hence $U_g(r)\le A(\lceil r\rceil)$, which is what Lemma~\ref{lem:axis-lip} needs\\
Lemma~\ref{lem:axis-lim} & only in the range of $f$ and in the one-sided bounds: Lemma~\ref{lem:signed-lim}\\
Lemmas~\ref{lem:axis-pos}, \ref{lem:axis-pow} & none: the positivity is that of the form (K4) with $0\le T_v\le1$, and that of $\abs x^{-\delta}$; one divides by $A(R)>0$\\
Lemma~\ref{lem:axis-schur} & only in ``$f_\delta\ge0$'' and in the bound for $H$: Lemma~\ref{lem:signed-lim}\\
Lemma~\ref{lem:axis-symbol} & \textbf{essential}: replaced by Lemma~\ref{lem:signed-symbol}\\
Lemma~\ref{lem:axis-recip}, Proposition~\ref{prop:rigidity} with Lemma~\ref{lem:M} & none: $g$ does not occur\\
Lemma~\ref{lem:axis-rot} & through Lemma~\ref{lem:axis-symbol} only\\
Lemma~\ref{lem:axis-back}, end of the proof of Theorem~\ref{thm:axisD}, proof of Theorem~\ref{thm:axis} & none: uniqueness of the Fourier transform in $L^1$; $A>0$; properties of $A$ alone\\
\bottomrule
\end{tabular}
\end{center}
The proofs of Theorems~\ref{thm:main} and~\ref{thm:points}, and with them the second proof in Section~\ref{sec:axis-second}, do use $g\ge0$ (in Lemmas~\ref{lem:block}, \ref{lem:smooth}(a) and~\ref{lem:pointwise}, and in the positivity of the measures $\mu_R$). For these theorems nothing is claimed here without (K1).

Until the end of the proof of Theorem~\ref{thm:axis-signed}, $g$ satisfies the hypotheses of part (a).

\begin{lemma}[Limits, and change of the exponent]\label{lem:signed-lim}
\textup{(i)} $\abs{g(x)}\le A(\nrm x)$ for every $x\in\Z^2$, and Lemma~\ref{lem:axis-lip} holds.
\textup{(ii)} Lemma~\ref{lem:axis-lim} holds with a continuous $f:\R^2\setminus\{0\}\to\R$, whose sign is not known, and with $\abs f$ in place of $f$ in \eqref{eq:axis-fbound}. Lemma~\ref{lem:axis-pos} holds for this $f$.
\textup{(iii)} With $\delta,a_1',a_2'$ as in \eqref{eq:delta} and below it, $f_\delta=f\abs x^{-\delta}$ is real, continuous off $0$ and $\Bt$-invariant, $f_\delta(e_1)=1$, $\abs{f_\delta}\le C\abs x^{-a_2'}$ for $0<\abs x\le1$ and $\abs{f_\delta}\le C\abs x^{-a_1'}$ for $\abs x\ge1$.
\textup{(iv)} For both pairs $(n,e)$, every real $\kappa$, including $\kappa=0$, and $t>0$, $H(t,\kappa)=\int_\R f_\delta(tn+ue)\cos(\kappa u)\,du=\int_{(0,\infty)}e^{-tE}\rho_\kappa(dE)$ with a measure $\rho_\kappa\ge0$.
\end{lemma}
\begin{proof}
(i) The form (K3) for the two sites $0,x$ gives $\abs{g(x)}\le1$, since $g(-x)=g(x)$. So Lemma~\ref{lem:transfer} holds, and by Lemma~\ref{lem:O1g}(i) the spectrum of $T_v$ lies in $[0,1]$ for all $v\in\D$. Hence Lemma~\ref{lem:axis-dom}(i) holds, and $A\ge0$ is non-increasing. The two Cauchy--Schwarz inequalities in the proof of Lemma~\ref{lem:axis-dom}(ii) read $g(x)^2\le A(\nrm x)^2$, and $A\ge0$.
So $U_g(r/9)=\sup_{\nrm y\ge r/9}\abs{g(y)}\le A(\lceil r/9\rceil)$, and Lemma~\ref{lem:O1g}(ii) gives Lemma~\ref{lem:axis-lip}.

(ii) Let $R=R_j$. For $\nrm x\ge\alpha R$ we have $\abs{g(x)}/A(R)\le A(\lceil\alpha R\rceil)/A(R)\le C_0\alpha^{-a_2}$. With this and Lemma~\ref{lem:axis-lip}, the proof of Lemma~\ref{lem:axis-lim} applies to real functions without change; the bounds for $\abs f$ follow from $\abs{g(x)}/A(R)\le A(\nrm x)/A(R)$ and \eqref{eq:doubling}. The proof of Lemma~\ref{lem:axis-pos} uses the convergence, $A(R)>0$ and $0\le T_v\le1$ only.

(iii) follows from (ii). (iv) By (iii) the integral converges absolutely and locally uniformly in $t>0$, because $a_1'>1$; so $H$ is finite and continuous in $t$. By the Leibniz formula in the proof of Lemma~\ref{lem:axis-schur}, $u\mapsto(-1)^j(\Delta_h^jf_\delta)(tn+ue)$, differences in $t$, is a sum of products of two continuous positive definite functions (Lemma~\ref{lem:axis-pos} for $f$, Lemma~\ref{lem:axis-pow} for $\abs x^{-\delta}$). So it is
positive definite, and it is continuous and integrable; its Fourier transform $(-1)^j\Delta_h^jH(t,\kappa)$ is therefore non-negative at every $\kappa$. Bernstein's theorem gives $\rho_\kappa\ge0$ on $[0,\infty)$. There is no atom at $0$, because for $t\ge1$
$0\le H(t,\kappa)\le\int\abs{f_\delta(tn+ue)}\,du\le C\int(t^2+u^2)^{-a_1'/2}du=C't^{1-a_1'}\to0$.
\end{proof}

\begin{lemma}[Symbol, without a sign of $f$]\label{lem:signed-symbol}
Let $\Theta(p)=\int_{\R^2}f_\delta(x)(1-\cos p\cdot x)\,dx$.
\begin{itemize}
\item[(i)] $\Theta$ is finite, continuous and $\Bt$-invariant, and $\Theta(0)=0$.
\item[(ii)] For both pairs $(n,e)$, every real $\kappa$ and $\omega\ge0$,
\begin{equation}\label{eq:signed-bernstein}
\Theta(\omega n+\kappa e)=\Theta(\kappa e)+\int_{(0,\infty)}\frac2E\,\frac{\omega^2}{\omega^2+E^2}\,\rho_\kappa(dE),
\end{equation}
and the integral is finite.
\item[(iii)] $\Theta\ge0$. For both pairs, $\Theta(p)$ is non-decreasing in $\abs{p\cdot n}$ at fixed $p\cdot e$, and non-decreasing in $\abs{p\cdot e}$ at fixed $p\cdot n$.
\item[(iv)] $\Theta(p)>0$ for $p\ne0$.
\item[(v)] $\Theta(p)\ge\frac12\,\Theta(e_1)\min(1,\abs p^2)$ for all $p$.
\item[(vi)] For both pairs, $\kappa\ne0$ and $Z>0$, \eqref{eq:axis-bernstein} holds.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $\abs{f_\delta(x)}(1-\cos p\cdot x)\le\abs{f_\delta(x)}\min(2,\frac12\abs p^2\abs x^2)$, which is integrable, locally uniformly in $p$, since $a_2'<4$ and $a_1'>2$. Use dominated convergence.

(ii) Write $x=tn+ue$ and $p=\omega n+\kappa e$, so $\cos p\cdot x=\cos\omega t\cos\kappa u-\sin\omega t\sin\kappa u$. The product of sines is at most $C\min(1,\abs x^2)$ in modulus, with $C$ depending on $p$, so it is absolutely integrable against $f_\delta$; it is odd in $u$ and $f_\delta$ is even in $u$, so its integral is $0$. Moreover
\[
1-\cos\omega t\cos\kappa u=(1-\cos\kappa u)+\cos\kappa u\,(1-\cos\omega t),
\]
and both terms are absolutely integrable against $f_\delta$. The first one gives $\Theta(\kappa e)$. By Fubini's theorem and the evenness in $t$ the second one gives $2\int_0^\infty(1-\cos\omega t)H(t,\kappa)\,dt$. Insert Lemma~\ref{lem:signed-lim}(iv). Since $\rho_\kappa\ge0$ and $1-\cos\omega t\ge0$, Tonelli's theorem applies, and $\int_0^\infty(1-\cos\omega t)e^{-tE}dt=\frac1E-\frac E{E^2+\omega^2}=\frac{\omega^2}{E(E^2+\omega^2)}$.
The left side of \eqref{eq:signed-bernstein} is finite, so the integral is.

(iii) The integrand in \eqref{eq:signed-bernstein} is non-negative and non-decreasing in $\omega\ge0$, and $\Theta(\omega n+\kappa e)$ is even in $\omega$ and in $\kappa$ by the $\Bt$-invariance. This is the monotonicity in $\abs{p\cdot n}$. The rotation by $\pi/2$ belongs to $\Bt$ and maps $(n,e)$ to $(e,-n)$ or $(-e,n)$; so the same holds with $n$ and $e$ exchanged. Hence $\Theta(\omega n+\kappa e)\ge\Theta(\kappa e)\ge\Theta(0)=0$.

(iv) Suppose $\Theta(q)=0$ with $q\ne0$, and let $m=\nrm q>0$. By the $\Bt$-invariance we may assume $\abs{q\cdot e_1}=m$. By (iii) for the pair $(e_1,e_2)$, $0\le\Theta(me_1)\le\Theta(q)=0$. Now \eqref{eq:signed-bernstein} with $(n,e)=(e_1,e_2)$, $\kappa=0$, $\omega=m$ says $\int\frac2E\frac{m^2}{m^2+E^2}\rho_0(dE)=0$. The integrand is positive on $(0,\infty)$, so $\rho_0=0$, and by \eqref{eq:signed-bernstein} again
$\Theta(\omega e_1)=0$ for every $\omega$. In the frame $\bigl(\frac{e_1-e_2}{\sqrt2},\frac{e_1+e_2}{\sqrt2}\bigr)$ both coordinates of $\omega e_1$ have modulus $\abs\omega/\sqrt2$. By (iii) for this pair, $\Theta(p)=0$ whenever both coordinates of $p$ in this frame have modulus at most $\abs\omega/\sqrt2$. As $\omega$ is arbitrary, $\Theta=0$ on $\R^2$. Then for all $p$
\[
0=\tfrac12\bigl(\Theta(p+e_1)+\Theta(p-e_1)\bigr)-\Theta(p)=\int f_\delta(x)(1-\cos x_1)\cos(p\cdot x)\,dx .
\]
So the even integrable function $f_\delta(x)(1-\cos x_1)$ has Fourier transform $0$ and vanishes almost everywhere. Hence $f_\delta=0$ almost everywhere, and everywhere off $0$ by continuity. This contradicts $f_\delta(e_1)=1$.

(v) By the $\Bt$-invariance and (iii) for $(e_1,e_2)$, $\Theta(p)\ge\Theta(\nrm p\,e_1)$. By \eqref{eq:signed-bernstein} with $\kappa=0$, with $Z=\nrm p^2$ and $\eta_0\ge0$ the image of $\frac2E\rho_0(dE)$ under $E\mapsto s=E^2$,
\[
\Theta(\nrm p\,e_1)=\int\frac Z{Z+s}\,\eta_0(ds)\ge\min(1,Z)\int\frac{\eta_0(ds)}{1+s}=\min(1,Z)\,\Theta(e_1),
\]
because $\frac Z{Z+s}\ge\frac{\min(1,Z)}{1+s}$ for $s>0$: for $Z\ge1$ the left side is at least $\frac1{1+s}$, and for $Z<1$ we have $Z+s<1+s$. Finally $\nrm p^2\ge\frac12\abs p^2$.

(vi) This is (ii) with $\omega=\sqrt Z$, $\beta=\Theta(\kappa e)$, which is positive by (iv), and $\eta$ the image of $\frac2E\rho_\kappa(dE)$ under $E\mapsto E^2$. The case $Z=1$ gives $\int\frac{\eta(ds)}{1+s}=\Theta(n+\kappa e)-\Theta(\kappa e)<\infty$.
\end{proof}
Both families of mirrors are used in (iv), and both frames in (iii).

\begin{proof}[Proof of Theorem~\ref{thm:axis-signed}]
(a) Let $\mathcal R=1/\Theta$. By Lemma~\ref{lem:signed-symbol}(i), (iv) it is continuous and positive on $\R^2\setminus\{0\}$. It satisfies the hypotheses of Proposition~\ref{prop:rigidity}: (C1) by (i); (C2) by (v), with the constant $2/\Theta(e_1)$; (C3) by (vi) and Lemma~\ref{lem:axis-recip}. So $\mathcal R$, and with it $\Theta$, is invariant under $O(2)$. The proof of Lemma~\ref{lem:axis-back} applies word for word: for $O\in O(2)$ the function $\sigma=f_\delta\circ O-f_\delta$ is even and is bounded by
$C\abs x^{-a_2'}$ near $0$ and by $C\abs x^{-a_1'}$ near infinity, by Lemma~\ref{lem:signed-lim}(iii), so $\sigma(x)(1-\cos z\cdot x)$ is integrable; its Fourier transform is $0$. So $f(y)=\ell(\abs y)$ for $y\ne0$. (In particular $f\ge0$, after the fact.) If the conclusion fails, there are $\epsilon>0$ and $x_j$ with $\abs{x_j}\to\infty$ and $\abs{g(x_j)/A(R_j)-1}\ge\epsilon$, $R_j=\lfloor\abs{x_j}\rfloor$. Along a subsequence as in Lemma~\ref{lem:signed-lim}(ii), with also $x_j/R_j\to y$, $\abs y=1$, we get $g(x_j)/A(R_j)\to f(y)=\ell(1)=1$, a contradiction.

(b) follows from (a) as Theorem~\ref{thm:axis} from Theorem~\ref{thm:axisD}; that argument concerns the sequence $A$ only, and uses of $g$ that $A$ is non-increasing and non-negative. The last statement holds in case (a) because $A>0$, and in case (b) because (b) is a case of (a).

This proof of (b) uses (K5). That (K5) is not needed for (b) is Proposition~\ref{prop:onemirror}(i); the last statement of the theorem then follows from the asymptotic formula in (b), since $L>0$.
\end{proof}
So under the hypotheses of the theorem a sign change can occur at finitely many sites only.

\begin{remark}[Input on the diagonal]\label{rem:signed-diag}
If \textup{(K2)--(K5)} hold, the axis values in both parts of Theorem~\ref{thm:axis-signed} may be replaced by the diagonal ones, as in Section~\ref{sec:axis-diag}. The Cauchy--Schwarz step in the proof of Proposition~\ref{prop:axis-diag} bounds $\abs{g(x)}$ by $A^{\mathrm d}(k-1)$, and $A^{\mathrm d}\ge0$. So Lemma~\ref{lem:signed-lim} holds with the normalisation $A^{\mathrm d}(R_j)$ and $f(e_1+e_2)=1$. In Lemma~\ref{lem:signed-symbol} the normalisation $f_\delta(e_1)=1$ is used only at the end of (iv), to say that $f_\delta$ is not identically $0$, and
$f_\delta(e_1+e_2)=2^{-\delta/2}$ does as well. The rest is unchanged, with the end of the proof as for Proposition~\ref{prop:axis-diag}. Here (K5) cannot be omitted, even if the diagonal values vary regularly: the kernel of Example~\ref{ex:noK5} satisfies (K1)--(K4), its diagonal values vary regularly because all sites $(n,n)$ are even, and $g(n,n+1)/g(n,n)\to(1-\epsilon)/(1+\epsilon)$.
\end{remark}

\begin{proposition}[Box sums, without a sign condition]\label{prop:signed-box}
Let $g$ satisfy $g(0)=1$ and \textup{(K2)--(K5)}, and let $A(n)>0$ for all $n$.
\begin{itemize}
\item[(i)] If \eqref{eq:karamata} holds with the constant $C$, then \eqref{eq:doubling} holds with $n_0=1$, $a_1=0$ and $a_2=2-\frac1C<2$, and Theorem~\ref{thm:axis-signed}(a) applies.
\item[(ii)] If $A(n)=n^{-a}L(n)(1+o(1))$ with $0\le a<2$ and $L>0$ slowly varying, then, with $I_a$ as in Proposition~\ref{prop:axis-second}, $\chi_R=\sum_{\nrm x\le R}g(x)=I_aR^{2-a}L(R)(1+o(1))$ and $\chi_R^{-1}\sum_xg(x)\psi(x/R)\to I_a^{-1}\int\psi(x)\abs x^{-a}dx$ for $\psi\in\Cc(\R^2)$.
\end{itemize}
\end{proposition}
\begin{proof}
(i) Let $B(R)=\sum_{k=1}^RkA(k)$. The case $R=1$ of \eqref{eq:karamata} gives $C\ge1$. For $R\ge2$, $B(R)-B(R-1)=RA(R)\ge B(R)/(CR)$, so $B(R)\ge(1-\frac1{CR})^{-1}B(R-1)\ge e^{1/(CR)}B(R-1)$. For $m\ge n\ge1$ this gives
\[
\frac{B(m)}{B(n)}\ge\exp\Bigl(\frac1C\sum_{k=n+1}^m\frac1k\Bigr)\ge\Bigl(\frac{m+1}{n+1}\Bigr)^{1/C}\ge\Bigl(\frac m{2n}\Bigr)^{1/C}.
\]
As $A$ is non-increasing, $B(n)\ge\frac12n^2A(n)$. So
\[
A(m)\ge\frac{B(m)}{Cm^2}\ge\frac1{2C}\Bigl(\frac m{2n}\Bigr)^{1/C}\frac{n^2}{m^2}\,A(n)=c\Bigl(\frac mn\Bigr)^{-(2-1/C)}A(n),\qquad c>0,
\]
the left half of \eqref{eq:doubling}. The right half with $a_1=0$ is monotonicity.

(ii) By Lemma~\ref{lem:signed-lim}(i), whose proof does not use \eqref{eq:doubling}, and Karamata's theorem~\cite[Theorem~1.5.11]{BGT87}, for $0<\epsilon<1$ and $R\ge R(\epsilon)$
\[
\sum_{\nrm x\le\epsilon R}\abs{g(x)}\le1+8\sum_{1\le k\le\epsilon R}kA(k)\le C'\epsilon^{2-a}R^{2-a}L(R).
\]
On $\epsilon R\le\nrm x\le MR$ Theorem~\ref{thm:axis-signed}(b) gives $g(x)=R^{-a}L(R)\abs{x/R}^{-a}(1+o(1))$ uniformly. Sum over $x$ (Riemann sums), then let $\epsilon\to0$.
\end{proof}

\begin{remark}[Truncated kernels of clock harmonics: a conditional statement]\label{rem:signed-clock}
By Theorem~\ref{thm:models}, $g^T$ satisfies (K2)--(K5) and $g^T(0)=1$ in all rows of Table~\ref{tab:models} that concern it, also in the row where (K1) is not proved. So Theorem~\ref{thm:axis-ext}(a), whose proof in Section~\ref{sec:axis-ext} does not use (K1), applies to these $g^T$ \emph{if} their axis values satisfy its hypothesis, that is, if $g^T(ne_1)>0$ for all $n$ and the left half of \eqref{eq:doubling} holds with some $0\le a_2<8$. (If \eqref{eq:doubling} holds with $a_2<4$ and $a_2-a_1<2$, Theorem~\ref{thm:axis-signed}(a) is enough.) Corollary~\ref{cor:axis}(d) is a case of this. We have verified this hypothesis for no truncated kernel with $m_l>0$, so nothing unconditional follows for them. The theorem does not prove (K1) for $g^T$ either: under its hypothesis it gives the sign at large distance only.
\end{remark}

\subsection{The range of the exponent is restricted}\label{sec:axis-range}
Theorems~\ref{thm:axis}, \ref{thm:axisD} and~\ref{thm:axis-signed} are proved for exponents less than $4$. The next proposition shows that some upper limit is necessary: at $a=8$ the conclusion is false, with and without (K1), and so it is at every larger exponent (Corollary~\ref{cor:axis-above}). Section~\ref{sec:axis-ext} shows that $8$ is the first such exponent.

\begin{proposition}[Counterexamples at $a=8$]\label{prop:axis-eight}
\begin{itemize}
\item[(i)] There is a kernel $g_8:\Z^2\to\R$ with \textup{(K2)--(K5)} and $g_8(0)>0$ such that, for $x=\abs x(\cos\theta,\sin\theta)$,
\[
g_8(x)=\frac{5040}{256\,\pi}\,\frac{\cos8\theta}{\abs x^8}+O(\abs x^{-9})\qquad(\abs x\to\infty).
\]
So $g_8(ne_1)=\frac{5040}{256\pi}\,n^{-8}(1+o(1))$, and for every $c>0$ we have $g_8(x)<0$ at all but finitely many sites $x$ with $\cos8\theta\le-c$.
\item[(ii)] There is a kernel $g$ with \textup{(K1)--(K5)} and $A(n)=c\,n^{-8}(1+o(1))$, $c>0$, for which $g(x)/A(\lfloor\abs x\rfloor)$ does not tend to $1$: along the sites $x=j(5,2)$, $j\to\infty$, it tends to a number smaller than $1$.
\end{itemize}
\end{proposition}
Thus $g_8/g_8(0)$ satisfies all hypotheses of Theorem~\ref{thm:axis-signed}(b), and the kernel in (ii) all hypotheses of Theorem~\ref{thm:axis}, except that $a=8$ instead of $a<4$. Both also satisfy \eqref{eq:doubling} for large $n$ with $a_1=a_2=8$.

\paragraph{The idea.} The harmonic $\cos8\theta$ has the same sign on the axes and on the diagonals. We write down a positive function on the torus that has the two reflection positivities because it is an entry of the inverse of a matrix that is affine in $\sin^2\frac{p_1}2$ on axial lines, and is a Schur complement of a matrix affine in $\cos\frac{p_1-p_2}2$ on diagonal lines. Its leading singularity at $p=0$ is $p_1^4p_2^4/(128\abs p^2)$, whose Fourier transform off the origin is a multiple of $\cos8\theta\,\abs x^{-8}$. For (ii) we add a large multiple of a positive, asymptotically radial kernel with the same decay.

\begin{proof}
\emph{Definition.} For $p\in\R^2$ let $s_i=\sin^2\frac{p_i}2$, $\sigma=s_1+s_2$, $\varpi=s_1s_2$, $\mathbf a=(1,1)^{\mathrm T}$, $\mathbf b=(1,-1)^{\mathrm T}$, and
\[
\mathbf N(p)=\begin{pmatrix}0&0\\0&1\end{pmatrix}+\sigma\,\mathbf a\mathbf a^{\mathrm T}+(\sigma-\varpi)\,\mathbf b\mathbf b^{\mathrm T}=\begin{pmatrix}2\sigma-\varpi&\varpi\\\varpi&1+2\sigma-\varpi\end{pmatrix}.
\]
Let $g_8(x)=\int_{[-\pi,\pi]^2}\Gamma(p)\,e^{ip\cdot x}\frac{d^2p}{(2\pi)^2}$ with
\begin{equation}\label{eq:Gamma8}
\Gamma(p)=\bigl(\mathbf N(p)^{-1}\bigr)_{22}=\Bigl(1+2\sigma-\varpi-\frac{\varpi^2}{2\sigma-\varpi}\Bigr)^{-1}\qquad(p\notin2\pi\Z^2).
\end{equation}

\emph{Step 1: bounds, \textup{(K2)}, \textup{(K3)}.} Let $p\notin2\pi\Z^2$. Then $0\le\varpi\le\min(s_1,s_2)\le\frac\sigma2$, so $2\sigma-\varpi\ge\frac32\sigma>0$ and $\varpi^2/(2\sigma-\varpi)\le\frac\varpi3$. The bracket in \eqref{eq:Gamma8} is therefore at least $1+2\sigma-\frac43\varpi\ge1$. So $\mathbf N(p)$ is positive definite and $0<\Gamma\le1$. As $\Gamma$ is even in $p_1$ and $p_2$ and symmetric, $g_8$ is real and (K2) holds. $\Gamma\ge0$ gives (K3), and $g_8(0)>0$.

\emph{Step 2: \textup{(K4)} for $e_1$, and \textup{(K5)}.} Fix $p_2\notin2\pi\Z$, so $s_2>0$. Then $\mathbf N=\mathbf N_0+s_1\mathbf N_1$ with
\[
\mathbf N_0=\begin{pmatrix}2s_2&0\\0&1+2s_2\end{pmatrix}>0,\qquad\mathbf N_1=\mathbf a\mathbf a^{\mathrm T}+(1-s_2)\,\mathbf b\mathbf b^{\mathrm T}\ge0 .
\]
Diagonalising $\mathbf N_0^{-1/2}\mathbf N_1\mathbf N_0^{-1/2}$ we get $\Gamma=\sum_{i=1}^2r_i/(1+\mu_is_1)$ with $r_i,\mu_i\ge0$ depending on $p_2$. Since $s_1=\frac12(1-\cos p_1)$,
\[
\int_{-\pi}^\pi\frac{e^{imp_1}}{1+\mu s_1}\,\frac{dp_1}{2\pi}=\frac{\lambda^{\abs m}}{\sqrt{1+\mu}},\qquad\lambda=\frac{\sqrt{1+\mu}-1}{\sqrt{1+\mu}+1}\in[0,1)\qquad(m\in\Z,\ \mu\ge0).
\]
So $g_8(x)=\int_{-\pi}^\pi\frac{dp_2}{2\pi}e^{ip_2x_2}\sum_iC_i\lambda_i^{\abs{x_1}}$ with $C_i\ge0$ and $\lambda_i\in[0,1)$, where $0^0=1$. Let $x,y$ have first coordinates $x_1,y_1\ge0$. The first coordinate of $x-\vartheta_{e_1}y$ is $x_1+y_1$, the second is $x_2-y_2$. So for real $c_x$
\[
\sum_{x,y}c_xc_y\,g_8(x-\vartheta_{e_1}y)=\int_{-\pi}^\pi\frac{dp_2}{2\pi}\sum_iC_i\,\Bigl|\sum_xc_x\lambda_i^{x_1}e^{ip_2x_2}\Bigr|^2\ge0 ,
\]
which is (K4) for $e_1$. If $x_1,y_1\ge1$, the first coordinate of $x-\vartheta_{\mathrm b}y$ is $x_1+y_1-1=(x_1-1)+(y_1-1)+1$. So the form in (K5) is the same integral with $\lambda_i^{x_1-1}$ in place of $\lambda_i^{x_1}$ and an additional factor $\lambda_i\ge0$.

\emph{Step 3: \textup{(K4)} for $e_1-e_2$.} Substitute $p_1=k+q$, $p_2=k-q$; the square $[-\pi,\pi]^2$ of $(k,q)$ covers the torus twice, so that averages do not change. Let $c=\cos k$, $d=\cos q$. Then $\sigma=1-\frac12(\cos p_1+\cos p_2)=1-cd$ and $1-\sigma+\varpi=(1-s_1)(1-s_2)=\cos^2\frac{p_1}2\cos^2\frac{p_2}2=\frac14(c+d)^2$. As $\mathbf a\mathbf a^{\mathrm T}+\mathbf b\mathbf b^{\mathrm T}=2$,
\[
\mathbf N=\begin{pmatrix}2&0\\0&3\end{pmatrix}-cd\,\mathbf a\mathbf a^{\mathrm T}-\tfrac14(c+d)^2\,\mathbf b\mathbf b^{\mathrm T}.
\]
This is the Schur complement of the last entry of the symmetric $3\times3$ matrix
\[
\mathbf K(d)=\begin{pmatrix}\operatorname{diag}(2,3)-cd\,\mathbf a\mathbf a^{\mathrm T}&-\frac12(c+d)\,\mathbf b\\-\frac12(c+d)\,\mathbf b^{\mathrm T}&1\end{pmatrix}=\mathbf K_0-d\,\mathbf K_1 ,
\]
where $\mathbf K_0,\mathbf K_1$ are real symmetric and do not depend on $d$. Let $k\notin\pi\Z$. Then $p\notin2\pi\Z^2$ for every real $q$, since $p\in2\pi\Z^2$ implies $2k=p_1+p_2\in2\pi\Z$. So $\mathbf N>0$ by Step~1, hence $\mathbf K(d)>0$, for all $d\in[-1,1]$. In particular $\mathbf K_0>0$; diagonalising $\mathbf K_0^{-1/2}\mathbf K_1\mathbf K_0^{-1/2}$ we get
\[
\Gamma=\bigl(\mathbf N^{-1}\bigr)_{22}=\bigl(\mathbf K(d)^{-1}\bigr)_{22}=\sum_{i=1}^3\frac{r_i}{1-\mu_id},\qquad r_i\ge0,\quad\abs{\mu_i}<1 ,
\]
with $r_i,\mu_i$ depending on $k$; $\abs{\mu_i}<1$ because $1-\mu_id>0$ for all $d\in[-1,1]$. For $\abs\mu<1$,
\[
\int_{-\pi}^\pi\frac{e^{imq}}{1-\mu\cos q}\,\frac{dq}{2\pi}=\frac{\lambda^{\abs m}}{\sqrt{1-\mu^2}},\qquad\lambda=\frac{\mu}{1+\sqrt{1-\mu^2}}\in(-1,1).
\]
We have $p\cdot z=k(z_1+z_2)+q(z_1-z_2)$. For $v=e_1-e_2$, $x,y\in H_v$ and $z=x-\vartheta_vy=(x_1-y_2,x_2-y_1)$ we have $z_1-z_2=(x_1-x_2)+(y_1-y_2)$, where both terms are non-negative, and $z_1+z_2=(x_1+x_2)-(y_1+y_2)$. So
\[
\sum_{x,y}c_xc_y\,g_8(x-\vartheta_vy)=\int_{-\pi}^\pi\frac{dk}{2\pi}\sum_iC_i\,\Bigl|\sum_xc_x\lambda_i^{x_1-x_2}e^{ik(x_1+x_2)}\Bigr|^2\ge0,\qquad C_i\ge0 .
\]
That $\lambda_i$ may be negative does no harm.

\emph{Step 4: asymptotics.} Let $E=2\sigma-\varpi$. Then
\[
\Gamma=\frac1{1+E-\varpi^2/E}=\frac1{1+E}+T,\qquad T=\frac{\varpi^2}{(1+E)\,\bigl(E(1+E)-\varpi^2\bigr)} .
\]
The first term is real analytic on the torus, so its Fourier coefficients decay exponentially. The denominator of $T$ vanishes only at $p\in2\pi\Z^2$, by Step~1. Near $0$ we have $E=\frac12\abs p^2+O(\abs p^4)$ and $\varpi=\frac1{16}p_1^2p_2^2+O(\abs p^6)$, both analytic, so
\[
T=T_0+\rho,\qquad T_0=\frac{p_1^4p_2^4}{128\,\abs p^2},\qquad\abs{\partial^\alpha\rho(p)}\le C_\alpha\abs p^{8-\abs\alpha}\quad(0<\abs p\le1),
\]
because $\rho$ is a quotient of analytic functions, with a numerator that vanishes at $0$ to order $12$ and a denominator comparable with $\abs p^4$. Let $\chi$ be a smooth cut-off with small support, $\chi=1$ near $0$. The function $\chi\rho+(1-\chi)T$, continued periodically, is smooth off $2\pi\Z^2$, its derivatives of order at most $8$ are bounded and those of order $9$ are $O(\abs p^{-1})$, hence integrable. Integrating by parts nine times we see that its Fourier coefficients are $O(\abs x^{-9})$. There remains $\chi T_0$. The function $(1-\chi)T_0$ is smooth, and
its derivatives of order $j$ are $O(\abs p^{6-j})$ at infinity, so off the origin its Fourier transform decays faster than any power. So up to $O(\abs x^{-9})$ the contribution of $\chi T_0$ is the Fourier transform of the tempered function $T_0$ off the origin. Let $w=-\frac1{2\pi}\log\abs x$; then $-\Delta w=\delta_0$, so the Fourier transform of $w$ is $\abs p^{-2}$ off $p=0$, and that of $\frac1{128}\partial_1^4\partial_2^4w$ is $T_0$ up to a distribution supported at $p=0$. The latter would
contribute a polynomial in $x$; both sides being homogeneous of degree $-8$ off the origin, it is absent there. Off the origin $\log\abs x$ is harmonic, so $\partial_2^4=\partial_1^4$ on it, and with $z=x_1+ix_2$
\[
\partial_1^8\log\abs x=\re\frac{d^8}{dz^8}\log z=-7!\,\re z^{-8}=-5040\,\frac{\cos8\theta}{\abs x^8}.
\]
So the Fourier transform of $T_0$ off the origin is $\frac1{128}\cdot\frac{5040}{2\pi}\cos8\theta\,\abs x^{-8}$. This is the formula in (i), and the other claims of (i) follow from it.

\emph{Step 5: an asymptotically radial kernel.} Let $g_{\mathrm{iso}}$ have the Fourier transform $\int_0^1\frac{s^3\,ds}{s+4\sigma}$, where $4\sigma=4-2\cos p_1-2\cos p_2$. (K2) and (K3) are clear. For $s>0$ the function $(s+4\sigma)^{-1}$ equals $r/(1+\mu s_1)$ with $r=(s+4s_2)^{-1}$, $\mu=4r$ at fixed $p_2$, and $r/(1-\mu d)$ with $r=(s+4)^{-1}$, $\mu=4cr$, $\abs\mu<1$, at fixed $k$; so (K4) and (K5) follow as in Steps~2 and~3. Expanding $(s+4-2\cos p_1-2\cos p_2)^{-1}$ in powers of
$2\cos p_1+2\cos p_2$ we see that $g_{\mathrm{iso}}(x)>0$ for every $x\in\Z^2$. With $\Lambda=4\sigma$,
\[
\int_0^1\frac{s^3\,ds}{s+\Lambda}=\frac13-\frac\Lambda2+\Lambda^2-\Lambda^3\log(1+\Lambda)+\Lambda^3\log\Lambda .
\]
All terms but the last are analytic on the torus. As $\Lambda=\abs p^2+O(\abs p^4)$ near $0$, $\Lambda^3\log\Lambda=\abs p^6\log\abs p^2+\rho'$, where $\partial^\alpha\rho'=O(\abs p^{8-\abs\alpha}(1+\abs{\log\abs p}))$; this is integrable for $\abs\alpha=9$, and its growth for $\abs\alpha\le8$ is too slow to leave a contribution at $p=0$ in the integrations by parts. As in Step~4, $g_{\mathrm{iso}}(x)$ is, up to $O(\abs x^{-9})$, the Fourier transform of $\abs p^6\log\abs p^2$ off the origin. That of $\log\abs p^2$ is $-\frac1{\pi\abs x^2}$ there, because $\Delta_p\log\abs p^2=4\pi\delta_0$. Hence, with $\Delta\abs x^{-m}=m^2\abs x^{-m-2}$,
\[
g_{\mathrm{iso}}(x)=(-\Delta)^3\Bigl(-\frac1{\pi\abs x^2}\Bigr)+O(\abs x^{-9})=\frac{4\cdot16\cdot36}{\pi\,\abs x^8}+O(\abs x^{-9})=\frac{2304}{\pi}\,\abs x^{-8}+O(\abs x^{-9}).
\]

\emph{Step 6: proof of \textup{(ii)}.} By Step~5, $g_{\mathrm{iso}}(x)\ge c_1(1+\abs x)^{-8}$ for all $x\in\Z^2$ with some $c_1>0$, and $\abs{g_8(x)}\le c_2(1+\abs x)^{-8}$ by Step~4. So for $M>c_2/c_1$ the function $Mg_{\mathrm{iso}}+g_8$ is positive on $\Z^2$. (K2)--(K5) are preserved under sums with positive coefficients, so $g=(Mg_{\mathrm{iso}}+g_8)/(Mg_{\mathrm{iso}}(0)+g_8(0))$ satisfies (K1)--(K5). Its axis values are $c\,n^{-8}(1+o(1))$ with $c>0$, and in a direction $\theta$ that contains infinitely many sites
\begin{equation}\label{eq:ratio8}
\lim\frac{g(x)}{A(\lfloor\abs x\rfloor)}=\frac{2304\,M+\frac{5040}{256}\cos8\theta}{2304\,M+\frac{5040}{256}} .
\end{equation}
For $x=j(5,2)$ we have $\cos8\theta=\re(5+2i)^8/29^4=-\frac{703919}{707281}$, and the limit is smaller than $1$.
\end{proof}

\begin{remark}\label{rem:eight}
(a) The proof gives no explicit $M$, and none is needed: for every $M>0$ the right side of \eqref{eq:ratio8} is smaller than $1$ in every direction with $\cos8\theta<1$, and it increases with $M$.
(b) The proof of Theorem~\ref{thm:axisD} stops at $4$ because it needs $\delta>0$ and $a_2+\delta<4$ (Section~\ref{sec:axis-hyp}). The exponents from $4$ up to, but not including, $8$ are treated in Section~\ref{sec:axis-ext}.
\end{remark}

\begin{corollary}[Every exponent from $8$ on]\label{cor:axis-above}
Let $a\ge8$.
\begin{itemize}
\item[(i)] There is a kernel $g_a$ with \textup{(K1)--(K5)} and $A(n)=c\,n^{-a}(1+o(1))$, $c>0$, for which $g_a(x)/A(\lfloor\abs x\rfloor)$ does not tend to $1$: along the sites $x=j(5,2)$, $j\to\infty$, it tends to a number smaller than $1$, which can be chosen independent of $a$.
\item[(ii)] There is a kernel with \textup{(K2)--(K5)}, a positive value at $0$ and the asymptotics $c\,\cos8\theta\,\abs x^{-a}+o(\abs x^{-a})$, $c>0$, uniformly in the direction.
\end{itemize}
\end{corollary}
So for no $a\ge8$ do the conclusions of Theorems~\ref{thm:axis}, \ref{thm:axisD} and~\ref{thm:axis-signed} hold for all kernels that satisfy their other hypotheses.
\begin{proof}
For $a=8$ this is Proposition~\ref{prop:axis-eight}. Let $a>8$, $b=\frac{a-8}2>0$, and let $B_b$ be the kernel of Lemma~\ref{lem:Bb} (whose proof uses only Appendix~\ref{app:examples}): $B_b>0$, (K2)--(K5) hold, and $B_b(x)=\beta_b\abs x^{-2b}(1+o(1))$ with $\beta_b>0$ as $\abs x\to\infty$. Let $g$ be the kernel of Proposition~\ref{prop:axis-eight}(ii), and
\[
g_a=g\,B_b/B_b(0),\qquad\text{and for (ii)}\quad g_8\,B_b .
\]
\emph{Hypotheses.} (K2) is clear for both kernels, and (K1) for $g_a$. The kernel $g_8B_b$ of (ii) takes negative values, and for it (K1) is not claimed; its value at $0$ is $g_8(0)B_b(0)>0$. In (K3), (K4) and (K5) the matrix of a product $FB_b$ is the entrywise product of the matrices $\bigl(F(x_i-\vartheta x_j)\bigr)$ and $\bigl(B_b(x_i-\vartheta x_j)\bigr)$, where $\vartheta$ is the identity, $\vartheta_{e_1}$, $\vartheta_{e_1-e_2}$ or $\vartheta_{\mathrm b}$. Both are symmetric: by (K2) if $\vartheta$ is linear, since then $x_j-\vartheta x_i=-\vartheta(x_i-\vartheta x_j)$; and for $\vartheta_{\mathrm b}$ because exchanging $x_i$ and $x_j$ changes only the sign of the second coordinate of $x_i-\vartheta_{\mathrm b}x_j$. Both are positive semidefinite, so their entrywise product is, by Schur's theorem.

\emph{Asymptotics.} The error term in Lemma~\ref{lem:Bb} is uniform in the direction, so $B_b(x)/B_b(\lfloor\abs x\rfloor e_1)\to1$ as $\abs x\to\infty$. Hence $g_a(x)/g_a(\lfloor\abs x\rfloor e_1)$ has along every sequence the same limits as $g(x)/g(\lfloor\abs x\rfloor e_1)$, in particular along $j(5,2)$ the limit \eqref{eq:ratio8} with $\cos8\theta=-\frac{703919}{707281}$, which does not depend on $a$. The axis values are $c\,n^{-8}\cdot\beta_bB_b(0)^{-1}n^{-2b}(1+o(1))$, and $8+2b=a$. For (ii) multiply the formula in Proposition~\ref{prop:axis-eight}(i) by that for $B_b$.
\end{proof}

\paragraph{Nearest printed statements.} We have not found Theorem~\ref{thm:axis-signed}, or another statement of this kind for sign-changing kernels, in the literature we read (Appendix~\ref{sec:searches}). The nearest statements are those listed for Theorems~\ref{thm:axis} and~\ref{thm:axisD} in Section~\ref{sec:related}; they concern non-negative two-point functions. Nor have we found, in what we read, a reflection-positive kernel with the symmetry of the square whose \emph{leading} power-law term is anisotropic, as in Proposition~\ref{prop:axis-eight}.
What we found concerns anisotropic \emph{corrections} to an isotropic leading term. For the critical Ising model on $\Z^2$ Caselle, Grinza and Magnoli~\cite[(22), (23), (25)]{CGM01} quote, from Au-Yang and Perk~\cite[(16)--(19)]{AP84}, an expansion of the logarithm of the two-point function: its leading terms are $\log A-\frac14\log r$, without dependence on the direction, the term of order $r^{-2}$ contains $\cos4\theta$ and that of order $r^{-4}$ contains $\cos8\theta$, $r$ being proportional to the Euclidean distance. In the language of conformal field theory, Caselle, Hasenbusch, Pelissetto and Vicari~\cite[Section~3]{CHPV01} state that on the
square lattice ``a lattice scalar operator is expressed as a sum of continuum operators of spin $4j$'', and name $T^2+\bar T^2$, of spin $4$, as the leading operator that breaks rotation invariance there; for $O(N)$ models see also~\cite[p.~4]{CPRV97}. Cardy~\cite[Section~5.3, (5.22)--(5.23)]{Car89}, in the setting of a conformally invariant continuum limit, writes that on the square lattice the lattice action differs from the fixed-point action by operators whose spin is a multiple of $4$, the most relevant of which has scaling dimension $4$; its first-order contribution to the two-point function of a scalar operator is proportional to $\cos4\theta/r^2$ relative to the leading term. \emph{Heuristically}, if a kernel has a scaling limit described by such a theory, with unitarity, then spins are multiples of $4$ and dimensions are at least the modulus of the spin; as the exponent is twice the dimension, the lowest exponent at which the leading term can be anisotropic is $8$, with $\cos8\theta$; this is consistent with
Proposition~\ref{prop:axis-eight}, but it is our inference, it assumes what the theorems do not, and it proves nothing for $4\le a<8$; the proof in Section~\ref{sec:axis-ext} realises both parts of this count without assuming a continuum limit of this kind: a growth bound excludes the harmonics $\cos m\theta$ with $m\ge8$ (Lemma~\ref{lem:ext-profile}), and the comparison of the two frames excludes $\cos4\theta$, which would belong to spin $2$ (Lemma~\ref{lem:ext-radial}).

\subsection{All exponents below \texorpdfstring{$8$}{8}}\label{sec:axis-ext}
The conclusion of Theorem~\ref{thm:axis-signed} holds for every exponent less than $8$. As in Section~\ref{sec:axis-signed}, (K1) is not assumed.

\begin{theorem}[From the axis to the plane, exponents below $8$]\label{thm:axis-ext}
Let $g:\Z^2\to\R$ satisfy $g(0)=1$, and let $A(n)=g(ne_1)$.
\begin{itemize}
\item[(a)] Let \textup{(K2)--(K5)} hold and let $A(n)>0$ for all $n$. If there are $0\le a_2<8$ and constants $C_0,n_0\ge1$ with
\[
A(m)\ge C_0^{-1}\Bigl(\frac mn\Bigr)^{-a_2}A(n)\qquad\text{for all integers }m\ge n\ge n_0,
\]
which is the left half of \eqref{eq:doubling}, then $g(x)/A(\lfloor\abs x\rfloor)\to1$ as $\abs x\to\infty$, uniformly in the direction.
\item[(b)] Let \textup{(K2)--(K4)} hold. If $A(n)=n^{-a}L(n)(1+o(1))$ with $0\le a<8$ and $L>0$ slowly varying, then $g(x)=\abs x^{-a}L(\abs x)(1+o(1))$ as $\abs x\to\infty$, uniformly in the direction.
\end{itemize}
In both cases $g(x)>0$ for all but finitely many $x\in\Z^2$.
\end{theorem}
\emph{The range is exact:} the passage from the axis to the plane is true for every exponent below $8$, by this theorem, and false at every exponent $a\ge8$, by Proposition~\ref{prop:axis-eight} and Corollary~\ref{cor:axis-above}. False means here that some kernel violates it; we do not know which leading terms are possible for $a\ge8$. The hypothesis of (a) on the axis values is one-sided: nothing is assumed about the right half of \eqref{eq:doubling}, and no condition on $a_2-a_1$ occurs, unlike in Theorems~\ref{thm:axisD} and~\ref{thm:axis-signed}(a). It can be put in the following form.

\begin{subnumbered}{1}
\begin{remark}[One-step form of the hypothesis]\label{rem:ext-onestep}
Let \textup{(K2)--(K5)} hold, $g(0)=1$ and $A(n)>0$ for all $n$. The condition on the axis values in Theorem~\ref{thm:axis-ext}(a) holds with some $a_2<8$ if and only if
\[
\liminf_{n\to\infty}\frac{A(Ln)}{A(n)}>L^{-8}\qquad\text{for one integer }L\ge2 .
\]
Suppose that the lower limit exceeds $L^{-8}$. There are $q$ with $L^{-8}<q\le1$ and $n_1\ge1$ with $A(Ln)\ge q\,A(n)$ for $n\ge n_1$. Let $a_2=\log(1/q)/\log L\in[0,8)$. For $m\ge n\ge n_1$ let $k\ge0$ be the integer with $L^kn\le m<L^{k+1}n$. As $A$ is non-increasing (Lemma~\ref{lem:axis-dom}(i), whose proof does not use the sign of $g$),
\[
A(m)\ge A(L^{k+1}n)\ge q^{k+1}A(n)=q\,(L^k)^{-a_2}A(n)\ge q\Bigl(\frac mn\Bigr)^{-a_2}A(n) .
\]
Conversely, the condition in (a) gives $A(Ln)/A(n)\ge C_0^{-1}L^{-a_2}$ for $n\ge n_0$, and this exceeds $L^{-8}$ if $L$ is large. The strict inequality cannot be replaced by $\ge$: for the kernel of Proposition~\ref{prop:axis-eight}(ii), $A(Ln)/A(n)\to L^{-8}$ for every $L$, and the conclusion of the theorem is false.
\end{remark}
\end{subnumbered}

\paragraph{The idea.} In the earlier proofs the limit $f$ was multiplied by a power $\abs x^{-\delta}$. The same $\delta$ had to serve at the origin, where $f$ may be as large as $\abs x^{-a_2}$, and at infinity, where only $\abs x^{-a_1}$ is known; this is the origin of the condition $a_2-a_1<2$. Now we multiply by $W(x)=K_0(\abs x)/(2\pi)$, where $K_0$ is the modified Bessel function. It has the same positivity as the powers. At the origin its singularity is only logarithmic, so that $f$ keeps its exponent there up to an arbitrarily small loss, and at infinity it decays exponentially, so that no decay of $f$ is needed. So $\tilde f=fW$ is at most $C\abs x^{-d}$ on the whole plane, with one exponent $d$ between $6$ and $8$. As $W$ is radial and has no zero, it is enough to show that $\tilde f$ is radial. The symbol exists only after two more Taylor terms of the cosine have been subtracted. On the lines of the two families it is a quadratic polynomial in $Z=\omega^2$ minus $Z^3$ times a Stieltjes transform of a positive measure. We do not pass to a reciprocal, but apply the argument of Proposition~\ref{prop:rigidity} to the symbol itself. It has less room than before: the averaged angular profile
is entire with a growth exponent below $8$, where it was $2$ there; so the harmonics $\cos m\theta$ with $m\ge8$ vanish, but $\cos4\theta$ may survive. It is excluded by a comparison of the two frames. On an axial line and on the corresponding diagonal line $\cos4\theta$ has opposite signs, while the two measures are both positive. So the anisotropic part is dominated by the radial part, uniformly over all lines. Letting the distance of the line from the origin tend to infinity we find that the coefficient of $\cos4\theta$ is a polynomial, and the growth
bounds leave only the polynomial $0$.

\paragraph{What is taken over.} The proof uses the following statements of this paper. Some are formulated under the assumptions $a_2<4$ and $a_2-a_1<2$. We list what their proofs use of the exponents.
\begin{center}\small
\begin{tabular}{p{4.9cm}p{10.1cm}}
\toprule
statement & what its proof uses of the exponents\\
\midrule
Lemmas~\ref{lem:transfer}, \ref{lem:diff}, \ref{lem:O1g}, with the walk in the proof of Lemma~\ref{lem:reg}(O1); Lemmas~\ref{lem:axis-dom}, \ref{lem:axis-lip}, \ref{lem:signed-lim}(i) & nothing: no exponent occurs\\
Lemma~\ref{lem:axis-lim} for real $f$, that is, Lemma~\ref{lem:signed-lim}(ii) & \eqref{eq:doubling} with some finite $a_2$ and some $a_1\ge0$; neither $a_2<4$ nor $a_2-a_1<2$\\
Lemma~\ref{lem:axis-pos} & nothing beyond Lemma~\ref{lem:axis-lim}\\
Lemma~\ref{lem:M} & nothing: no exponent occurs\\
Steps 2 to 7 of the proof of Proposition~\ref{prop:rigidity} & only parts without exponents are used: the geometry of the strips, the bounds for $\cot^2u$ and $M$, the contour shift; the bounds that contain the exponent $-2$ are replaced below\\
end of the proof of Theorem~\ref{thm:axis-signed} & nothing: it uses that $f$ is radial\\
\bottomrule
\end{tabular}
\end{center}
Not used are Lemma~\ref{lem:axis-pow} and Lemma~\ref{lem:signed-lim}(iii), (iv), in whose place Lemmas~\ref{lem:ext-W} and~\ref{lem:ext-product} stand; Lemmas~\ref{lem:axis-symbol} and~\ref{lem:signed-symbol}, where $a_2'<4$ is needed, Lemma~\ref{lem:axis-recip}, and the statement of Proposition~\ref{prop:rigidity}.

Until the end of the proof of Theorem~\ref{thm:axis-ext}, $g$ satisfies the hypotheses of part (a). We have $\abs{g(x)}\le A(\nrm x)$, and $A$ is non-increasing, by Lemma~\ref{lem:signed-lim}(i) and its proof, where \eqref{eq:doubling} is not used. So \eqref{eq:doubling} holds with the given $a_2$ and with $a_1=0$. Fix a limit $f$ as in Lemma~\ref{lem:signed-lim}(ii). It is real, continuous off $0$ and $\Bt$-invariant, it has the positivity stated in Lemma~\ref{lem:axis-pos}, and $\abs{f(x)}\le C\abs x^{-a_2}$ for $0<\abs x\le1$, $\abs{f(x)}\le C$ for $\abs x\ge1$. We do not know at this point that $f$ decays at infinity, and we do not need it. Choose
\begin{equation}\label{eq:ext-delta}
d\quad\text{with}\quad\max(6,a_2)<d<8 .
\end{equation}

\begin{subnumbered}{2}
\begin{lemma}[The factor]\label{lem:ext-W}
Let $W(x)=K_0(\abs x)/(2\pi)$ for $x\in\R^2\setminus\{0\}$. $W$ is positive, continuous and radial. For every orthonormal pair $(n,e)$ of $\R^2$, $t>0$ and real $u$, with $E(k)=(1+k^2)^{1/2}$,
\[
W(tn+ue)=\int_\R e^{iku}\,\frac{e^{-tE(k)}}{2E(k)}\,\frac{dk}{2\pi} .
\]
Hence for all integers $j\ge0$ and all $t,h>0$ the function $u\mapsto(-1)^j(\Delta_h^jW)(tn+ue)$, with differences in $t$, is continuous, even and positive definite on $\R$.
\end{lemma}
That products of reflection-positive functions are reflection positive, by Schur's theorem, is~\cite[Theorem~5.3(b)]{FILS1}; it is used there, starting from the massive free field, to obtain the reflection positivity of $\abs n^{-\beta}$ for every $\beta>0$ \cite[p.~32, Remark~A]{FILS1}. Here the factor $W$ is multiplied onto the limit $f$ and divided out at the end.
The formula is standard; we include the short proof.
\begin{proof}
We have $K_0(r)=\frac12\int_0^\infty e^{-s-r^2/(4s)}\frac{ds}s$, so $W(x)=\int_0^\infty e^{-s-\abs x^2/(4s)}\frac{ds}{4\pi s}$. This is positive, continuous and radial. For $x=tn+ue$ insert $(4\pi s)^{-1/2}e^{-u^2/(4s)}=\int_\R e^{iku-sk^2}\frac{dk}{2\pi}$ and integrate over $s$ first, with
\[
\int_0^\infty(4\pi s)^{-1/2}e^{-t^2/(4s)-E^2s}\,ds=\frac{e^{-tE}}{2E}\qquad(t,E>0).
\]
As $\int_\R\frac{e^{-tE(k)}}{2E(k)}dk<\infty$, Fubini's theorem applies. A difference in $t$ acts on $e^{-tE}$ only, so
\[
(-1)^j(\Delta_h^jW)(tn+ue)=\int_\R e^{iku}\,\frac{e^{-tE(k)}\bigl(1-e^{-hE(k)}\bigr)^j}{2E(k)}\,\frac{dk}{2\pi},
\]
the Fourier transform of a non-negative, integrable and even function of $k$.
\end{proof}
\end{subnumbered}

The next lemma treats one pair at a time, and allows smaller $d$ than \eqref{eq:ext-delta}; both are used in Section~\ref{sec:axis-nec}. As in Lemma~\ref{lem:axis-schur}, the positivity of the product comes from Schur's theorem (compare~\cite[Theorem~5.3(b)]{FILS1}).
\begin{subnumbered}{3}
\begin{lemma}[The product]\label{lem:ext-product}
Let $F:\R^2\setminus\{0\}\to\R$ be continuous, with $\abs{F(x)}\le C\abs x^{-a_2}$ for $0<\abs x\le1$ and $\abs{F(x)}\le C$ for $\abs x\ge1$, where $a_2\ge0$. Let $d>\max(1,a_2)$.
\begin{itemize}
\item[(i)] $\abs{F(x)W(x)}\le C_d\,\abs x^{-d}$ for all $x\ne0$.
\item[(ii)] Let $(n,e)$ be one of the two pairs, and let $F$ have for this pair the property stated for $f$ in Lemma~\ref{lem:axis-pos}. Then for all real $\kappa$ and $t>0$
\[
\int_\R(FW)(tn+ue)\cos(\kappa u)\,du=\int_{(0,\infty)}e^{-tE}\rho_\kappa(dE)\qquad\text{with a measure }\rho_\kappa\ge0 .
\]
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $\abs x\le1$ we have $W(x)\le C(1+\log\frac1{\abs x})$, and $\abs x^{d-a_2}(1+\log\frac1{\abs x})$ is bounded because $d>a_2$. For $\abs x\ge1$, $F$ is bounded and $W(x)\le Ce^{-\abs x}$.

(ii) Let $H(t)$ be the left side. By (i) the integrand is at most $C_d(t^2+u^2)^{-d/2}$ in modulus. As $d>1$, the integral converges absolutely and locally uniformly in $t>0$, and $H$ is continuous. For functions $F,G$ of $t$,
\[
(-1)^j\Delta_h^j(FG)(t)=\sum_{i=0}^j\binom ji\bigl[(-1)^i\Delta_h^iF(t)\bigr]\bigl[(-1)^{j-i}\Delta_h^{j-i}G(t+ih)\bigr].
\]
Indeed, let $S_F$ and $S_G$ be the shifts by $h$ of the argument of the one and of the other factor. They commute, $1-S_FS_G=(1-S_F)S_G+(1-S_G)$, and the binomial formula gives the claim. Take $F(tn+ue)$ and $G(t)=W(tn+ue)$. The first bracket is a positive definite function of $u$ by hypothesis, the second one by Lemma~\ref{lem:ext-W} at $t+ih>0$. All these functions are real, even and continuous. So by Schur's theorem $u\mapsto(-1)^j\bigl(\Delta_h^j(FW)\bigr)(tn+ue)$ is positive definite. It is continuous, and integrable by (i); so its Fourier transform is non-negative at every $\kappa$, that is, $(-1)^j\Delta_h^jH(t)\ge0$ for all $j\ge0$ and $t,h>0$. By Bernstein's theorem $H(t)=\int_{[0,\infty)}e^{-tE}\rho_\kappa(dE)$ with $\rho_\kappa\ge0$. There is no atom at $0$, because $\abs{H(t)}\le C_d\int(t^2+u^2)^{-d/2}du=C't^{1-d}\to0$ as $t\to\infty$.
\end{proof}
\end{subnumbered}

Let $\tilde f=fW$. From here up to the words ``Hence $\tilde f$ is radial'' in the proof of Theorem~\ref{thm:axis-ext} we use only the following three properties of $\tilde f$, with two numbers $6<a_1'\le a_2'<8$. By Lemma~\ref{lem:ext-product} and \eqref{eq:ext-delta} they hold for $\tilde f=fW$ with $a_1'=a_2'=d$; we keep two letters, because the proofs show in this way which bound is used at the origin and which at infinity. First, $\tilde f$ is real, continuous off $0$ and $\Bt$-invariant. Second,
\begin{equation}\label{eq:ext-fbound}
\abs{\tilde f(x)}\le C\bigl(\abs x^{-a_1'}+\abs x^{-a_2'}\bigr)\qquad(x\ne0).
\end{equation}
Third, for both pairs $(n,e)$, every real $\kappa$ and $t>0$
\[
H(t,\kappa)=\int_\R\tilde f(tn+ue)\cos(\kappa u)\,du=\int_{(0,\infty)}e^{-tE}\rho_\kappa(dE)\qquad\text{with a measure }\rho_\kappa\ge0 .
\]
No normalisation is used, and $\tilde f=0$ is allowed.

For $\lambda>0$ let
\[
B_*(\lambda)=\max\bigl(\lambda^{a_1'-2},\lambda^{a_2'-2}\bigr).
\]
The two exponents lie strictly between $4$ and $6$, so $B_*(\sqrt2\,\lambda)\le8B_*(\lambda)$. For real $y$ let
\[
\varphi_2(y)=\cos y-1+\frac{y^2}2,\qquad\varphi_3(y)=\cos y-1+\frac{y^2}2-\frac{y^4}{24}.
\]
By Taylor's formula $0\le\varphi_2(y)\le\min\bigl(\frac{y^4}{24},\frac{y^2}2\bigr)$, $\varphi_3\le0$ and $\abs{\varphi_3(y)}\le\min\bigl(\frac{y^6}{720},\frac{y^4}{24}\bigr)$.

\begin{lemma}[Symbol with two more Taylor terms subtracted]\label{lem:ext-symbol}
Let $\Xi(p)=\int_{\R^2}\tilde f(x)\,\varphi_3(p\cdot x)\,dx$.
\begin{itemize}
\item[(i)] The integral converges absolutely, $\Xi$ is continuous and $\Bt$-invariant, and $\abs{\Xi(p)}\le C\,B_*(\abs p)$ for $p\ne0$.
\item[(ii)] For both pairs $(n,e)$, every $\kappa\ne0$ and $Z>0$,
\begin{equation}\label{eq:ext-line}
\Xi(\sqrt Z\,n+\kappa e)=\alpha_0-\alpha_1Z+\alpha_2Z^2-Z^3\int_{(0,\infty)}\frac{\eta(ds)}{Z+s}
\end{equation}
with real numbers $\alpha_j$ and a measure $\eta\ge0$ that depend on $\kappa$ and on the pair, $\int\frac{\eta(ds)}{1+s}<\infty$, and
\begin{equation}\label{eq:ext-coeff}
\abs{\alpha_0}+\kappa^2\abs{\alpha_1}+\kappa^4\abs{\alpha_2}+\kappa^6\int\frac{\eta(ds)}{\kappa^2+s}\le C\,B_*(\abs\kappa),
\end{equation}
where $C$ does not depend on $\kappa$.
\end{itemize}
\end{lemma}
\begin{proof}
For $\lambda>0$ let $J(\lambda)=\int\abs{\tilde f(x)}\min\bigl((\lambda\abs x)^6,(\lambda\abs x)^4\bigr)dx$. By \eqref{eq:ext-fbound} and the substitution $y=\lambda x$,
\[
J(\lambda)\le C\sum_{i=1}^2\lambda^{a_i'-2}\int\abs y^{-a_i'}\min\bigl(\abs y^6,\abs y^4\bigr)dy\le C'B_*(\lambda).
\]
The integrals converge at $0$ because $a_i'<8$, and at infinity because $a_i'>6$.

(i) $\abs{\tilde f(x)\varphi_3(p\cdot x)}\le\abs{\tilde f(x)}\min((\abs p\abs x)^6,(\abs p\abs x)^4)$, and the integral of the right side is $J(\abs p)$. Continuity follows by dominated convergence, locally uniformly in $p$, and the invariance from that of $\tilde f$.

(ii) Write $x=tn+ue$ and $p=\omega n+\kappa e$ with $\omega=\sqrt Z$. As $\tilde f$ is even in $u$, $\Xi(p)$ is the integral of $\tilde f$ against $\frac12\bigl(\varphi_3(\omega t+\kappa u)+\varphi_3(\omega t-\kappa u)\bigr)$. The mean of $\cos(\omega t\pm\kappa u)$ is $\cos\omega t\cos\kappa u$, that of the squares is $\omega^2t^2+\kappa^2u^2$ and that of the fourth powers is $\omega^4t^4+6\omega^2t^2\kappa^2u^2+\kappa^4u^4$. This gives the identity
\begin{equation}\label{eq:ext-split}
\frac{\varphi_3(\omega t+\kappa u)+\varphi_3(\omega t-\kappa u)}2=\cos(\kappa u)\,\varphi_3(\omega t)+\varphi_3(\kappa u)-\frac{\omega^2t^2}2\,\varphi_2(\kappa u)+\frac{\omega^4t^4}{24}\,(\cos\kappa u-1).
\end{equation}
Each of the four terms is bounded by $C_{\omega,\kappa}\min(\abs x^6,\abs x^4)$, since $\abs t,\abs u\le\abs x$; so each is absolutely integrable against $\tilde f$. Hence
\[
\alpha_0=\int \tilde f\,\varphi_3(\kappa u)\,dx,\qquad\alpha_1=\int \tilde f\,\frac{t^2}2\,\varphi_2(\kappa u)\,dx,\qquad\alpha_2=\int \tilde f\,\frac{t^4}{24}(\cos\kappa u-1)\,dx
\]
are finite. For the first term of \eqref{eq:ext-split} Fubini's theorem and the evenness in $t$ give the contribution $2\int_0^\infty\varphi_3(\omega t)H(t,\kappa)\,dt$. We insert the representation of $H$. As $\varphi_3\le0$ and $\rho_\kappa\ge0$, Tonelli's theorem applies, and
\[
2\int_0^\infty\varphi_3(\omega t)e^{-tE}dt=2\Bigl[\frac E{E^2+\omega^2}-\frac1E+\frac{\omega^2}{E^3}-\frac{\omega^4}{E^5}\Bigr]=-\frac2{E^5}\,\frac{\omega^6}{E^2+\omega^2}.
\]
So the first term contributes $-\int\rho_\kappa(dE)\frac2{E^5}\frac{\omega^6}{E^2+\omega^2}$, which is finite because the other terms and $\Xi(p)$ are. Let $\eta$ be the image of $\frac2{E^5}\rho_\kappa(dE)$ under $E\mapsto s=E^2$. This is \eqref{eq:ext-line}, and $Z=1$ gives $\int\frac{\eta(ds)}{1+s}<\infty$.

The integrands of $\alpha_0$, $\kappa^2\alpha_1$ and $\kappa^4\alpha_2$ are at most $\abs{\tilde f}\min((\abs\kappa\abs x)^6,(\abs\kappa\abs x)^4)$ in modulus. So these three numbers are bounded by $J(\abs\kappa)\le C'B_*(\abs\kappa)$. Finally \eqref{eq:ext-line} with $Z=\kappa^2$ expresses $\kappa^6\int\frac{\eta(ds)}{\kappa^2+s}$ as $\alpha_0-\alpha_1\kappa^2+\alpha_2\kappa^4-\Xi(\abs\kappa n+\kappa e)$, and the last term is at most $C\,B_*(\sqrt2\abs\kappa)\le8C\,B_*(\abs\kappa)$ by (i).
\end{proof}

The next lemma is the counterpart of Proposition~\ref{prop:rigidity}. There the function has degree $-2$ in the homogeneous case, and the growth exponent of the averaged profile is $2$, which comes from the Stieltjes form. Here the degree is $a'-2$, between $4$ and $6$, and it adds to that $2$.

\begin{lemma}[Only one harmonic is left]\label{lem:ext-profile}
There are continuous functions $P,Q:(0,\infty)\to\R$ with
\begin{equation}\label{eq:ext-PQ}
\Xi(p)=P(\abs p^2)+Q(\abs p^2)\,\re(p_1+ip_2)^4\qquad(p\ne0).
\end{equation}
\end{lemma}
\begin{proof}
Fix $\tau_0\in\R$ and $\sigma>0$, and let $\gamma(\zeta)=(2\pi\sigma^2)^{-1/2}e^{-\zeta^2/(2\sigma^2)}$ as in the proof of Proposition~\ref{prop:rigidity}. Put $c_i=a_i'-2\in(4,6)$. For real $\lambda$ and $c$ we have $\int\gamma(x-\lambda)e^{cx}dx=e^{c\lambda+c^2\sigma^2/2}$, so
\begin{equation}\label{eq:ext-gauss}
\int\gamma(x-\lambda)\,B_*(e^x)\,dx\le\sum_{i=1}^2e^{c_i\lambda+c_i^2\sigma^2/2}\le e^{18\sigma^2}\bigl(e^{c_1\lambda}+e^{c_2\lambda}\bigr).
\end{equation}

\emph{Step 1: the averaged profile.} For real $\theta$ let $\Psi(\theta)=\int_\R\gamma(\tau-\tau_0)\,\Xi(e^\tau\cos\theta,e^\tau\sin\theta)\,d\tau$. By Lemma~\ref{lem:ext-symbol}(i) the integrand is dominated by $C\gamma(\tau-\tau_0)B_*(e^\tau)$, which is integrable and does not depend on $\theta$. So $\Psi$ is continuous. By the $\Bt$-invariance of $\Xi$ it has period $\frac\pi2$ and is even.

\emph{Step 2: strip coordinates.} Let $\alpha\in\{0,-\frac\pi4\}$ and let $n,e,u=\theta-\alpha$, $I_k$, $\epsilon$ and $s=\epsilon\sin u$ be as in Step~2 of the proof of Proposition~\ref{prop:rigidity}. With $w=\tau+\log s$ and the invariance of $\Xi$ under $n\mapsto-n$ and $e\mapsto-e$,
\begin{equation}\label{eq:ext-strip}
\Psi(\theta)=\int_\R\gamma(w-\tau_0-\log s)\,S_w(\cot^2u)\,dw,\qquad S_w(Z):=\Xi\bigl(e^w\sqrt Z\,n+e^we\bigr)\quad(Z>0).
\end{equation}
Let $\kappa=e^w$ and let $\hat\eta\ge0$ be $\kappa^4$ times the image of the measure $\eta$ of \eqref{eq:ext-line} under $s\mapsto s/\kappa^2$. By \eqref{eq:ext-line} with $\kappa^2Z$ in place of $Z$,
\[
S_w(Z)=\alpha_0-\alpha_1\kappa^2Z+\alpha_2\kappa^4Z^2-Z^3\int_{(0,\infty)}\frac{\hat\eta(ds)}{Z+s},\qquad\int\frac{\hat\eta(ds)}{1+s}=\kappa^6\int\frac{\eta(ds)}{\kappa^2+s}.
\]
So $S_w$ extends holomorphically to $\Omega=\C\setminus(-\infty,0]$. With $M$ from Lemma~\ref{lem:M} we have $\abs{Z+s}^{-1}\le M(Z)/(1+s)$ for $s\ge0$. By \eqref{eq:ext-coeff}, and since $M\ge1$,
\begin{equation}\label{eq:ext-S}
\abs{S_w(Z)}\le C\,B_*(e^w)\,(1+\abs Z^3)\,M(Z)\qquad(Z\in\Omega).
\end{equation}
Moreover $(w,Z)\mapsto S_w(Z)$ is continuous on $\R\times\Omega$. For $Z>0$ it is continuous in $w$, because $\Xi$ is continuous. By \eqref{eq:ext-S} the $S_w$ are bounded on compact subsets of $\Omega$, locally uniformly in $w$. If $w_j\to w$, then by Montel's theorem every subsequence of $S_{w_j}$ has a further one that converges locally uniformly on $\Omega$, and the limit equals $S_w$ on $(0,\infty)$, hence on $\Omega$.

\emph{Step 3: continuation inside one strip.} Let $\Sigma_k=\{u=x+iy:x\in I_k\}$. As in the proof of Proposition~\ref{prop:rigidity}, on $\Sigma_k$ the function $\log s(u)$, $s(u)=\epsilon\sin u$, is holomorphic with $\abs{\im\log s}<\frac\pi2$ and $\re\log s=\log\abs{\sin u}$, and $u\mapsto\cot^2u$ maps $\Sigma_k$ holomorphically into $\Omega$. Define $\Phi_{\alpha,k}(u)$ for $u\in\Sigma_k$ by the integral in \eqref{eq:ext-strip}. By \eqref{eq:G1} and \eqref{eq:ext-S} the modulus of the integrand is at most
\[
C\,e^{\pi^2/(8\sigma^2)}\,\gamma\bigl(w-\tau_0-\log\abs{\sin u}\bigr)\,B_*(e^w)\,(1+\abs{\cot^2u}^3)\,M(\cot^2u).
\]
For $u$ in a compact subset of $\Sigma_k$ the numbers $\log\abs{\sin u}$ stay in a compact interval $[\lambda_-,\lambda_+]$ and the last two factors are bounded. As $\gamma$ is unimodal, $\gamma(w-\tau_0-\lambda)\le\gamma(w-\tau_0-\lambda_-)+\gamma(w-\tau_0-\lambda_+)+\gamma(0)\ind_{[\tau_0+\lambda_-,\tau_0+\lambda_+]}(w)$ for $\lambda\in[\lambda_-,\lambda_+]$. So the integrand is dominated by one integrable function of $w$, by \eqref{eq:ext-gauss}. It is jointly continuous, and holomorphic in $u$ for fixed $w$. By dominated convergence, Fubini and Morera, $\Phi_{\alpha,k}$ is holomorphic on $\Sigma_k$.
By \eqref{eq:ext-strip}, $\Phi_{\alpha,k}(u)=\Psi(u+\alpha)$ on $I_k$. By \eqref{eq:ext-gauss} with $\lambda=\tau_0+\log\abs{\sin u}$ and a constant that depends on $\tau_0$ and $\sigma$,
\begin{equation}\label{eq:ext-Phi}
\abs{\Phi_{\alpha,k}(u)}\le C_{\tau_0,\sigma}\bigl(\abs{\sin u}^{c_1}+\abs{\sin u}^{c_2}\bigr)(1+\abs{\cot^2u}^3)\,M(\cot^2u)\qquad(u\in\Sigma_k).
\end{equation}

\emph{Step 4: gluing.} Step~4 of the proof of Proposition~\ref{prop:rigidity} uses only that the $\Phi_{\alpha,k}(\theta-\alpha)$ are holomorphic on their strips and equal $\Psi$ on the real intervals. It applies without change: $\Psi$ extends to an entire function with $\Psi(\theta+\frac\pi2)=\Psi(\theta)$ on $\C$.

\emph{Step 5: growth.} Let $\theta=x'+iy$ with $\abs y\ge1.2$, and choose $\alpha\in\{0,-\frac\pi4\}$ such that $x=x'-\alpha$ satisfies $\abs{\sin2x}\ge1/\sqrt2$. By Step~5 of the proof of Proposition~\ref{prop:rigidity}, for $u=\theta-\alpha$, $\abs{\cot^2u+1}\le\frac12$ and $M(\cot^2u)\le6e^{2\abs y}$; so $\abs{\cot^2u}\le\frac32$. Further $\abs{\sin u}^2=\sin^2x+\sinh^2y\le\cosh^2y\le e^{2\abs y}$, so $\abs{\sin u}^{c_i}\le e^{c_2\abs y}$ for $i=1,2$. By \eqref{eq:ext-Phi}, $\abs{\Psi(\theta)}\le C\,e^{(c_2+2)\abs y}$. On $\abs{\im\theta}\le1.2$ the function $\Psi$ is bounded, being continuous and periodic.
As $c_2+2=a_2'$, with a constant that depends on $\tau_0$ and $\sigma$,
\begin{equation}\label{eq:ext-growth}
\abs{\Psi(\theta)}\le C_{\tau_0,\sigma}\,e^{a_2'\abs{\im\theta}}\qquad(\theta\in\C).
\end{equation}

\emph{Step 6: harmonics.} Only the Fourier coefficients $a_m=\frac2\pi\int_0^{\pi/2}\Psi(\theta)e^{-im\theta}d\theta$ with $m\in4\Z$ occur. The shift of the contour to $\im\theta=-\sgn(m)Y$, as in Step~6 of the proof of Proposition~\ref{prop:rigidity}, gives $\abs{a_m}\le C_{\tau_0,\sigma}e^{(a_2'-\abs m)Y}$ for all $Y>0$. So $a_m=0$ for $\abs m\ge8>a_2'$. A continuous function with finitely many non-zero Fourier coefficients is a trigonometric polynomial, and $\Psi$ is even. So $\Psi(\theta)$ is a linear combination of $1$ and $\cos4\theta$, for all $\tau_0$ and $\sigma$.

\emph{Step 7: removing the average.} Let $\sigma\to0$ at fixed $\tau_0$. Then $\Psi(\theta)\to\Xi(e^{\tau_0}\cos\theta,e^{\tau_0}\sin\theta)$ for every $\theta$. This is Step~7 of the proof of Proposition~\ref{prop:rigidity} with $C\,B_*(e^\tau)$ in place of $A\max(1,e^{-2\tau})$: the integral over $\abs{\tau-\tau_0}>d$ tends to $0$ by the Cauchy--Schwarz inequality, because $\int\gamma(\tau-\tau_0)B_*(e^\tau)^2d\tau\le\sum_ie^{2c_i\tau_0+2c_i^2\sigma^2}$ is bounded. A pointwise limit of functions in the span of $1$ and $\cos4\theta$ belongs to this span. So
$\Xi(e^{\tau_0}\cos\theta,e^{\tau_0}\sin\theta)=P_0(\tau_0)+Q_0(\tau_0)\cos4\theta$, and $P_0\pm Q_0$ are the values at $\theta=0$ and $\theta=\frac\pi4$, so that $P_0$ and $Q_0$ are continuous. Put $P(r)=P_0(\frac12\log r)$ and $Q(r)=r^{-2}Q_0(\frac12\log r)$, and note $\re(p_1+ip_2)^4=\abs p^4\cos4\theta$.
\end{proof}

We need two facts on Stieltjes transforms of order $4$. The first is a uniqueness statement, for which we include a proof; see also~\cite[Section~2]{GT23}, where it is stated that the Stieltjes representation of a generalised Stieltjes function is determined uniquely, as a consequence of a complex inversion theorem, for which Sumner and Byrne and Love are cited there~\cite{Sum49,BL74}; Sumner's is Theorem~4b of~\cite{Sum49}, and Byrne and Love prove inversion formulae for complex $p$ with $\re p>0$~\cite[Theorem~6, p.~329]{BL74}.
\begin{lemma}\label{lem:ext-unique}
Let $m\ge0$ be a measure on $[0,\infty)$ with $\int\frac{m(ds)}{(1+s)^4}<\infty$ and let $G(Z)=\int\frac{m(ds)}{(Z+s)^4}$ for $Z\in\Omega$.
\begin{itemize}
\item[(i)] $G$ determines $m$.
\item[(ii)] If $c>0$ and $G$ extends holomorphically to $\C\setminus(-\infty,-c]$, then $m([0,c))=0$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $\tilde m=(1+s)^{-3}m$, so $\int\frac{\tilde m(ds)}{1+s}<\infty$. By the formula for the remainder of a geometric series,
\[
F(Z):=\int m(ds)\Bigl[\frac1{Z+s}-\frac1{1+s}+\frac{Z-1}{(1+s)^2}-\frac{(Z-1)^2}{(1+s)^3}\Bigr]=-(Z-1)^3\int\frac{\tilde m(ds)}{Z+s}.
\]
$F$ is holomorphic on $\Omega$ and $F'''=-6G$.

(ii) The domain $\C\setminus(-\infty,-c]$ is simply connected, so the extension of $-6G$ has a third primitive there. On $\Omega$ it differs from $F$ by a polynomial. So $F$ extends holomorphically to $\C\setminus(-\infty,-c]$, and $\int\frac{\tilde m(ds)}{Z+s}=-F(Z)/(Z-1)^3$ extends holomorphically across $(-c,0]$. It is real on $(0,\infty)$, hence on $(-c,0]$. The Stieltjes inversion formula gives $\tilde m([0,c))=0$.

(i) Let $m_1,m_2$ have the same $G$. Then the corresponding functions $F_1$ and $F_2$ differ by a polynomial $h=F_1-F_2$ of degree at most $2$, and $\int\frac{(\tilde m_1-\tilde m_2)(ds)}{Z+s}=-h(Z)/(Z-1)^3$. The left side is holomorphic at $Z=1$, so $(Z-1)^3$ divides $h$ and $h=0$. The inversion formula gives $\tilde m_1=\tilde m_2$.
\end{proof}

The comparison of the two frames has one obstacle. On a line at distance $\kappa$ from the origin the representation \eqref{eq:ext-line} is available for $Z>0$ only, that is, for $r=\abs p^2>\kappa^2$; so one cannot let $\kappa\to\infty$ in it at fixed $r$. The next proof goes round this as follows. The sum of the two third derivatives is a multiple of $P'''(r)$, which does not depend on $\kappa$. Therefore, since $\kappa$ may be taken arbitrarily small, it continues to $\C\setminus(-\infty,0]$, the sum of the two measures has no mass below $\kappa^2$ (Lemma~\ref{lem:ext-unique}(ii)), and after a shift by $\kappa^2$ it is one and the same measure for all $\kappa$. The bound for the difference that follows holds for all $r>0$, by analyticity, and in it $\kappa\to\infty$ is allowed.

That $\cos4\theta$ changes sign between the two frames, while the measures of both representations are positive, is also what the angular step of~\cite[Proposition~4.4 and its proof]{OAI-AT} rests on (Section~\ref{sec:related}); there the conclusion comes from a bound summable over scales, here from a comparison of the two measures.
\begin{lemma}[The two frames exclude $\cos4\theta$]\label{lem:ext-radial}
$Q=0$. So $\Xi$ is radial.
\end{lemma}
\begin{proof}
Fix $\kappa>0$. For $Z>0$ let $r=Z+\kappa^2$ and $q_\kappa(r)=r^2-8\kappa^2r+8\kappa^4$. For $p=\sqrt Z\,e_1+\kappa e_2$ we have $\re(p_1+ip_2)^4=Z^2-6\kappa^2Z+\kappa^4=q_\kappa(r)$. For $p=\sqrt Z\,\frac{e_1-e_2}{\sqrt2}+\kappa\,\frac{e_1+e_2}{\sqrt2}$ we have $p_1+ip_2=e^{-i\pi/4}(\sqrt Z+i\kappa)$, so $\re(p_1+ip_2)^4=-q_\kappa(r)$. Let $D^+(Z)$ and $D^-(Z)$ be the functions $\Xi(\sqrt Z\,n+\kappa e)$ for the axial and for the diagonal pair. By \eqref{eq:ext-PQ} and \eqref{eq:ext-line}
\begin{equation}\label{eq:ext-D}
D^\pm(Z)=P(r)\pm Q(r)\,q_\kappa(r)=\alpha_0^\pm-\alpha_1^\pm Z+\alpha_2^\pm Z^2-Z^3\int\frac{\eta^\pm(ds)}{Z+s},\qquad\eta^\pm\ge0 .
\end{equation}

\emph{Step 1: third derivatives.} We have $\frac{d^3}{dZ^3}\frac{Z^3}{Z+s}=\frac{6s^3}{(Z+s)^4}$. Let $\mu^\pm=s^3\eta^\pm\ge0$; then $\int\frac{\mu^\pm(ds)}{(1+s)^4}\le\int\frac{\eta^\pm(ds)}{1+s}<\infty$, and
\begin{equation}\label{eq:ext-third}
(D^\pm)'''(Z)=-6\int\frac{\mu^\pm(ds)}{(Z+s)^4}\qquad(Z>0).
\end{equation}
By \eqref{eq:ext-D} the $D^\pm$ are real analytic on $(0,\infty)$. So $P$ and $Qq_\kappa$ are real analytic on $(\kappa^2,\infty)$. Here $\kappa>0$ is arbitrary, and for given $r_0>0$ we have $q_\kappa(r_0)\ne0$ if $\kappa$ is small. So $P$ and $Q$ are real analytic on $(0,\infty)$.

\emph{Step 2: one measure for all $\kappa$.} Let $m_\kappa=\mu^++\mu^-$. Adding the two equations \eqref{eq:ext-third},
\[
G_P(r):=-\tfrac13P'''(r)=\int\frac{m_\kappa(ds)}{(r-\kappa^2+s)^4}\qquad(r>\kappa^2).
\]
So $G_P$ extends holomorphically to $\C\setminus(-\infty,\kappa^2]$, for every $\kappa>0$. These domains are nested and the extensions agree on a real half-line; so $G_P$ extends holomorphically to $\C\setminus(-\infty,0]$. In the variable $Z=r-\kappa^2$ this is $\C\setminus(-\infty,-\kappa^2]$, and Lemma~\ref{lem:ext-unique}(ii) with $c=\kappa^2$ gives $m_\kappa([0,\kappa^2))=0$. Let $m^{(\kappa)}$ be the image of $m_\kappa$ under $s\mapsto\tau=s-\kappa^2$, a measure on $[0,\infty)$. As $1+s\le(1+\kappa^2)(1+s-\kappa^2)$ for $s\ge\kappa^2$, $\int\frac{m^{(\kappa)}(d\tau)}{(1+\tau)^4}<\infty$. We have
$\int\frac{m^{(\kappa)}(d\tau)}{(r+\tau)^4}=G_P(r)$ for $r>\kappa^2$, and hence for all $r>0$, because both sides are real analytic on $(0,\infty)$. By Lemma~\ref{lem:ext-unique}(i), $m^{(\kappa)}=:m$ does not depend on $\kappa$.

\emph{Step 3: domination.} Since $0\le\mu^\pm\le m_\kappa$, the measures $\mu^\pm$ are carried by $[\kappa^2,\infty)$, and the image $\nu_\kappa$ of $\mu^+-\mu^-$ under $s\mapsto s-\kappa^2$ satisfies $\abs{\nu_\kappa}\le m$. Subtracting the two equations \eqref{eq:ext-third}, $(Qq_\kappa)'''(r)=-3\int\frac{\nu_\kappa(d\tau)}{(r+\tau)^4}$ for $r>\kappa^2$. Again both sides are real analytic on $(0,\infty)$, so this holds for all $r>0$. Therefore
\begin{equation}\label{eq:ext-dom}
\abs{(Qq_\kappa)'''(r)}\le3\int\frac{m(d\tau)}{(r+\tau)^4}=\abs{P'''(r)}\qquad\text{for all }r>0\text{ and all }\kappa>0 .
\end{equation}

\emph{Step 4: large $\kappa$.} By Leibniz' rule
\[
(Qq_\kappa)'''=8\kappa^4Q'''-\kappa^2\bigl(8rQ'''+24Q''\bigr)+\bigl(r^2Q'''+6rQ''+6Q'\bigr).
\]
At fixed $r$ this is a polynomial in $\kappa^2$, and it is bounded for $\kappa\to\infty$ by \eqref{eq:ext-dom}, since the right side there does not depend on $\kappa$. So $Q'''(r)=0$, and then $Q''(r)=0$. Hence $Q(r)=q_0+q_1r$ with real $q_0,q_1$.

\emph{Step 5: growth.} By \eqref{eq:ext-PQ} at $\theta=0$ and $\theta=\frac\pi4$, $2r^2Q(r)=\Xi(\sqrt r\,e_1)-\Xi\bigl(\sqrt{r/2}\,(e_1+e_2)\bigr)$, so $r^2\abs{Q(r)}\le C\,B_*(\sqrt r)$ by Lemma~\ref{lem:ext-symbol}(i). For $r\le1$ this says $\abs{q_0+q_1r}\le C\,r^{(a_1'-2)/2-2}$, and the exponent is positive because $a_1'>6$; letting $r\to0$ we get $q_0=0$. For $r\ge1$ it says $\abs{q_1}r^3\le C\,r^{(a_2'-2)/2}$ with $\frac{a_2'-2}2<3$, because $a_2'<8$; so $q_1=0$.
\end{proof}
The bounds $6<a_1'\le a_2'<8$, that is, $6<d<8$ for $\tilde f=fW$, are used for the convergence of the integrals in Lemma~\ref{lem:ext-symbol} and, at the origin, in \eqref{eq:ext-third-diff}, for the absence of $\cos8\theta$ in Lemma~\ref{lem:ext-profile} ($a_2'<8$), and in the last step, where they exclude the polynomials $\re(p_1+ip_2)^4$ and $\abs p^2\re(p_1+ip_2)^4$, of degree $4$ and $6$. Both families of mirrors are used in Lemma~\ref{lem:ext-profile} and in Lemma~\ref{lem:ext-radial}.

\begin{proof}[Proof of Theorem~\ref{thm:axis-ext}]
(a) \emph{The limit is radial.} For $z\in\R^2$ and a function $F$ on $\R^2$ let $(\mathcal L_zF)(p)=\frac12\bigl(F(p+z)+F(p-z)\bigr)-F(p)$. If $F$ is a polynomial, $\mathcal L_z$ lowers its degree by at least $2$, so $\mathcal L_z^3$ annihilates polynomials of degree at most $4$. Moreover $\mathcal L_z\cos(p\cdot x)=(\cos z\cdot x-1)\cos(p\cdot x)$ as a function of $p$. For fixed $x$, $\varphi_3(p\cdot x)-\cos(p\cdot x)$ is a polynomial of degree $4$ in $p$. So
\begin{equation}\label{eq:ext-third-diff}
(\mathcal L_z^3\Xi)(p)=\int \tilde f(x)\,(\cos z\cdot x-1)^3\cos(p\cdot x)\,dx .
\end{equation}
The function $\tilde f(x)(\cos z\cdot x-1)^3$ is integrable: it is $O(\abs x^{6-a_2'})$ near $0$ and $O(\abs x^{-a_1'})$ near infinity. For $O\in O(2)$ the function $\tilde f\circ O$ satisfies the same bounds, and $\int \tilde f(Ox)\varphi_3(p\cdot x)\,dx=\Xi(Op)=\Xi(p)$ by Lemma~\ref{lem:ext-radial}. So \eqref{eq:ext-third-diff} holds with $\tilde f\circ O$ in place of $\tilde f$ and the same left side. With $\sigma=\tilde f\circ O-\tilde f$, which is even, the integrable function $\sigma(x)(\cos z\cdot x-1)^3$ has Fourier transform $0$ and vanishes almost everywhere.
For $z\ne0$ the set $\{\cos z\cdot x=1\}$ is a null set. So $\sigma=0$ almost everywhere, and everywhere off $0$ by continuity. Hence $\tilde f$ is radial. As $W$ is radial and has no zero, $f=\tilde f/W$ is radial. So $f(y)=f(\abs y\,e_1)=\ell(\abs y)$.

\emph{Conclusion.} If the conclusion fails, there are $\epsilon>0$ and $x_j$ with $\abs{x_j}\to\infty$ and $\abs{g(x_j)/A(R_j)-1}\ge\epsilon$, $R_j=\lfloor\abs{x_j}\rfloor$. Along a subsequence as in Lemma~\ref{lem:signed-lim}(ii), with also $x_j/R_j\to y$, $\abs y=1$, we get $g(x_j)/A(R_j)\to f(y)=\ell(1)=1$, a contradiction.

(b) $A(n)>0$ for large $n$, hence for all $n$ by Lemma~\ref{lem:axis-dom}(i), whose proof does not use the sign of $g$. By Potter's bounds~\cite[Theorem~1.5.6]{BGT87} the left half of \eqref{eq:doubling} holds with $a_2=a+\epsilon$ for every $\epsilon>0$; take $\epsilon$ with $a+\epsilon<8$. Now (a) and the uniform convergence theorem for $L$~\cite[Theorem~1.2.1]{BGT87} give (b), as in the proof of Theorem~\ref{thm:axis}. The last statement of the theorem follows from $A>0$.

This proof of (b) uses (K5). That (K5) is not needed for (b) is Proposition~\ref{prop:onemirror}(i), whose proof uses the proof of (a) above and not the statement (b); the last statement of the theorem then follows from the asymptotic formula in (b), since $L>0$.
\end{proof}

\begin{remark}[Relation to the earlier theorems]\label{rem:ext-relation}
Theorem~\ref{thm:axis-ext} contains Theorems~\ref{thm:axis}, \ref{thm:axisD} and~\ref{thm:axis-signed}, and it shows that the right half of \eqref{eq:doubling} and the condition $a_2-a_1<2$ can be omitted in the last two. We keep their proofs, which are shorter, and which need the subtraction of the constant term only. The proof above does not need that the symbol is positive, nor a reciprocal. As in Remark~\ref{rem:signed-diag}, the axis values may be replaced by the diagonal ones, in the following sense: for $g$ with $g(0)=1$ and \textup{(K2)--(K5)}, if $A^{\mathrm d}(n)=g(n(e_1+e_2))>0$ for all $n$ and the left half of \eqref{eq:doubling} holds for $A^{\mathrm d}$ in place of $A$, with some $0\le a_2<8$, then $g(x)/A^{\mathrm d}(\lfloor\abs x/\sqrt2\rfloor)\to1$, uniformly in the direction. Indeed, the Cauchy--Schwarz step in the proof of Proposition~\ref{prop:axis-diag} bounds $\abs{g(x)}$ by $A^{\mathrm d}(k-1)$ and uses neither \textup{(K1)} nor the range of the exponents, and $A^{\mathrm d}$ is non-increasing, so that the right half of \eqref{eq:doubling} holds for it with $a_1=0$; so the domination, equicontinuity and limit statements used above hold with the normalisation $A^{\mathrm d}(R_j)$, with $f(e_1+e_2)=1$ and with the same exponents in the bounds. The normalisation $f(e_1)=1$ enters the proof above only in the conclusion, which is then that of Proposition~\ref{prop:axis-diag}, with $R_j=\lfloor\abs{x_j}/\sqrt2\rfloor$.
\end{remark}

As for the literature, we have not found, in what we read, a statement that the values on one axis determine the asymptotics in all directions (Section~\ref{sec:axis-range}, Appendix~\ref{sec:searches}), and a later, short search made for the range of this section did not find it either.

\subsection{On the hypotheses}\label{sec:axis-nec}
We start, for both parts of Theorem~\ref{thm:axis-ext}, from the full list $g(0)=1$, (K2)--(K5), and ask for each condition whether it can be omitted. The answer is not the same for all of them, and for the axial mirrors it is different for parts (a) and (b). (K3) follows from the rest, and $g(0)=1$ is only a normalisation. In part (b) \emph{one} of the two axial mirrors is enough; the theorem is stated there with the site mirror, that is, without (K5). In part (a) the bond mirror is needed, and the site mirror is needed only for exponents $a_2\ge4$. (K2) and the diagonal mirror cannot be omitted. Table~\ref{tab:nec} is the summary. Condition (K1) is not assumed in this subsection. Let $\chi(x)=(-1)^{x_1+x_2}$; a site is even or odd according to the sign of $\chi$.

\begin{table}[ht]
\centering\small
\begin{tabular}{p{3.5cm}p{5.6cm}p{5.6cm}}
\toprule
omitted & Theorem~\ref{thm:axis-ext}(a) & Theorem~\ref{thm:axis-ext}(b)\\
\midrule
(K3); $g(0)=1$ & remains true (Lemma~\ref{lem:redundant}) & remains true (Lemma~\ref{lem:redundant})\\
(K2) & false for every $a_2\in(0,8)$ (Example~\ref{ex:noK2}) & false for every $a\in[0,8)$ (Examples~\ref{ex:noK2}, \ref{ex:noK2-zero})\\
(K4) for $e_1-e_2$ & false (Example~\ref{ex:l1}) & false (Example~\ref{ex:l1})\\
(K4) for $e_1$ & true if $a_2<4$ (Proposition~\ref{prop:onemirror}(iii)); false for every $a_2\in[4,8)$ (Example~\ref{ex:noaxial}) & remains true (Proposition~\ref{prop:onemirror}(i))\\
(K5) & false for every $a_2\in[0,8)$ (Example~\ref{ex:noK5}) & remains true (Proposition~\ref{prop:onemirror}(i))\\
(K4) for $e_1$ and (K5) & false & false (Example~\ref{ex:noboth})\\
decay of power type & false (Example~\ref{ex:massive}) & ---\\
\bottomrule
\end{tabular}
\caption{What happens if, from the list $g(0)=1$, (K2)--(K5) and the condition on the axis values, that which the first column names is omitted and all the rest is kept. Part (b) is stated without (K5), in accordance with the row for (K5); the other rows for (b) refer to the full list.}\label{tab:nec}
\end{table}

\paragraph{Two redundant hypotheses.}
\begin{lemma}\label{lem:redundant}
Let $g:\Z^2\to\R$ satisfy \textup{(K2)} and the inequality of \textup{(K4)} for one of the two vectors $v\in\{e_1,e_1-e_2\}$. Then $\abs{g(x)}\le g(0)$ for all $x$, and \textup{(K3)} holds.
\end{lemma}
So (K3) can be deleted from the hypotheses of every theorem of this paper that assumes (K2) and (K4). In Theorem~\ref{thm:axis-ext} the condition $g(0)=1$ is only a normalisation: $A(n)>0$ for one $n$ gives $g(0)>0$ by the lemma, and hypotheses and conclusion do not change if $g$ is divided by $g(0)$.
\begin{proof}
\emph{Bound.} The form $\ip\cdot\cdot_v$ of Lemma~\ref{lem:transfer} is positive semidefinite, and it is symmetric by (K2). Let $x\in H_v$. As $0\in H_v$ and $\vartheta_v0=0$, the Cauchy--Schwarz inequality for $[x]$ and $[0]$ gives $g(x)^2\le g(x-\vartheta_vx)\,g(0)$, and $x-\vartheta_vx=mv$ with an integer $m\ge0$. Let $b=e_2$ if $v=e_1$ and $b=e_1+e_2$ if $v=e_1-e_2$. By (K2), $g(mv)=g(mb)$. The site $mb$ lies on the mirror, so
$g(mb)=\ip{[mb]}{[0]}_v\le\ip{[mb]}{[mb]}_v^{1/2}\ip{[0]}{[0]}_v^{1/2}=g(0)$. Hence $\abs{g(x)}\le g(0)$ on $H_v$, and on $\Z^2=H_v\cup(-H_v)$ by (K2).

\emph{Operators.} If $g(0)=0$, then $g=0$. Otherwise let $g(0)=1$. The proof of Lemma~\ref{lem:transfer}(i) uses the symmetry of the form, (K4) for $v$ and $\abs g\le1$ only; so $T_v$ is a self-adjoint contraction on the Hilbert space $\mathcal H$ of $\ip\cdot\cdot_v$, which we complexify. As $\vartheta_vb=b$, the shift $U[y]=[y+b]$ is unitary on $\mathcal H$, and it commutes with $T_v$. We define a normal contraction $S$ on $\mathcal H$ that commutes with $U$. For $v=e_1$ let $S=T_{e_1}$. For $v=e_1-e_2$ let $S[y]=[y+e_1]$. Then
$\ip{[x]}{S[y]}_v=g(x-\vartheta_vy-e_2)=\ip{[x-e_2]}{[y]}_v$, and $-e_2\cdot v=1$, so that $[y]\mapsto[y-e_2]$ is the adjoint of $S$ on finitely supported vectors; thus $\ip{Sa}{Sa}_v=\ip a{T_va}_v\le\ip aa_v$, and $S$ is a contraction with $S^*S=SS^*=T_v$.
Put $S^{(n)}=S^n$ for $n\ge0$ and $S^{(n)}=(S^*)^{-n}$ for $n<0$. Write $z\in\Z^2$ as $z=k(z)b+n(z)e_1$ with integers $k(z)=z_2$ and $n(z)=z_1$ if $v=e_1$, $n(z)=z_1-z_2$ if $v=e_1-e_2$. We claim
\[
g(z)=\ip{U^{k(z)}S^{(n(z))}[0]}{[0]}_v\qquad(z\in\Z^2).
\]
If $n(z)\ge0$, then $z\in H_v$, $U^{k(z)}S^{n(z)}[0]=[z]$, and the right side is $g(z)$. If $n(z)<0$, use this for $-z$, $g(z)=g(-z)$, and that the numbers are real.

\emph{Positivity.} Let $0<r<1$. As $S$ is a normal contraction, the norm-convergent series
\[
P_r(\phi)=\sum_{n\in\Z}r^{\abs n}S^{(n)}e^{-in\phi}=(1-r^2S^*S)\,\bigl((1-re^{-i\phi}S)(1-re^{-i\phi}S)^*\bigr)^{-1}
\]
is a positive operator, which commutes with $U$, and $r^{\abs n}S^{(n)}=\int_{-\pi}^\pi P_r(\phi)e^{in\phi}\frac{d\phi}{2\pi}$. Both $k$ and $n$ are additive. So for sites $x_i$ and real $c_i$
\[
\sum_{i,j}c_ic_j\,r^{\abs{n(x_i-x_j)}}g(x_i-x_j)=\int_{-\pi}^\pi\bigl\langle P_r(\phi)\xi_\phi,\xi_\phi\bigr\rangle\frac{d\phi}{2\pi}\ge0,\qquad\xi_\phi=\sum_ic_ie^{in(x_i)\phi}U^{k(x_i)}[0],
\]
and $r\to1$ gives (K3).
\end{proof}
The argument is of a standard type (the powers of a contraction form a positive definite sequence); that the powers of a contraction $T$ on a Hilbert space, continued by $T^{*\abs n}$ to $n<0$, form a positive definite function on $\Z$, and that $T$ therefore has a unitary dilation, is in the book of Sz.-Nagy, Foias, Bercovici and K\'erchy~\cite[Chapter~I, Sections~7 and~8, pp.~24--28]{SNBK10}.

\begin{remark}[Complex coefficients, and \textup{(K2)}]\label{rem:K2complex}
(K3) and (K4) are formulated with real coefficients. If one requires $\sum_{i,j}c_i\bar c_j(\cdot)\ge0$ for complex $c_i$, then the matrices are Hermitian, hence symmetric, and (K2) \emph{follows} from (K3) and (K4). Indeed, (K3) gives $g(-x)=g(x)$. (K4) for $e_1$ gives $g(n,s)=g(n,-s)$ for $n\ge0$, and for $n<0$ by evenness. (K4) for $e_1-e_2$ gives $g(z_1,z_2)=g(-z_2,-z_1)$ for $z_1\ge z_2$, and with evenness $g(z_1,z_2)=g(z_2,z_1)$ for all $z$. These reflections generate $\Bt$. With real coefficients (K2) is an independent condition, as the next example shows.
\end{remark}

\paragraph{One axial mirror.} In the presence of (K2) and the diagonal mirror, the site mirror and the bond mirror on the axis can replace each other, if the axis values have no parity effect.
\begin{proposition}\label{prop:onemirror}
Let $g:\Z^2\to\R$ satisfy $g(0)=1$, \textup{(K2)}, \textup{(K4)} for $v=e_1-e_2$, and at least one of the two conditions
\[
\text{\textup{(S)} the inequality of \textup{(K4)} for }v=e_1;\qquad\text{\textup{(B)} \textup{(K5)}}.
\]
Let $A(n)>0$ for $n\ge n_0$, and let the left half of \eqref{eq:doubling} hold with some $0\le a_2<8$.
\begin{itemize}
\item[(i)] $g(x)/A(\lfloor\abs x\rfloor)\to1$ as $\abs x\to\infty$, uniformly in the direction, if and only if $A(n+1)/A(n)\to1$. This condition holds if $A(n)=n^{-a}L(n)(1+o(1))$ with $0\le a<8$ and $L>0$ slowly varying, and then $g(x)=\abs x^{-a}L(\abs x)(1+o(1))$ uniformly in the direction.
\item[(ii)] If \textup{(S)} holds, then $g(x)/A(n(x))\to1$ uniformly in the direction, where $n(x)$ is that one of the two integers $\lfloor\abs x\rfloor,\lfloor\abs x\rfloor+1$ that has the parity of $x_1+x_2$.
\item[(iii)] If \textup{(B)} holds and $a_2<4$, then $A(n+1)/A(n)\to1$, so that the conclusion of \textup{(i)} holds.
\end{itemize}
\end{proposition}
So Theorem~\ref{thm:axis-ext}(b), and with it Theorems~\ref{thm:axis} and~\ref{thm:axis-signed}(b), hold as stated, without (K5): they are the last sentence of (i) in case (S). They also hold with (K5) in place of the axial half of (K4). If (S) and (B) hold, the spectrum of $T_{e_1}$ lies in $[0,1]$, there is no parity effect, and Theorem~\ref{thm:axis-ext}(a) applies.

\emph{The idea.} With one axial mirror the axial transfer operator is still a contraction, but it may have spectrum near $-1$. Then the limits of $g$ on the even and on the odd sites may differ. Half their sum is positive in both families of lines and is therefore radial. Half their difference is positive in both families if (S) holds, and has opposite signs in the two families if (B) holds.

\begin{proof}
\emph{Step 1: bounds.} By Lemma~\ref{lem:redundant}, for $v=e_1-e_2$, (K3) holds and $\abs g\le1$. So Lemma~\ref{lem:transfer} holds for the diagonal $v\in\D$, and there $0\le T_v\le1$. In case (S) let $T=T_{e_1}$, on the space of functions on $H_{e_1}$. In case (B) let $T$ be the shift by $e_1$ on functions on $\{x_1\ge1\}$ with the form $\ip ab_{\mathrm b}=\sum a(x)b(y)g(x-\vartheta_{\mathrm b}y)$. As $\vartheta_{\mathrm b}(y+e_1)=\vartheta_{\mathrm b}y-e_1$,
it is symmetric, and the proof of Lemma~\ref{lem:transfer}(i) shows that $T$ is a self-adjoint contraction. In both cases $-1\le T\le1$ and $T^2\ge0$. Put $\varsigma=0$ in case (S) and $\varsigma=1$ in case (B). Then
\begin{equation}\label{eq:nec-T}
\ip{[(\varsigma,s)]}{T^n[(\varsigma,s')]}=g(n+\varsigma,s-s')\qquad(n\ge0;\ s,s'\in\Z).
\end{equation}
In particular $A(n)$, for $n\ge\varsigma$ and $n\equiv\varsigma$ modulo $2$, is a moment sequence of $T^2$; it is non-negative and non-increasing. For $N\ge1$ let $N^\circ\in\{N-1,N\}$ be congruent to $\varsigma$ modulo $2$. Then
\begin{equation}\label{eq:nec-dom}
\abs{g(x)}\le A(\nrm x^\circ)\qquad(x\ne0).
\end{equation}
For $\nrm x\equiv\varsigma$ this is the proof of Lemma~\ref{lem:axis-dom}(ii). Otherwise let $x_1=\nrm x$. In case (S), $x_1=2m+1$; the points $(m,x_2)$ and $(m+1,0)$ give $g(x)^2\le A(2m)A(2m+2)\le A(2m)^2$. In case (B), $x_1=2m$ with $m\ge1$; the same two points, now with $\vartheta_{\mathrm b}$, give $g(x)^2\le A(2m-1)A(2m+1)\le A(2m-1)^2$.

\emph{Step 2: equicontinuity on each parity class.} For $r\ge48$, $\nrm x\ge r$, $\nrm z\le r/24$ and $\chi(z)=1$,
\begin{equation}\label{eq:nec-lip}
\abs{g(x+z)-g(x)}\le36\,(\nrm z/r)\,U_g(r/9).
\end{equation}
By (K2) let $x_1=\nrm x$, $x_2\ge0$, and write $z=a_1e_1+a_2(e_1+e_2)$ with $a_2=z_2$ and $a_1=z_1-z_2$, which is even. Walk from $x$ to $x+z$ by $\abs{a_1}/2$ steps $\pm2e_1$, then $\abs{a_2}$ steps $\pm(e_1+e_2)$. As $\abs{a_1}+\abs{a_2}\le3\nrm z\le r/8$, every visited site $w$ has $w\cdot e_1\ge7r/8$ and $w\cdot(e_1+e_2)\ge3r/4$. A diagonal step changes $g$ by at most $(12/r)U_g(r/9)$, as in the proof of Lemma~\ref{lem:O1g}(ii); there only $T_v$ for diagonal $v$ is used.
For a step $\pm2e_1$ we have to bound $g(w+2e_1)-g(w)$ at a visited $w$. Let $n=w_1-\varsigma$ and $a=\lfloor n/3\rfloor$. By \eqref{eq:nec-T} the difference is $\ip{T^a[(\varsigma,w_2)]}{T^{n-2a}(T^2-1)T^a[(\varsigma,0)]}$. The two outer vectors have squared norm $A(2a+\varsigma)\le U_g(2a+\varsigma)$. The operator in the middle has norm at most $\sup_{0\le s\le1}s^{n-2a}(1-s^2)\le2\sup_ss^{n-2a}(1-s)\le2/(n-2a)\le6/n$. Since $r\ge48$, $n\ge\frac{7r}8-1\ge\frac r2$ and $2a\ge\frac{2(n-2)}3\ge\frac r9$.
So this step changes $g$ by at most $(12/r)U_g(r/9)$ as well. There are at most $3\nrm z$ steps.

\emph{Step 3: two limits.} First, the right half of \eqref{eq:doubling} holds with $a_1=0$, the constant $2^{a_2}C_0$ and $n_0+1$ in place of $n_0$. Let $m\ge n\ge n_0+1$. If $n\equiv\varsigma$ modulo $2$, then $m^\circ\ge n$, and $A(m)\le A(m^\circ)\le A(n)$ by \eqref{eq:nec-dom} and Step~1. Otherwise $n-1\equiv\varsigma$ and $m^\circ\ge n-1\ge n_0$, so $A(m)\le A(n-1)\le C_0\bigl(\frac n{n-1}\bigr)^{a_2}A(n)\le2^{a_2}C_0A(n)$ by the left half for the pair $n-1,n$.

Let $R_j\to\infty$ be integers. By \eqref{eq:nec-dom} and \eqref{eq:doubling}, for $0<\alpha\le1$ and $j$ large, $\abs{g(x)}/A(R_j)\le C_\alpha$ for $\nrm x\ge\alpha R_j$. With \eqref{eq:nec-lip} the Arzel\`a--Ascoli argument of Lemma~\ref{lem:axis-lim} applies on the even and on the odd sites separately (each class is a translate of the lattice spanned by $e_1\pm e_2$). So along a subsequence there are continuous $f_0,f_1:\R^2\setminus\{0\}\to\R$ with $g(x)/A(R_j)-f_\sigma(x/R_j)\to0$ uniformly for $x/R_j$ in compact subsets of $\R^2\setminus\{0\}$ and $x_1+x_2\equiv\sigma$ modulo $2$.
Both are $\Bt$-invariant, because $\Bt$ preserves $\chi$, and $\abs{f_\sigma(y)}\le C\abs y^{-a_2}$ for $\abs y\le1$, $\abs{f_\sigma(y)}\le C$ for $\abs y\ge1$. Moreover
\begin{equation}\label{eq:nec-axis}
f_\sigma(te_1)=\lim_jA(n_j)/A(R_j)\qquad\text{whenever }n_j/R_j\to t>0,\ n_j\equiv\sigma\text{ modulo }2 .
\end{equation}
Let $f_\pm=\frac12(f_0\pm f_1)$. The index is not that of a positive part.

\emph{Step 4: positivity.} We say that a continuous $F:\R^2\setminus\{0\}\to\R$ is positive for the pair $(n,e)$ if it has the property stated in Lemma~\ref{lem:axis-pos}. We claim:
\begin{itemize}
\item for the diagonal pair $f_+$ and $f_-$ are positive;
\item for the axial pair $f_+$ and $f_-$ are positive in case \textup{(S)}, and $f_+$ and $-f_-$ are positive in case \textup{(B)}.
\end{itemize}
Let $u_i,c_i$ be real, $t,h>0$, $R=R_j$, and let $j'\ge0$ be the order of the difference. \emph{Axial pair.} Let $k_i,m,l$ be even integers with $k_i/R\to u_i$, $m/R\to t$, $l/R\to h$, and $\mathbf a=\sum_ic_i[(\varsigma,k_i)]$. As $-1\le T\le1$ and $m$ is even, the operators $T^m$, $1-T^l$ and $1\pm T$ are positive, and they commute. So by \eqref{eq:nec-T}
\[
0\le\ip{\mathbf a}{T^m(1-T^l)^{j'}(1\pm T)\mathbf a}=\sum_{i,i'}c_ic_{i'}\sum_{p=0}^{j'}\binom{j'}p(-1)^p\bigl[g(m+pl+\varsigma,k_i-k_{i'})\pm g(m+pl+\varsigma+1,k_i-k_{i'})\bigr].
\]
The first site in the bracket has the parity of $\varsigma$, the second one the other parity. Divide by $A(R)$ and let $j\to\infty$: $\sum c_ic_{i'}(-1)^{j'}\Delta_h^{j'}(f_\varsigma\pm f_{1-\varsigma})(te_1+(u_i-u_{i'})e_2)\ge0$. This is the claim, since $f_0-f_1=2f_-$ and $f_1-f_0=-2f_-$.
\emph{Diagonal pair.} Let $v=e_1-e_2$, $b=e_1+e_2$, and let $k_i,m,l$ be integers with $k_i\sqrt2/R\to u_i$, $m\sqrt2/R\to t$, $l\sqrt2/R\to h$. Let $\mathbf a_\pm=\sum_ic_i\bigl([k_ib]\pm[k_ib+e_1]\bigr)$; the points are in $H_v$. For $x,y\in\{0,e_1\}$ the site $(k_ib+x)-\vartheta_v(k_{i'}b+y)+(m+pl)v$ equals $(k_i-k_{i'})b+(m+pl)v+x-\vartheta_vy$, with $x-\vartheta_vy\in\{0,\,e_1,\,-e_2,\,v\}$; it is even if $x=y$ and odd if $x\ne y$.
As $0\le T_v\le1$, $0\le\ip{\mathbf a_\pm}{T_v^m(1-T_v^l)^{j'}\mathbf a_\pm}_v$. Divide by $A(R)$; in the limit $2\sum c_ic_{i'}(-1)^{j'}\Delta_h^{j'}(f_0\pm f_1)(tn+(u_i-u_{i'})e)\ge0$, with differences in $t$.

\emph{Step 5: a function that is positive for both pairs is radial.} Let $F$ be real, continuous off $0$ and $\Bt$-invariant, with the bounds of Step~3, and positive for both pairs. The proof of Theorem~\ref{thm:axis-ext}(a), from Lemma~\ref{lem:ext-W} up to the words ``$f=\tilde f/W$ is radial'', uses no other property of the limit $f$, and in particular not that $f\ne0$. So $F$ is radial. Hence $f_+$ is radial, and in case (S) so is $f_-$.

\emph{Step 6: \textup{(ii)}.} In case (S), $f_0$ and $f_1$ are radial. If (ii) fails, there are $\epsilon>0$ and $x_j$ with $\abs{x_j}\to\infty$ and $\abs{g(x_j)/A(n(x_j))-1}\ge\epsilon$; we may assume that all $x_j$ have the same parity $\sigma$. Take $R_j=n(x_j)$, which has the parity $\sigma$, and a subsequence as in Step~3 with $x_j/R_j\to y$, $\abs y=1$. Then $g(x_j)/A(R_j)\to f_\sigma(y)=f_\sigma(e_1)=1$ by \eqref{eq:nec-axis} with $n_j=R_j$, a contradiction.

\emph{Step 7: \textup{(i)}.} Let $A(n+1)/A(n)\to1$. By \eqref{eq:nec-axis}, $f_0(te_1)=f_1(te_1)$, so $f_-(te_1)=0$ for $t>0$. By Step~4 $u\mapsto\pm f_-(te_1+ue_2)$ is positive definite for one choice of the sign, so its modulus is at most its value at $u=0$, which is $0$. With the $\Bt$-invariance, $f_-=0$. So $f_0=f_1=f_+$ is radial and has the value $1$ at $e_1$, and the conclusion follows as at the end of the proof of Theorem~\ref{thm:axis-ext}(a).
Conversely, suppose $g(x)/A(\lfloor\abs x\rfloor)\to1$, and let $\sigma\in\{0,1\}$ and integers $R_j\to\infty$ with $R_j\not\equiv\sigma$ modulo $2$ be given, with a subsequence as in Step~3. The sites $(R_j,1)$ have the parity $\sigma$, and $\lfloor\abs{(R_j,1)}\rfloor=R_j$. So $f_\sigma(e_1)=\lim g(R_j,1)/A(R_j)=1$, and by \eqref{eq:nec-axis} $A(R_j+1)/A(R_j)\to1$. As every sequence of integers has a subsequence of this kind, $A(n+1)/A(n)\to1$.
If $A$ varies regularly, then $A(n+1)/A(n)\to1$ by the uniform convergence theorem for $L$~\cite[Theorem~1.2.1]{BGT87}, and the left half of \eqref{eq:doubling} holds by Potter's bounds~\cite[Theorem~1.5.6]{BGT87} with $a_2=a+\epsilon<8$ and small $\epsilon>0$. Then the asymptotic formula follows as in the proof of Theorem~\ref{thm:axis-ext}(b).

\emph{Step 8: \textup{(iii)}.} In case (B) let $a_2<4$, choose $d$ with $\max(2,a_2)<d<4$, and with $W$ as in Lemma~\ref{lem:ext-W} let $\Theta_-(p)=\int f_-(x)W(x)(1-\cos p\cdot x)\,dx$. By Lemma~\ref{lem:ext-product}(i), $\abs{f_-W}\le C\abs x^{-d}$. As $2<d<4$, the integral converges absolutely, as in Lemma~\ref{lem:signed-symbol}(i). For the pair for which $f_-$ is positive, the diagonal one, Lemma~\ref{lem:ext-product}(ii) applies to $f_-$, and with it the proofs of Lemma~\ref{lem:signed-symbol}(i), (ii) and (iii), with $f_-W$ in place of $f_\delta$; they treat one pair at a time, and the rotation by $\pi/2$ used in (iii) maps this pair to itself up to order and signs. So $\Theta_-$ is non-decreasing in the modulus of each of the two diagonal coordinates of $p$, and $\Theta_-\ge\Theta_-(0)=0$.
For the axial pair the same applies to $-f_-$, so $-\Theta_-\ge0$. Hence $\Theta_-=0$, and as at the end of the proof of Lemma~\ref{lem:signed-symbol}(iv), $f_-W=0$, and $f_-=0$. So $f_0=f_1$. If $A(n+1)/A(n)$ does not tend to $1$, choose $R_j$ along which it stays away from $1$, and a subsequence as in Step~3; by \eqref{eq:nec-axis}, $A(R_j+1)/A(R_j)\to f_\sigma(e_1)$ and $1=A(R_j)/A(R_j)\to f_{1-\sigma}(e_1)$ for one $\sigma$ (after passing to $R_j$ of one parity), and the two limits agree, a contradiction.
\end{proof}

\paragraph{Building blocks for the examples.} All the conditions (K2)--(K5) are stable under positive sums, and under products, by Schur's theorem; for products and the mirrors between sites this is~\cite[Theorem~5.3(b)]{FILS1}. (The matrices in (K4) and (K5) are symmetric if (K2) holds.) The function $\delta_0=\ind\{x=0\}$ satisfies (K2)--(K5): for $x,y\in H_v$ we have $x=\vartheta_vy$ only if $x=y$ is on the mirror, and $x=\vartheta_{\mathrm b}y$ does not occur for $x_1,y_1\ge1$.
\begin{lemma}\label{lem:Bb}
For $b>0$ let $B_b(x)=\int_0^\infty(1+t)^{-b}p_t(x)\,dt$, with $p_t$ as in Appendix~\ref{app:examples}. Then $B_b>0$, $B_b$ satisfies \textup{(K2)--(K5)}, $\sum_xB_{b}(x)=\frac1{b-1}$ if $b>1$, and
\[
B_b(x)=\beta_b\abs x^{-2b}(1+o(1))\quad(\abs x\to\infty),\qquad\beta_b=\frac{4^{b-1}\Gamma(b)}\pi .
\]
\end{lemma}
\begin{proof}
As $(1+t)^{-b}=\Gamma(b)^{-1}\int_0^\infty s^{b-1}e^{-s}e^{-st}ds$, $B_b=\Gamma(b)^{-1}\int_0^\infty s^{b-1}e^{-s}G_{\sqrt s}\,ds$. The proof of Lemma~\ref{lem:Gm}(a) is valid for every $m>0$. The integral at $0$ is finite, since $p_t(0)\le C/(1+t)$. This gives (K2)--(K5). The sum is clear. Let $r=\abs x$, $0<\eta<1$, and let $k>b$ be an integer. One of $\abs y,\abs{x-y}$ is at least $r/2$, so $p_t(x)=\sum_yp_{t/2}(y)p_{t/2}(x-y)\le2\sup p_{t/2}\cdot P(\abs{X_{t/2}}\ge r/2)\le C_k(1+t)^{k-1}r^{-2k}$. Hence the times $t\le\eta r^2$ contribute at most
$C_kr^{-2k}(1+\eta r^2)^{k-b}/(k-b)$, and $\limsup_{r\to\infty}r^{2b}(\cdot)\le C'_k\eta^{k-b}$. For $t\ge\eta r^2$ the local limit theorem $p_t(x)=\frac1{4\pi t}e^{-r^2/4t}+O(t^{-2})$ and $t=ur^2$ give $r^{-2b}\bigl(\frac1{4\pi}\int_\eta^\infty u^{-b-1}e^{-1/4u}du+o(1)\bigr)$. Let $r\to\infty$, then $\eta\to0$; $\int_0^\infty u^{-b-1}e^{-1/4u}du=4^b\Gamma(b)$.
\end{proof}

\paragraph{Without \textup{(K2)}.}
\begin{example}\label{ex:noK2}
Let $a>0$ and $b=\frac a2$. Let $Q(x)=4x_1x_2(x_1^2-x_2^2)$, which is $\abs x^4\sin4\theta$ for $x=\abs x(\cos\theta,\sin\theta)$, and
\[
\Phi(p)=Q(p)\int_1^\infty t^{2-b}e^{-t\abs p^2}\,dt\quad(p\in\R^2\setminus\{0\}),\qquad h(x)=\int_{\R^2}\Phi(p)\,e^{ip\cdot x}\,\frac{d^2p}{(2\pi)^2}\quad(x\in\Z^2).
\]
We show that for small $\epsilon>0$ the kernel $g=(B_b+\epsilon h)/B_b(0)$ satisfies (K1), (K3), (K4) and (K5), that its axis values are $A(n)=B_b(ne_1)/B_b(0)=c\,n^{-a}(1+o(1))$ with $c>0$, and that in every direction $\theta$ that contains lattice points
\begin{equation}\label{eq:noK2}
\frac{g(x)}{A(\lfloor\abs x\rfloor)}\longrightarrow1+\epsilon\,b(b+1)\sin4\theta .
\end{equation}
For $x=j(2,1)$ this is $1+\frac{24}{25}\epsilon b(b+1)$. So without (K2) the conclusions (a) and (b) of Theorem~\ref{thm:axis-ext} are false, for every exponent $a\in(0,8)$.

\emph{The function $h$.} If $b\ge1$, then $t^{2-b}\le t$ for $t\ge1$, and $\abs{\Phi(p)}\le\abs p^4\int_0^\infty te^{-t\abs p^2}dt=1$. If $b<1$, then $\abs{\Phi(p)}\le\Gamma(3-b)\abs p^{2b-2}$. For $\abs p\ge1$ and $t\ge1$ we have $t\abs p^2\ge\frac12(t+\abs p^2)$, so $\abs{\Phi(p)}\le16\,\abs p^4e^{-\abs p^2/2}$. Hence $\Phi$ is integrable. It is real and even, so $h$ is real and even.
As $\int\abs{Q(p)}e^{-t\abs p^2}d^2p=Ct^{-3}$ and $\int_1^\infty t^{2-b}t^{-3}dt<\infty$, we may integrate over $p$ first. The Gaussian $e^{-t\abs p^2}$ has the transform $\frac1{4\pi t}e^{-\abs x^2/4t}$, and the factor $Q(p)$ becomes $Q(-i\nabla)=Q(\nabla)$. For a homogeneous harmonic polynomial $Q$ of degree $4$ one has $Q(\nabla)e^{-\abs x^2/4t}=(2t)^{-4}Q(x)e^{-\abs x^2/4t}$. So, with $v=\abs x^2/4t$,
\[
h(x)=\frac{Q(x)}{64\pi}\int_1^\infty t^{-3-b}e^{-\abs x^2/4t}\,dt=\frac{4^{b-1}}\pi\,\frac{\sin4\theta}{\abs x^{2b}}\int_0^{\abs x^2/4}v^{1+b}e^{-v}\,dv\quad(x\ne0),\qquad h(0)=0 .
\]
With $\beta_b$ as in Lemma~\ref{lem:Bb} and $\frac{4^{b-1}}\pi\Gamma(b+2)=b(b+1)\beta_b$ it follows that $\abs{h(x)}\le b(b+1)\beta_b\abs x^{-2b}$ and $h(x)=\abs x^{-2b}\bigl(b(b+1)\beta_b\sin4\theta+o(1)\bigr)$ as $\abs x\to\infty$. As $h=0$ on the axes, Lemma~\ref{lem:Bb} gives the axis values and \eqref{eq:noK2}.
The function $h$ is invariant under the rotation by $\pi/2$ and changes sign under each of the four reflections in $\Bt$. So (K2) fails for these reflections if $\epsilon\ne0$; it holds for the four rotations in $\Bt$.

\emph{\textup{(K1)}.} $g(0)=1$ because $h(0)=0$. By Lemma~\ref{lem:Bb}, $B_b>0$ and $B_b(x)\ge c\abs x^{-2b}$ for $x\ne0$, with some $c>0$. So $\abs h\le CB_b$ on $\Z^2$, and $g>0$ for $\epsilon<1/C$.

\emph{\textup{(K3)}.} Let $\Lambda(p)=4-2\cos p_1-2\cos p_2$, so that $0\le\Lambda\le\min(8,\abs p^2)$. As $\sum_xp_t(x)\,e^{-ip\cdot x}=e^{-t\Lambda(p)}$, $B_b$ and $h$ are the Fourier coefficients of the functions
\[
\widehat B_b(p)=\int_0^\infty(1+t)^{-b}e^{-t\Lambda(p)}\,dt,\qquad\Phi_{\mathrm{per}}(p)=\sum_{k\in\Z^2}\Phi(p+2\pi k)
\]
on the torus, both integrable; for the second one use that $\Phi$ is integrable and $x\in\Z^2$. We claim that $\abs{\Phi_{\mathrm{per}}}\le C'\widehat B_b$ on $[-\pi,\pi]^2\setminus\{0\}$. The times $t\le1$ give $\widehat B_b\ge2^{-b}e^{-8}$ everywhere. For $0<\abs p\le1$ and $\abs p^{-2}\le t\le2\abs p^{-2}$ we have $1+t\le3\abs p^{-2}$ and $t\Lambda(p)\le2$; so $\widehat B_b(p)\ge3^{-b}e^{-2}\abs p^{2b-2}$ there.
By the bounds on $\Phi$, the terms with $k\ne0$, for which $\abs{p+2\pi k}\ge\pi$, have a bounded sum; the term with $k=0$ is bounded if $b\ge1$, and it is at most $\Gamma(3-b)\abs p^{2b-2}$ if $b<1$. This proves the claim. For $\epsilon\le1/C'$ the function $\widehat B_b+\epsilon\Phi_{\mathrm{per}}$ is non-negative, integrable and even, and (K3) holds.

\emph{\textup{(K4)} and \textup{(K5)}} hold for every real $\epsilon$, because the forms of $h$ vanish identically. For $v=e_1$ and for $\vartheta_{\mathrm b}$ the site $z=x-\vartheta y$ has second coordinate $x_2-y_2$ and a first coordinate that is symmetric in $x,y$; the exchange of $x$ and $y$ gives $(z_1,-z_2)$. For $v=e_1-e_2$ the site is $z=(x_1-y_2,x_2-y_1)$, and the exchange gives $(-z_2,-z_1)$. Both are reflections of $z$ in $\Bt$, so $h$ changes its sign. Hence all these matrices are antisymmetric, and with real $c_i$ the forms are $0$. The forms of $g$ are those of $B_b/B_b(0)$. For the same reason the inequalities hold for all mirrors $\vartheta_v$, $v\in\D$, and for the images of $\vartheta_{\mathrm b}$ under $\Bt$.
\end{example}
For $0<a<2$ the kernel $g$ also shows that (K2) cannot be omitted in Theorems~\ref{thm:main} and~\ref{thm:points}: as $g(x)=c\,\abs x^{-a}(1+\epsilon b(b+1)\sin4\theta+o(1))$, the only tangent of $g$ is a constant multiple of $(1+\epsilon b(b+1)\sin4\theta)\abs x^{-a}dx$, which is not invariant under all rotations; and Theorem~\ref{thm:points}(b) fails for $x=(2,1)$ and $Ox=\abs x\,e_1$.

The example uses that (K3)--(K5) are required for real coefficients only (Remark~\ref{rem:K2complex}). So does the next one, which concerns the exponent $0$. There a slowly decaying kernel is changed on a sparse set of sites, by amounts that are summable and yet comparable with the kernel at each of these sites.

\begin{subnumbered}{1}
\begin{example}[Without \textup{(K2)}, exponent $0$]\label{ex:noK2-zero}
With $p_t$ as in Appendix~\ref{app:examples} let
\[
w(t)=\frac1{(1+\log(1+t))^2},\qquad S(x)=\int_0^\infty w(t)\,p_t(x)\,dt\qquad(x\in\Z^2).
\]
We construct from $S$ a kernel $g$ that satisfies (K1), (K3), (K4) and (K5) and is invariant under the four rotations in $\Bt$, with axis values $A(n)=c\,(\log n)^{-1}(1+o(1))$, $c>0$, for which $g(x)/A(\lfloor\abs x\rfloor)$ does not tend to $1$ along a sequence of sites on the ray through $(2,1)$. So without (K2) the conclusion of Theorem~\ref{thm:axis-ext}(b) is false for $a=0$ as well.

\emph{The kernel $S$.} As $\int_0^\infty b\,e^{-cb}db=c^{-2}$ for $c>0$, we have $w(t)=\int_0^\infty b\,e^{-b}(1+t)^{-b}db$, and by Tonelli's theorem $S=\int_0^\infty b\,e^{-b}B_b\,db$ with the kernels $B_b$ of Lemma~\ref{lem:Bb}. Since $p_t(x)\le C/(1+t)$ and $\int_0^\infty\frac{w(t)}{1+t}dt=1$, $S$ is finite. By Lemma~\ref{lem:Bb}, $S>0$, and $S$ satisfies (K2)--(K5), because these conditions are stable under integration with a positive weight.

\emph{Asymptotics of $S$.} We claim that, with $r=\abs x\to\infty$ and uniformly in the direction,
\[
S(x)=\frac1{4\pi(1+\log(1+r^2))}+O\bigl((\log r)^{-2}\bigr).
\]
The bound $p_t(x)\le C_k(1+t)^{k-1}r^{-2k}$ in the proof of Lemma~\ref{lem:Bb} holds for every integer $k\ge1$; for $k=1$ it says $p_t(x)\le C_1r^{-2}$ for all $t$. As $w\le1$ is decreasing, the times $t\le r$ contribute at most $C_1r^{-1}$, and the times $r\le t\le r^2$ at most $C_1w(r)\le C_1(\log r)^{-2}$. For $t\ge1$ the local limit theorem is, uniformly in $x$,
\[
p_t(x)=\frac1{4\pi t}\,e^{-r^2/4t}+O(t^{-2}).
\]
Indeed, let $\Lambda(p)=4-2\cos p_1-2\cos p_2$. The kernel $p_t(x)$ is the integral of $e^{-t\Lambda(p)}e^{ip\cdot x}(2\pi)^{-2}$ over $[-\pi,\pi]^2$, and the first term on the right is that of $e^{-t\abs p^2}e^{ip\cdot x}(2\pi)^{-2}$ over $\R^2$. On the square $0\le\abs p^2-\Lambda(p)\le\frac1{12}\abs p^4$ and $\Lambda(p)\ge\frac4{\pi^2}\abs p^2$, so there the integrands differ by at most $t\abs p^4e^{-4t\abs p^2/\pi^2}$ in modulus, whose integral is $O(t^{-2})$; the integral of $e^{-t\abs p^2}$ over the rest of the plane is exponentially small in $t$. Moreover
\[
\Bigl|\frac1{4\pi t}\,e^{-r^2/4t}-\frac1{4\pi(1+t)}\Bigr|\le\frac{r^2}{16\pi t^2}+\frac1{4\pi t^2}.
\]
As $w(t)\le w(r^2)$ for $t\ge r^2$ and $\int_{r^2}^\infty t^{-2}dt=r^{-2}$, replacing $p_t(x)$ by $\frac1{4\pi(1+t)}$ for the times $t\ge r^2$ costs $O(w(r^2))$. Finally $\frac{w(t)}{1+t}$ is the derivative of $-\frac1{1+\log(1+t)}$, so that $\frac1{4\pi}\int_{r^2}^\infty\frac{w(t)}{1+t}dt=\frac1{4\pi(1+\log(1+r^2))}$. This proves the claim. In particular
\begin{gather*}
S(x)\to0\quad\text{and}\quad S(x)/S(\lfloor\abs x\rfloor e_1)\to1\quad\text{as }\abs x\to\infty,\\
S(ne_1)=\frac{1+o(1)}{8\pi\log n}\quad\text{as }n\to\infty.
\end{gather*}

\emph{The perturbation.} As $S(x)\to0$, there are positive integers $N_1<N_2<\dots$ such that the sites $x_j=N_j(2,1)$ satisfy $S(x_j)\le2^{-j}$. No $P\ne1$ in $\Bt$ fixes $(2,1)$, so the eight sites $Px_j$ are distinct, and for different $j$ they have different norms. So we may define
\[
h(Px_j)=\det(P)\,S(x_j)\quad(P\in\Bt,\ j\ge1),\qquad h=0\ \text{at all other sites}.
\]
Then $h\circ P=\det(P)\,h$ for $P\in\Bt$. So $h$ is invariant under the four rotations in $\Bt$, in particular even, and changes its sign under each of the four reflections. It vanishes at $0$ and on the axes; $\abs h\le S$, because $S$ is $\Bt$-invariant; and $s:=\sum_x\abs{h(x)}=8\sum_jS(x_j)<\infty$. Fix $0<\epsilon<1$ and let
\[
g=\frac{S+\epsilon h+\epsilon s\,\delta_0}{S(0)+\epsilon s}.
\]

\emph{The hypotheses.} (K1): $g(0)=1$ as $h(0)=0$, and $S+\epsilon h\ge(1-\epsilon)S>0$. (K3): $S$ satisfies (K3). For distinct sites $x_i$ and real $c_i$, with $\hat h(p)=\sum_xh(x)\cos(p\cdot x)\ge-s$,
\[
\sum_{i,j}c_ic_jh(x_i-x_j)=\int_{[-\pi,\pi]^2}\Bigl|\sum_ic_ie^{ip\cdot x_i}\Bigr|^2\hat h(p)\,\frac{d^2p}{(2\pi)^2}\ge-s\sum_ic_i^2,
\]
because $h$ is even and summable. The form of $s\,\delta_0$ is $s\sum_ic_i^2$, so the form of $\epsilon h+\epsilon s\delta_0$ is non-negative. (K4) and (K5): as shown at the end of Example~\ref{ex:noK2}, for $v\in\{e_1,e_1-e_2\}$ and for $\vartheta_{\mathrm b}$ the exchange of $x$ and $y$ changes $x-\vartheta y$ into its image under a reflection in $\Bt$. So the matrices of $h$ are antisymmetric, and with real $c_i$ their forms are $0$. $S$ and $\delta_0$ satisfy (K4) and (K5). For the same reasons the inequalities hold for all mirrors $\vartheta_v$, $v\in\D$, and for the images of $\vartheta_{\mathrm b}$ under $\Bt$. (K2) holds for the rotations in $\Bt$ and fails for the reflections.

\emph{The conclusion fails.} As $h=0$ on the axes, $A(n)=S(ne_1)/(S(0)+\epsilon s)$ for $n\ge1$. This is $n^{-a}L(n)(1+o(1))$ with $a=0$ and the slowly varying function $L(r)=\bigl(8\pi(S(0)+\epsilon s)\log r\bigr)^{-1}$. But for every reflection $P\in\Bt$
\[
\frac{g(x_j)}{A(\lfloor\abs{x_j}\rfloor)}=(1+\epsilon)\frac{S(x_j)}{S(\lfloor\abs{x_j}\rfloor e_1)}\longrightarrow1+\epsilon,\qquad\frac{g(Px_j)}{A(\lfloor\abs{x_j}\rfloor)}\longrightarrow1-\epsilon .
\]
By Potter's bounds~\cite[Theorem~1.5.6]{BGT87} these axis values also satisfy the left half of \eqref{eq:doubling} with every $a_2>0$. They do not satisfy it with $a_2=0$, because $A(n)\to0$.
\end{example}
\end{subnumbered}

\paragraph{Without the diagonal mirror.} This is Example~\ref{ex:l1}, for every $a>0$. There the ratio on the diagonal has the limit $2^{-a/2}$. The product $g(x)=(1+\abs{x_1})^{-a}(1+\abs{x_2})^{-a}$ also satisfies (K1)--(K3), (K5) and (K4) for $e_1$, by the argument given there; its axis values are $(1+n)^{-a}$ and its diagonal values are $(1+n)^{-2a}$, so that the ratio tends to $0$.

\paragraph{Without \textup{(K5)}.}
\begin{example}\label{ex:noK5}
Let $b\ge0$, where $B_0:=1$, let $0<\epsilon<1$ and $g=(1+\epsilon\chi)B_b/((1+\epsilon)B_b(0))$. The constant $B_0$ satisfies (K2)--(K5), since its forms are $\bigl(\sum_ic_i\bigr)^2$. For $b=0$ the kernel $g$ takes the value $1$ on the even and $\frac{1-\epsilon}{1+\epsilon}$ on the odd sites. We have $\chi(x-y)=\chi(x-\vartheta_vy)=\chi(x)\chi(y)$ for $v\in\{e_1,e_1-e_2\}$. So the forms (K3) and (K4) of $\chi B_b$ at $(c_i)$ are those of $B_b$ at $(\chi(x_i)c_i)$, and $g$ satisfies (K1)--(K4). The axis values are positive, $A(n)=c\,(1+\epsilon(-1)^n)n^{-2b}(1+o(1))$ with $c>0$, and \eqref{eq:doubling} holds with $a_1=a_2=2b$. But along the sites $x=(n,n)$ with $\lfloor\sqrt2\,n\rfloor$ odd, of which there are infinitely many,
\[
\frac{g(x)}{A(\lfloor\abs x\rfloor)}\longrightarrow\frac{1+\epsilon}{1-\epsilon}\ne1 .
\]
So Theorem~\ref{thm:axis-ext}(a) is false without (K5), for every exponent $a_2\in[0,8)$, and so is Theorem~\ref{thm:axisD}, for exponents below $4$. (K5) fails for $g$, since $A(n+1)>A(n)$ for large odd $n$, against Lemma~\ref{lem:axis-dom}(i); for the bond mirror $\chi(x-\vartheta_{\mathrm b}y)=-\chi(x)\chi(y)$. The axis values are not regularly varying, in accordance with Proposition~\ref{prop:onemirror}(i), and the ratio in Proposition~\ref{prop:onemirror}(ii) does tend to $1$.
\end{example}

\paragraph{Without the axial site mirror.} By Proposition~\ref{prop:onemirror}(iii) an example must have $a_2\ge4$. It is found by asking for a function with $-f_-$ positive for the axial pair and $f_-$ for the diagonal pair. The function $f_-=-\cos4\theta\,\abs x^{-4}=-\re(x_1+ix_2)^{-4}$ has this property: $\re(t+iu)^{-4}=\frac16\int_0^\infty E^3e^{-tE}\cos(Eu)\,dE$ for $t>0$, and a rotation by $\pi/4$ changes the sign of $\cos4\theta$. We need a kernel on the lattice.
\begin{lemma}\label{lem:kappa}
Let $s_i=\sin^2\frac{p_i}2$ and
\[
\kappa(x)=\int_{[-\pi,\pi]^2}\frac{s_1+s_2}{s_1+s_2-\frac12s_1s_2}\,e^{ip\cdot x}\,\frac{d^2p}{(2\pi)^2}.
\]
Then $\kappa$ satisfies \textup{(K2)}, \textup{(K3)} and \textup{(K4)} for $e_1-e_2$; the function $-\kappa$ satisfies the inequality in \textup{(K5)}; and
\[
\kappa(x)=-\frac3{8\pi}\,\frac{\cos4\theta}{\abs x^4}+O(\abs x^{-5})\qquad(\abs x\to\infty).
\]
\end{lemma}
\begin{proof}
Let $\sigma=s_1+s_2$, $\varpi=s_1s_2$ and $\Gamma=\sigma/(\sigma-\frac12\varpi)$, for $p\notin2\pi\Z^2$. As $\varpi\le\frac14\sigma^2\le\frac12\sigma$, $\sigma-\frac12\varpi\ge\frac34\sigma>0$ and $1\le\Gamma\le\frac43$. This gives (K2) and (K3).

\emph{Bond mirror.} Fix $p_2\notin2\pi\Z$, so $0<s_2\le1$. Then with $\mu=(1-\frac12s_2)/s_2>0$
\[
\Gamma=\frac{s_1+s_2}{s_2+s_1(1-\frac12s_2)}=\frac1{1-\frac12s_2}-\frac{\frac12s_2}{1-\frac12s_2}\cdot\frac1{1+\mu s_1},
\]
as one sees by multiplying with the denominator. The first term does not depend on $p_1$. By the formula in Step~2 of the proof of Proposition~\ref{prop:axis-eight}, for $x_1\ne0$
\[
-\kappa(x)=\int_{-\pi}^\pi\frac{dp_2}{2\pi}\,e^{ip_2x_2}\,C\lambda^{\abs{x_1}},\qquad C\ge0,\ \lambda\in[0,1)\text{ depending on }p_2 .
\]
For $x_1,y_1\ge1$ the first coordinate of $x-\vartheta_{\mathrm b}y$ is $(x_1-1)+(y_1-1)+1\ge1$. So the form of $-\kappa$ is $\int\frac{dp_2}{2\pi}C\lambda\,\bigl|\sum_xc_x\lambda^{x_1-1}e^{ip_2x_2}\bigr|^2\ge0$.

\emph{Diagonal mirror.} Let $p_1=k+q$, $p_2=k-q$, $c=\cos k$, $d=\cos q$ as in Step~3 of the proof of Proposition~\ref{prop:axis-eight}. There $\sigma=1-cd$ and $1-\sigma+\varpi=\frac14(c+d)^2$, so $\varpi=\frac14(c-d)^2$. Hence $\Gamma=\bigl(\mathbf K(d)^{-1}\bigr)_{11}$ with
\[
\mathbf K(d)=\begin{pmatrix}1&\frac{c-d}{2\sqrt2}\\\frac{c-d}{2\sqrt2}&1-cd\end{pmatrix},\qquad\det\mathbf K(d)=\sigma-\tfrac12\varpi .
\]
$\mathbf K(d)$ is symmetric and affine in $d$. For $k\notin\pi\Z$ and $d\in[-1,1]$ we have $p\notin2\pi\Z^2$, so the determinant is positive and $\mathbf K(d)>0$. As in that proof, $\Gamma=\sum_{i=1}^2\frac{r_i}{1-\mu_id}$ with $r_i\ge0$, $\abs{\mu_i}<1$ depending on $k$, and (K4) for $e_1-e_2$ follows word for word.

\emph{Asymptotics.} $\Gamma-1=\frac12\varpi/(\sigma-\frac12\varpi)$. Near $0$, $\sigma=\frac14\abs p^2+O(\abs p^4)$ and $\varpi=\frac1{16}p_1^2p_2^2+O(\abs p^6)$, both analytic, so $\Gamma-1=T_0+\rho$ with $T_0=\frac{p_1^2p_2^2}{8\abs p^2}$ and $\abs{\partial^\alpha\rho}\le C_\alpha\abs p^{4-\abs\alpha}$. As in Step~4 of the proof of Proposition~\ref{prop:axis-eight}, with five integrations by parts in place of nine, $\kappa(x)$ is up to $O(\abs x^{-5})$ the Fourier transform of $T_0$ off the origin. This is
$\frac18\partial_1^2\partial_2^2w$ with $w=-\frac1{2\pi}\log\abs x$. Off the origin $\partial_1^2\partial_2^2\log\abs x=-\partial_1^4\log\abs x=-\re\frac{d^4}{dz^4}\log z=6\re z^{-4}$, where $z=x_1+ix_2$. So the transform is $-\frac6{16\pi}\cos4\theta\,\abs x^{-4}$.
\end{proof}

\begin{example}\label{ex:noaxial}
Let $4\le a<8$ and $b=\frac a2-2\in[0,2)$, and put $B_0:=1$, $\beta_0:=1$. For $M>0$ let
\[
g_0=M\,B_{b+2}+\chi\,\kappa\,B_b,\qquad g=g_0/g_0(0).
\]
\emph{(K2), (K3) and (K4) for $e_1-e_2$} hold for $\chi\kappa$, by Lemma~\ref{lem:kappa} and the argument of Example~\ref{ex:noK5}. \emph{(K5)} holds for $\chi\kappa$: as $\chi(x-\vartheta_{\mathrm b}y)=-\chi(x)\chi(y)$, its form at $(c_i)$ is the form of $-\kappa$ at $(\chi(x_i)c_i)$. All these conditions hold for $B_b$ and $B_{b+2}$ and are stable under products and positive sums; so $g$ satisfies them. By Lemmas~\ref{lem:Bb} and~\ref{lem:kappa}, uniformly in the direction,
\[
g_0(x)=\abs x^{-a}\Bigl(M\beta_{b+2}-\frac{3\beta_b}{8\pi}\,\chi(x)\cos4\theta+o(1)\Bigr).
\]
As $B_{b+2}(x)\ge c(1+\abs x)^{-a}$ and $\abs{\kappa B_b}\le C(1+\abs x)^{-a}$, $g>0$ on $\Z^2$ for $M$ large, and then \eqref{eq:doubling} holds with $a_1=a_2=a$. With $q=\frac{3\beta_b}{8\pi M\beta_{b+2}}<1$, along the sites $x=(n,n)$ with $\lfloor\sqrt2\,n\rfloor$ even, where $\chi(x)\cos4\theta=-1$,
\[
\frac{g(x)}{A(\lfloor\abs x\rfloor)}\longrightarrow\frac{1+q}{1-q}\ne1 .
\]
So Theorem~\ref{thm:axis-ext}(a) is false without the axial half of (K4), for every exponent $a_2\in[4,8)$, and by Proposition~\ref{prop:onemirror}(iii) it is true without it for $a_2<4$. (The inequality of (K4) for $e_1$ fails for $g$, by Theorem~\ref{thm:axis-ext}.)
\end{example}

\paragraph{Without both axial mirrors.}
\begin{example}\label{ex:noboth}
Let $a>0$ and $g(x)=(1+\abs{x_1+x_2})^{-a/2}(1+\abs{x_1-x_2})^{-a/2}$. (K1) and (K2) are clear. $(1+\abs m)^{-a/2}$ is a positive mixture of the functions $e^{-s\abs m}$ (as in~\cite[Proposition~5.4]{FILS1}), so it is positive definite on $\Z$, and (K3) holds. For $v=e_1-e_2$, $x,y\in H_v$ and $z=x-\vartheta_vy$ we have $z_1-z_2=(x_1-x_2)+(y_1-y_2)$ with both terms non-negative and $z_1+z_2=(x_1+x_2)-(y_1+y_2)$; so (K4) holds for $e_1-e_2$. The axis values $(1+n)^{-a}$ vary regularly, but $g(n,n)=(1+2n)^{-a/2}$ and $g(n,n)/A(\lfloor\sqrt2\,n\rfloor)\to\infty$. So in Proposition~\ref{prop:onemirror} one of the conditions (S) and (B) is needed.
\end{example}

\paragraph{What is left open.} By Examples~\ref{ex:noK2} and~\ref{ex:noK2-zero}, (K2) cannot be omitted in Theorem~\ref{thm:axis-ext}(b) for any $a\in[0,8)$, nor in Theorem~\ref{thm:axis-ext}(a) for any $a_2\in(0,8)$. In (a) with $a_2=0$ the axis values are bounded below by a positive constant; the examples do not have this property, and we do not know whether (K2) can be omitted there. Another question that earlier versions of this paper left open here, whether the condition $a_2-a_1<2$ is needed in Theorem~\ref{thm:axis-ext}(a), is answered by the theorem in its present form: it is not, nor is the right half of \eqref{eq:doubling}.

\space%
\section{The hypotheses for clock and XY models}\label{sec:models}
This section proves Theorem~\ref{thm:models}. The models are those of Section~\ref{sec:models-intro}. Conditions (K4) and (K5) come from cutting a finite box along a mirror; the point that needs an argument is that boxes adapted to different mirrors have the \emph{same} infinite-volume limit.
Correlation inequalities provide this, as in~\cite[Section~6]{Qiu26a}.

\begin{lemma}[Fourier coefficients]\label{lem:fourier}
Both weights in \eqref{eq:weights} are even, positive, non-increasing on $[0,\pi]$, extend to entire functions, and have an expansion $W(\phi)=\sum_{k\in\Z}w_k\cos k\phi$ with $w_k=w_{-k}>0$ and $\sum w_k<\infty$.
\end{lemma}
\begin{proof}
For $e^{K\cos\phi}$, $w_k=I_k(K)$, a modified Bessel function. For the Villain weight, Poisson summation gives $w_k=(2\pi K)^{-1/2}e^{-k^2/(2K)}$ (\cite[Lemma~4.2]{Hos26}). Monotonicity is clear for the cosine weight. By Jacobi's triple product
\begin{equation}\label{eq:jacobi}
V_K(\phi)=c\prod_{j\ge1}\bigl(1+2r_j\cos\phi+r_j^2\bigr),\qquad r_j=e^{-(2j-1)/(2K)},\quad c>0,
\end{equation}
and each factor is positive and non-increasing on $[0,\pi]$.
\end{proof}

\subsection{Correlation inequalities}
Let $\mathcal C_+$ be the set of finite combinations with non-negative coefficients of functions $\cos(\sum_xM_x\theta_x)$, $M_x\in\Z$. The next statement is Ginibre's inequality~\cite{Gin70} (his Example~4 covers products of circles and finite cyclic groups), extended to the Villain weight.

\begin{proposition}\label{prop:ginibre}
Consider any of the models on a finite graph, free or with $0$-boundary condition, and $f,f'\in\mathcal C_+$. Then
\textup{(G1)} $\av f\ge0$;
\textup{(G2)} $\av f$ does not decrease when an edge is added, or when a factor $e^{\eta\cos\theta_x}$ is inserted and $\eta\ge0$ is increased;
\textup{(G3)} $\av{ff'}\ge\av f\av{f'}$.
\end{proposition}
\begin{proof}
\emph{Cosine weight.} The logarithm of the density is $\sum_AJ_A\cos(M_A\cdot\theta)$ with $J_A\ge0$; an edge to a boundary spin $0$ gives a term $K\cos\theta_x$. (G1) and (G3) are Ginibre's inequalities, see \cite[Lemmas~E.1, E.3]{Hos26} for proofs for $U(1)$ and $\Z_q$. The derivative of $\av f$ in a coupling $J_A$ is $\av{f\cos(M_A\cdot\theta)}-\av f\av{\cos(M_A\cdot\theta)}\ge0$; this is (G2).

\emph{Villain weight.} By \eqref{eq:jacobi}, $\log V_K$ has Fourier coefficients of both signs, so the first argument does not apply. Replace every edge by a chain of $N$ cosine bonds of coupling $NK$ in series, with $N-1$ free $U(1)$ spins inside. Integrating out an inner spin is a convolution, which multiplies Fourier coefficients. So the effective weight, divided by $I_0(NK)^N$, is $\sum_{k\in\Z}c_k^{(N)}\cos k\phi$ with $c_k^{(N)}=c_{-k}^{(N)}=\bigl(I_k(NK)/I_0(NK)\bigr)^N$. For fixed $k$, $I_k(x)/I_0(x)=1-\frac{k^2}{2x}+O(x^{-2})$ as $x\to\infty$, so $c_k^{(N)}\to e^{-k^2/(2K)}$. The convergence is dominated: let $x>0$ and $\varrho_k(x)=I_k(x)/I_{k-1}(x)$, $k\ge1$. For $a=k+\frac12$ the function $\varrho=\varrho_{k+1}>0$ satisfies $\varrho'=1-\varrho^2-2a\varrho/x$, while $v=1-a/x$ satisfies $v'=a/x^2<a^2/x^2=1-v^2-2av/x$, because $a>1$; as $v\le0<\varrho$ for $x\le a$, it follows that $\varrho_{k+1}\ge1-(k+\frac12)/x$ for all $x>0$. The recurrence $I_{k-1}-I_{k+1}=\frac{2k}xI_k$ now gives $1/\varrho_k=\frac{2k}x+\varrho_{k+1}\ge1+(k-\frac12)/x$. With $x=NK$ and $(1+\frac tN)^N\ge1+t$ for $t\ge0$ we get
\[
0<c_k^{(N)}\le\prod_{j=1}^k\Bigl(1+\frac{j-\frac12}{NK}\Bigr)^{-N}\le\prod_{j=1}^k\Bigl(1+\frac{j-\frac12}K\Bigr)^{-1}\qquad(k\ge1),
\]
which is summable in $k$ and does not depend on $N$. So the normalised effective weights converge uniformly to $\sum_ke^{-k^2/(2K)}\cos k\phi=(2\pi K)^{1/2}V_K(\phi)$ (proof of Lemma~\ref{lem:fourier}). This is \cite[Lemma~E.7]{Hos26}, there with another bound for the tail; the device is known, see~\cite{NW19,AHPS}. For finite $N$ the enlarged system is a cosine system. If $\mathbb G=\Z_q$, take all spins in $U(1)$ and insert $e^{\eta'\cos q\theta_x}$ at the original vertices; as $\eta'\to\infty$ these spins become uniform on $\Z_q$ \cite[Lemma~E.2]{Hos26}, and the inequalities for $U(1)$ pass to the limit. Adding an edge is
realised by multiplying the $N$ couplings of its chain by $t\in[0,1]$ and increasing $t$ from $0$ to $1$. An edge to a boundary spin is a chain with one end fixed at the angle $0$, whose terms are still of the form $J\cos(M\cdot\theta)$. So (G1)--(G3) hold for each $N$, and pass to the limit $N\to\infty$ because the weights converge uniformly and the partition functions stay bounded below.
\end{proof}

\begin{lemma}[One limit for all boxes]\label{lem:limits}
For local $f\in\mathcal C_+$, $\av f_D^{\free}$ converges to the same limit along every increasing sequence of finite sets exhausting $\Z^2$, and so does $\av f^0_D$. The limits define states that are invariant under translations and under $\Bt$. In particular the limits in \eqref{eq:gl} exist, do not depend on the sequence, and are functions of $x-y$.
\end{lemma}
\begin{proof}
Let $D\subset D'$. Adding first the sites of $D'\setminus D$ without edges and then the missing edges, (G2) gives $\av f_D^{\free}\le\av f_{D'}^{\free}$. So the free limit is $\sup_D\av f_D^{\free}$ along every exhaustion. For the $0$-boundary law insert $\prod_{x\in D'\setminus D}e^{\eta\cos\theta_x}$ in $P^0_{D'}$ and let $\eta\to\infty$: these spins are pinned to $0$, and what remains is $P^0_D$. So
$\av f^0_{D'}\le\av f^0_D$, and the limit is $\inf_D\av f_D^0$. Since $\av{\sin(M\cdot\theta)}_D=0$ by the symmetry $\theta\mapsto-\theta$, all local characters converge, which defines the states. The image of an exhaustion under a lattice isometry is an exhaustion, whence the invariance. Finally $\cos l(\theta_x-\theta_y)\in\mathcal C_+$.
\end{proof}

\subsection{Mirrors in a finite volume}
Let $G_D(x,y)=\E_D[Y_l(\theta_x)\cdot Y_l(\theta_y)]$, for the free or the $0$-boundary law on $D$.

\begin{lemma}\label{lem:mirrors}
Let $D\subset\Z^2$ be finite, $\vartheta D=D$, and $c_i\in\R$.
\begin{itemize}
\item[(a)] If $\vartheta=\vartheta_v$, $v\in\{e_1,e_1-e_2\}$, and $x_i\in D$ with $x_i\cdot v\ge0$, then $\sum_{i,j}c_ic_jG_D(x_i,\vartheta x_j)\ge0$.
\item[(b)] The same holds for $\vartheta=\vartheta_{\mathrm b}$ and $x_i\in D$ with $x_{i,1}\ge1$.
\end{itemize}
Both remain true if $Y_l(\theta_x)$ is replaced by $Y_l(\theta_x)-\E_DY_l(\theta_x)$.
\end{lemma}
The free case is \cite[Lemma~6.1]{Qiu26a}; the method is that of~\cite{FILS1,FILS2}. We include the proof because of the boundary factors.
\begin{proof}
(a) A lattice step changes $x\cdot v$ by $0$ or $\pm1$ if $v=e_1$, and by $\pm1$ if $v=e_1-e_2$. So no edge joins $D_+=\{x\cdot v>0\}$ to $D_-=\{x\cdot v<0\}$: the mirror cuts no bond. The one-body factors $W(\theta_x)^{k_x}$ satisfy $k_{\vartheta x}=k_x$, and $W$ is even, so that the weight of an edge does not depend on its orientation. Hence, given the
spins on $D_0=\{x\cdot v=0\}$, the spins on $D_+$ and on $D_-$ are independent, and $\vartheta$ exchanges their conditional laws. Let $\mathcal F=\sum_ic_iY_l(\theta_{x_i})$ and $\vartheta\mathcal F=\sum_ic_iY_l(\theta_{\vartheta x_i})$. Then $\sum c_ic_jG_D(x_i,\vartheta x_j)=\E[\mathcal F\cdot\vartheta\mathcal F]=\E\,\bigl|\E[\mathcal F\mid D_0]\bigr|^2\ge0$.

(b) Let $D_+=\{x\in D:x_1\ge1\}$. The edges between $D_+$ and its complement are the pairs $\{y,\vartheta_{\mathrm b}y\}$ with $y_1=1$. By Lemma~\ref{lem:fourier} each of them contributes $W(s-t)=\sum_kw_k(\cos ks\cos kt+\sin ks\sin kt)$, a sum of products $\varphi(s)\varphi(t)$ with non-negative summable weights. The remaining weight factorises as $\mathcal A(\theta_{D_+})\,\mathcal A(\vartheta_{\mathrm b}\theta_{D_-})$. Expanding the product over the crossing edges,
$Z\,\E[\mathcal F\cdot\vartheta_{\mathrm b}\mathcal F]$ is a sum of terms $\kappa_\beta\bigl|\int\mathcal F\,\Phi_\beta\,\mathcal A\bigr|^2$ with $\kappa_\beta\ge0$.

For the last statement: $\mathcal F-\E\mathcal F$ is again a function of the spins on the closed half-space, and $\E\,\vartheta\mathcal F=\E\mathcal F$ by symmetry.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:models}, first four rows of Table~\ref{tab:models}]
(K1) is (G1) and $\abs{Y_l}=1$. (K2) is Lemma~\ref{lem:limits}. (K3): $(G_D(x_i,x_j))$ is a Gram matrix. For (K4) use the squares $D=[-n,n]^2$, which are symmetric under both site mirrors, for (K5) the rectangles $[1-n,n]\times[-n,n]$, symmetric under $\vartheta_{\mathrm b}$. By Lemma~\ref{lem:limits}, $G_D(x,y)\to g(x-y)$ along both sequences, with the same $g$. Each inequality in (K4), (K5) involves finitely many values of $g$, so
Lemma~\ref{lem:mirrors} passes to the limit.
\end{proof}

\begin{remark}[Other states]\label{rem:states}
The conditions (K1)--(K5) are convex in $g$. So they hold for mixtures of the free and the $0$-boundary state and of the images of the latter under global rotations of the spins, which have the same $g$. For an arbitrary Gibbs state, even a translation-invariant one, we have no proof of (K4): Lemma~\ref{lem:mirrors} uses finite volumes and boundary conditions that are symmetric under the mirror. We make no claim for such states.
\end{remark}

\subsection{The truncated kernel in the $0$-boundary state}\label{sec:trunc}
Let $q\nmid l$ if $\mathbb G=\Z_q$, and $l\ne0$ if $\mathbb G=U(1)$. Then $0\le m_l<1$, by (G1), Lemma~\ref{lem:limits} and because every configuration has positive density in a finite box.

\begin{lemma}\label{lem:cluster}
In the $0$-boundary state $g-m_l^2$ satisfies \textup{(K2)--(K5)}, and $g(x)\to m_l^2$ as $\abs x\to\infty$.
\end{lemma}
\begin{proof}
(K3)--(K5) follow from the last statement of Lemma~\ref{lem:mirrors} and from the covariance matrix, since $\E_DY_l(\theta_x)\to(m_l,0)$.

\emph{Upper bound.} Let $B(x,n)$ be the box of radius $n$ around $x$. If $B(0,n)$ and $B(x,n)$ are disjoint and not adjacent, then by Lemma~\ref{lem:limits} $g(x)\le\av{\cos l(\theta_0-\theta_x)}^0_{B(0,n)\cup B(x,n)}=(\av{\cos l\theta_0}^0_{B(0,n)})^2$. So $\limsup g(x)\le m_l^2$.

\emph{Clustering.} Put $k=g-m_l^2$. By (K4) with one point, $k(2ae_1)\ge0$ for $a\ge0$, so $k(2ae_1)\to0$ as $a\to\infty$. Given $x$, use (K2) to arrange $x_1=\nrm x$, and let $a=\lfloor x_1/2\rfloor$. Then $x=p-\vartheta_{e_1}r$ with $p=(x_1-a,x_2)$, $r=(a,0)$, and the Cauchy--Schwarz inequality for the form (K4) gives $k(x)^2\le k(2(x_1-a)e_1)\,k(2ae_1)\to0$.
\end{proof}

\begin{lemma}\label{lem:noorder}
For the XY model with either weight, every $K>0$ and every $l\neq0$: $m_l=0$.
\end{lemma}
This is well known, and is a statement of the type of Mermin and Wagner~\cite{MW66}, who prove that the isotropic quantum spin-$S$ Heisenberg model with finite-range exchange has neither spontaneous magnetization nor sublattice magnetization at positive temperature in one and two dimensions, and remark that classical spin systems can be treated by classical arguments~\cite[p.~1135]{MW66}, and whom~\cite[p.~79]{FSS76} cites for the absence of symmetry breaking in one and two dimensions; more generally, \cite{DS75} shows that Gibbs states of two-dimensional models with smooth interactions inherit a continuous symmetry. We include a short proof by the complex translation of McBryan and Spencer~\cite{MS77}.
\begin{proof}
Let $l>0$, $D=\{\nrm x\le n\}$, $0<\eta\le1$, and $\psi_x=\eta\log\frac{n+2}{1+\nrm x}$ on $D$, $\psi=0$ outside. The numerator of $\av{e^{il\theta_0}}^0_D$ is the integral of a function that is entire and $2\pi$-periodic in each $\theta_x$, so the shift $\theta_x\mapsto\theta_x+i\psi_x$ does not change it. With $u=\psi_x-\psi_y$ on an edge and $\abs u\le1$,
\[
\abs{e^{K\cos(\phi+iu)}}=e^{K\cos\phi\cosh u}\le e^{K(\cosh u-1)}e^{K\cos\phi}\le e^{Ku^2}e^{K\cos\phi},\qquad\abs{V_K(\phi+iu)}\le e^{Ku^2/2}V_K(\phi).
\]
There are $4(2k+1)$ edges between $\nrm x=k$ and $\nrm x=k+1$, on which $\abs u=\eta\log\frac{k+2}{k+1}\le\frac\eta{k+1}$, and $u=0$ on the other edges. So
\[
\abs{\av{e^{il\theta_0}}^0_D}\le\exp\Bigl(-l\eta\log(n+2)+K\eta^2\sum_{k=0}^n\frac{4(2k+1)}{(k+1)^2}\Bigr)\le e^{8K\eta^2}(n+2)^{-l\eta+8K\eta^2}.
\]
For $\eta=\min(1,l/(16K))$ the exponent is at most $-l\eta/2$. Let $n\to\infty$.
\end{proof}

The rows $l\equiv\pm2$ of Table~\ref{tab:models} rest on an inequality for even $q$. Its proof is an argument of the type of Griffiths' first inequality (compare~\cite{Gin70}; for spins on a sphere the same expansion is in~\cite[proof of Lemma~6.8]{Qiu26a}), in the coordinates $\cos\theta$ and $\sin\theta$: expand the weight and use that every site measure has non-negative moments.

\begin{lemma}[Monomials in cosine and sine]\label{lem:monomial}
Let $V$ be a finite set and, for $y\in V$, let $\rho_y$ be a probability measure on the circle that is invariant under $\theta\mapsto-\theta$ and under $\theta\mapsto\pi-\theta$. Let $J_{yz}\ge0$, $h_y\ge0$ and
$w=\exp\bigl(\sum_{\{y,z\}}J_{yz}\cos(\theta_y-\theta_z)+\sum_yh_y\cos\theta_y\bigr)$. Then for all integers $m_y,n_y\ge0$
\[
\int\prod_{y\in V}(\cos\theta_y)^{m_y}(\sin\theta_y)^{n_y}\;w\;\prod_{y\in V}\rho_y(d\theta_y)\ \ge0 .
\]
\end{lemma}
\begin{proof}
Since $\cos(\theta_y-\theta_z)=\cos\theta_y\cos\theta_z+\sin\theta_y\sin\theta_z$, the expansion of the exponential writes $w$ as a power series in the variables $\cos\theta_y,\sin\theta_y$ with non-negative coefficients. It converges absolutely and uniformly, because the variables are bounded by $1$. So the integral is a convergent sum, with non-negative coefficients, of
products over $y$ of moments $M_y(m,n)=\int(\cos\theta)^m(\sin\theta)^n\rho_y(d\theta)$. The invariance under $\theta\mapsto-\theta$ gives $M_y(m,n)=0$ for odd $n$, the invariance under $\theta\mapsto\pi-\theta$ gives $M_y(m,n)=0$ for odd $m$, and for $m,n$ both even the integrand is non-negative.
\end{proof}
The Haar measure of the circle satisfies the hypothesis, and so does the uniform measure on $\Z_q$ if $q$ is even. For odd $q$ it does not, since $\pi\notin\Z_q$, and the moments can be negative: on $\Z_3$ the mean of $\cos\theta\sin^2\theta$ is $-\frac14$.

\begin{proposition}[Second harmonic, even $q$]\label{prop:second}
Let $q$ be even, $l\equiv\pm2$ modulo $q$, $q\nmid l$, $0<K<\infty$, with the cosine or the Villain weight. In the $0$-boundary state of the $\Z_q$ model $\av{\sin l\theta_0\sin l\theta_x}^0\ge0$ for every $x\in\Z^2$, and $g(x)\ge m_l^2$. So $g^T$ satisfies \textup{(K1)--(K5)}.
\end{proposition}
\begin{proof}
On $\Z_q$, $\sin l\theta_0\sin l\theta_x=\sin2\theta_0\sin2\theta_x=4\cos\theta_0\sin\theta_0\cos\theta_x\sin\theta_x$, a monomial with a positive coefficient. Let $D$ be finite and contain $0$ and $x$. For the cosine weight the law $P^0_D$ has the density $w$ of Lemma~\ref{lem:monomial} with $J_{yz}=K$ on edges, $h_y=Kk_y$ and $\rho_y$ uniform on $\Z_q$, so
$\av{\sin l\theta_0\sin l\theta_x}^0_D\ge0$. For the Villain weight replace every edge, and every bond to a boundary spin $0$, by a chain of $N$ cosine bonds of coupling $NK$ with $N-1$ inner spins that carry the Haar measure, as in the proof of Proposition~\ref{prop:ginibre}; the last bond of a chain that ends at the boundary is a factor
$e^{NK\cos\theta}$. Lemma~\ref{lem:monomial} applies to the enlarged system, and the inequality passes to the limit $N\to\infty$, because the effective weights, suitably normalised, converge uniformly and the partition function stays bounded below. Now let $D\uparrow\Z^2$: $\sin l\theta_0\sin l\theta_x=\frac12\cos l(\theta_0-\theta_x)-\frac12\cos l(\theta_0+\theta_x)$, and both means converge by
Lemma~\ref{lem:limits}. Finally
\begin{equation}\label{eq:covsplit}
g(x)-m_l^2=\bigl(\av{\cos l\theta_0\cos l\theta_x}^0-m_l^2\bigr)+\av{\sin l\theta_0\sin l\theta_x}^0,
\end{equation}
and the bracket is $\ge0$ by (G3). This is (K1) for $g^T$; the other conditions are in Lemma~\ref{lem:cluster}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:models}, truncated rows of Table~\ref{tab:models}]
(K2)--(K5) for $g^T$ and $g^T(0)=1$ are clear from Lemma~\ref{lem:cluster}. It remains to see when $g^T\ge0$. If $m_l=0$ then $g^T=g$. This is the case for the XY model by Lemma~\ref{lem:noorder}, and for the cosine clock model with $q\ge17$ and $0<K\le\Kst(q)$ by \cite[Theorem~1.2(i$'$)]{Hos26}. The rows $l\equiv\pm2$ are Proposition~\ref{prop:second}. In general \eqref{eq:covsplit} holds for every $l$ and either $\mathbb G$, and the bracket is $\ge0$ by (G3). If $q$ is even and $l\equiv q/2$ then $\sin l\theta=0$ on $\Z_q$. Let $l=\pm1$; on $\Z_q$ this covers $l\equiv\pm1$ modulo $q$. Write $\theta_x=\varepsilon_xa_x$ with $a_x\in[0,\pi]$ and $\varepsilon_x=\pm1$. Given $(a_x)$, an edge has the weight $W(a-a')$ if $\varepsilon\varepsilon'=1$ and $W(a+a')$ if $\varepsilon\varepsilon'=-1$. Since $\abs{a-a'}\le\dist(a+a',2\pi\Z)$ and $W$ is even,
$2\pi$-periodic and non-increasing on $[0,\pi]$, $W(a-a')\ge W(a+a')$. Boundary factors do not depend on $\varepsilon$. So, given $(a_x)$, the $\varepsilon_x$ form a ferromagnetic Ising model without field (to pass in this way to Ising spins with couplings that depend on the remaining variables is a device of Kunz, Pfister and Vuillermot~\cite[Sections~3.1 and~4]{KPV76}, used also in~\cite[proof of Proposition~6.9]{Qiu26a}), $\E[\varepsilon_0\varepsilon_x\mid a]\ge0$ (Griffiths' inequality, the case $\Z_2$ of (G1)), and $\av{\sin\theta_0\sin\theta_x}_D=\E[\sin a_0\sin a_x\,\E[\varepsilon_0\varepsilon_x\mid a]]\ge0$. Let $D\uparrow\Z^2$.
\end{proof}

For the remaining harmonics ($q\ge5$ odd and $l\not\equiv0,\pm1$; $q\ge8$ even and $l\not\equiv0,\pm1,\pm2,q/2$) both arguments stop: $\sin la$ changes sign on $[0,\pi]$; for odd $q$ Lemma~\ref{lem:monomial} is not available; and for even $q$ and, for instance, $l=3$, $\sin3\theta=\sin\theta\,(4\cos^2\theta-1)$ has a negative coefficient. We do not prove $g^T\ge0$ for them, and we know no counterexample;
this is the entry ``not proved'' of Table~\ref{tab:models}. By \eqref{eq:covsplit}, positivity of $\av{\sin l\theta_0\sin l\theta_x}^0$ would be sufficient, not necessary.
\space%
\section{When the first theorem has content}\label{sec:content}
By Theorem~\ref{thm:main}(d) the conclusion is void for a tangent along $R_j$, that is, $\mu=\delta_0$, exactly when $\chi_{2R_j}/\chi_{R_j}\to1$. It is trivial for $\mu=c\,\delta_0+(1-c)\frac14dx$, $0\le c<1$. Lower bounds on $\chi_R$ alone exclude the first case only; with an upper bound the second can be excluded too, along some scales (Section~\ref{sec:window}), and along suitable scales the limits have no atom (Section~\ref{sec:noatom}).

\begin{proof}[Proof of Proposition~\ref{prop:content}]
(a) If $g$ is summable then $\chi_R\to\sum g$, and the mass of $\mu_R$ outside any neighbourhood of $0$ tends to $0$. If $g\to c>0$ then $\chi_R\sim4cR^2$ and $\int\psi\,d\mu_R\to\frac14\int\psi\,dx$.
(b) For $0<a<2$, $\chi_R$ is between two constants times $R^{2-a}$. So $\mu_R([-\epsilon,\epsilon]^2)\le C\epsilon^{2-a}$ for large $R$, and no tangent has an atom at $0$. For $x\neq0$, $R^2g(x)/\chi_R$ lies between constants times $\abs{x/R}^{-a}$, which gives the bounds on the density. For $a=2$, $\chi_R$ is of order $\log R$ while the sum of $g$ over $\epsilon R\le\nrm x\le LR$ is bounded. For $a>2$ use (a).
(c) Let $d_i=\chi_{2^{i+1}}/\chi_{2^i}$. Then $\prod_{1\le i<J}d_i\ge c''2^{\delta J}$, and $d_i\le64$ for $i\ge1$ by Lemma~\ref{lem:block}. If $N_J$ is the number of $i<J$ with $d_i\ge c$, then $N_J\log64+(J-N_J)\log c\ge\delta J\log2-C$, which gives \eqref{eq:density}. Let $R$ run through such scales along which $\mu_R\to\mu$. As $\mu_R([-2,2]^2)\ge c$ and $\mu_R((-1,1)^2)\le1$, the closed set
$[-2,2]^2\setminus(-1,1)^2$ has $\mu_R$-mass at least $c-1$, and this passes to the vague limit.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:content}]
Let $K\ge b_1$. For $x\neq0$ with $x_1+x_2$ even, $g(x)\ge1/(8\nrm x)$: for the clock models in both states by \cite[Theorem~1.2(ii)]{Hos26}, for the XY model in the free state by \cite[Theorem~3.19(a)]{Hos26}, and then in the $0$-boundary state since $\av f^{\free}_D\le\av f^0_D$ by (G2) (raise the boundary fields from $0$). The set $\{\nrm x=n\}$ contains $4n$ such points,
so its $g$-sum is at least $\frac12$, and $\chi_R\ge1+R/2$. For $\delta=1$ and $c=\sqrt2$ the number \eqref{eq:density} is $\frac{1/2}{6-1/2}=\frac1{11}$. This is (a). (b) is Theorem~\ref{thm:main}(b) with Proposition~\ref{prop:content}(c), and Theorem~\ref{thm:points}(c) with $s=2$.
(c) We have $m_1=0$, for the XY model by Lemma~\ref{lem:noorder} and for the clock models with $q\ge17$ and $K\le\Kst(q)$ by \cite[Theorem~1.2(i)]{Hos26}. So $g(x)\to0$ in the $0$-boundary state by Lemma~\ref{lem:cluster}, and in the free state because $0\le\av f^{\free}\le\av f^0$ for $f=\cos(\theta_0-\theta_x)$.
\end{proof}

\subsection{Convergence along all scales}\label{sec:allscales} Theorem~\ref{thm:main} allows different tangents along different sequences of scales. If there is only one, it is a power.

\begin{proposition}\label{prop:power}
Let $g$ satisfy \textup{(K1)--(K4)}, and suppose that $\mu_R$ converges vaguely to a measure $\mu\ne\delta_0$ as $R\to\infty$ through all integers. Then $\mu=C\abs x^{-a}dx$ with $0\le a<2$ and $C>0$, and $\chi_{sR}/\chi_R\to s^{2-a}$ for every integer $s\ge1$.
\end{proposition}
\begin{proof}
The idea is to compare the scales $R$ and $sR$. By Theorem~\ref{thm:main}, $\mu=c_0\delta_0+F(\abs x)dx$ with $F$ continuous, non-increasing and positive. Let $s\ge2$ be an integer. By \eqref{eq:muR}, $\mu_{sR}$ is the image of $(\chi_R/\chi_{sR})\,\mu_R$ under $x\mapsto x/s$, and
$\chi_{sR}/\chi_R=\mu_R([-s,s]^2)\to\lambda_s:=\mu([-s,s]^2)>\mu([-1,1]^2)=1$. Both $\mu_R$ and $\mu_{sR}$ converge to $\mu$, so $\mu$ is the image of $\lambda_s^{-1}\mu$ under $x\mapsto x/s$. Comparing the atoms at $0$, $c_0=c_0/\lambda_s$, hence $c_0=0$. Comparing the densities, $F(r)=\lambda_s^{-1}s^2F(sr)$ for $r>0$.
Let $\psi(u)=\log F(e^u)$. Then $\psi(u+\log s)=\psi(u)-a_s\log s$ with $a_s=2-\log\lambda_s/\log s$. As $\psi$ is monotone, $\psi(u)/u\to-a_s$ as $u\to\infty$, so $a_s=a$ does not depend on $s$, and $a\ge0$. The continuous function $\psi(u)+au$ has the periods $\log2$ and $\log3$, whose ratio is irrational; so it is constant, and $F(r)=Cr^{-a}$. Finally
$\lambda_s=s^{2-a}>1$ gives $a<2$.
\end{proof}
That a monotone function $U$ varies regularly if $U(nm)/U(n)\to m^\rho$, with $n$ running through the integers, for two integers $m$ whose logarithms have an irrational ratio, is~\cite[Theorem~1.1.2, p.~6]{dH70}; it is also~\cite[Theorem~1.10.7, p.~56]{BGT87}, credited there to de Haan.
The value of $a$ is not determined by this argument, and by Example~\ref{ex:Y} the hypothesis that $\mu_R$ converges does not follow from (K1)--(K5) and power bounds.

\subsection{A non-constant profile in every window of scales}\label{sec:window}
This subsection proves Theorem~\ref{thm:window} and Corollary~\ref{cor:profile}. For $0\le c\le1$ let $\alpha_c=c\,\delta_0+(1-c)\frac14dx$; these are the measures with constant profile and $\alpha_c([-1,1]^2)=1$. For an integer $R\ge1$ let $\mathrm d_R=\chi_{2R}/\chi_R$, and for a tangent $\mu$ let
\[
\mathrm d(\mu)=\mu([-2,2]^2),\qquad\mathrm D(\mu)=\bigl[\mu([-2,2]^2)-1\bigr]-\tfrac14\bigl[\mu([-4,4]^2)-\mu([-2,2]^2)\bigr].
\]
If $\mu_{R_j}\to\mu$ vaguely, then $\mathrm d_{R_j}\to\mathrm d(\mu)$ and $\mathrm D_{R_j}\to\mathrm D(\mu)$, since $\chi_{sR}/\chi_R=\mu_R([-s,s]^2)$ and the boundary of $[-s,s]^2$ is $\mu$-null: it does not contain $0$, and off $0$ the tangent has a density. Every sequence of scales has a subsequence with a tangent (Theorem~\ref{thm:main}(a)).

\begin{lemma}[Which tangents have a constant profile]\label{lem:affine}
Let $\mu=c_0\delta_0+F(\abs x)dx$ be a tangent.
\begin{itemize}
\item[(i)] $1\le\mathrm d(\mu)\le4-3c_0$. Moreover $\mathrm d(\mu)=1$ if and only if $\mu=\delta_0$, and $\mathrm d(\mu)=4$ if and only if $\mu=\frac14dx$.
\item[(ii)] $\mathrm D(\mu)=\int_{[-2,2]^2\setminus[-1,1]^2}\bigl(F(\abs x)-F(2\abs x)\bigr)dx\ge0$, and $\mathrm D(\mu)=0$ if and only if $\mu=\alpha_c$ for some $c\in[0,1]$.
\item[(iii)] If $\mathrm D(\mu)>0$, then $F$ is positive and strictly decreasing on $(0,\infty)$, and $c_0<1$.
\end{itemize}
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:main}(b), $F$ is completely monotone. So it is non-increasing and real-analytic on $(0,\infty)$.

(ii) Let $S=[-2,2]^2\setminus[-1,1]^2$. The substitution $x\mapsto2x$ gives $\int_{2S}F(\abs x)dx=4\int_SF(2\abs x)dx$, which is the formula. If $\mathrm D(\mu)=0$ then $F(2r)=F(r)$ for $1<r<2\sqrt2$, the values of $\abs x$ in the interior of $S$, by continuity. So $F$, being non-increasing, is constant on each interval $[r,2r]$ with $1<r<2\sqrt2$, hence on $(1,4\sqrt2)$, and by analyticity on
$(0,\infty)$; $\mu([-1,1]^2)=1$ gives $F=(1-c_0)/4$. Conversely $\mathrm D(\alpha_c)=0$ is a computation.

(i) In the same way $\mathrm d(\mu)-c_0=4\int_{[-1,1]^2}F(2\abs x)dx\le4\int_{[-1,1]^2}F(\abs x)dx=4(1-c_0)$, and $\mathrm d(\mu)-1=\int_SF(\abs x)dx\ge0$. If $\mathrm d(\mu)=1$, then $F$ vanishes on an interval, so $F\equiv0$. If $\mathrm d(\mu)=4$, then $c_0=0$ and $F(2r)=F(r)$ for $0<r<\sqrt2$, so $F$ is constant on $(0,2\sqrt2)$, hence everywhere. The converses are clear.

(iii) By (ii) $F$ is not constant. In $F(t)=\int e^{-tE}\rho(dE)$ the measure $\rho$ is then not carried by $\{0\}$, so $F'(t)=-\int Ee^{-tE}\rho(dE)<0$ for all $t>0$. In particular $F\not\equiv0$, so $F>0$ and $c_0<1$.
\end{proof}

\begin{lemma}[Doubling the scale]\label{lem:motion}
$\mathrm d(\alpha_c)=4-3c$. If $\mu_{R_j}\to\alpha_c$, then $\mathrm d_{R_j}\to d:=4-3c$ and $\mathrm d_{2R_j}\to\varphi(d)$ with $\varphi(d)=5-\frac4d$. The function $\varphi$ is increasing, and $\varphi(d)-d=(d-1)(4-d)/d$ is positive on $(1,4)$ and $0$ at $d=1$ and $d=4$.
\end{lemma}
\begin{proof}
The first two claims are clear. As $\mu_{2R}$ is the image of $(\chi_R/\chi_{2R})\mu_R$ under $x\mapsto x/2$, the limit of $\mu_{2R_j}$ is $\alpha_{c'}$ with $c'=c/(4-3c)$, and $4-3c'=4-(4-d)/d=5-4/d$.
\end{proof}
In words: an atom together with a flat part turns into the flat part when one goes to larger scales. The way back needs a scale with a non-constant profile.

\begin{proof}[Proof of Theorem~\ref{thm:window}]
Write $d_i=\mathrm d_{2^i}$ and $\ell_i=\log_2\chi_{2^i}$, so $\ell_{i+1}-\ell_i=\log_2d_i\ge0$, and $a=2-b$. We have $\lambda^*\ge1$ because $(2-s)b\ge s(2-b)$ is $b\ge s$. Suppose that the first statement fails for some $\lambda>\lambda^*$. With $\eta=1/j$ and $n_0=j$ we get integers $n_j\ge j$ with
$\mathrm D_{2^i}<1/j$ for all $i\in W_j:=\Z\cap[n_j,\lambda n_j]$.

\emph{Step 1: $e_j:=\max\{\abs{d_{i+1}-\varphi(d_i)}:i\in W_j\}\to0$.} Otherwise there are $i_j\in W_j$ with $\abs{d_{i_j+1}-\varphi(d_{i_j})}\ge\epsilon_0>0$ along a subsequence, and along a further one $\mu_{2^{i_j}}\to\mu$ for some tangent $\mu$. Then $\mathrm D(\mu)=\lim\mathrm D_{2^{i_j}}\le0$, so $\mu=\alpha_c$ for some $c$ by Lemma~\ref{lem:affine}(ii), and Lemma~\ref{lem:motion} gives a contradiction.

\emph{Step 2: growth within the window.} Let $0<\epsilon<1$ and $\kappa=\min\{\varphi(d)-d:1+\epsilon\le d\le4-\epsilon\}>0$, and let $j$ be so large that $e_j\le\kappa/2$. If $i\in W_j$ and $1+\epsilon\le d_i\le4-\epsilon$, then $d_{i+1}\ge d_i+\kappa/2$. If $d_i\ge4-\epsilon$, then $d_{i+1}\ge\varphi(4-\epsilon)-\kappa/2\ge4-\epsilon$. So once $d_i\ge1+\epsilon$ in $W_j$, after at most
$k_0=k_0(\epsilon)$ further steps $d\ge4-\epsilon$, and this remains true up to the end of $W_j$.

\emph{Step 3: use of the bounds.} Let $E_j=1+\max W_j$, and let $p_j$ be the first $i\in W_j$ with $d_i\ge1+\epsilon$, or $p_j=E_j$ if there is none. Then
\[
\ell_{p_j}\le\ell_{n_j}+(p_j-n_j)\log_2(1+\epsilon),\qquad\ell_{E_j}\ge\ell_{p_j}+(E_j-p_j-k_0)\log_2(4-\epsilon).
\]
Insert the lower bound of \eqref{eq:LU} at $p_j$, that is $\ell_{p_j}\ge sp_j-O(1)$, and the upper bound at $n_j$ and at $E_j$. Divide by $n_j$ and pass to a subsequence with $p_j/n_j\to p\in[1,\lambda]$; $E_j/n_j\to\lambda$. This gives
\[
sp\le b+\lambda\log_2(1+\epsilon),\qquad sp+(\lambda-p)\log_2(4-\epsilon)\le b\lambda .
\]

\emph{Step 4.} Let $\epsilon\to0$ along a sequence for which $p=p(\epsilon)$ converges. In the limit $sp\le b$ and $sp+2(\lambda-p)\le b\lambda$, that is, $a\lambda\le(2-s)p\le(2-s)b/s$. So $\lambda\le\lambda^*$, a contradiction.

(a) Let $\lambda^*<\lambda'<\lambda$ and take $\eta$, $n_0$ for $\lambda'$; they serve for $\lambda$ as well. For large $k$ the window that starts at $n=\lceil\lambda^k\rceil$ satisfies $\lambda'n<\lambda^{k+1}$, so that $I_\eta$ meets every interval $[\lambda^k,\lambda^{k+1})$ with $k$ large. (b) is Lemma~\ref{lem:affine}(iii), as $\mathrm D(\mu)\ge\eta$. (c) $\mathrm D_R\le\mathrm d_R-1$, so $\chi_{2R_j}/\chi_{R_j}\ge1+\eta$, and Theorem~\ref{thm:points}(c) applies with $s=2$.
\end{proof}
If \eqref{eq:LU} holds with $s=b$, every tangent has $\mu([-r,r]^2)$ between two constant multiples of $r^s$, $0<s<2$, so no tangent has a constant profile, and $\liminf_{R\to\infty}\mathrm D_R>0$: there is content at every scale.

The defect is a function of two successive ratios: with $d_i=\mathrm d_{2^i}$ we have $\chi_{2^{i+2}}/\chi_{2^i}=d_id_{i+1}$, and \eqref{eq:defect} becomes
\begin{equation}\label{eq:identity}
\mathrm D_{2^i}=(d_i-1)-\tfrac14\,d_i(d_{i+1}-1)=\tfrac14\,d_i\bigl(\varphi(d_i)-d_{i+1}\bigr),\qquad\varphi(d)=5-\frac4d .
\end{equation}

\begin{remark}[What is elementary]\label{rem:elementary}
That \emph{infinitely many} scales have $\mathrm D_{2^i}$ bounded below needs neither compactness nor (K1)--(K4), only \eqref{eq:LU}. Let $\ell_i=\log_2\chi_{2^i}$, let $\sigma_-\le\sigma_+$ be the lower and the upper limit of $\ell_i/i$, so that $s\le\sigma_-\le\sigma_+\le b$, and let $\kappa(\gamma)=\frac14(2^\gamma-1)(4-2^\gamma)$ as in \eqref{eq:kappa}, which is positive for $0<\gamma<2$.

\emph{If $\sigma_-<\gamma<\sigma_+$}, the sequence $\ell_i-\gamma i$ has lower limit $-\infty$ and upper limit $+\infty$, so it has infinitely many local maxima. At a local maximum $i$ we have $d_{i-1}\ge2^\gamma\ge d_i$, and by \eqref{eq:identity} $\mathrm D_{2^{i-1}}=\frac14\bigl(d_{i-1}(5-d_i)-4\bigr)\ge\frac14\bigl(2^\gamma(5-2^\gamma)-4\bigr)=\kappa(\gamma)$.

\emph{If $\sigma_-=\sigma_+=\gamma$}, then $\limsup_i\mathrm D_{2^i}\ge\kappa(\gamma)$. Otherwise $\mathrm D_{2^i}\le\eta$ for all $i\ge i_0$, with some $0\le\eta<\kappa(\gamma)$. Let $d_-<d_+$ be the roots of $d^2-5d+4(1+\eta)=0$; then $d_-<2^\gamma<d_+$. By \eqref{eq:identity}, $d_{i+1}\ge\psi(d_i)$ with $\psi(d)=5-4(1+\eta)/d$, which is increasing, and $\psi(d)-d=(d-d_-)(d_+-d)/d$.
If $d_i>d_-$ for one $i\ge i_0$, then $\liminf_id_i\ge d_+$, since the iterates of $\psi$ that start above $d_-$ converge to $d_+$; so $\sigma_-\ge\log_2d_+>\gamma$. If there is no such $i$, then $\sigma_+\le\log_2d_-<\gamma$. Both are contradictions.

So under (K1)--(K4) and \eqref{eq:LU} some tangent has a non-constant profile, by Lemma~\ref{lem:affine}, without Theorem~\ref{thm:window}. The first argument is a discrete analogue of the P\'olya peaks of growth theory (Section~\ref{sec:related}). It is now a case of Lemma~\ref{lem:peaks} with Proposition~\ref{prop:dyadic}(i), where a peak takes the place of the local maximum, every $\gamma\in[\sigma_-,\sigma_+]$ is allowed, also if $\sigma_-=\sigma_+$, the bound $\kappa(\gamma)$ is reached up to an arbitrarily small loss, and the limits have no atom. We keep the argument here because it is short and does not need these statements. It gives no information on where the scales are; the content of Theorem~\ref{thm:window} is that they are found in every window of exponents $[n,\lambda n]$ with $\lambda>\lambda^*$ and $n$ large.
\end{remark}

The first statement of Theorem~\ref{thm:window} has an explicit form with an elementary proof. Let
$\eta_{\max}=\frac14\min\{(2^s-1)(4-2^s),(2^b-1)(4-2^b)\}$. For $0\le\eta<\eta_{\max}$ let $d_-<d_+$ be the roots of $d^2-5d+4(1+\eta)=0$, $e_\pm=\log_2d_\pm$ and
\[
\lambda(\eta)=\frac{(e_+-s)(b-e_-)}{(s-e_-)(e_+-b)} .
\]
Then $1\le d_-<2^s\le2^b<d_+\le4$, because $(z-1)(4-z)>4\eta$ for $z=2^s$ and $z=2^b$. We have $\lambda(0)=\lim_{\eta\downarrow0}\lambda(\eta)=\lambda^*$, and if $s<b$ the function $\lambda(\eta)$ is strictly increasing and tends to $\infty$ as $\eta\uparrow\eta_{\max}$, since $\lambda(\eta)=\bigl(1+\frac{b-s}{e_+-b}\bigr)\bigl(1+\frac{b-s}{s-e_-}\bigr)$.

\begin{proposition}[Explicit windows]\label{prop:sharp}
Let $g$ satisfy \textup{(K1)}, let \eqref{eq:LU} hold with $0<s\le b<2$, and let $0\le\eta<\eta_{\max}$. Put
\[
\mathcal N(\eta)=\frac1{e_+-b}\Bigl[\frac{e_+-s}{s-e_-}\,\log_2\frac{3\cdot2^s\,C}{(d_+-2^s)\,c}+\log_2\frac{(d_+-d_-)\,C}{(2^s-d_-)\,c}\Bigr].
\]
If $\lambda>\lambda(\eta)$, then for every integer $n\ge\mathcal N(\eta)/(\lambda-\lambda(\eta))$ there is an integer $i$ with $n\le i\le\lambda n$ and $\mathrm D_{2^i}>\eta$.
\end{proposition}
\begin{proof}
Note $\mathcal N(\eta)>0$. Write $\chi_{(i)}=\chi_{2^i}$ and $d_i=\chi_{(i+1)}/\chi_{(i)}\ge1$. By \eqref{eq:identity}, and since $d_-+d_+=5$ and $d_-d_+=4(1+\eta)$, $\mathrm D_{2^i}\le\eta$ is the inequality
\begin{equation}\label{eq:linrec}
\chi_{(i+2)}\ge(d_-+d_+)\,\chi_{(i+1)}-d_-d_+\,\chi_{(i)} .
\end{equation}
Suppose that it holds for all integers $i$ with $n\le i\le\lambda n$, and let $E=\lfloor\lambda n\rfloor+1$, so that it holds for $n\le i\le E-1$. Let $p$ be the first $i\in[n,E-1]$ with $d_i\ge2^s$, or $p=E$ if there is none.

\emph{After $p$.} Let $u_i=\chi_{(i+1)}-d_-\chi_{(i)}$. By \eqref{eq:linrec}, $u_{i+1}\ge d_+u_i$ for $n\le i\le E-1$. If $p<E$, then $u_p\ge(2^s-d_-)\chi_{(p)}>0$, and with $k=E-p$
\[
\chi_{(E)}=d_-^k\chi_{(p)}+\sum_{i=p}^{E-1}d_-^{E-1-i}u_i\ge\Bigl[d_-^k+(2^s-d_-)\frac{d_+^k-d_-^k}{d_+-d_-}\Bigr]\chi_{(p)}\ge\frac{2^s-d_-}{d_+-d_-}\,d_+^{E-p}\,\chi_{(p)} .
\]
For $p=E$ this is trivial.

\emph{Before $p$.} Let $w_i=d_+\chi_{(i)}-\chi_{(i+1)}$. By \eqref{eq:linrec}, $w_{i+1}\le d_-w_i$ for $n\le i\le E-1$, and $w_n\le(d_+-1)\chi_{(n)}\le3\chi_{(n)}$. If $p>n$, then $d_{p-1}<2^s$, so $(d_+-2^s)\chi_{(p-1)}\le w_{p-1}\le3\,d_-^{p-1-n}\chi_{(n)}$, and as $d_-\ge1$
\[
\chi_{(p)}\le2^s\chi_{(p-1)}\le\frac{3\cdot2^s}{d_+-2^s}\,d_-^{p-n}\,\chi_{(n)} .
\]
For $p=n$ this holds because the fraction is at least $1$.

\emph{Use of the bounds.} Insert $c2^{sp}\le\chi_{(p)}$ in both displays, $\chi_{(n)}\le C2^{bn}$ and $\chi_{(E)}\le C2^{bE}$, and take logarithms:
\[
(s-e_-)\,p\le(b-e_-)\,n+\log_2\frac{3\cdot2^sC}{(d_+-2^s)c},\qquad(e_+-b)\,E\le(e_+-s)\,p+\log_2\frac{(d_+-d_-)C}{(2^s-d_-)c}.
\]
Eliminating $p$ gives $E\le\lambda(\eta)\,n+\mathcal N(\eta)$. As $E>\lambda n$, $n<\mathcal N(\eta)/(\lambda-\lambda(\eta))$.
\end{proof}
As $\lambda(\eta)\to\lambda^*$ for $\eta\downarrow0$, this contains the first statement of Theorem~\ref{thm:window}, without compactness and without (K2)--(K4). We keep the first proof, because it shows what happens to the tangents.

\begin{remark}[Sharpness, and numbers]\label{rem:sharp}
(i) The length of the window cannot be improved for kernels, even with pointwise bounds. The second of the following statements, for $\lambda<\lambda^*$, is proved at the end of the proof of Proposition~\ref{prop:lacunary} in Appendix~\ref{app:examples}. The first, which reaches beyond $\lambda^*$, up to $\lambda(\eta)$, is \emph{not} proved in this paper, and nothing in it depends on it; the proof is in the supplement, in part (S) of step RX.4$'$ (Table~\ref{tab:dep} gives its status). Let $0<s<b<2$. If $0<\eta<\eta_{\max}$ and $1\le\lambda<\lambda(\eta)$, there are a kernel with (K1)--(K5) and $c\nrm x^{-(2-s)}\le g(x)\le C\nrm x^{-(2-b)}$ for $x\ne0$, hence with \eqref{eq:LU}, and $n_k\to\infty$ with $\mathrm D_{2^i}\le\eta$ for all $i\in[n_k,\lambda n_k]$. If $1\le\lambda<\lambda^*$, there is such a kernel for which the maximum of $\mathrm D_{2^i}$ over $[n_k,\lambda n_k]$ tends to $0$.

(ii) For the XY model at $K=5$, which is at least $\beta_c$ since $\beta_c\le b_1$, in the setting of Corollary~\ref{cor:profile}: $s=1$, $b=2-\frac1{160}$, $c=1$ and $C=1+8e^{1/2}$ (Lemmas~\ref{lem:shell} and~\ref{lem:MS}), $\lambda^*=319$ and $\eta_{\max}=0.01289\dots$. For $\lambda=2\lambda^*=638$ every $\eta\le0.00645$ is allowed in Proposition~\ref{prop:sharp}; for $\eta=0.0032$ it applies to all $n\ge11$, for $\eta=0.006$ to all $n\ge78$. For $\lambda=10\lambda^*=3190$ every $\eta\le0.0116$ is allowed; for $\eta=0.0058$ it applies to all $n\ge2$, for $\eta=0.011$ to all $n\ge12$ (ball arithmetic). These are exponents: for $\lambda=638$ and $n=11$ the scales are $2^{11}\le R\le2^{7018}$. So the windows start at small scales, but they are too long for a direct computation.
\end{remark}

\paragraph{The two bounds for the XY model.}
\begin{lemma}[Lower bound]\label{lem:shell}
Let $l=1$, let the weight be the cosine weight and $K\ge\beta_c$. For the XY model and for every clock model, $q\ge2$, in the free and in the $0$-boundary state, $\sum_{\nrm x=n}g(x)\ge1$ for every $n\ge1$. So $\chi_R\ge1+R$ for every $R\ge1$.
\end{lemma}
\begin{proof}
For a finite $G\subset\Z^2$ containing $0$ let $\phi_G=\sum_{w\in\partial G}\av{\cos(\theta_0-\theta_w)}^{\free}_G$ in the XY model, where $\partial G$ is the set of vertices of $G$ with a neighbour outside $G$. Van Engelenburg and Lis define $\beta_c$ as the supremum of the $K$ for which some finite $G$ has $\phi_G<1$ and show that $\phi_G\ge1$ for every finite $G$ at every $K\ge\beta_c$~\cite[Section~6, (16)]{vEL}: $\phi_G$ is
continuous in $K$ and, by (G2), non-decreasing, so that the set of these $K$ is an open interval that ends at $\beta_c$. Take $G=\Lambda_n$; then $\partial G=\{\nrm w=n\}$. By (G2) and Lemma~\ref{lem:limits} the free correlations in $\Lambda_n$ are at most $g(w)$ in the free state. So $\sum_{\nrm w=n}g(w)\ge\phi_{\Lambda_n}\ge1$. The free two-point function is at most that of the $0$-boundary state, by
(G2), and the two-point function of $\Z_q$ is at least that of the XY model at the same $K$ in the free state (\cite[(1.41)]{FS81}, \cite[Proposition~E.4(f)]{Hos26}).
\end{proof}
The criterion $\phi_G<1$ for exponential decay, and its use, go back to Simon~\cite[Theorem~1.3]{Sim80}, who names two predecessors for the idea, Krinsky and Emery~\cite{KE74}, and Lebowitz~\cite[(2.7), p.~375]{Leb75} (the letter of Krinsky and Emery bounds the two-point function of a ferromagnetic Ising model by a solution of the non-linear Debye--H\"uckel equation, by iterating a weakened form of an inequality that sharpens Griffiths' third inequality~\cite[(3), (5)--(7)]{KE74}; we found no statement on exponential decay printed in it, and Simon states the mass gap he attributes to them as~\cite[Theorem~4.1]{Sim80}); see Lieb~\cite[(2), p.~128]{Lie80} for Ising ferromagnets and Rivasseau~\cite{Riv80} for plane rotors, whose inequality van Engelenburg and Lis iterate; for the Ising model see also Duminil-Copin and Tassion~\cite[Section~2.1]{DCT}, where the critical point is characterised in this way.
The pointwise bound $g(x)\ge1/(8\abs x)$ for $x\neq0$, $K\ge\beta_c$, printed in \cite[Theorem~1]{vEL}, gives the same with a smaller constant. Its proof uses reflections in lines through midpoints of bonds in a lemma whose proof in that case is left to the reader there~\cite[Lemma~22]{vEL}; the argument above does not need it.

\begin{lemma}[Upper bound]\label{lem:MS}
Consider the XY model with the cosine or the Villain weight, $0<K<\infty$, and $a_K=\frac12\min(1,\frac1{16K})$. For every infinite-volume Gibbs state and every $x\ne0$, $\abs{\av{e^{i(\theta_0-\theta_x)}}}\le e^{1/2}(1+\nrm x)^{-a_K}$.
\end{lemma}
This is the method of McBryan and Spencer~\cite{MS77}. Their Theorem~1 has the better exponent $(1-\varepsilon)/(2\pi K)$ for $K$ large depending on $\varepsilon$, in the limit of periodic boxes; see also \cite[(1.31)]{FS81}. We need a bound at every $K$ in the two states considered here.
\begin{proof}
Let $N=\nrm x$, $0<\eta\le1$, $\psi_y=\eta\log\frac{N+1}{1+\nrm y}$ for $\nrm y\le N$ and $\psi_y=0$ elsewhere. So $\psi_x=0$ and $\psi_0=\eta\log(N+1)$. Condition on the spins outside $\Lambda_N$. In the conditional law the numerator of the mean is the integral over the spins in $\Lambda_N$ of a function that is entire and $2\pi$-periodic in each of them, so the shift $\theta_y\mapsto\theta_y+i\psi_y$ does not
change it. At the edges between $\Lambda_N$ and its complement $\psi=0$ at both ends. An edge along which $\psi$ changes by $u$, $\abs u\le1$, contributes a factor at most $e^{Ku^2}$ to the modulus, as in the proof of Lemma~\ref{lem:noorder}. There are $4(2k+1)$ edges between $\nrm y=k$ and $\nrm y=k+1$, $0\le k<N$, on which $\abs u=\eta\log\frac{k+2}{k+1}\le\frac\eta{k+1}$, and $u=0$ on the edges within a shell. So
the modulus of the conditional mean is at most
\[
\exp\Bigl(-\eta\log(N+1)+K\eta^2\sum_{k<N}\frac{4(2k+1)}{(k+1)^2}\Bigr)\le\exp\bigl(-\eta\log(N+1)+8K\eta^2(1+\log(N+1))\bigr).
\]
With $\eta=\min(1,\frac1{16K})$ we have $8K\eta^2\le\frac\eta2\le\frac12$, and the bound is $e^{1/2}(N+1)^{-\eta/2}$. Average over the spins outside.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:profile}]
(K1)--(K5) hold by Theorem~\ref{thm:models}. Lemma~\ref{lem:shell} is the lower bound in \eqref{eq:LU} with $s=1$. The free and the $0$-boundary state are Gibbs states, and there are $8n$ points with $\nrm x=n$, so Lemma~\ref{lem:MS} gives the upper bound with $b=2-a_K$. Here $\lambda^*=(2-a_K)/a_K=2/a_K-1$. Apply Theorem~\ref{thm:window}. For the last statement: if $K<\beta_c$ the free two-point function decays exponentially
\cite[Theorem~1]{vEL} and the only tangent is $\delta_0$; if $K\ge\beta_c$ use Theorem~\ref{thm:window}(b).
\end{proof}

\subsection{What cannot be deduced from the hypotheses}\label{sec:limits}
For the class of kernels with \eqref{eq:LU} and $s<b$ the window $\lambda^*$ is optimal, and Theorem~\ref{thm:window} cannot be improved to a positive density of scales, without more information on $g$.

\begin{proposition}[Lacunary kernels]\label{prop:lacunary}
Let $0<s<b<2$. For every $\lambda$ with $1\le\lambda<\lambda^*$ there is $g$ with \textup{(K1)--(K5)} and \eqref{eq:LU} such that
\begin{itemize}
\item[(i)] for every $\epsilon>0$ there is $C_\epsilon$ with $\#\{i\le J:1+\epsilon\le\mathrm d_{2^i}\le4-\epsilon\}\le C_\epsilon\log J$ and $\#\{i\le J:\mathrm D_{2^i}\ge\epsilon\}\le C_\epsilon\log J$ for $J\ge2$; so both sets have density $0$;
\item[(ii)] there are $n_j\to\infty$ with $\max\{\mathrm D_{2^i}:n_j\le i\le\lambda n_j\}\to0$;
\item[(iii)] $\delta_0$ and $\frac14dx$ are both tangents of $g$.
\end{itemize}
Moreover there are kernels with \textup{(K1)--(K5)}, \eqref{eq:LU}, \textup{(i)} and \textup{(iii)} that satisfy $c\nrm x^{-(2-s)}\le g(x)\le C\nrm x^{-(2-b)}$ for all $x\ne0$.
\end{proposition}
\begin{proof}[Sketch of proof; the complete proof is in Appendix~\ref{app:examples}]
Let $G_m$ be the massive lattice Green function. It satisfies (K1)--(K5) up to its value at $0$, and so do convergent sums of $G_m$ with positive weights. Take $g$ proportional to $\sum_km_k^{2-u}G_{m_k}$ with $u\in(s,b]$ and masses $m_k=2^{-n_k}$, $n_k\approx\lambda_0^k$ with $\lambda<\lambda_0<\lambda^*$, so sparse that at most two terms matter at any scale. At a scale $R=2^n$ with $n_k<n<n_{k+1}$ the $k$-th term is saturated and contributes
the constant $X\approx2^{un_k}$ to $\chi_R$, and the $(k+1)$-st is still flat and contributes $Y\approx2^{2n-(2-u)n_{k+1}}$, up to logarithms. Then $\chi_R,\chi_{2R},\chi_{4R}\approx X+Y,X+4Y,X+16Y$, whatever $X:Y$ is, and $\mathrm D_R\approx(3Y-\frac{12}4Y)/(X+Y)=0$. So for each $\epsilon>0$ there is a bound, independent of $k$, for the number of $i$ near $n_k$ with $\mathrm D_{2^i}\ge\epsilon$. The ratio $\mathrm d_{2^i}$ can lie in $[1+\epsilon,4-\epsilon]$ near $n_k$, and also near the crossover between $n_k$ and $n_{k+1}$, where $X$ and $Y$ are of the same order; the number of these $i$ is bounded in the same way. The bounds \eqref{eq:LU} hold for a suitable choice
of $u$, because $\lambda_0<\lambda^*$. Where $X\gg Y$ the measure $\mu_R$ is close to $\delta_0$, where $Y\gg X$ close to $\frac14dx$.
\end{proof}

\begin{example}[The tangent need not be unique]\label{ex:Y}
Let $B\ge2$ be an integer and $0<a<2$, let $G_m$ be the massive lattice Green function (Appendix~\ref{app:examples}), and
\[
g_0=\sum_{k\ge0}B^{-ka}G_{B^{-k}},\qquad g=g_0/g_0(0).
\]
Then $g$ satisfies (K1)--(K5), $cR^{2-a}\le\chi_R\le CR^{2-a}$ and $c\abs x^{-a}\le g(x)\le C\abs x^{-a}$ for $x\neq0$. For every integer $c\ge1$, along the scales $R_j=cB^j$, $\mu_{R_j}$ converges to
\begin{equation}\label{eq:FB}
\mu^{(c)}=N_c\,F_B(c\abs x)\,dx,\qquad F_B(r)=\sum_{t\in\Z}B^{-ta}K_0(B^{-t}r),\qquad F_B(Br)=B^{-a}F_B(r),
\end{equation}
where $K_0$ is the modified Bessel function and $N_c$ is the constant with $\mu^{(c)}([-1,1]^2)=1$. The masses $\mu^{(c)}([-2,2]^2)$ for $B=64$ are, correct to the digits shown,
\begin{center}\small
\begin{tabular}{lcccccc}
\toprule
$c$ & $1$ & $2$ & $4$ & $8$ & $16$ & $32$\\
\midrule
$a=\frac12$ & $2.618887$ & $2.713591$ & $2.954718$ & $3.034026$ & $2.927668$ & $2.745056$\\
$a=1$ & $1.853254$ & $1.606114$ & $1.791794$ & $2.239460$ & $2.412427$ & $2.221173$\\
\bottomrule
\end{tabular}
\end{center}
(digits truncated; computed in ball arithmetic with explicit bounds for the tails, radii below $10^{-12}$). For $c=64$ one is back at $c=1$; a pure power $\abs x^{-a}$ would give $2^{2-a}$, that is $2.828\dots$ and $2$, for every $c$. The table illustrates that the tangents differ; the proof does not use it. For all integers $B\ge2$ and $c,c'\ge1$ and all $0<a<2$ we have $\mu^{(c)}=\mu^{(c')}$ only if $c/c'$ is an integer power of $B$ (Appendix~\ref{app:examples}); for instance $\mu^{(1)}\ne\mu^{(8)}$ for $B=64$, and $\mu^{(1)}\ne\mu^{(3)}$ for $B=2$. That for $B=64$ the mass of the square $[-2,2]^2$ already distinguishes $\mu^{(1)}$ from $\mu^{(8)}$ is what the numbers add. Hence (K1)--(K5), even together with two-sided bounds with one exponent, where all tangents have content, do not imply that the
tangent is unique. This does not contradict Theorem~\ref{thm:axisD}: here $g(x)/A(\lfloor\abs x\rfloor)\to1$, but $A$ does not vary regularly. For $B=2$ the dependence on $c$ is very small; the example concerns the principle. The proof is in Appendix~\ref{app:examples}.
\end{example}

\subsection{Limits without an atom}\label{sec:noatom}
This subsection proves Theorem~\ref{thm:noatom} and Corollary~\ref{cor:noatom}. It does not use Theorem~\ref{thm:window}, and of its proof only the counting argument for part (a), in the proof of Theorem~\ref{thm:noatom}(c). The idea is to choose the scale well. Suppose that $x$ maximises $\log_2\chi_{2^y}-\gamma y$ up to a small error over all $y$ in a long interval around $x$, and let $R=2^x$. Then $\chi_{tR}\le(1+\epsilon)\,t^\gamma\chi_R$ for a long range of $t$ on both sides of $1$. For $t<1$ this says that little mass sits near the origin, and in the limit there is no atom; for $t>1$ it says that the mass grows more slowly than $t^2$, and the
profile is not constant. Such scales are the P\'olya peaks of growth theory. Lemmas~\ref{lem:chain} and~\ref{lem:peaks} concern peaks of monotone functions and are elementary; Proposition~\ref{prop:peaklimit} takes the limit at peaks; Proposition~\ref{prop:peakwindow} finds a peak in every window.

\paragraph{Peaks.} Let $\mathcal S$ be $[0,\infty)$ or $\{0,1,2,\dots\}$, and let $\ell:\mathcal S\to\R$ be non-decreasing; for us $\ell(x)=\log_2\chi_{\lfloor2^x\rfloor}$. Let $A\ge1$, $\epsilon>0$ and $\gamma\ge0$. We call $x\in\mathcal S$ an \emph{$(A,\epsilon)$-peak of order $\gamma$} if
\[
\ell(y)-\gamma y\le\ell(x)-\gamma x+\epsilon\qquad\text{for all }y\in\mathcal S\text{ with }\abs{y-x}\le A .
\]
In terms of $\chi$, with $r=2^x$: $\chi_{\lfloor tr\rfloor}\le2^\epsilon t^\gamma\chi_{\lfloor r\rfloor}$ for $2^{-A}\le t\le2^A$, $tr\ge1$. Given $A,\epsilon,\gamma$ put $\delta=\epsilon/A$ and $B=\epsilon+\gamma A$.

The first lemma says that where there is no peak of order $\gamma$, the function $\ell$ grows with a slope larger than $\gamma$ to the right of a point, or with a slope smaller than $\gamma$ up to that point.

\begin{lemma}[Intervals without a peak]\label{lem:chain}
Let $X\in\mathcal S$, $X\le E\le\infty$, and suppose that $I=\mathcal S\cap[X,E]$ contains no $(A,\epsilon)$-peak of order $\gamma$. Then for each $x\in I$ at least one of the following holds:
\begin{itemize}
\item[(R)] $\ell(y)-\ell(x)\ge(\gamma+\delta)(y-x)-B$ for all $y\in I$ with $y\ge x$;
\item[(L)] $\ell(x)-\ell(y)\le(\gamma-\delta)(x-y)+B$ for all $y\in I$ with $y\le x$.
\end{itemize}
\end{lemma}
\begin{proof}
Write $u(y)=\ell(y)-\gamma y$. Put $x_0=x$. As long as $x_j\in I$, choose $x_{j+1}\in\mathcal S$ with $\abs{x_{j+1}-x_j}\le A$ and $u(x_{j+1})>u(x_j)+\epsilon$. So $u(x_j)\ge u(x)+j\epsilon$. As $\ell$ is monotone, $u$ is bounded on bounded sets. So if the chain never leaves $I$, it has only finitely many points in each bounded set; then $E=\infty$ and $x_j\to\infty$. Hence either (1) some $x_j>E$, or $x_j\to\infty$; or (2) some $x_j<X$.

(1) Let $y\in I$, $y\ge x$, and let $j\ge1$ be the first index with $x_j>y$. Then $y-A<x_{j-1}\le y$ and $j-1\ge(x_{j-1}-x)/A\ge(y-x)/A-1$. Since $\ell(y)\ge\ell(x_{j-1})$,
\[
u(y)\ge u(x_{j-1})-\gamma A\ge u(x)+\delta(y-x)-\epsilon-\gamma A ,
\]
which is (R).

(2) Let $y\in I$, $y<x$ (the case $y=x$ is trivial), and let $j\ge1$ be the first index with $x_j\le y$. Then $y-A\le x_j\le y$, $j\ge(x-x_j)/A\ge(x-y)/A$, and $u(y)\ge u(x_j)-\gamma A\ge u(x)+\delta(x-y)-\gamma A$, which gives (L).
\end{proof}
\begin{remark}[On the chain]
The chain is a device of Edrei and Fuchs~\cite[pp.~318--324]{EF59}: they show first that a certain function has no peak of order $c$, in a range of fixed ratio on both sides, and then pass from point to point in the same way to obtain points of one-sided maximality. That the absence of peaks of an order implies a one-sided inequality at all large distances is used, without constants, in~\cite[p.~410]{DS72}.
\end{remark}

Let $\sigma_-\le\sigma_+$ be the lower and the upper limit of $\ell(x)/x$ as $x\to\infty$. The indices of Drasin and Shea~\cite[(7), (8)]{DS72}, who write $\rho_*$ and $\mu_*$ for our $\rho^*$ and $\rho_*$, are defined by joint limits, in which $x$ and $y-x$ tend to infinity:
\begin{align*}
\rho^*&=\sup\bigl\{p\in\R:\ \limsup\,[\ell(y)-\ell(x)-p(y-x)]=\infty\bigr\},\\
\rho_*&=\inf\bigl\{p\in\R:\ \liminf\,[\ell(y)-\ell(x)-p(y-x)]=-\infty\bigr\}.
\end{align*}
For a function $\varphi=2^{\ell(\log_2\cdot)}$ of her class they are the indices $\sigma_\varphi$ and $s_\varphi$ of Matuszewska~\cite[2.1, p.~273]{Mat64}. She defines them by iterated limits, $\sigma_\varphi=\lim_{h\to\infty}\frac1h\limsup_{x\to\infty}[\ell(x+h)-\ell(x)]$ and $s_\varphi$ with $\liminf$, and notes that these are an infimum and a supremum over $h>0$ (the Matuszewska indices of~\cite[Section~2.1.2, p.~68]{BGT87} are defined there, ``after Matuszewska (1964)'', the upper one by an upper bound and the lower one by a lower bound for $\varphi(\lambda x)/\varphi(x)$, and shown to be equal to these limits~\cite[Theorem~2.1.5, Corollary~2.1.6]{BGT87}). That the joint and the iterated limits give the same numbers is~\cite[Exercise~7, p.~124]{BGT87}, and is noted in~\cite[p.~410]{DS72} for the iterated limits of Silverman~\cite[(2.1), p.~651]{Sil71}; one sees it by adding up steps of a fixed length $h$.

\begin{lemma}[P\'olya peaks]\label{lem:peaks}
For every finite $\gamma\in[\rho_*,\rho^*]$ and all $A\ge1$, $\epsilon>0$, $X\ge0$ there is an $(A,\epsilon)$-peak of order $\gamma$ in $\mathcal S\cap[X,\infty)$. Moreover $[\sigma_-,\sigma_+]\subset[\rho_*,\rho^*]$. So there are such peaks for every finite $\gamma\in[\sigma_-,\sigma_+]$, also if $\sigma_-=\sigma_+=\gamma$. Hence for each such $\gamma$ there are $x_k\to\infty$, $x_k\ge k$, such that $x_k$ is a $(k,\frac1k)$-peak of order $\gamma$.
\end{lemma}
For $\mathcal S=[0,\infty)$ this is a special case of a theorem of Drasin and Shea~\cite[Theorem~1 and~(10)]{DS72}, applied to $g(t)=2^{\ell(\log_2t)}$, $t\ge1$ (see also~\cite[Lemma~5.1]{EZ26} and~\cite[p.~6]{BEH18}). They show that a positive function $g$, not necessarily monotone, with $g(x)>\delta g(t)(x/t)^K$ for $t_0\le t<x$, where $\delta>0$ and $K>-\infty$, has P\'olya peaks of the first and of the second kind of a finite order $p$ if and only if $p$ lies between two indices, which are the present $\rho_*$ and $\rho^*$. The lemma uses only the sufficiency, for non-decreasing $g$ and peaks of the first kind. The necessity is as short here as there~\cite[p.~408]{DS72}: if $x_k\to\infty$ are $(k,\frac1k)$-peaks of order $\gamma$ and $j_k=\min(k,\lfloor x_k/2\rfloor)$, then $\ell(x_k+k)-\ell(x_k)\le\gamma k+\frac1k$ and $\ell(x_k)-\ell(x_k-j_k)\ge\gamma j_k-\frac1k$, so that $\rho_*\le\gamma\le\rho^*$. For non-decreasing continuous functions the necessity had been proved by Silverman~\cite[Theorem~3, p.~651]{Sil71}, for both kinds, with bounds that Drasin and Shea identify with their indices (note added in proof, \cite[p.~410]{DS72}). Proposition~\ref{prop:orders} is the corresponding statement for tangents. Drasin and Shea~\cite[p.~403]{DS72} state that Edrei~\cite{Edr65} has shown that an increasing function has peaks of the first kind of every order between its lower order and its order. In~\cite{Edr65} we find this for the lower order: the existence theorem on p.~82, proved in Section~1, pp.~85--86, gives peaks whose exponent tends to the lower order, and we did not find the other orders there. The orders strictly between the lower order and the order are in his paper of 1964~\cite[Lemma~1, p.~6]{Edr64}, and peaks of the second kind of every finite order from the lower order to the order are in~\cite[Lemma~1, p.~208]{She66}. Edrei calls his lemma a complement of, and Shea uses in his proof~\cite[p.~211]{She66}, a lemma of P\'olya in the form for continuous functions of Edrei and Fuchs~\cite[Lemma~1, p.~237]{EF60}, who call it an analogue of a lemma stated and proved for sequences by P\'olya and refer for the latter to the problem book of P\'olya and Szeg\H{o}~\cite[First part, No.~109, p.~18]{PS25}. The solution printed there~\cite[p.~173]{PS25} names as its source~\cite[pp.~170--171]{Pol23}, where the lemma for two sequences is Theorem~III; P\'olya applies it to the exponent of convergence of a sequence~\cite[Theorem~IV, p.~172]{Pol23}. Edrei and Fuchs add that, as a referee remarked to them, their lemma is not new: it is essentially a lemma of S.~M.~Shah, for which they name two papers. It is~\cite[Lemma~II, p.~25]{Sha40}, where the comparison function is $x$, and~\cite[Lemma~3, p.~184]{Sha41}, where it is any positive continuous increasing function; both are for a function that is continuous apart from isolated jumps and non-increasing between them. Shah obtains the first as a corollary of the same lemma of P\'olya and writes that the proof of the second is similar to that of the first; a footnote~\cite[p.~179]{Sha41} corrects a hypothesis of the first. Drasin and Shea~\cite[pp.~403--404]{DS72} note that the peaks of the first kind whose order is the order of the function, if this is finite, can be deduced from a growth lemma of P\'olya. That two orders of peaks of one kind, of a continuous non-decreasing function, give all orders between them is~\cite[Theorem~2, p.~651]{Sil71}; Silverman remarks that this is implicit in a paper of Drasin on a Tauberian theorem. There~\cite[Theorem~2, p.~337]{Dra68} gives, in additive notation, sequences of upper and of lower peaks of every exponent between two indices (defined there through a shift~$a$) for a nonnegative function~$f$ on the line that satisfies regularity conditions and the Tauberian hypothesis of that paper, namely that the convolution of~$f$ with a suitable positive kernel is asymptotically a positive multiple of~$f$. The theorem states that the sequences exist and gives no location for their points beyond their tending to infinity. The theorem of Drasin and Shea on peaks of both kinds, for the orders between the two Matuszewska indices, is also~\cite[Theorem~2.5.2, p.~89]{BGT87}, with a proof that avoids the approximation by continuous functions used in~\cite{DS72}; the inclusion $[\sigma_-,\sigma_+]\subset[\rho_*,\rho^*]$ is~\cite[(10)]{DS72} and~\cite[Proposition~2.2.5, p.~74]{BGT87}. The case of the integers follows from that of $[0,\infty)$, applied to $\ell(\lfloor x\rfloor)$: if $x$ is an $(A+1,\epsilon)$-peak of this function, of order $\gamma\ge0$, then $\lfloor x\rfloor$ is an $(A,\epsilon)$-peak of $\ell$ on the integers. We include a proof for completeness; it uses Lemma~\ref{lem:chain}, which we need again for Proposition~\ref{prop:peakwindow}, and treats both cases at once.
\begin{proof}
As $\ell$ is non-decreasing, $\rho_*\ge0$, so $\gamma\ge0$. Suppose that $I=\mathcal S\cap[X,\infty)$ contains no peak.

\emph{Case 1: some $x_0\in I$ satisfies (R).} Then for all $x_0\le x\le y$
\begin{equation}\label{eq:peaks1}
\ell(y)-\ell(x)\ge(\gamma+\delta)(y-x)-2B .
\end{equation}
This is clear if $x$ satisfies (R). If $x$ satisfies (L), then $\ell(x)-\ell(x_0)\le(\gamma-\delta)(x-x_0)+B$, and by (R) at $x_0$
\[
\ell(y)-\ell(x)\ge(\gamma+\delta)(y-x_0)-B-(\gamma-\delta)(x-x_0)-B\ge(\gamma+\delta)(y-x)-2B .
\]
By \eqref{eq:peaks1} the lower limit in the definition of $\rho_*$ is $+\infty$ for every $p<\gamma+\delta$. So $\rho_*\ge\gamma+\delta$, a contradiction.

\emph{Case 2: every $x\in I$ satisfies (L).} Then $\ell(x)-\ell(y)\le(\gamma-\delta)(x-y)+B$ for $X\le y\le x$, the upper limit in the definition of $\rho^*$ is less than $\infty$ for $p=\gamma-\delta$ and for all larger $p$, and $\rho^*\le\gamma-\delta$, a contradiction.

\emph{The inclusion.} If $p<\rho_*$, there are $c$, $x_0$ and $h_0$ with $\ell(x_0+h)\ge\ell(x_0)+ph-c$ for $h\ge h_0$, so $\sigma_-\ge p$. In the same way $\sigma_+\le\rho^*$.
\end{proof}
If $\abs{\ell(x)-sx}\le c$ for all $x$, a chain as in the proof of Lemma~\ref{lem:chain} with $\gamma=s$ stops after at most $2c/\epsilon$ steps. So then every $x\ge2cA/\epsilon$ has an $(A,\epsilon)$-peak of order $s$ within distance $2cA/\epsilon$.

\paragraph{The limit at peaks.} For a tangent $\mu$ and $t>0$ write $M_\mu(t)=\mu([-t,t]^2)$, so that $M_\mu(1)=1$. We use $\kappa(\gamma)$ from \eqref{eq:kappa}, and $\mathrm d(\mu)$, $\mathrm D(\mu)$, $\alpha_c$ from Section~\ref{sec:window}.

\begin{proposition}[Tangents at peaks]\label{prop:peaklimit}
Let $g$ satisfy \textup{(K1)--(K4)}, let $0<\gamma<2$, and let $x_k\ge0$ be real $(A_k,\epsilon_k)$-peaks of $\ell(x)=\log_2\chi_{\lfloor2^x\rfloor}$ of orders $\gamma_k\to\gamma$, with $x_k\to\infty$, $A_k\to\infty$ and $\epsilon_k\to0$. Put $R_k=\lfloor2^{x_k}\rfloor$. Every subsequence of $\mu_{R_k}$ has a further one that converges, and every limit $\mu=c_0\delta_0+F(\abs x)dx$ has the following properties.
\begin{itemize}
\item[(a)] $M_\mu(t)\le t^\gamma$ for all $t>0$, with equality at $t=1$.
\item[(b)] $c_0=0$.
\item[(c)] $\mu$ is none of the measures $\alpha_c$, $0\le c\le1$; $\mathrm D(\mu)>0$; and $F$ is positive, strictly decreasing and completely monotone.
\item[(d)] $M_\mu$ is differentiable, and $M_\mu'(1)=8\int_0^1F(\sqrt{1+u^2})\,du=\gamma$. In particular $F(\sqrt2)<\gamma/8<F(1)$.
\item[(e)] $F(r)\le2^{-1-\gamma/2}\,r^{-(2-\gamma)}$ for all $r>0$. So $F(r)\to0$ as $r\to\infty$, and in Proposition~\ref{prop:kl} both constants vanish: $\G(p)=\int\frac{\xi(ds)}{\abs p^2+s}$ and $F(r)=\frac1{2\pi}\int\xi(ds)K_0(\sqrt s\,r)$, with $\xi\ne0$.
\item[(f)] The image $\mu'$ of $\mu/M_\mu(\frac12)$ under $x\mapsto2x$ is a tangent of $g$, along the scales $\lfloor R_k/2\rfloor$. It has no atom, and $\mathrm D(\mu')\ge\kappa(\gamma)$.
\end{itemize}
Such $x_k$, with $\gamma_k=\gamma$, exist for every $\gamma\in[\rho_*,\rho^*]\cap(0,2)$, in particular for every $\gamma\in[\sigma_-,\sigma_+]\cap(0,2)$. If instead $\gamma=0$, every limit is $\delta_0$; if $\gamma=2$, every limit is $\frac14dx$.
\end{proposition}
\begin{proof}
Compactness is Theorem~\ref{thm:main}(a), and existence is Lemma~\ref{lem:peaks}. Let $\mu_{R_k}\to\mu$ along a subsequence.

(a) Fix $t>0$. For large $k$ we have $2^{-A_k}\le t\le2^{A_k}$ and $t2^{x_k}\ge1$. As $\lfloor tR_k\rfloor\le\lfloor t2^{x_k}\rfloor$ and $\chi$ is non-decreasing,
\[
\mu_{R_k}([-t,t]^2)=\chi_{\lfloor tR_k\rfloor}/\chi_{R_k}\le2^{\epsilon_k}t^{\gamma_k}.
\]
The left side tends to $M_\mu(t)$, because the boundary of $[-t,t]^2$ is $\mu$-null: it does not contain $0$, and off $0$ the tangent has a density. This is the only interchange of limits, and $t$ is fixed in it.

(b) $c_0\le M_\mu(t)\le t^\gamma$ for every $t>0$. Let $t\to0$.

(c) $M_{\alpha_c}(t)=c+(1-c)t^2$. If $c>0$, (a) fails as $t\to0$. If $c=0$, $t^2\le t^\gamma$ fails for every $t>1$. (It holds for $t\le1$: the scales below $R_k$ alone do not exclude $\frac14dx$.) The rest is Lemma~\ref{lem:affine}(ii), (iii).

(d) By (b), integrating over the shells $\nrm x=r$, $M_\mu(t)=\int_0^t8r\int_0^1F(r\sqrt{1+u^2})\,du\,dr$. So $M_\mu$ is continuously differentiable on $(0,\infty)$, with $M_\mu'(1)$ as stated. The function $t^\gamma-M_\mu(t)$ is non-negative and vanishes at $t=1$, an interior minimum, so $M_\mu'(1)=\gamma$. As $F$ is strictly decreasing, $F(\sqrt2)<\gamma/8<F(1)$.

(e) $[-t,t]^2$ is contained in the disc $\abs x\le\sqrt2\,t$, where $F(\abs x)\ge F(\sqrt2\,t)$. So $4t^2F(\sqrt2\,t)\le M_\mu(t)\le t^\gamma$; put $r=\sqrt2\,t$. The rest is Proposition~\ref{prop:kl} with $c_0=F(\infty)=0$.

(f) Let $R_k'=\lfloor R_k/2\rfloor$. Then $\mu_{R_k'}$ is the image of $(\chi_{R_k}/\chi_{R_k'})\mu_{R_k}$ under multiplication by $R_k/R_k'\to2$, and $\chi_{R_k'}/\chi_{R_k}\to M_\mu(\frac12)>0$. So $\mu_{R'_k}\to\mu'$, which has no atom by (b). Let $d=\mathrm d(\mu')=1/M_\mu(\frac12)\ge2^\gamma$ and $d'=M_{\mu'}(4)/M_{\mu'}(2)=M_\mu(2)\le2^\gamma$. As $5-d'>0$,
\[
\mathrm D(\mu')=\tfrac14\bigl(d(5-d')-4\bigr)\ge\tfrac14\bigl(2^\gamma(5-2^\gamma)-4\bigr)=\kappa(\gamma).
\]

\emph{End points.} The proofs of (a) and, for $\gamma=2$, of (b) cover these cases. If $\gamma=0$, then $M_\mu(t)\le1$ for $t\ge1$, so $F=0$ on $[-t,t]^2\setminus[-1,1]^2$ and $\mu=\delta_0$. If $\gamma=2$, then $c_0=0$, and for $t\le1$, $M_\mu(t)=t^2\int_{[-1,1]^2}F(t\abs x)dx\ge t^2$ since $F$ is non-increasing. So equality holds, and $F(t\abs x)=F(\abs x)$ on $[-1,1]^2$. Hence $F$ is constant near $0$, and everywhere by analyticity.
\end{proof}
By (d), tangents that belong to different $\gamma$ are different measures; they may be rescalings of each other. From below we have in general nothing beyond $M_\mu(t)\ge t^2$ for $t\le1$ and $M_\mu(t)\ge1$ for $t\ge1$. The number $\gamma$ is attached to the choice of the scales. It is not a decay exponent of $g$.

The two indices say exactly which $\gamma$ occur, and when all tangents have content.
\begin{proposition}[The orders that occur]\label{prop:orders}
Let $g$ satisfy \textup{(K1)--(K4)}, and let $\rho_*,\rho^*$ be the indices of $\ell(x)=\log_2\chi_{\lfloor2^x\rfloor}$, $x\ge0$. Then $0\le\rho_*\le\rho^*\le2$.
\begin{itemize}
\item[(a)] Let $0\le\gamma\le2$. There is a tangent $\mu$ with $M_\mu(t)\le t^\gamma$ for all $t>0$ if and only if $\rho_*\le\gamma\le\rho^*$. In particular $\delta_0$ is a tangent if and only if $\rho_*=0$, and $\frac14dx$ is a tangent if and only if $\rho^*=2$.
\item[(b)] No tangent has an atom if and only if $\rho_*>0$.
\item[(c)] The following are equivalent: \textup{(1)} $\liminf_{R\to\infty}\mathrm D_R>0$; \textup{(2)} every tangent has a non-constant profile, that is, no $\alpha_c$ is a tangent; \textup{(3)} $\rho_*>0$ and $\rho^*<2$; \textup{(4)} there are $0<p\le p'<2$ and $C$ with $C^{-1}t^p\le\chi_{tR}/\chi_R\le Ct^{p'}$ for all integers $t,R\ge1$.
\end{itemize}
\end{proposition}
\begin{proof}
\emph{The indices.} For $x,h\ge0$ let $R=\lfloor2^x\rfloor$. Then $\lfloor2^h\rfloor R\le\lfloor2^{x+h}\rfloor\le2^h(R+1)\le\lceil2^{h+1}\rceil R$. By Lemma~\ref{lem:block}, $0\le\ell(x+h)-\ell(x)\le2h+C$, so $\rho_*\ge0$ and $\rho^*\le2$. By Lemma~\ref{lem:peaks}, $\rho_*\le\rho^*$.

\emph{From a tangent to the indices.} Let $\mu_{R_j}\to\mu$, $\gamma\ge0$ and $c>0$. We claim:
\begin{align*}
M_\mu(2^k)\le c\,2^{\gamma k}\ \ (k\ge1)&\ \Rightarrow\ \rho_*\le\gamma,&M_\mu(2^{-k})\ge c\,2^{-\gamma k}\ \ (k\ge1)&\ \Rightarrow\ \rho_*\le\gamma,\\
M_\mu(2^{-k})\le c\,2^{-\gamma k}\ \ (k\ge1)&\ \Rightarrow\ \rho^*\ge\gamma .
\end{align*}
For fixed $k$, $\chi_{2^kR_j}/\chi_{R_j}\to M_\mu(2^k)$ and $\chi_{\lfloor2^{-k}R_j\rfloor}/\chi_{R_j}\to M_\mu(2^{-k})$, as in the proof of Proposition~\ref{prop:peaklimit}(a). Choose $j=j(k)$ so large that $R_j\ge2^{2k}$ and that the assumed inequality holds for the quotient at $R_j$, with $2c$ or $\frac c2$ in place of $c$. Put $z_k=\log_2R_{j(k)}\ge2k$. In the first case take $x=z_k$, $y=z_k+k$, in the other two $x=z_k-k$, $y=z_k$. So $x\to\infty$ and $y-x=k\to\infty$. In the first two cases $\ell(y)-\ell(x)\le\gamma k+O(1)$, so $\ell(y)-\ell(x)-p(y-x)\to-\infty$ for every $p>\gamma$, and $\rho_*\le\gamma$. In the third $\ell(y)-\ell(x)\ge\gamma k-O(1)$, so $\ell(y)-\ell(x)-p(y-x)\to\infty$ for every $p<\gamma$, and $\rho^*\ge\gamma$.

(a) If $\rho_*\le\gamma\le\rho^*$, Lemma~\ref{lem:peaks} gives peaks $x_k$ of order $\gamma$, and every limit point of $\mu_{\lfloor2^{x_k}\rfloor}$, which exists by Theorem~\ref{thm:main}(a), has the bound by Proposition~\ref{prop:peaklimit}(a), whose proof covers $\gamma=0$ and $\gamma=2$. The converse is the first and the third implication, with $c=1$. The last paragraph of the proof of Proposition~\ref{prop:peaklimit} uses only the bound: a tangent with $M_\mu(t)\le1$ for all $t$ is $\delta_0$, and one with $M_\mu(t)\le t^2$ for all $t$ is $\frac14dx$. Conversely $M_{\delta_0}(t)=1$ and $M_{\frac14dx}(t)=t^2$.

(b) If $\rho_*=0$, then $\delta_0$ is a tangent by (a). If a tangent has an atom of mass $c_0>0$, then $M_\mu(2^{-k})\ge c_0$ for all $k$, and the second implication with $\gamma=0$ gives $\rho_*=0$.

(c) \emph{(1)$\Leftrightarrow$(2).} Let $\mathrm D_{R_j}$ tend to the lower limit and, along a subsequence, $\mu_{R_j}\to\mu$. Then the lower limit is $\mathrm D(\mu)\ge0$, and it is $0$ only if $\mu$ is some $\alpha_c$, by Lemma~\ref{lem:affine}(ii). If some $\alpha_c$ is a tangent, $\mathrm D_R$ tends to $\mathrm D(\alpha_c)=0$ along a sequence. \emph{(2)$\Leftrightarrow$(3).} If $\rho_*=0$ or $\rho^*=2$, then $\alpha_1=\delta_0$ or $\alpha_0=\frac14dx$ is a tangent, by (a). If $\alpha_c$ is a tangent, then $\rho_*=0$ by (b) if $c>0$, and $\rho^*=2$ by (a) if $c=0$. \emph{(3)$\Rightarrow$(4).} Let $0<p<\rho_*$ and $\rho^*<p'<2$. By the definition of the indices there are $x_0,h_0,C'$ with $ph-C'\le\ell(x+h)-\ell(x)\le p'h+C'$ for $x\ge x_0$, $h\ge h_0$. As $\ell$ is non-decreasing and $\ell(x+h)-\ell(x)\le2h+C$, this holds for all $x,h\ge0$ with a larger $C'$. Take $x=\log_2R$ and $h=\log_2t$. \emph{(4)$\Rightarrow$(3).} By the first inequalities of this proof, (4) gives $ph-C'\le\ell(x+h)-\ell(x)\le p'h+C'$ for all $x,h\ge0$, so $\rho_*\ge p$ and $\rho^*\le p'$.
\end{proof}
So the numbers $\gamma$ in Theorem~\ref{thm:noatom}(a) lie in $[\rho_*,\rho^*]$. What the proposition says about the indices alone is contained in the theory of the Matuszewska indices: that a bound on a tangent bounds the indices follows from~\cite[Theorem~2.1.5, Corollary~2.1.6]{BGT87}, as in the necessity part of the theorems on one-sided peaks~\cite[p.~92]{BGT87} and on P\'olya peaks~\cite[p.~408]{DS72}, and the equivalence of (3) and (4) is, up to small scales, contained in~\cite[Proposition~2.2.1 and Theorem~2.2.2, p.~72]{BGT87}. What is added here is the translation into statements about tangents. The condition (4) compares $\chi$ at two scales. It does not follow from \eqref{eq:LU}: for the kernels of Proposition~\ref{prop:lacunary} $\delta_0$ and $\frac14dx$ are both tangents, so $\rho_*=0$ and $\rho^*=2$.

The next proposition is the version for dyadic scales. Part (i) concerns the defect \eqref{eq:defect}. For $0<\gamma_1<s\le b<\gamma_2<2$ let
\begin{equation}\label{eq:lamgam}
\lambda(\gamma_1,\gamma_2)=\frac{(\gamma_2-s)(b-\gamma_1)}{(s-\gamma_1)(\gamma_2-b)}=\Bigl(1+\frac{b-s}{\gamma_2-b}\Bigr)\Bigl(1+\frac{b-s}{s-\gamma_1}\Bigr).
\end{equation}
It decreases to $\frac{2-s}{2-b}\cdot\frac bs=\lambda^*$ as $\gamma_1\downarrow0$ and $\gamma_2\uparrow2$.

\begin{proposition}[Dyadic scales]\label{prop:dyadic}
\begin{itemize}
\item[(i)] Let $\chi_{2^i}>0$ be non-decreasing in $i$, let $\sigma_-\le\sigma_+$ be the lower and the upper limit of $\frac1i\log_2\chi_{2^i}$, and let $\gamma\in[\sigma_-,\sigma_+]$, $\gamma\le2$. No other hypothesis is made. There are integers $i_k\ge k$ with
\[
\chi_{2^{i_k+j}}\le2^{1/k}\,2^{\gamma j}\,\chi_{2^{i_k}}\quad\text{for all integers }\abs j\le k,\qquad\text{and}\qquad\liminf_{k\to\infty}\mathrm D_{2^{i_k-1}}\ge\kappa(\gamma).
\]
If \textup{(K1)--(K4)} hold and $0<\gamma<2$, every tangent $\mu$ along the scales $2^{i_k}$ satisfies $M_\mu(2^j)\le2^{\gamma j}$ for all $j\in\Z$, hence $M_\mu(t)\le2^\gamma t^\gamma$ for all $t>0$; it has no atom and is none of the $\alpha_c$. Every tangent along the scales $2^{i_k-1}$ has no atom and satisfies $\mathrm D\ge\kappa(\gamma)$.
\item[(ii)] Let $g$ satisfy \textup{(K1)--(K4)} and \eqref{eq:LU}, let $\lambda>\lambda^*$, let $0<\gamma_1<s\le b<\gamma_2<2$ with $\lambda(\gamma_1,\gamma_2)<\lambda$, and let $n_j\to\infty$ be integers. For $j$ large there are integers $i_j$ with $n_j<i_j\le\lambda n_j$ such that every limit point $\mu$ of $\mu_{2^{i_j}}$ satisfies, with some $\gamma\in[\gamma_1,\gamma_2]$, $M_\mu(2^h)\le2^{\gamma h}$ for all $h\in\Z$, hence $M_\mu(t)\le2^\gamma t^\gamma$ for all $t>0$; it has no atom,
is none of the $\alpha_c$, and its $F$ is positive and strictly decreasing. Every limit point $\mu'$ of $\mu_{2^{i_j-1}}$ has no atom and satisfies $\mathrm D(\mu')\ge\min(\kappa(\gamma_1),\kappa(\gamma_2))>0$.
\end{itemize}
\end{proposition}
\begin{proof}[Proof of \textup{(i)}]
Apply Lemma~\ref{lem:peaks} to $\ell(i)=\log_2\chi_{2^i}$ on $\mathcal S=\{0,1,\dots\}$. With $d_i=\mathrm d_{2^i}$ we have $d_{i_k-1}\ge2^{\gamma-1/k}$ and $d_{i_k}\le2^{\gamma+1/k}$, and $\mathrm D_{2^{i-1}}=\frac14(d_{i-1}(5-d_i)-4)$ by \eqref{eq:identity}. For $k\ge4$, $d_{i_k}\le2^{2+1/4}<5$ because $\gamma\le2$. So both bounds may be inserted, and
\[
\mathrm D_{2^{i_k-1}}\ge\tfrac14\bigl(2^{\gamma-1/k}(5-2^{\gamma+1/k})-4\bigr)\to\kappa(\gamma).
\]

\emph{Tangents.} $M_\mu(2^j)\le2^{\gamma j}$ follows as in the proof of Proposition~\ref{prop:peaklimit}(a), and for $2^{j-1}<t\le2^j$ we get $M_\mu(t)\le2^{\gamma j}<2^\gamma t^\gamma$. Letting $j\to-\infty$ shows $c_0=0$. If $\mu=\alpha_c$, then $c+(1-c)4^j\le2^{\gamma j}$ for all $j$, which forces $c=0$ and then fails at $j=1$. The tangents along $2^{i_k}$ are the images of those along $2^{i_k-1}$ under $x\mapsto x/2$, normalised; so the latter have no atom either, and the bound for $\mathrm D$ passes to the limit.
\end{proof}
Without the condition $\gamma\le2$ the bound for $\mathrm D$ in (i) is false: if the increments of $\log_2\chi_{2^i}$ are $8$, then ten times $2.5$, and so on periodically, then $\sigma_\pm=3$, while $\kappa(3)=-7$ and $\mathrm D_{2^{i-1}}=\frac14(2^8(5-2^{2.5})-4)<-43$ at the peaks of order $3$ with $\epsilon<\frac12$ and $A\ge11$. For kernels the condition is automatic, since $0\le g\le1$ gives $\chi_R\le(2R+1)^2$.

\paragraph{A peak in every window.} The two power bounds \eqref{eq:LU} enter here.
\begin{proposition}[A peak in every window]\label{prop:peakwindow}
Let $\mathcal S$, $\ell$ be as above, $0<s\le b<2$, and suppose that $\ell(x)\ge sx-c_1$ and $\ell(x)\le bx+c_2$ for all $x\in\mathcal S$ with $x\ge x_0$. Let $0<\gamma_1<s\le b<\gamma_2<2$. For all $A\ge1$ and $\epsilon>0$ there is an explicit $N=N(A,\epsilon,\gamma_1,\gamma_2,s,b,c_1+c_2)$, given in \eqref{eq:peakN}, such that: if $x_0\le n<E$, $n,E\in\mathcal S$, and $\mathcal S\cap[n,E]$ contains no $(A,\epsilon)$-peak of any order in $[\gamma_1,\gamma_2]$, then
\[
E\le\lambda(\gamma_1,\gamma_2)\,n+N .
\]
Consequently, for every $\lambda>\lambda^*$ there are $0<\gamma_1<\gamma_2<2$, depending on $s,b,\lambda$ only, such that for all $A,\epsilon$ there is $n_0$ for which every window $[n,\lambda n]$, $n\ge n_0$, contains an $(A,\epsilon)$-peak of some order in $[\gamma_1,\gamma_2]$. If $s=b$, then $\lambda(\gamma_1,\gamma_2)=1$ and the gaps between such peaks are bounded by $N+2$.
\end{proposition}
The proof makes the following picture precise. In a window without peaks $\ell$ first grows with a slope below $\gamma_1$ and then with a slope above $\gamma_2$, and the change from one to the other takes a bounded time. The two power bounds limit the length of both parts. The statement on windows can also be obtained from the proofs of Drasin and Shea~\cite{DS72} and of Bingham, Goldie and Teugels~\cite[Lemma~2.5.3 and Theorem~2.5.2]{BGT87}, by the same count of slopes, with another $N$ of the same order in $A$ and $\epsilon$ (Section~\ref{sec:related}); the proof below is direct. For points of one-sided maximality a statement about every interval of a fixed ratio is printed, for the characteristics of a class of meromorphic functions~\cite[Theorem~5, p.~297]{EF59} (Section~\ref{sec:related}).
\begin{proof}
Let $\delta=\epsilon/A$, $B=\epsilon+2A$, $N_0=\lceil(\gamma_2-\gamma_1)/\delta\rceil$ and $m_k=\gamma_1+k(\gamma_2-\gamma_1)/N_0$ for $0\le k\le N_0$, a grid with spacing at most $\delta$. Let $W=\mathcal S\cap[n,E]$. By Lemma~\ref{lem:chain}, with this larger $B$, every $x\in W$ satisfies (R) or (L) at each order $m_k$; choose one of the two for each pair $(x,k)$ and call it the type of $x$ at $m_k$.

\emph{Step 1: two points.} Let $p$ be the supremum of the $x\in W$ of type (L) at $m_0$, or $p=n$ if there is none. Choose $p_1=n$, or $p_1$ of type (L) at $m_0$, with $p-1<p_1\le p$. Then
\begin{equation}\label{eq:pw1}
\ell(p_1)\le\ell(n)+\gamma_1(p_1-n)+B .
\end{equation}
Let $q$ be the infimum of the $x\in W$ of type (R) at $m_{N_0}$, or $q=E$ if there is none. Choose $q_1=E$, or $q_1$ of type (R) at $m_{N_0}$, with $q\le q_1<q+1$. Then
\begin{equation}\label{eq:pw2}
\ell(E)\ge\ell(q_1)+\gamma_2(E-q_1)-B .
\end{equation}

\emph{Step 2: $q_1\le p_1+Q$ with $Q=N_0(2B/\delta+1)+4$.} This is clear if $q\le p$. Let $q>p$. Each $x\in W$ with $p<x<q$ has type (R) at $m_0$ and type (L) at $m_{N_0}$. So there is $k=k(x)<N_0$ such that $x$ has type (R) at $m_k$ and type (L) at $m_{k+1}$. If $x<x'$ are two such points and $w=x'-x$, then
\[
(m_{k(x)}+\delta)w-B\le\ell(x')-\ell(x)\le(m_{k(x')+1}-\delta)w+B\le m_{k(x')}w+B ,
\]
so $m_{k(x')}-m_{k(x)}\ge\delta-2B/w$, which is positive if $w>2B/\delta$. As $k(\cdot)$ takes at most $N_0$ values, there are no $N_0+1$ such points with successive distances larger than $2B/\delta$. Since $\mathcal S$ contains points with successive distances in $(2B/\delta,2B/\delta+1]$, the first of them in $(p,p+1]$, we get $q-p\le N_0(2B/\delta+1)+2$.

\emph{Step 3: $\ell(E)\ge\ell(p_1)+\gamma_2(E-p_1)-B_2$ with $B_2=2Q+2B$.} If $q_1\ge p_1$, this follows from \eqref{eq:pw2}, $\ell(q_1)\ge\ell(p_1)$, Step~2 and $\gamma_2<2$. If $q_1<p_1$, then $q_1<E$ has type (R) at $m_{N_0}$, and $p_1>n$ has type (L) at $m_0$, so $\ell(p_1)-\ell(q_1)\le\gamma_1(p_1-q_1)+B$. Subtract this from \eqref{eq:pw2}:
\[
\ell(E)-\ell(p_1)\ge\gamma_2(E-p_1)+(\gamma_2-\gamma_1)(p_1-q_1)-2B .
\]

\emph{Step 4: use of the bounds.} Let $c=c_1+c_2$. Insert the lower bound at $p_1$ and the upper bound at $n$ and at $E$ in \eqref{eq:pw1} and in Step~3:
\[
(s-\gamma_1)p_1\le(b-\gamma_1)n+c+B,\qquad(\gamma_2-b)E\le(\gamma_2-s)p_1+c+B_2 .
\]
Eliminating $p_1$ gives
\begin{equation}\label{eq:peakN}
E\le\lambda(\gamma_1,\gamma_2)\,n+N,\qquad N=\frac1{\gamma_2-b}\Bigl[\frac{(\gamma_2-s)(c+B)}{s-\gamma_1}+c+B_2\Bigr].
\end{equation}

\emph{Windows.} Given $\lambda>\lambda^*$ choose $\gamma_1,\gamma_2$ with $\lambda(\gamma_1,\gamma_2)<\lambda$, and $n_0>\max\bigl(x_0,(N+1)/(\lambda-\lambda(\gamma_1,\gamma_2))\bigr)$. If $[n,\lambda n]$ contained no peak, the largest point $E$ of $\mathcal S$ in it would satisfy $E>\lambda n-1$, against \eqref{eq:peakN}.
\end{proof}
As $A\to\infty$ and $\epsilon\to0$, $N$ is of order $A^3/\epsilon^2$, and $n_0$ of order $(A^3/\epsilon^2)/(\lambda-\lambda(\gamma_1,\gamma_2))$. So the statement is effective, but the sizes, which are exponents of $2$, are not of practical use.

\begin{proof}[Proof of Theorem~\ref{thm:noatom}]
By \eqref{eq:LU} the function $\ell(x)=\log_2\chi_{\lfloor2^x\rfloor}$ satisfies the hypotheses of Proposition~\ref{prop:peakwindow} on $[0,\infty)$ and on $\{0,1,\dots\}$, with $x_0=0$; note that $\lfloor2^x\rfloor\ge2^{x-1}$. Let $\gamma_1,\gamma_2$ be as there. The proof uses only that $0<\gamma_1<s\le b<\gamma_2<2$ and $\lambda(\gamma_1,\gamma_2)<\lambda$, so any such pair will do.

(a) As $n_0$ depends on $A,\epsilon$ but $\gamma_1,\gamma_2$ do not, a diagonal choice gives, for large $j$, $(A_j,\epsilon_j)$-peaks $x_j\in[n_j,\lambda n_j]$ of orders $\gamma^{(j)}\in[\gamma_1,\gamma_2]$ with $A_j\to\infty$ and $\epsilon_j\to0$. If $\mu_{R_j}\to\mu$ along a subsequence, then $\gamma^{(j)}\to\gamma\in[\gamma_1,\gamma_2]$ along a further one. Apply Proposition~\ref{prop:peaklimit}.

(b) Let $n_0\ge M+1$. Use Proposition~\ref{prop:peakwindow} on $\mathcal S=\{0,1,\dots\}$ with $A=M+1$ and $\epsilon$ small, in particular $\epsilon\le1$ and $2^{\gamma_2+\epsilon}<5$, for the window $[n+1,\lambda n]$; a slightly smaller $\lambda>\lambda(\gamma_1,\gamma_2)$ absorbs the $1$. This gives a peak $i'$ of an order $\gamma\in[\gamma_1,\gamma_2]$. Let $i=i'-1$. As in the proof of Proposition~\ref{prop:dyadic}(i),
\[
\mathrm D_{2^i}\ge\tfrac14\bigl(2^{\gamma-\epsilon}(5-2^{\gamma+\epsilon})-4\bigr)\ge\eta'
\]
if $\epsilon$ is small enough, because $\kappa(\gamma)$ is a concave function of $2^\gamma$ and so is at least the smaller of its values at $\gamma_1$ and $\gamma_2$. Moreover $\chi_{2^{i-j}}\le2^\epsilon2^{-\gamma(j+1)}\chi_{2^{i'}}$ for $0\le j\le M$, and $\chi_{2^{i'}}\le100\,\chi_{2^i}$ by Lemma~\ref{lem:block}.

(c) This follows from (b) as in the proof of Theorem~\ref{thm:window}(a).

(d) Take the kernel and the $n_j$ of Proposition~\ref{prop:lacunary}(ii). First let $R_j=2^{i_j}$ with $n_j\le i_j\le\lambda n_j$. Then $\limsup_j\mathrm D_{R_j}\le0$, so every tangent $\mu$ along these scales has $\mathrm D(\mu)=0$, and is some $\alpha_c$ by Lemma~\ref{lem:affine}(ii). In general write $R_j=s_j2^{i_j}$ with an integer $i_j$ and $1\le s_j<2$; then $n_j\le i_j\le\lambda n_j$. Along a subsequence $s_j\to\bar s\in[1,2]$ and $\mu_{2^{i_j}}\to\alpha_c$. For $t>0$, $0<h<t\bar s$ and $j$ large, monotonicity of $\chi$ gives
\[
M_{\alpha_c}(t\bar s-h)-o(1)\le\frac{\chi_{\lfloor tR_j\rfloor}}{\chi_{2^{i_j}}}\le M_{\alpha_c}(t\bar s+h)+o(1).
\]
Let $h\to0$, and divide by the same relation for $t=1$: $\mu_{R_j}([-t,t]^2)\to M_{\alpha_c}(t\bar s)/M_{\alpha_c}(\bar s)=c'+(1-c')t^2$ with $c'=c/(c+(1-c)\bar s^2)$. So a tangent along the $R_j$ has these box masses, hence $\mathrm D=0$, and is some $\alpha_{c''}$ by Lemma~\ref{lem:affine}(ii).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dyadic}\textup{(ii)}]
As in the proof of Theorem~\ref{thm:noatom}(b), Proposition~\ref{prop:peakwindow} on $\{0,1,\dots\}$ for the windows $[n_j+1,\lambda n_j]$ gives $(A_j,\epsilon_j)$-peaks $i_j$ of orders $\gamma^{(j)}\in[\gamma_1,\gamma_2]$ with $A_j\to\infty$, $\epsilon_j\to0$. If $\mu_{2^{i_j}}\to\mu$ and $\gamma^{(j)}\to\gamma$ along a subsequence, then for fixed $h\in\Z$, $\mu_{2^{i_j}}([-2^h,2^h]^2)\le2^{\epsilon_j}2^{\gamma^{(j)}h}$ for $j$ large. The rest for $\mu$ is as in part (i); since $\mu$ is no $\alpha_c$, Lemma~\ref{lem:affine}(ii), (iii) gives the statement on $F$. For $\mu'$ pass to a further subsequence with $\mu_{2^{i_j}}\to\mu$. Then $\mu$ is the normalised image of $\mu'$ under $x\mapsto x/2$, so $\mu'$ has no atom, $\mathrm d(\mu')=1/M_\mu(\frac12)\ge2^\gamma$ and
$M_\mu(2)\le2^\gamma<4$. As in Proposition~\ref{prop:peaklimit}(f), $\mathrm D(\mu')\ge\kappa(\gamma)$, and $\kappa$ is concave in $2^\gamma$.
\end{proof}

\paragraph{Lattice points at peaks.} With the bond mirror, Proposition~\ref{prop:peaklimit} has consequences for the values of $g$.
\begin{proposition}\label{prop:peaklattice}
In Proposition~\ref{prop:peaklimit} let \textup{(K5)} hold as well, and let $r_k=2^{x_k}$.
\begin{itemize}
\item[(a)] If $\mu_{R_k}\to\mu$ along a subsequence, then along it $R_k^2g(x)/\chi_{R_k}-F(\abs x/R_k)\to0$, uniformly on $\{\zeta\le\nrm x/R_k\le1/\zeta\}$, for each $\zeta\in(0,1)$. So along the whole sequence the upper limit of the supremum of $R_k^2g(x)/\chi_{R_k}-2^{-1-\gamma/2}(\abs x/R_k)^{-(2-\gamma)}$ over this set is at most $0$.
\item[(b)] Along the whole sequence $R_k$, $g(y_k)/g(z_k)\to1$ whenever $y_k,z_k\in\Z^2$ and $\abs{y_k}/R_k$ and $\abs{z_k}/R_k$ tend to the same $r\in(0,\infty)$.
\item[(c)] $\liminf_kR_k^2\,g(R_ke_1)/\chi_{R_k}\ge\gamma/8$.
\item[(d)] There is $C=C(g)$ such that for $k$ large and all $x$ with $\nrm x\ge1$ and $2^{-A_k}r_k\le\nrm x\le2^{A_k}r_k$, $g(x)\le\frac C\gamma\bigl(R_k/\nrm x\bigr)^{2-\gamma_k}g(R_ke_1)$.
\item[(e)] For each fixed $\zeta>0$, $\sum_{\nrm x\le\zeta R_k}g(x)\le(1+o(1))\,\zeta^\gamma\chi_{R_k}$. This does not need \textup{(K5)}.
\end{itemize}
\end{proposition}
\begin{proof}
(a) is \eqref{eq:unif} with Proposition~\ref{prop:peaklimit}(e); for the second part pass to subsequences. (b) No limit is $\delta_0$, so $\liminf_k\chi_{2R_k}/\chi_{R_k}>1$ by Theorem~\ref{thm:main}(a), (d). After passing to a subsequence $y_k/R_k\to x$ and $z_k/R_k\to Ox$ with $O\in O(2)$; use Theorem~\ref{thm:points}(c). (c) By Proposition~\ref{prop:peaklimit}(d), $F(1)>\gamma/8$ for every limit; use (a).
(d) By Theorem~\ref{thm:points}(a), $g(x)\le C\chi_{\nrm x}/\nrm x^2$ for $\nrm x\ge1$, and $\chi_{\nrm x}\le2^{\epsilon_k}(\nrm x/r_k)^{\gamma_k}\chi_{R_k}$ at a peak. Since $r_k/R_k\to1$, $g(x)\le C'(\nrm x/R_k)^{\gamma_k-2}\chi_{R_k}/R_k^2$, and $\chi_{R_k}/R_k^2\le\frac9\gamma g(R_ke_1)$ for $k$ large by (c). (e) is contained in the proof of Proposition~\ref{prop:peaklimit}(a).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:noatom}]
(K1)--(K5) hold by Theorem~\ref{thm:models}. Lemma~\ref{lem:shell} gives $\chi_R\ge1+R$, so $\sigma_-\ge1$, and Lemma~\ref{lem:MS} gives the upper bound in \eqref{eq:LU} with $b=2-a_K$, as in the proof of Corollary~\ref{cor:profile}, so $\sigma_+\le2-a_K$. (a) is Lemma~\ref{lem:peaks} with Proposition~\ref{prop:peaklimit}; $t^\gamma\le t$ for $t\le1$ and $t^\gamma\le t^{2-a_K}$ for $t\ge1$.
(b) is Theorem~\ref{thm:noatom}(a), with the remark at the beginning of its proof, for $s=1$ and $b=2-a_K>1$: here $\lambda^*=2/a_K-1$, and $\lambda(\gamma_1,\gamma_2)>\lambda^*$ decreases to $\lambda^*$ as $\gamma_1\downarrow0$, $\gamma_2\uparrow2$. The bounds follow since $t^\gamma$ lies between $t^{\gamma_1}$ and $t^{\gamma_2}$, $2^{-1-\gamma/2}r^{-(2-\gamma)}=\frac14(r/\sqrt2)^{\gamma-2}$, and $\kappa$ is concave in $2^\gamma$. (c) is Proposition~\ref{prop:peaklattice}(b), (c), for the scales of (b) applied along subsequences.
(d) If $K<\beta_c$ the free two-point function decays exponentially~\cite[Theorem~1]{vEL}, and the only tangent is $\delta_0$. If $K\ge\beta_c$ use (a).
\end{proof}

\paragraph{What the window statement gives in numbers.} Among the pairs with a given value $\lambda(\gamma_1,\gamma_2)$, the balanced one, with $2^{\gamma_1}+2^{\gamma_2}=5$ and so $\kappa(\gamma_1)=\kappa(\gamma_2)$, gives the best lower bound for $\mathrm D(\mu')$ in Corollary~\ref{cor:noatom}(b). With $\eta$ for this common value, $\lambda(\gamma_1,\gamma_2)$ is the $\lambda(\eta)$ of Proposition~\ref{prop:sharp}. For the XY model at $K=5$ one has $\lambda^*=319$. The value $638=2\lambda^*$ belongs in this way to $\gamma_1=0.01239\dots$, $\gamma_2=2-0.00311\dots$, and for $\lambda=638$ every number up to $0.00645$ is reached as a lower bound for $\mathrm D(\mu')$ by an admissible pair; for
$\lambda=3190=10\lambda^*$ the numbers are $\gamma_1=0.02226\dots$, $\gamma_2=2-0.00562\dots$ and $0.0116$. At the other extreme, $\gamma_1$ can be taken as close as one likes to $0.6673\dots$ for $\lambda=638$, and to $0.9475\dots$ for $\lambda=3190$, but only with $\gamma_2$ close to $2$, where the bound for $\mathrm D(\mu')$ tends to $0$. So at $K=5$ and $\lambda=638$ the limits have no atom, but near the balanced pair the bound on the mass near the origin is only $\mu([-t,t]^2)\le t^{0.0123}$ for $t\le1$, with $\mathrm D(\mu')\ge0.0064$,
where the largest value of $\kappa$ is $\frac9{16}$. ``No atom'' is exact; ``not constant'' is quantitatively weak.

\paragraph{A non-constant profile does not exclude an atom.} Lemma~\ref{lem:affine}(iii) gives $c_0<1$ along scales with $\mathrm D_{2^i}\ge\eta$. This cannot be improved to $c_0=0$ for all such scales.

\begin{example}[An atom beside a non-constant profile]\label{ex:atom}
Let $0<s<b<2$. There are a kernel $g$ with \textup{(K1)--(K5)} and \eqref{eq:LU}, a number $\eta>0$ and $i_k\to\infty$ with $\mathrm D_{2^{i_k}}\ge\eta$ such that
\[
\mu_{2^{i_k}}\longrightarrow\frac1{1+\varkappa}\Bigl(\delta_0+\frac1{2\pi}K_0(\abs x)\,dx\Bigr),\qquad\varkappa=\frac1{2\pi}\int_{[-1,1]^2}K_0(\abs x)\,dx=0.44676\dots
\]
The atom has mass $1/(1+\varkappa)=0.6911\dots$, and $\mathrm D$ of the limit is $0.1873\dots$. The proof is in Appendix~\ref{app:examples}. By Theorem~\ref{thm:noatom} the same kernel has, in every window $[n,\lambda n]$ with $\lambda>\lambda^*$ and $n$ large, other scales, and along these no limit has an atom.
\end{example}
\space%
\subsection{What is known at other couplings}\label{sec:known}
We collect the cases in which printed results supply the input of Proposition~\ref{prop:content}, for $l=1$.
\begin{itemize}
\item \emph{XY and clock models, cosine weight, $K\ge\beta_c$.} Van Engelenburg and Lis~\cite[Theorem~1]{vEL}: there is $\beta_c\in(0,\infty)$ such that the XY two-point function decays exponentially for $K<\beta_c$ and satisfies $g(x)\ge1/(8\abs x)$, $x\ne0$, for $K\ge\beta_c$. By Lemma~\ref{lem:shell}, $\chi_R\ge1+R$, and part (c) holds with $\delta=1$ for every $K\ge\beta_c$, for the XY model and every $q\ge2$, in both states. No numerical value of
$\beta_c$ is involved. For the XY model Corollaries~\ref{cor:profile} and~\ref{cor:noatom} say more, along fewer scales.
\item \emph{Villain weight.} For large $K$, \cite[Theorem~C]{FS81} gives a lower bound of order $\abs x^{-1/(2\pi K')}$ with $K'>1/(4\pi)$, that is, with an exponent below $2$. So part (c) applies to the XY model, and to the clock models by comparison, as in the proof of Proposition~\ref{prop:ginibre}. For the XY model at low temperature, \eqref{eq:PW} gives one exponent and content at every scale,
and it is itself a stronger statement than Theorem~\ref{thm:main}.
\item \emph{Critical Ising model} ($q=2$). $g(x)\sim C\abs x^{-1/4}$~\cite{Pin12,CHI}: part (b) with $a=\frac14$, where rotation invariance is known.
\end{itemize}

\paragraph{Upper bounds.} For the XY model in the limit of periodic boxes, and for $K$ large depending on $\varepsilon$, McBryan and Spencer~\cite[Theorem~1]{MS77} prove that $g(x)\le C\abs x^{-(1-\varepsilon)/(2\pi K)}$; \cite[(1.31)]{FS81} quotes the bound for every $K$ and $\varepsilon>0$. For the clock models, \cite[Theorem~E]{FS81} prints a power-law upper bound only for harmonics $l$ with $\min(l/q,1-l/q)$ bounded below and $q$ large. For $l=1$, the cosine weight and general
$q$ we know of no printed power-law upper bound. For the Villain weight, $l=1$ and the free state, a bound $g(x)\le C\abs x^{-a}$ with $a=\frac1{2\pi K}\bigl(1+O(e^{-cq^2/K})\bigr)^{-1}$, for $K_0<K\le q^2/\beta_0$ with unspecified constants $K_0,\beta_0$ (hence only for $q$ large enough, with no explicit threshold), is a direct consequence of printed results: the comparison inequality of Elitzur, Pearson and Shigemitsu~\cite[(2.21) and Appendix]{EPS79} with the integer-valued Gaussian field,
an inequality of Ginibre's type~\cite{Gin70} between the free state and the torus, and the asymptotics of the fractional-charge correlation of that field due to Park~\cite[Theorem~1.1, Corollary~1.3]{Par22}. Here $C$ depends on $q$ and $K$. The deduction is ours, and we have not found its result stated in what we read (Table~\ref{tab:dep} gives its status, Appendix~\ref{sec:searches} the search). It does not apply as it stands to the cosine weight, and we do not use it.

For the cosine weight, $q\ge17$ and every $0<K\le\Kst(q)$, the proof of Corollary~\ref{cor:content}(c) gives $g(x)\to0$ in both states, without a rate; it uses $K\ge b_1$ nowhere. With the first item above, the two facts of that corollary hold for $q\ge17$ at every $K\in[\beta_c,\Kst(q)]$. In no case with a cosine weight, $K>\beta_c$ and $g(x)\to0$ do we know of two-sided bounds with one exponent. This is why Corollaries~\ref{cor:content}, \ref{cor:profile} and~\ref{cor:noatom} speak of selected scales. For the clock models with $l=1$ and the cosine weight we state Theorems~\ref{thm:window} and~\ref{thm:noatom} only conditionally, for want of a printed upper bound (Remarks~\ref{rem:clock} and~\ref{rem:clockatom}). For the Villain clock models in the free state, with $K$ and $q^2/K$ large, the bound described above and the lower bound of the second item have the form \eqref{eq:LU}, and Theorem~\ref{thm:window} would then apply; we have not written this out and do not claim it as a result.

\paragraph{The $0$-boundary state of a clock model with $m_1>0$.} There $g\to m_1^2$ and every tangent of $g$ is $\frac14dx$. The kernel $g^T$ is the one to consider, and Theorem~\ref{thm:main} applies to it for $l\equiv\pm1$ modulo $q$. We do not discuss when the conclusion has content for it.
\space%
\section{Summary and open questions}\label{sec:open}

\paragraph{Summary.} The two-point function of a planar lattice model is expected to be rotation invariant at large distance. Results of this kind were available where the model is solvable, where it can be reached perturbatively by the renormalisation group, and, in a preprint, for the logarithmic covariance of a height function (Section~\ref{sec:related}). We have shown two things for every
non-negative positive definite function on $\Z^2$ with the symmetries of the square that is reflection positive in the coordinate and in the diagonal lines through sites. First, every subsequential scaling limit is rotation invariant and has a completely monotone radial profile (Theorem~\ref{thm:main}); with the bond mirror the statement passes to lattice points (Theorem~\ref{thm:points}). The
strategy is that of Qiu's proof for $\Z^3$, and the addition is an average over the logarithm of the frequency, which takes the place of the third frequency. Second, asymptotics of power type on one lattice axis, with exponent less than $4$, hold in all directions (Theorem~\ref{thm:axis}); with the bond mirror, bounds of power type on the ratios of the axis values are enough for the comparison with the axis (Theorem~\ref{thm:axisD}). For this second statement non-negativity is not needed (Theorem~\ref{thm:axis-signed}); it holds for every exponent below $8$, and there a lower bound of power type on the ratios is enough (Theorem~\ref{thm:axis-ext}), and it is false for every exponent $a\ge8$ (Proposition~\ref{prop:axis-eight}, Corollary~\ref{cor:axis-above}).

The hypotheses hold for the XY and clock models at every coupling in two natural states (Theorem~\ref{thm:models}). What the theorems then say about these models depends on further input. Theorem~\ref{thm:axis} needs the asymptotics on the axis, which are known for the critical Ising model and, if a recent preprint is correct, for the critical XY model (Corollary~\ref{cor:axis}). Theorem~\ref{thm:main} is
void where the limit is $\delta_0$ and trivial where the profile is constant. For the XY model with the cosine weight, $l=1$, both states and every $K$ at or above the critical coupling $\beta_c$, there are scales in every window $[R,R^\lambda]$, for a fixed $\lambda$ and $R$ large, along which all limits have a strictly decreasing profile, so that the theorem has content (Corollary~\ref{cor:profile}); and in the same windows there are scales, in general different ones, along which moreover no limit has an atom at the origin (Corollary~\ref{cor:noatom}). For all clock models at $K\ge\beta_c$ we exclude the limit $\delta_0$ along a set of
scales of positive lower density (Corollary~\ref{cor:content}, Section~\ref{sec:known}); for $q\ge17$ and $\beta_c\le K\le\Kst(q)$ there is also no order, $g(x)\to0$, but in these cases we do not exclude a constant profile.

Rotation invariance is one part of the expected description of a massless phase. We have \emph{not} shown, for any of these models in a massless phase: that the limits have content at every scale, or on a set of scales of positive density; that the limit is unique; a power law; that no limit has an atom. Proposition~\ref{prop:lacunary} and Example~\ref{ex:Y} show that the first two do not follow from (K1)--(K5) and power bounds: density does not follow from bounds with two
different exponents, and uniqueness does not even follow from bounds with one. In increasing order of difficulty as it appears to us, what is still needed for the two-point function is: content at every scale (question~1 below); regularity on the axis (question~2), which by Theorem~\ref{thm:axis-ext}(a) gives pointwise isotropy; uniqueness of the tangent (question~3), which by Proposition~\ref{prop:power} would make it a power of the distance if it is not $\delta_0$; and the exponent as a
function of the coupling. A natural continuation is to correlations of higher order (question~5).

\paragraph{Open questions.}
\begin{enumerate}
\item \emph{Every scale.} For the XY model at $K\ge\beta_c$, or a clock model in its massless phase, is $\liminf_{R\to\infty}\chi_{2R}/\chi_R>1$? By Theorem~\ref{thm:main}(d) this is equivalent to the absence of the tangent $\delta_0$, and by Theorem~\ref{thm:points}(d) it would give $g(k)/g(l)\to1$ as $\abs k\to\infty$, $\abs k/\abs l\to1$, without restriction on the scales. It is also equivalent to the statement that \emph{no} tangent has an atom: if a tangent has one, its normalised rescalings to smaller and smaller scales are tangents that converge to $\delta_0$, and a diagonal choice of scales gives the tangent $\delta_0$. Theorem~\ref{thm:noatom} gives some tangents without atom, not this. Is $\liminf_{R\to\infty}\mathrm D_R>0$, that is, do all limits have content? By Proposition~\ref{prop:orders}(c) this is equivalent to $C^{-1}t^p\le\chi_{tR}/\chi_R\le Ct^{p'}$ for all integers $t,R\ge1$, with some $C$ and $0<p\le p'<2$. Two-sided bounds with one
exponent would suffice for both and are not necessary; by Proposition~\ref{prop:lacunary} bounds with two exponents do not suffice.
\item \emph{Regularity on the axis.} Does the left half of \eqref{eq:doubling} hold with some $a_2<8$ for the XY model at $K\ge\beta_c$, or for a clock model with $q\ge5$ in its massless phase? It would give $g(x)/g(\lfloor\abs x\rfloor e_1)\to1$ uniformly in the direction (Corollary~\ref{cor:axis}(c)). By Remark~\ref{rem:ext-onestep} it is equivalent to $\liminf_{n\to\infty}g(Lne_1)/g(ne_1)>L^{-8}$ for one integer $L\ge2$. The right half with $a_1=0$ is Lemma~\ref{lem:axis-dom}.
\item \emph{Uniqueness.} Is the tangent unique for these models? If it is, and is not $\delta_0$, then it is $C\abs x^{-a}dx$ with some $a\in[0,2)$ (Proposition~\ref{prop:power}). What is $a$? The proof of Theorem~\ref{thm:main} works with one tangent at a time and does not answer either question, and Example~\ref{ex:Y} shows that properties of the model beyond (K1)--(K5) must enter.
\item \emph{Rate.} Theorems~\ref{thm:main}, \ref{thm:axis} and~\ref{thm:axisD} are proved by compactness and give no rate.
\item \emph{Higher correlations.} For fields on $\R^3$ see~\cite{Qiu26b}. The case of interest here, a planar field with a power-law two-point function, needs moment bounds that are not discussed in this paper.
\item \emph{Clock models.} For $l=1$ and the cosine weight, for which $q\ge5$ and $K\ge\beta_c$ is there a bound $g(x)\le C\nrm x^{-a}$ with $a>0$? By Remarks~\ref{rem:clock} and~\ref{rem:clockatom} it gives a non-constant profile, and limits without an atom, along scales found in every window $[R,R^\lambda]$ with $R$ large, for a fixed $\lambda$. We know of no printed bound of this kind; for the Villain weight and large $q$ see Section~\ref{sec:known}.
\item \emph{Hypotheses of Theorem~\ref{thm:axis}.} The range $4\le a<8$ is covered by Theorem~\ref{thm:axis-ext}, and for every $a\ge8$ the statement is false (Section~\ref{sec:axis-range}); what are the possible leading terms for $a\ge8$? Section~\ref{sec:axis-nec} says for each hypothesis whether it can be omitted; left open there: whether (K2) can be omitted in Theorem~\ref{thm:axis-ext}(a) for $a_2=0$. Whether the condition $a_2-a_1<2$ of Theorem~\ref{thm:axisD} is needed, a question of earlier versions of this paper, is answered by Theorem~\ref{thm:axis-ext}(a): it is not. See also Section~\ref{sec:axis-hyp}.
\item \emph{Other Gibbs states.} Does (K4) hold for the two-point function of every translation-invariant Gibbs state of the clock model?
\item \emph{Positivity of $g^T$.} Is $g\ge m_l^2$ in the $0$-boundary state of a clock model with $m_l>0$ in the cases left open by Proposition~\ref{prop:second}: $q\ge5$ odd and $l\not\equiv0,\pm1$, or $q\ge8$ even and $l\not\equiv0,\pm1,\pm2,q/2$ modulo $q$? The smallest are $q=5$, $l=2$ and $q=8$, $l=3$.
\item \emph{Other lattices and interactions.} The proof uses two families of mirrors that are not equivalent under the symmetry group, and a gap between harmonics that exceeds the growth exponent. We have not examined other planar lattices; for height functions on the triangular lattice see~\cite[Section~4.3]{OAI-Lip}. Longer-range couplings change the picture, since a bond may jump over a site mirror.
\end{enumerate}
\space%
\section*{Acknowledgements}
\paragraph{Use of AI systems.} The proofs, the verification described in Appendix~\ref{sec:howchecked} (apart from one check and two referee reports by models of another family, mentioned below) and the text of this paper were produced by AI systems, Anthropic's Claude models (Claude Fable~5.2 as the directing agent, with Claude Opus, Sonnet and Haiku sub-agents), working under the direction of the author, who set the goal, the strategy and the scope and takes responsibility for this work. The refereeing was done by AI systems of the same model family, on the documents from which this paper was written and, of the paper itself, on the parts named in Appendix~\ref{sec:howchecked}; in addition, a model of another family checked the source text of Section~\ref{sec:axis-ext} (not the wording of this paper), and one refereed two earlier versions of the paper adversarially and proposed arguments that were entered after checks by the first family, as described there; the author has not independently verified every step of the proof.
Appendix~\ref{sec:howchecked} describes in detail how the work was produced and checked, and what was not done.

\paragraph{Support.} The author was supported by the U.S. Department of Energy, Office of Science, under the Funding Opportunity Announcement Scientific Discovery through Advanced Computing: High Energy Physics, LAB 22-2580, and by the National Science Foundation under Grant No.~2139536 (Characteristic Science Applications for the Leadership Class Computing Facility). Any opinions, findings and conclusions or recommendations
expressed in this material are those of the author(s) and do not necessarily reflect the views of the National Science Foundation. Test computations were run on Big Red 200 at Indiana University. This research was supported in part by Lilly Endowment, Inc., through its support for the Indiana University Pervasive Technology Institute. Access to the OpenAI Codex tool used for the independent check described in Appendix~\ref{sec:howchecked} was provided by Indiana University through its ChatGPT Edu licence.

The usage credits for the Anthropic Claude models that served as the main agents of this work were supplied by the author.
\space%

\space%
\appendix
\section{How this work was produced and checked}\label{sec:howchecked}
All refereeing described in this paper as done for it, or for~\cite{Hos26}, was done by AI systems. The words ``AI referee'' and ``AI-refereed'' mean this, and not peer review by a journal.

\subsection{Production}
The author initiated and directed the work and set its goal, strategy and scope. Within these, AI systems (Anthropic's Claude models: Claude Fable~5.2 as the directing agent, with Claude Opus, Sonnet and Haiku sub-agents; several instances with separate contexts) read the literature, found and wrote the proofs, wrote and ran the tests, AI-refereed the arguments and drafted this text. The starting point was the reading of~\cite{Qiu26a}: the observation that the spectator frequency enters his Theorem~4.3 only through uniform
bounds, and that a Gaussian average in $\log\abs p$ can replace them, was made by one instance while reading problem~(6) and was turned into a proof by another. Theorem~\ref{thm:axis} was first sketched, for $a<2$, by the instance that wrote the first version of this paper, along the lines of Section~\ref{sec:axis-second}; another instance, asked to refute it first, completed the sketch and found the proof
of Theorem~\ref{thm:axisD}. That scaling limits with content exist for the XY model was noticed by the AI referee of an earlier version, together with the idea of Example~\ref{ex:Y}; a further instance found Theorem~\ref{thm:window} and Proposition~\ref{prop:lacunary}. The connection with P\'olya peaks, which led to Remark~\ref{rem:elementary}, was noticed by the instance that searched the literature for Theorem~\ref{thm:window}. It also stated, without proof, that limits at such peaks have no atom; another instance proved this and found that there are peaks in every window, which is Theorem~\ref{thm:noatom}. That the symbol in the proof of Theorem~\ref{thm:axisD} is positive also without $g\ge0$ was noticed by an AI referee who read later edits of the source of Section~\ref{sec:axis}; another instance wrote this out as Theorem~\ref{thm:axis-signed}, and, when it re-examined the expectation, stated in earlier versions, that the theorem holds for every exponent, found the counterexample of Proposition~\ref{prop:axis-eight}. The proof of Theorem~\ref{thm:axis-ext}, for the exponents between, was found by a further instance. The author has not independently verified every step of the proof; the checks that stand behind it are those described in this appendix. The author takes responsibility for this work and for its presentation.

\subsection{Checking}
\emph{The kernel theorems} (Section~\ref{sec:proof} and Appendix~\ref{app:kl}). A first version was read by two AI referees, one for the lattice and Fourier part and one for the remainder. Each received a copy with one deliberately planted error (a wrong power of $r$ in Lemma~\ref{lem:pointwise}; harmonics $2\Z$ in place of $4\Z$ in Proposition~\ref{prop:rigidity}); both were found. They also found repairable defects in the proofs
of Proposition~\ref{prop:fourier} (the partition of unity and the range of the difference estimates) and gaps in the complements, now Theorem~\ref{thm:points} and Proposition~\ref{prop:kl}. A different instance made the repairs. A second AI referee was then asked to break the repaired text, read all of it, and found no error, only points of notation. It also tested the statements on $25$ explicit kernels.

\emph{The model part} (Sections~\ref{sec:models}, \ref{sec:content}). A first AI referee, again with a planted error that was found, was followed by a second one who asked for five repairs. These were made, by a different instance, but have not been re-read by a further AI referee. Lemma~\ref{lem:monomial} and Proposition~\ref{prop:second} were proposed by the second AI referee and written out by another instance; one further AI referee, without a planted error, read that proof line by line and found it correct.

\emph{From the axis to the plane} (Section~\ref{sec:axis}). The source text was read by a first AI referee, on a copy with one planted error (the end point $a=2$ included in Proposition~\ref{prop:axis-second}), which was found; the proof of Theorem~\ref{thm:axisD} was found correct step by step. A second AI referee was asked to break the statements and searched for counterexamples; it did
not find any, found no error in the proof, and proposed the test of Section~\ref{sec:axis-num}. Five repairs of the text (missing explanations, an equality that should be an inequality) and corrections of wording, chiefly the states named in Corollary~\ref{cor:axis}, were entered by another instance; they were read, in the wording of this paper, by the further AI referee of this section named below.

\emph{Without the sign condition, and the exponent $8$} (Sections~\ref{sec:axis-signed}, \ref{sec:axis-range}). These two subsections were added late, before Section~\ref{sec:axis-ext}. The source text of the first was read line by line by one AI referee, on a copy with one planted false line (a wrong denominator in the inequality that gives Lemma~\ref{lem:signed-symbol}(v)), which was found; it found all steps correct, and no use of $g\ge0$ that the source had overlooked in a step on which Theorem~\ref{thm:axis-signed} rests. The source text of the second was read by one AI referee who was asked to
break the statement, without a planted error. It did not break it. It checked the algebra symbolically, computed $g_8$ independently to about $60$ digits, and found the forms (K3)--(K5) positive on $17$ sets of sites, while controls failed as they should, and the asymptotic constants confirmed in ten directions. On larger boxes the forms in (K4) for $e_1$ and in (K5) are exactly degenerate, so that the sign of the smallest eigenvalue cannot be tested numerically there. No certified arithmetic was used. So each of the two source texts has had one round of
AI refereeing. Some steps of the first were later read a second time, as described below for Section~\ref{sec:axis-ext}. The transcription of both into this paper was made by another instance and then read line by line by one further AI referee of the same model family, who also compared it with the sources; no error was found in it. A false word had been placed in the referee's copy as a control (in the proof of Lemma~\ref{lem:signed-symbol}(iv), ``at least'' in place of ``at most''). The referee reported it, but it had seen an earlier state of the file, so the control line does not count as a blind detection. The instance that made the transcription re-read every step, and the proof of every lemma named in the table of Section~\ref{sec:axis-signed}, while carrying it over.

\emph{The one-sided form of Theorem~\ref{thm:axis-ext}(a).} The checks described in the next paragraph concern the earlier form of part (a), with both halves of \eqref{eq:doubling}, the condition $a_2-a_1<2$ and a power as the factor. The present form came from the adversarial referee report described below. It has had three AI checks, all by the model family that wrote the paper: the verifier who was asked to break it, on the proposal; the instance that entered it, on each step and on what Lemmas~\ref{lem:ext-symbol} to~\ref{lem:ext-radial} use; and one AI referee on the wording of this paper, line by line, on a copy with one planted error (the shift dropped in the product rule of Lemma~\ref{lem:ext-product}), which it found. That referee found every other inference correct, including Steps 1 to 8 of the proof of Proposition~\ref{prop:onemirror}, looked in the proofs of the earlier lemmas for a hidden use of a two-sided bound and found none, did not find a counterexample, and put its probability that the proof is complete at $0.97$. Its numerical tests and the verifier's were in floating point. The other model family read the present form for its second report, described below. That report states that it found no blocking error in the revised arguments, and that, since some of them originated in its first report, it is not an independent replication.
\emph{All exponents below $8$} (Section~\ref{sec:axis-ext}). Theorem~\ref{thm:axis-ext} closes the range $4\le a<8$, which earlier versions of this paper called open; its proof has had two AI checks of the source text and one of this transcription, followed by the two later checks of source texts described at the end of this paragraph. The first AI referee read the source line by line, on a copy with one planted error (a wrong exponent in the last step of the proof of Lemma~\ref{lem:ext-radial}), which was found; it found every other inference correct, apart from a misprint, and opened the cited steps, none of which uses that the exponent is below $4$. The second was asked to break the statement or the proof. It did not break them. It put its probability that the theorem is true at $0.9$, and that the proof is correct as written, given the cited steps, at $0.8$. It did not read the source of Lemma~\ref{lem:signed-lim}(i), of Lemma~\ref{lem:axis-lip} without the sign condition, of Lemma~\ref{lem:O1g} and of Remark~\ref{rem:signed-diag}. Its numerical tests on finite sets of points agreed with the theorem where they decided anything; they cannot see a small anisotropy when the exponent is near $8$. The transcription was made by another instance, which re-read every step and checked the algebraic identities symbolically with its own program, and the representation \eqref{eq:ext-line} numerically for the function $\abs x^{-7}$ in place of $\tilde f$. It bounded the integrals in Lemma~\ref{lem:ext-symbol} by a scaling argument in place of the four radial integrals of the source. Section~\ref{sec:axis-ext} was then read line by line by one further AI referee of the same model family, who compared it with the source, opened the proofs of the statements named in its table, and recomputed the identities with its own program. No error was found in it. Two recommended corrections were entered: the sentence after that table no longer says that Lemma~\ref{lem:axis-recip} needs $a_2'<4$, for no exponent occurs in it; and the Stieltjes inversion formula, which the proof of Lemma~\ref{lem:ext-unique} uses, was added to Table~\ref{tab:lit}. A false line had been placed in the referee's copy as a control (a wrong power of $\kappa$ in Step~4 of the proof of Lemma~\ref{lem:ext-radial}). The referee reported it, but the control line does not count as a blind detection, because the referee had the source text open. Two later checks of source texts were made on 22 December 2026. First, one further AI reader of the same model family was asked to break, in the setting of Theorem~\ref{thm:axis-ext}, some of the steps of the source texts on which Section~\ref{sec:axis-ext} rests: the domination, equicontinuity and limit lemmas, the two reflection-positivity lemmas without $g\ge0$, Lemma~\ref{lem:O1g}, the Laplace representation as used with the larger $\delta$, and the closing step. It was not asked to check the proofs of Lemmas~\ref{lem:ext-symbol}, \ref{lem:ext-profile}, \ref{lem:ext-unique} and~\ref{lem:ext-radial}, the end of the proof of Theorem~\ref{thm:axis-ext}, Lemma~\ref{lem:M}, or Steps 2 to 7 of the proof of Proposition~\ref{prop:rigidity}. It found the false line that had been planted in its copy, and found that the steps stand. It also found a gap in the source's sentence on input along the diagonal, which was then repaired in parts three and six of the supplement. Part three has a second sentence of this kind, with the same gap; this was noticed later and repaired after both checks. These repairs of the source texts have had no second reader. Second, a model of another family, gpt-6.2-sol (OpenAI), was run by the author through the Codex command-line tool on five packets cut from version~1.1 of the source text of Section~\ref{sec:axis-ext}: the statement alone; the setting with the first two steps of the proof (called B0 and B1 there); the next two steps (B2, B3); the following step with the lemma on generalised Stieltjes transforms (B4), in two copies of which one carried a planted false inference; and the last step (B5). There was one packet per run, in a read-only sandbox, in a directory that held that packet alone. The planted inference was found. The unaltered copy and the packets of B0--B1 and B2--B3 were judged correct. Only the packet B4 had an altered copy as a control, so the verdicts of correctness on the other packets are not calibrated. In B5 the axis theorem and its corollary for regularly varying axis values were judged correct, and one gap was reported, in a closing sentence of that source on input along the diagonal. On the statement alone the model reported no obstruction and no reference known to it. This check did not cover the wording of Section~\ref{sec:axis-ext} in this paper, since the packets were cut from the source text; nor Proposition~\ref{prop:axis-eight}; nor any other section. Part six of the supplement is version~1.2 of that source text, with the repair, and not the version that was checked. The sentences of this paper on input along the diagonal, in Remarks~\ref{rem:signed-diag} and~\ref{rem:ext-relation}, take the end of the proof from Proposition~\ref{prop:axis-diag}; they were part of neither of these two later checks.

\emph{Non-constant profiles, and examples} (Sections~\ref{sec:window}, \ref{sec:limits}, Appendix~\ref{app:examples}). The source text was read by a first AI referee, on a copy with one planted error (the two bounds of \eqref{eq:LU} exchanged in Step~3 of the proof of Theorem~\ref{thm:window}), which was found. It recomputed the table of Example~\ref{ex:Y} with its own program in ball arithmetic. It proposed Lemma~\ref{lem:shell} in its present form, to
avoid an unproved case in a cited lemma. A second AI referee, of the same model family, was asked to break the statements. It found no error and required no repair, gave the argument of Lemma~\ref{lem:shell} independently, proved the reflection positivity of $G_m$ by another route, and recomputed the table again. It also gave a direct argument for Theorem~\ref{thm:window} with explicit constants. Another instance wrote it out, with proofs of the optimality statements, and one AI referee read the result, on a copy with one planted error, which was found; it found all statements correct. The optimality statement for $\lambda<\lambda(\eta)$ is given without proof in Remark~\ref{rem:sharp}(i) and is not used here; its proof is in the supplement. The one for $\lambda<\lambda^*$ is proved in Appendix~\ref{app:examples}. For the window with explicit constants another instance later found the shorter proof, with much smaller thresholds, that is given for Proposition~\ref{prop:sharp}; it replaces the earlier one in this paper, and the thresholds in Remark~\ref{rem:sharp}(ii) are computed from it. The checks of the numbers of that remark that are reported below concern the thresholds printed in earlier versions; the present ones were recomputed in ball arithmetic by one further AI reader.

\emph{Limits without an atom} (Section~\ref{sec:noatom}, Example~\ref{ex:atom}). The first version of the source text was read by an AI referee, on a copy with one planted error (a wrong inequality in the proof of Lemma~\ref{lem:chain}), which was found. It also found one real error, in an auxiliary statement: the bound for $\mathrm D$ in Proposition~\ref{prop:dyadic}(i) was stated without the condition $\gamma\le2$, and it gave the counterexample that now follows that proposition. No other statement rested on the false case. A second AI referee, of the same model family, was asked to break the statements. It found none false and asked for clarifications, chiefly that in Corollary~\ref{cor:noatom}(b) the number $\gamma$ is known to lie in $[\gamma_1,\gamma_2]$ only.
Another instance made the repairs and added Proposition~\ref{prop:dyadic}(ii) and the passage from dyadic scales to all integers in Theorem~\ref{thm:noatom}(d). One further AI referee read these edits, found no proof step wrong, and required repairs of wording, which are entered in this paper. The transcription of the source into this paper, by one more instance, was read line by line against the source by a further AI referee of the same model family, on a copy with one planted error (a wrong sign in the proof of Proposition~\ref{prop:peakwindow}), which was found. It found no other false line, and asked for changes of wording and for the correction of one constant (the last sentence of that proposition); these were entered and have not been re-read.

\emph{This text.} A first version was written from the first two documents by an instance that re-read every step while carrying it over and found no error. Another AI reader compared every numbered statement of that version with the two documents, re-read the proofs of what had been added, and traced the sentences on related work to their sources. No planted errors were used in this comparison, so its rate of detection is not known.
It found no error in a proof, and it asked for corrections of claims and of wording, among them a sentence of the abstract that did not say where the conclusion is trivial. The second version contained these corrections. Proposition~\ref{prop:power}, Corollary~\ref{cor:content}(c), the second kernel of Example~\ref{ex:axes}, the summary in Section~\ref{sec:open} and the paragraph on planar heights in Section~\ref{sec:related} were written
or added at that stage; the question answered by Proposition~\ref{prop:power}, with the idea of the proof, came from the comparison. These additions, with Lemma~\ref{lem:monomial}, Proposition~\ref{prop:second} and Table~\ref{tab:models}, were then read by one AI referee of the same model family, without a planted error; the summary was read for its claims on content only.
It found no error in a proof and required six changes of claims and of wording, chiefly to say that only the limit $\delta_0$ is excluded in Corollary~\ref{cor:content}, and not $\frac14dx$. The next version contained these changes; they were re-read, as claims, by the second of the two referees of the third version named next. The third version added Section~\ref{sec:axis}, Sections~\ref{sec:window} and~\ref{sec:limits}, Appendix~\ref{app:examples} and the parts of the introduction and of Section~\ref{sec:open} that refer to them. They were transcribed from the sources by one instance, which re-read
every step while carrying it over and found no error. Two further AI referees of the same model family then read the new parts of the third version line by line against the sources, one Section~\ref{sec:axis}, the other Section~\ref{sec:content}, Appendix~\ref{app:examples} and the claims of the whole paper. Each referee's copy carried one planted false line: a wrong exponent in the proof of Lemma~\ref{lem:axis-lim}, and the two states interchanged in the proof of Lemma~\ref{lem:shell}. Both were found, and no other false line was found in a proof.
The first referee required changes of wording, among them the sentence on the critical Ising model in Section~\ref{sec:related}, and asked that the last step of the proof of Proposition~\ref{prop:axis-diag} be made explicit. The second required changes of claims and wording, among them two sentences that overlooked the ordered phases, where $g$ does not tend to $0$; it recomputed the table of Example~\ref{ex:Y}.

The next version contained these changes. It added Example~\ref{ex:massive}, Remarks~\ref{rem:elementary} and~\ref{rem:sharp}, the identity \eqref{eq:identity}, and the paragraph of Section~\ref{sec:related} on scales with a non-constant profile. One further AI referee of the same model family read these changes and additions, on a copy with one planted false line (the two inequalities at a local maximum in Remark~\ref{rem:elementary} exchanged), which was found. It found everything else in the mathematics correct and recomputed the numbers of Example~\ref{ex:massive} and Remark~\ref{rem:sharp}.
It required changes of wording, chiefly of the sentences on upper bounds for clock models, which had overlooked what follows from printed results for the Villain weight. The next version contained these changes, the account of the Villain upper bound and of the search for it, and a description of the supplement. The version after that added Theorem~\ref{thm:noatom}, Corollary~\ref{cor:noatom}, Remark~\ref{rem:clockatom}, Section~\ref{sec:noatom}, Example~\ref{ex:atom} with its proof, and the sentences elsewhere that refer to them, and described the supplement anew. One further AI referee read these new parts, with the result stated above, and the claims made about them in the rest of the paper. What the version before had added, chiefly the account of the Villain upper bound, and the description of the supplement it read as text only, without comparing them with their sources. The next version contained the changes that it asked for; they have not been read by an AI referee. Of that version one more AI reader, who had not seen the paper before, read only the first pages, up to the end of Section~\ref{sec:defs}, and reported what it had understood and where it had not been able to follow; this was a test of the presentation and not refereeing. It pointed to a wrong sentence in Section~\ref{sec:overview}, where a variable was named without its scale factor; the proof of Proposition~\ref{prop:rigidity} was not affected. The next version contained changes of wording and explanation made after that test, in the abstract, in Sections~\ref{sec:intro} and~\ref{sec:defs} and in this appendix, and one corrected remark in Section~\ref{sec:axis-hyp}. The instance that made them compared those that explain a proof with that proof; no other AI system has read them. The next version added Sections~\ref{sec:axis-signed} and~\ref{sec:axis-range} and the sentences elsewhere that refer to them, and corrected two remarks in Section~\ref{sec:axis-hyp}, on (K1) and on exponents $a\ge4$; these parts were read by one AI referee in the wording of this paper, as stated above. The next version added Section~\ref{sec:axis-ext} and the sentences elsewhere that refer to it, among them those in Remark~\ref{rem:eight}(b), in Section~\ref{sec:axis-hyp} on exponents $a\ge4$, and in Section~\ref{sec:axis-range} on conformal field theory; these parts were read by one AI referee in the wording of this paper, as stated above. The next version contained the two corrections that this referee recommended, the statements on its reading in this appendix and in Appendix~\ref{app:dep}, and a new description of the supplement there; the one after it added two sentences with citations, of Cardy's lectures in Section~\ref{sec:axis-range} and of~\cite{GT23} in Section~\ref{sec:axis-ext}. The next version brought up to date the statements on checks and searches in this appendix, in Appendix~\ref{app:dep}, in the acknowledgements and at the end of Section~\ref{sec:axis-ext}, and it rewrote the last sentence of Remark~\ref{rem:ext-relation}, which now states hypotheses on the diagonal values, the scale and the argument. The rewritten sentence was read once, by one AI verifier of the same model family, on a copy with a planted alteration, which was found. The new statements on checks and searches were compared once with the records by one AI reader. The corrections entered after these two readings have not been read. The present version was made in a later working session, also on 22 December 2026, by an AI editor. Before that, one more AI reader read only the first pages, up to the end of Section~\ref{sec:defs}, and reported what it had understood and where it had not been able to follow; as before, this was a test of the presentation and not refereeing. The present version has a new title; it states Theorem~\ref{thm:axis-ext-intro} in the introduction, which repeats Theorem~\ref{thm:axis-ext}; it adds to the abstract the clause on exponents below $8$; and it contains changes of wording and explanation in the abstract and in Section~\ref{sec:intro}, and additions to this appendix and to Appendix~\ref{app:dep}. The editor compared the changes with the statements and proofs concerned, and one further AI reader read them against the body, on a copy with one planted difference between the two statements of the theorem, which it found; its other findings, all of wording, were entered. On its proposal the range of the exponent in Corollary~\ref{cor:axis}(c) was changed from $[0,4)$ to $[0,8)$, with the proof now citing Theorem~\ref{thm:axis-ext}; this change of a statement and of its proof, and the corrections entered after that reading, were then read by one further AI reader, on a copy in which one range of the corollary had been altered; it reported the altered range and found nothing else to correct. It read the proof of Theorem~\ref{thm:axis-ext} in large part and did not referee it. No other proof was changed. The proofs of Section~\ref{sec:proof} and the older parts of Section~\ref{sec:models} have been AI-refereed in their sources and compared with them, but not AI-refereed again in this text.

\emph{Numerical tests.} They are not part of any proof. The inequalities of Lemma~\ref{lem:mirrors} were tested on Gram matrices for $q\in\{5,6,7,12,20\}$, both weights, both states and couplings between $0.05$ and $8$ on boxes of at most $6\times5$ sites, in ball arithmetic; $1468$ matrices for $g$ and $734$ for the truncated kernel were all certified positive definite. Controls that violate a hypothesis (an antiferromagnetic coupling at the bond mirror, longer-range bonds that jump a mirror) failed as they should.
Rotation invariance was confirmed on the kernel of $(-\Delta)^{-1/2}$ on $\Z^2$ and fails, as it should, for $(\lambda_1^2+\lambda_2^2)^{-1/4}$, where $\lambda_i=2-2\cos p_i$, which violates (K4). For Theorem~\ref{thm:axis} see Section~\ref{sec:axis-num}. In addition the conclusion was compared with the exact correlations of the critical Ising model at distances up to $\nrm x=700$: with the constant $B$ of the axis (Corollary~\ref{cor:axis}(a)), $\abs{x}^{1/4}g(x)/B-1$ is at most $3.6\cdot10^{-8}$ in modulus over all directions at $\nrm x=700$. The recursion used for the off-diagonal values is the quadratic difference equation for the Ising correlations in Au-Yang and Perk~\cite[(2), p.~131]{AP84}, who refer for it to Perk~\cite{Per80} and, for partial difference equations of this kind in general, also to McCoy and Wu~\cite{MW80}. It is the critical case of Perk's identities~\cite[(10a), (10b), p.~4]{Per80}, which follow from his identity for general planar lattices~\cite[(2), p.~3]{Per80}; McCoy and Wu~\cite[(19), (20)]{MW80} give, at arbitrary temperature, a nonlinear partial difference equation of another form for a function with a parameter, through whose value at parameter $1$ they express the two-point function, and Perk notes that for the correlations this equation is implied by his identities~\cite[pp.~3, 5]{Per80}. It was written into the program from memory; the comparison with~\cite{AP84}, made afterwards, shows that it is their equation in the symmetric case. The values were
validated on the axis against Toeplitz determinants. The decay rates of Example~\ref{ex:massive}, the identity \eqref{eq:identity}, the inequality at local maxima in Remark~\ref{rem:elementary} and the numbers of Remark~\ref{rem:sharp} were checked numerically, with controls that failed as they should. For Theorem~\ref{thm:noatom} the tests used sequences of numbers and box sums in the scaling limit, for the kernels of Proposition~\ref{prop:lacunary}, Example~\ref{ex:Y} and Example~\ref{ex:atom}: the bound $\mu([-t,t]^2)\le t^\gamma$ at peaks, the integral in \eqref{eq:noatom}, and the largest distance between peaks were as stated, and controls at scales that are not peaks violated the bound. The one test with sums over the lattice went up to $R$ of about $2^{14}$. It shows that lattice and scaling limit agree there, but it is too small to separate peaks from other scales at the end orders $\sigma_\pm$.

\subsection{Literature searches}\label{sec:searches}
Searches were made on 21 December 2026 for statements on rotation invariance of two-point functions or scaling limits on $\Z^2$: eight queries, each on arXiv, Hexagon, Zenodo, GitHub and the public repository \texttt{github.com/openai/math}, restricted to the preceding $400$ days, with a control query; recent arXiv listings; and the papers citing the main references, in two citation databases. Some requests failed for technical reasons.
We found no theorem of the type of Theorem~\ref{thm:main} for $\Z^2$ and no statement on rotation invariance for clock models with $q\ge5$. The preprint~\cite{OAI-AT}, which uses the same two families of mirrors for a height function, was not found by these searches; it was noticed later among papers already held. A second search, on 22 December 2026, asked whether asymptotics on one axis are known to imply the same asymptotics in all directions: six queries on the same five sources with a control query (some requests failed, among them the control query on arXiv, and were repeated in part), and two web searches. They found no such statement. The statement ``we did not find'' in
Section~\ref{sec:related} refers to these searches and to the following works, read at least at the places that concern two-point functions: \cite{MMS77,Heg77,LT20,Pin12,Qiu26a}, and in part \cite{Sok82,ADC21,Aiz25,LT19,Qiu26b,Duc26,Wan26}. The paper of Schrader~\cite{Sch77}, those of Wu~\cite{Wu66} and of Cheng and Wu~\cite{CW67}, and the book of McCoy and Wu~\cite{MW73}, were not available to us at the time of these searches, and what was then said about them was taken from
the works that cite them. The three papers were read later: Schrader's monotonicity is~\cite[Corollaries~3.3 and~3.6]{Sch77}; Wu gives the asymptotics on an axis at the critical temperature~\cite[(7.2)]{Wu66}; Cheng and Wu give the asymptotics off the axes away from it~\cite[(5.1), (5.2)]{CW67} and, at it, the correlations on the diagonal and the conjecture on isotropy mentioned in Section~\ref{sec:related}~\cite[Appendix~A]{CW67}. The book we could not obtain; what we say about it is taken from~\cite[p.~265]{Heg77} and~\cite[(20)]{Pin12}. The papers~\cite{FILS1,FILS2} were searched by keyword only for this question; the passages of~\cite{FILS1} that this paper cites by number were read later.

A third search, on 22 December 2026 and by one AI instance, concerned Theorem~\ref{thm:window}, the optimality of $\lambda^*$ (Proposition~\ref{prop:lacunary}) and the non-uniqueness of Example~\ref{ex:Y}: seven queries and a control query on the same five sources, for the preceding $400$ days, all answered, and web searches. The window statement and the optimality of $\lambda^*$ were not found in what we read. Read in part, at the places concerned: \cite{ADC21} (Sections~5.3 and~5.6), \cite{Qiu26a}, \cite{Qiu26b}, one statement of~\cite{DKKMO},
and passages on P\'olya peaks, on limit sets of subharmonic functions and on tangent measures in~\cite{BEH18}, \cite{EZ26} and the preprints~\cite{Aza08,Sah14,OrS11}. \emph{Not} read at that time: the original papers of Edrei~\cite{Edr65}, of Preiss~\cite{Pre87} and of O'Neil~\cite{ONe95}, the book of Bingham, Goldie and Teugels~\cite{BGT87} on regular variation, and that of Mattila~\cite{Mat95} on the geometry of measures. All but the last were read later at the places concerned, and neither window statement was found there. The book of Mattila we could not obtain (\cite[Remark~2.1]{Sah14} refers to its Lemma~14.13 and Remark~14.15 for the weak convergence of measures); a statement of this kind might be found there. The paper of Drasin and Shea~\cite{DS72} had not been read at the time of this search; one AI instance read it in full afterwards and found in it neither peaks, on both sides, in windows $[n,\lambda n]$ of exponents nor a statement on the optimality of $\lambda^*$. What we say about tangent measures is taken from the papers of Preiss and O'Neil and from later papers, and what was then said about Edrei's work was taken from his paper of 1965, from~\cite{DS72} and from later works. Theorem~\ref{thm:noatom} was found after this search, and no separate literature search was made for it, nor for the window form of the peak theorem, Proposition~\ref{prop:peakwindow}; the citation audit described below looked for printed counterparts of the propositions behind it and found none. Afterwards one AI instance compared these statements with Sections~2.1, 2.2, 2.5 and~2.12 of~\cite{BGT87} and with~\cite{DS72}. It found neither the statements for every window nor the optimality of $\lambda^*$, but it found that the existence of a peak in every window can be obtained from the printed proofs of the peak theorem; this is said in Section~\ref{sec:related}. A second AI instance wrote that derivation out in full, found it correct, without the compactness argument of the first sketch and with an explicit bound, and tested it numerically.

Five further works on P\'olya peaks were obtained after this and read by one AI instance, on 22 December 2026: \cite{Pol23} in full (on page images; in German), \cite{Sil71} in full, \cite{Edr64} in full, \cite{EF59} at pp.~292--298 and Sections~10 and~11, and \cite{She66} at pp.~201--214 and 225--227 and at the places where the peaks are used. In \cite{Pol23,Edr64,She66} we found no statement that locates the peaks beyond their being arbitrarily large, in~\cite{Sil71} none in a theorem (the proofs of its Theorems~1 and~2 locate peaks, in an example and between two given ones), and in~\cite{EF59} the statements on one-sided points in every interval quoted in Section~\ref{sec:related}; in none of the five, a peak on both sides in every window. Two works to which these refer were obtained later and read by one AI instance on page images, on the same day, only at the pages cited: \cite{EF60} at p.~237 and \cite{Dra68} at pp.~334 and~337. A second AI instance then compared the sentences that cite these two works, and those entered with them, with page images of the sources, among them \cite{EF60} at pp.~237 and~249 and \cite{Dra68} at pp.~333--337, 340 and~343; its corrections are entered. Last, \cite{Sha41}, \cite{Sha40} and~\cite{PS25} were obtained and read on page images, only at the pages cited (\cite{Sha41} at pp.~179 and~184, \cite{Sha40} at p.~25 and \cite{PS25} at pp.~18 and~173), and one further AI instance compared every sentence entered in this last round with page images of the sources; its corrections are entered in turn, and those last corrections have not been read again.

A fourth search, on 22 December 2026 and by one AI instance, asked for a printed power-law upper bound, $l=1$, for the two-point function of a clock model in its massless phase: nine queries and a control query on the same five sources, for the preceding $400$ days, all answered, and web searches. No such statement was found, for either weight. The two works from which the bound for the Villain weight in Section~\ref{sec:known} is deduced, \cite{EPS79} and~\cite{Par22}, were read in part. Other works on these models, among them~\cite{AHPS},
were searched by keyword only for this question, and a survey by Fr\"ohlich and Spencer of 1983~\cite{FrSp83} was not available to us at the time of this search. It was read in part afterwards (Theorems~A to~C of its Section~1, and Sections~8.1 and~8.3): we found there no power-law upper bound for the two-point function of a clock model; Theorem~C states a massless intermediate phase for large $q$.

A fifth search, on 22 December 2026 and by one AI instance, concerned Theorem~\ref{thm:axis-signed} and Proposition~\ref{prop:axis-eight}: six queries and a control query on the same five sources, for the preceding $120$ days (one request failed), and three web searches. Neither statement was found in what was read; the nearest printed statements are given at the end of Section~\ref{sec:axis-range}. The works \cite{CGM01,CHPV01,CPRV97} were read in part, at the places cited and by keyword; the paper of Au-Yang and Perk~\cite{AP84} was not available at the time of the search; its expansion (16)--(19) was read afterwards, on the page. This search covers the question whether the values on the axis determine all directions; a separate one for the range of Theorem~\ref{thm:axis-ext} was made later.

A sixth search, on 22 December 2026 and by one AI instance, concerned the range of Theorem~\ref{thm:axis-ext}: whether reflection positivity and the symmetry of the square are known to exclude an anisotropic leading term for exponents below $8$, with related questions on spins and dimensions, on examples at the exponent $8$ and on the tools of Lemma~\ref{lem:ext-unique}: five queries on the same five sources, for the preceding $120$ days (one request failed and was repeated), web searches, and a keyword search of the index of the papers already held; those known from earlier searches were not reopened. No statement answering the question, or the related ones on spins and dimensions and on examples at the exponent $8$, was found in what was read. Cardy's lectures~\cite[Section~5.3]{Car89} print the continuum picture behind the heuristic at the end of Section~\ref{sec:axis-range}. For the uniqueness part of Lemma~\ref{lem:ext-unique} a printed statement was found~\cite[Section~2]{GT23}; it is cited there. The readings were partial: of the lectures only that section and neighbouring pages; the paper of Sumner~\cite{Sum49} on generalised Stieltjes transforms was not available then (its inversion theorems were read later), and that of Au-Yang and Perk~\cite{AP84} only afterwards.

\emph{An adversarial referee report by another model family.} On 22 December 2026 the author asked OpenAI's \texttt{gpt-6.3-astra} for an adversarial referee report on version 4.9.1 of this paper. The report claimed no error in a proof. An AI instance of the family that wrote the paper examined its statements about the paper one by one and found them accurate; its corrections of statements were entered (its larger requests about the organisation of the paper were not), among them the range $1\le\lambda<\lambda^*$ in Proposition~\ref{prop:lacunary}, where the printed range had included values of $\lambda$ for which one clause was empty; the same instance found and corrected the same slip in Remark~\ref{rem:sharp}(i). The report also proposed arguments that were not in the paper, and the following were entered after one AI verifier of the family that wrote the paper had checked each line by line, with numerical tests: that Theorem~\ref{thm:points}(a) does not need (K5); Corollary~\ref{cor:axis-above}; Example~\ref{ex:noK2} in its present form, which the verifier extended from $0<a\le2$ to all $a>0$; and the analytic proof that the tangents of Example~\ref{ex:Y} differ, which the verifier stated for all $B\ge2$. The largest of the report's proposals concerned Theorem~\ref{thm:axis-ext}(a): to remove the condition $a_2-a_1<2$ by multiplying the limit with the factor $W$ of Lemma~\ref{lem:ext-W} in place of a power. An AI verifier, asked to break the proposal, checked it line by line and did not break it; the report had also said that the left half of \eqref{eq:doubling} should then suffice, which the verifier confirmed; the one-step form of Remark~\ref{rem:ext-onestep} is the verifier's. With the author's agreement a second AI instance, which checked the steps again against Lemmas~\ref{lem:ext-symbol} to~\ref{lem:ext-radial}, entered the one-sided form in Theorems~\ref{thm:axis-ext-intro} and~\ref{thm:axis-ext}, in Proposition~\ref{prop:onemirror} and in Corollary~\ref{cor:axis}(c). A seventh search, on the same day and by one AI instance, looked for the device and for the one-sided statement in arXiv, Crossref, OpenAlex, Semantic Scholar and zbMATH, by web searches, in five sources of recent AI-generated results, and in passages of works held; five of six queries to Semantic Scholar failed, three queries to zbMATH returned an error that was taken to mean no result, and MathSciNet, Google Scholar and citing-paper lists were not searched. It found the product property in~\cite{FILS1} and no statement of the one-sided form. Of these, Corollary~\ref{cor:axis-above}, Example~\ref{ex:noK2} and the one-sided form have source texts in the supplement (seventh and eighth parts); the others have none.

\emph{A second report by the same system.} On the same day the author asked \texttt{gpt-6.3-astra} for a report on the revised version, 4.10. The report states that it compared the revised portions with the earlier version and did not re-referee every unchanged line; it claimed no error in a proof. It asked for a change of notation in the proof of Lemma~\ref{lem:axis-pos}, for a restriction of one sentence in the proof of Corollary~\ref{cor:axis-above} to its part (i), and for the exponent $a_2=0$ in the row of Table~\ref{tab:nec} on (K5); an AI verifier of the family that wrote the paper found these three points accurate, and they were entered. The report also proposed Example~\ref{ex:noK2-zero}, which answers a question that version 4.10 had left open, and asked for a separate check of it. The verifier, asked to break the example, checked it line by line, with numerical tests in floating point, did not break it, and wrote the present text, with a proof of the error term in the local limit theorem. One AI referee of the same family then read the changed places of this version line by line, on a copy in which one inequality of the local limit estimate in Example~\ref{ex:noK2-zero} had been replaced by a false one. It reported that line and confirmed by hand and numerically that it is false; but the list of changes it had been given contained the correct text, so that this detection was not blind. It found every other line of the example correct, checked that the example contradicts no theorem of the paper, redid Example~\ref{ex:noK5} for $b=0$, made its own numerical tests in floating point, and put its probability that the proof of the example is complete at $0.98$. It also checked the sentences of the abstract on the axis, which were rewritten in this version as the second report had asked, clause by clause against the theorems.

\emph{Citation audit.} On 22 December 2026 one AI instance audited the citations of the version of this paper that preceded the present one. It went through the paper section by section and listed the devices and lemmas that could have an earlier source; it compared the bibliography with those of $17$ earlier versions, and the texts from which the paper was written with the paper; and it looked for sources in the papers already held, in about $45$ web queries, and in four queries on the five sources named above, for the preceding $120$ days (one of the four, on indices of regular variation and P\'olya peaks, got no answer from two of the sources). It found that no reference had been lost between versions of the paper, but that some had been lost on the way from the working texts to the paper, among them those to Simon, Lieb and Rivasseau at Lemma~\ref{lem:shell} and to Panis~\cite{Pan23} at Theorem~\ref{thm:window}; and it found printed sources for several devices that had been used without one. For Propositions~\ref{prop:sharp}, \ref{prop:orders} and~\ref{prop:onemirror} and Lemmas~\ref{lem:redundant}, \ref{lem:Bb} and~\ref{lem:kappa} it found no printed counterpart; for the part of Proposition~\ref{prop:orders} that concerns the indices alone, printed theorems were found later in~\cite{BGT87} and are cited after the proposition. A second AI instance then entered the references, after opening the works that were held at the passages cited.
The following works we have \emph{not} read: \cite{GJ87,MW73,Mat95}. These are three books that we tried to obtain and could not; what is said about their contents is taken from the works that cite them, named where they are cited. The works \cite{OS73,OS75,FSS76,Sum49,ONe95,Mat64,Kal52,BL74,dH70,Leb75} were read only at the places that concern the passages for which they are cited. The same holds for the following works, read after the citation audit: \cite{Edr65} (pp.~79--86), \cite{Pre87} (p.~539, Section~2.3 and Examples~5.9), \cite{Leh54} (pp.~342--346), \cite{SSV12} (Theorem~7.3 and its proof), \cite{BGT87} (the statements cited, and Sections~2.1, 2.2, 2.5 and~2.12), \cite{SNBK10} (Sections~7 and~8 of Chapter~I), \cite{FrSp83} (as said above), \cite{Sch77} (Sections~I and~III), \cite{Wu66} (the introduction and the beginning of Section~7), \cite{CW67} (the introduction, Section~5 and Appendix~A), and \cite{GJ73} (the contents, the beginning of the introduction and a keyword search of the text). The letters \cite{KE74,Per80,MW80,MW66} were read in full.
Many arguments in this paper were written by AI systems from what they had learned in training, and such a system does not recall reliably where it learned an argument. So sources may still be missing.

Such searches do not establish absence. The descriptions in Section~\ref{sec:related} were made from the texts themselves. We know that classical works on the subject, among them the book of Glimm and Jaffe~\cite{GJ87}, which we could not obtain (\cite[Section~1.7]{Qiu26a} refers to it for the spectral representation in Euclidean field theory), were not available to us and may contain relevant remarks.

\subsection{What was not done}
\begin{itemize}
\item One check by an AI system of another model family was made, of one part only: the source text of Section~\ref{sec:axis-ext}, version~1.1 (above). It did not cover the wording of that section in this paper, Proposition~\ref{prop:axis-eight}, or any other section of this paper. Separate from it are the two adversarial referee reports, on versions~4.9.1 and~4.10, described above. The second one covers the changes made on the proposals of the first; the changes made after the second have not been read by that family.
\item No part of the proof was formalised. The Lean code reported in~\cite{Qiu26a} was not inspected.
\item The five repairs to the model part were not re-read by a further AI referee, except where they concern Section~\ref{sec:content}. Of the paper as a text only the parts named above were AI-refereed, each in one round, and the changes made after the last of these rounds were not re-read.
\item Example~\ref{ex:massive} and Remark~\ref{rem:elementary} have been read by one AI referee only. The first statement of Remark~\ref{rem:sharp}(i) is given without proof; the proof is in the supplement (Appendix~\ref{app:dep}). Propositions~\ref{prop:sharp} and~\ref{prop:orders} were added late and have been read by one AI reader only. Section~\ref{sec:axis-nec} was added last. Its starting point was a list of examples proposed, without proofs that we could use, by the model of the second family in its reply to a packet on Theorem~\ref{thm:axis-ext}; one AI instance tested them, found that one of the four kernels fails a condition it was meant to keep and that the proposed proof of the redundancy of (K3) had a gap, and wrote the subsection with its own proofs, among them Proposition~\ref{prop:onemirror} and the kernel of Lemma~\ref{lem:kappa}. It has had one AI referee and one AI reader who was asked to break it and did not (Appendix~\ref{app:dep}), and no check by the second family except for what the two referee reports described above say about it. On its account (K5) was removed afterwards from the hypotheses of Theorem~\ref{thm:axis} and of parts (b) of Theorems~\ref{thm:axis-signed} and~\ref{thm:axis-ext}. The proofs of these three statements in Sections~\ref{sec:axis-end}, \ref{sec:axis-signed} and~\ref{sec:axis-ext}, and the checks of them described above, are for the statements with (K5); without it they rest on Proposition~\ref{prop:onemirror}(i). The edits that shortened the statements, and every place of the paper that cites these statements, were read once by one further AI reader, on a copy with one planted false formula, which it reported; it checked that each shortened statement is a special case of the proposition, found no place that needs (K5) without saying so, and asked for two changes of wording.
\item In the wording of this paper, Theorem~\ref{thm:noatom}, Corollary~\ref{cor:noatom}, Section~\ref{sec:noatom} and the proof for Example~\ref{ex:atom} were read by one AI referee only, and the changes made after that were not re-read. The account of the Villain upper bound in Section~\ref{sec:known} and the description of the supplement in Appendix~\ref{app:dep} have not been compared with their sources by an AI referee of this paper.
\item The item that follows was written for the earlier form of Theorem~\ref{thm:axis-ext}(a). For the present, one-sided form two lattice kernels with only a comparison condition were computed off the axis, in floating point: one with local exponents between $0.96$ and $7.05$, followed to distance $650000$, and one that is not regularly varying, with local exponents between about $1.5$ and $13.8$; both were consistent with the theorem. The sentence at the end of the next item is to be read with this.
\item Section~\ref{sec:axis-ext}, that is, Theorem~\ref{thm:axis-ext} with its proof, has been read in the wording of this paper by one AI referee without a blind control and, in its present form, by one further AI referee on a copy with one planted error; its source text by two, and then by the two later checks described above, each on the parts named there; of the changes made after the reading of the wording of this paper, the rewritten sentence of Remark~\ref{rem:ext-relation} was read again, once, and the other changes to that section were read by the referee of the present form. In none of the two rounds on the source and the one on the transcription, nor by the instance that found the proof, was a kernel on the lattice with an exponent in $[4,8)$ computed as a test. Such a test was made afterwards: twelve lattice kernels for which the hypotheses are proved, with exponents between $4$ and $7.5$, were followed to distance $10^7$, and all were consistent with the theorem. For these kernels the radial limit also follows directly, so the test bears on the statement and not on the hard step of the proof. No lattice values off the axis were computed for a kernel that satisfies only the two-exponent condition \eqref{eq:doubling}; the model of the other family, given the statement alone, described such a family and reported effective exponents on the axis for it, which have not been reproduced. The arguments and computations of this test have not been AI-refereed.
\item Sections~\ref{sec:axis-signed} and~\ref{sec:axis-range} have been read by one AI referee only in the wording of this paper, and their source texts by one each, apart from the second reading of some steps of the first that is described above; the changes made after that reading were not re-read, except for the sentences that concern Section~\ref{sec:axis-ext}. The literature search for their statements was short, and its record has not been checked by a second instance.
\item Earlier sources of the individual lemmas were searched for only in the citation audit of 22 December 2026 (Appendix~\ref{sec:searches}) and, for the tools of Lemma~\ref{lem:ext-unique}, in the sixth search and, for the factor of Lemma~\ref{lem:ext-W}, in the seventh. The audit was made by one AI instance in one pass and covered many lemmas briefly; it is not a search in depth for any of them. The search for Theorem~\ref{thm:window}, Proposition~\ref{prop:lacunary} and Example~\ref{ex:Y} did not reach the works listed above as not read.
\item The preprint~\cite{Hos26}, on which Corollary~\ref{cor:content}, one row of Table~\ref{tab:models} and the clock case of Lemma~\ref{lem:shell} rest (for the last there is also~\cite[(1.41)]{FS81}), was produced with AI systems, is AI-refereed, and is not peer-reviewed.
\end{itemize}
\space%
\section{Dependencies and results used}\label{app:dep}
Table~\ref{tab:dep} lists what each statement depends on, and Table~\ref{tab:lit} the results of other works that are used in proofs. ``Two rounds'' and ``one round'' refer to rounds of AI refereeing of the \emph{source text} from which the statement was transcribed, as described in Appendix~\ref{sec:howchecked}. Of the paper itself, the statements marked ``on this paper'' were AI-refereed in an earlier version, in one round, by a referee of the same model family and without a planted error (for Example~\ref{ex:massive} and Remark~\ref{rem:elementary}: with one, which was found). In addition, the text of Section~\ref{sec:axis}, of Section~\ref{sec:content} and of Appendix~\ref{app:examples} in an earlier version of this paper was read against the sources, line by line, by two further AI referees of the same model family, one for the first and one for the others, each on a copy with one planted error; the entries concerned are marked ``text read''. What was changed or added after that reading was read by two more AI referees, one after the other, each on a copy with one planted error, which was found; Appendix~\ref{sec:howchecked} says what each of them read, what was read as text only, and which last corrections have not been read. Sections~\ref{sec:axis-signed} and~\ref{sec:axis-range} were added after all these readings: their source text was AI-refereed in one round, and their wording in this paper was read line by line by one AI referee; no error found; the control line placed in its copy does not count as a blind detection (Appendix~\ref{sec:howchecked}). Section~\ref{sec:axis-ext} was added after that: its source text had two rounds, and its wording in this paper was read line by line by one AI referee; no error was found in it; two recommended corrections were entered, and these have not been re-read; the control line placed in its copy does not count as a blind detection (Appendix~\ref{sec:howchecked}). Afterwards some steps of the source texts on which Section~\ref{sec:axis-ext} rests were read once more, and the source text of that section was checked by a model of another family; Appendix~\ref{sec:howchecked} says what these two checks covered. They are not counted in the numbers of rounds given here and in the table.

\emph{The supplement} that accompanies this paper (\href{https://doi.org/10.5281/zenodo.25546626}{doi:10.5281/zenodo.25546626}) consists of the structured source texts of its eight parts, each with a header that states how it was checked: the kernel theorems; the hypotheses for clock and XY models; from the axis to the plane; non-constant profiles and examples; limits without an atom; from the axis to the plane for all exponents below $8$, in the earlier form of Theorem~\ref{thm:axis-ext}(a); from the axis to the plane under the left half of \eqref{eq:doubling} alone; two families of examples (Corollary~\ref{cor:axis-above} and Example~\ref{ex:noK2}). They are the working texts, changed only in the following: internal identifiers and remarks on working conditions were removed or replaced, statements of status and references to this paper were brought up to date, a conditional statement about clock models (compare Remark~\ref{rem:clock}) was removed, and references to it, or to bounds for clock models that are not in print, were removed or replaced by the hypothesis in words; one comment on the ordered phase was restricted to the $0$-boundary state (compare Remark~\ref{rem:clockatom}); in the third part a few remarks that its AI referees had asked for were entered, none of them a step of a proof; in the third and the sixth part the sentences on exponents from $4$ to $8$ were made to agree with what the sixth part proves; in the fourth part the range of the constant $C$ in two statements was corrected to $1\le C<C^*$, which is marked there; a note at the head of the sixth part says that it is the source of the earlier form of Theorem~\ref{thm:axis-ext}(a); in the seventh part a list of edits to this paper was removed except for two of its items, and in the eighth the header and the section headings were replaced and such a list was left out; and the closing sentences on diagonal input were completed after the check by a model of another family (Appendix~\ref{sec:howchecked}). No step of a proof was changed. A table in the supplement gives the step for each statement of the paper that has one. The headers in the supplement count rounds for a part, or for groups of its steps; the counts given here are for single statements.

{\small
\begin{longtable}{p{4.2cm}p{6.6cm}p{4.2cm}}
\caption{Dependencies.}\label{tab:dep}\\
\toprule
statement & depends on & checked how\\
\midrule
\endfirsthead
\toprule
statement & depends on & checked how\\
\midrule
\endhead
Theorem~\ref{thm:main} & Lemmas~\ref{lem:transfer}--\ref{lem:same}; Propositions~\ref{prop:density}, \ref{prop:laplace}, \ref{prop:fourier}; Lemmas~\ref{lem:line}--\ref{lem:M}; Proposition~\ref{prop:rigidity}; Lemma~\ref{lem:cm}. No model input, no unproved assumption, no result quoted from~\cite{Qiu26a} & two rounds\\
Theorem~\ref{thm:points} & Theorem~\ref{thm:main}, Lemma~\ref{lem:O1g}; for (a) only Lemmas~\ref{lem:block}, \ref{lem:smooth}, \ref{lem:pointwise} & two rounds, with (K5) also in (a); that (a) does not need (K5) was pointed out by an AI referee of another model family and checked by one AI reader\\
Theorem~\ref{thm:axisD} & Lemmas~\ref{lem:axis-dom}--\ref{lem:axis-back}; Lemmas~\ref{lem:transfer}, \ref{lem:diff}, \ref{lem:O1g} (with the walk from the proof of Lemma~\ref{lem:reg}); Proposition~\ref{prop:rigidity}. No model input, no result quoted from~\cite{Qiu26a}, no scaling limit of measures & two rounds; text read\\
Theorem~\ref{thm:axis} & with (K5): Theorem~\ref{thm:axisD}; Potter's bounds. Without (K5), as it is stated: Proposition~\ref{prop:onemirror}(i) & with (K5), as in the source text: as above; without (K5): as Section~\ref{sec:axis-nec}\\
Proposition~\ref{prop:axis-second} & Lemma~\ref{lem:axis-dom}, Theorems~\ref{thm:main}, \ref{thm:points}, \eqref{eq:unif}; Karamata's theorem & two rounds; text read\\
Proposition~\ref{prop:axis-diag} & proof of Theorem~\ref{thm:axisD} & two rounds (the second read the inequality only); text read, the last step written out afterwards and read in one further round\\
Theorem~\ref{thm:axis-signed}; Lemmas~\ref{lem:signed-lim}, \ref{lem:signed-symbol} & Lemmas~\ref{lem:transfer}, \ref{lem:diff}, \ref{lem:O1g} (with the walk from the proof of Lemma~\ref{lem:reg}), \ref{lem:axis-dom}--\ref{lem:axis-schur}, \ref{lem:axis-recip}, \ref{lem:axis-back}, in each case the proof, which does not use $g\ge0$ or is adapted in Lemma~\ref{lem:signed-lim}; Proposition~\ref{prop:rigidity}; Potter's bounds for (b). Lemma~\ref{lem:axis-symbol} is not used. For (b) without (K5), as it is stated: Proposition~\ref{prop:onemirror}(i) & (b) without (K5): as Section~\ref{sec:axis-nec}. The rest, with (K5) in both parts: source text: one round (line by line, with a planted false line, which was found; all steps correct); some steps read once more later. Transcription in this paper: read line by line by one AI referee; no error found; the control line placed in its copy does not count as a blind detection\\
Remark~\ref{rem:signed-diag}; Proposition~\ref{prop:signed-box} & Theorem~\ref{thm:axis-signed} and its proof; proof of Proposition~\ref{prop:axis-diag}; Karamata's theorem & as Theorem~\ref{thm:axis-signed}; a gap was found later in the source's step for diagonal input, and repaired in the source (Appendix~\ref{sec:howchecked})\\
Remark~\ref{rem:signed-clock} & Theorems~\ref{thm:axis-ext}, \ref{thm:models}; conditional on the axis, and the condition is verified for no truncated kernel with $m_l>0$ & as Theorem~\ref{thm:axis-ext}, also for the present hypothesis on the axis; the range $a_2<8$ was entered later, after one AI reader had checked that (K1) is not used\\
Proposition~\ref{prop:axis-eight} & elementary; no other statement of this paper & source text: one round (an AI referee asked to break it, with an independent computation; not broken). No certified arithmetic. Transcription in this paper: read line by line by one AI referee; no error found; the control line placed in its copy does not count as a blind detection; some values of $g_8$ and $g_{\mathrm{iso}}$ recomputed\\
Remark~\ref{rem:eight} & Proposition~\ref{prop:axis-eight} & as Proposition~\ref{prop:axis-eight}\\
Corollary~\ref{cor:axis-above} & Proposition~\ref{prop:axis-eight}, Lemma~\ref{lem:Bb}, Schur's theorem & proposed by an AI referee of another model family (Appendix~\ref{sec:howchecked}); checked line by line, with numerics, by one AI verifier, who wrote the text; then one AI referee on a copy with one planted error (a wrong $b$ in the proof), which it found; source text: eighth part of the supplement\\
Section~\ref{sec:axis-nec}: Lemma~\ref{lem:redundant}, Proposition~\ref{prop:onemirror}, Lemmas~\ref{lem:Bb}, \ref{lem:kappa}, Examples~\ref{ex:noK2}, \ref{ex:noK2-zero}, \ref{ex:noK5}, \ref{ex:noaxial}, \ref{ex:noboth}, Table~\ref{tab:nec} & Lemmas~\ref{lem:transfer}, \ref{lem:axis-dom}, \ref{lem:axis-lim}, \ref{lem:axis-pos}, \ref{lem:O1g}, \ref{lem:signed-lim}, \ref{lem:signed-symbol}, \ref{lem:ext-W}, \ref{lem:ext-product}, \ref{lem:Gm}; the proof of Theorem~\ref{thm:axis-ext}(a) up to the radial symmetry of the limit; Proposition~\ref{prop:axis-eight} (formulas of its proof) & added last; no source text in the supplement, except for Example~\ref{ex:noK2} in its present form (eighth part) and the removal of the width condition in Proposition~\ref{prop:onemirror} (seventh part); one round: one AI referee of the same model family, line by line, on a copy with one planted error, which it reported with a counterexample; it found one gap (the case $a=0$ in the last sentence of Step~7), whose repair is its own (the present Step~3 makes this repair superfluous). A second AI reader, asked to break the statements, rederived the steps of the proof of Proposition~\ref{prop:onemirror} with this repair in place, on a copy with one planted error, which it reported, and did not break them. Forms on a window and far-field ratios computed in floating point by the author of the text and again by the referee; no certified arithmetic; Example~\ref{ex:noK2} in its present form (all exponents $a>0$) was proposed, for $0<a\le2$, by an AI referee of another model family and checked line by line, with numerics, by one AI verifier, who extended it and wrote the text. Example~\ref{ex:noK2-zero}, which uses Lemma~\ref{lem:Bb} and its proof, the local limit theorem, proved there, and Potter's bounds, and the case $b=0$ of Example~\ref{ex:noK5} were proposed in the second report of the same AI referee (Appendix~\ref{sec:howchecked}) and checked line by line, the first one also with numerics in floating point, by one AI verifier, who wrote the text; they have no source text in the supplement; then read line by line by one AI referee (Appendix~\ref{sec:howchecked}). Proposition~\ref{prop:onemirror} was proved at first with the condition $a_2-a_1<2$ and both halves of \eqref{eq:doubling}; the present form (Steps~3, 5, 7 and~8) was entered after the two readings, checked by one AI verifier and again by the AI instance that entered it, and then read line by line (Steps~1 to~8) by one further AI referee of the same model family, on a copy with one planted error (in Lemma~\ref{lem:ext-product}), which it found; it found these steps correct\\
Theorem~\ref{thm:axis-ext}; Remark~\ref{rem:ext-onestep}; Lemmas~\ref{lem:ext-W}, \ref{lem:ext-product}, \ref{lem:ext-symbol}, \ref{lem:ext-profile}, \ref{lem:ext-unique}, \ref{lem:ext-radial} & Lemmas~\ref{lem:transfer}, \ref{lem:diff}, \ref{lem:O1g} (with the walk from the proof of Lemma~\ref{lem:reg}), \ref{lem:axis-dom}--\ref{lem:axis-pos}, \ref{lem:signed-lim}(i), (ii), \ref{lem:M}; an integral formula for $K_0$ and its behaviour at $0$ and at infinity; Schur's theorem; for the last sentence of the remark Proposition~\ref{prop:axis-eight}; parts of Steps 2 to 7 of the proof of Proposition~\ref{prop:rigidity}; textbook facts (Montel, Morera, Stieltjes inversion); Potter's bounds for (b). Lemmas~\ref{lem:axis-pow}, \ref{lem:axis-symbol}, \ref{lem:axis-recip}, \ref{lem:signed-symbol} are not used. For (b) without (K5), as it is stated: Proposition~\ref{prop:onemirror}(i) & (b) without (K5): as Section~\ref{sec:axis-nec}. The rest, with (K5) in both parts: source text: two rounds (one line by line, with a planted false exponent, which was found, all else correct up to a misprint; one by an AI referee asked to break it, not broken), and later a check by a model of another family (Appendix~\ref{sec:howchecked}). Transcription in this paper: read line by line by one AI referee; no error found; the control line placed in its copy does not count as a blind detection. All this concerns the earlier form, whose source text is the sixth part of the supplement: (a) with both halves of \eqref{eq:doubling} and $a_2-a_1<2$, proved with the factor $\abs x^{-\delta}$ in place of $W$. The present hypothesis of (a), the remark and Lemmas~\ref{lem:ext-W} and~\ref{lem:ext-product} were entered later; they were checked line by line, with numerical tests, by one AI verifier, who wrote out the proof (seventh part of the supplement), and again by the AI instance that entered them, which also checked that Lemmas~\ref{lem:ext-symbol}--\ref{lem:ext-radial}, whose proofs did not change, use only the properties listed before them. The present wording was then read line by line by one AI referee of the same model family, on a copy with one planted error (the shift in the product rule of Lemma~\ref{lem:ext-product}), which it found; it found one inaccurate sentence after Lemma~\ref{lem:ext-radial}, since changed, and no other error\\
Theorem~\ref{thm:axis-ext-intro} & Theorem~\ref{thm:axis-ext}, whose statement it repeats & as Theorem~\ref{thm:axis-ext}; the copy in the introduction was entered later by an AI editor and compared with it character by character by one further AI reader; when (K5) was removed from part (b), both statements were changed in the same way and compared again, by a program, and so once more when the hypothesis of (a) was weakened\\
Remark~\ref{rem:ext-relation} & Theorem~\ref{thm:axis-ext} and its proof; Remark~\ref{rem:signed-diag} & the sentence on the diagonal: stated in the source, not reported as checked in either of its two rounds. A gap was found later in the source's sentence, by an AI reader of the same model family and by a model of another family, and repaired in the source; the sentence of this paper was part of neither check. It was then rewritten, with hypotheses on the diagonal values, and the rewritten sentence was read once, by one AI verifier of the same model family, on a copy with a planted alteration, which was found; a clause added after that reading and the later change to the left half of \eqref{eq:doubling} were read by the AI referee of the present form of Theorem~\ref{thm:axis-ext}\\
Example~\ref{ex:l1} & elementary & two rounds; text read\\
Example~\ref{ex:massive} & Lemma~\ref{lem:Gm}(a); elementary & one round, on this paper; the kernel and the two rates were proposed and tested numerically by the AI referee of Section~\ref{sec:axis}\\
Corollary~\ref{cor:axis} & Theorems~\ref{thm:axis}, \ref{thm:axis-ext}, \ref{thm:models}; (b) rests on~\cite[Theorem~1.1]{OAI-log}, used as stated, (a), (c), (d) on the hypotheses named in them & one round, on the source; text read; the range $[0,8)$ in the first condition of (c) was entered later, on the proposal of one AI reader, and read once after that; the range $a_2<8$ in the second one was entered with the present form of Theorem~\ref{thm:axis-ext}(a); (d) in all rows, without (K1), was entered later still, after one AI reader had checked that (K1) is not used\\
Remark~\ref{rem:d3} & \cite[Theorem~B(ii)]{Qiu26a} (preprint) & also in the supplement (Sect.~6.3 of the third part), where it is marked as not AI-refereed; text read\\
Theorem~\ref{thm:models}, rows for $g$ & Lemma~\ref{lem:fourier}, Proposition~\ref{prop:ginibre}, Lemmas~\ref{lem:limits}, \ref{lem:mirrors} & two rounds; last repairs not re-read\\
Theorem~\ref{thm:models}, rows for $g^T$ & the same; Lemmas~\ref{lem:cluster}, \ref{lem:noorder}; for clock models with $m_l=0$: \cite[Theorem~1.2(i$'$)]{Hos26} & as above\\
Theorem~\ref{thm:models}, rows $l\equiv\pm2$; Proposition~\ref{prop:second} & Lemmas~\ref{lem:monomial}, \ref{lem:limits}, \ref{lem:cluster}; Proposition~\ref{prop:ginibre} & one round; one round on this paper\\
Proposition~\ref{prop:content} & Lemma~\ref{lem:block} & two rounds; text read\\
Corollary~\ref{cor:content}(a), (b) & Theorems~\ref{thm:main}, \ref{thm:points}, \ref{thm:models}, Proposition~\ref{prop:content}, \cite[Theorems~1.2(ii), 3.19(a)]{Hos26} & two rounds; text read\\
Corollary~\ref{cor:content}(c) & Lemmas~\ref{lem:cluster}, \ref{lem:noorder}, Proposition~\ref{prop:ginibre}, \cite[Theorem~1.2(i)]{Hos26} & one round, on this paper; text read\\
Proposition~\ref{prop:power} & Theorem~\ref{thm:main} & one round, on this paper; text read\\
Lemmas~\ref{lem:affine}, \ref{lem:motion}; Theorem~\ref{thm:window} & Theorems~\ref{thm:main}, \ref{thm:points}(c) & two rounds; text read\\
Remark~\ref{rem:elementary} & \eqref{eq:LU}, the identity \eqref{eq:identity}; Lemma~\ref{lem:affine} for the statement on tangents & one round, on this paper\\
Proposition~\ref{prop:sharp} & \eqref{eq:LU} and \eqref{eq:identity}; elementary & added late; its statement without the explicit $\mathcal N(\eta)$ is step RX.4$'$(W) of the supplement, with another proof and much larger thresholds (one round); the present proof read line by line by one AI reader of the same model family, on a copy with one planted error, which it reported, and compared by it with explicit extremal sequences; its two product bounds tested in rational arithmetic\\
Remark~\ref{rem:sharp} & (ii): Proposition~\ref{prop:sharp}, Lemmas~\ref{lem:shell}, \ref{lem:MS}; (i): Lemma~\ref{lem:Gm}, the kernels of Proposition~\ref{prop:lacunary} (for its last sentence), the kernel of Example~\ref{ex:Y} with $B=2$, Theorem~\ref{thm:points}(a) & one round, on the source; proof of the first statement of (i) in the supplement, steps RX.4$'$ and RX.7$'$, not in this paper; that of the second in Appendix~\ref{app:examples}, step~7\\
Lemma~\ref{lem:shell} & (G2), Lemma~\ref{lem:limits}, \cite[Section~6]{vEL}; for clock models \cite[(1.41)]{FS81}, \cite[Proposition~E.4(f)]{Hos26} & argument given independently by both AI referees of the source; text read\\
Lemma~\ref{lem:MS} & proof of Lemma~\ref{lem:noorder} & two rounds; text read\\
Corollary~\ref{cor:profile} & Theorems~\ref{thm:window}, \ref{thm:models}, Lemmas~\ref{lem:shell}, \ref{lem:MS}, \cite[Theorem~1]{vEL} & two rounds, with a pointwise lower bound in place of Lemma~\ref{lem:shell}; text read\\
Theorem~\ref{thm:noatom}; Lemmas~\ref{lem:chain}, \ref{lem:peaks}; Propositions~\ref{prop:peaklimit}, \ref{prop:dyadic}, \ref{prop:peakwindow} & Lemmas~\ref{lem:chain}, \ref{lem:peaks} and Proposition~\ref{prop:peakwindow}: elementary. The rest: these; Theorem~\ref{thm:main}, Lemma~\ref{lem:affine}; for Proposition~\ref{prop:dyadic} also \eqref{eq:identity}; for (b) also \eqref{eq:identity} and Lemma~\ref{lem:block}; for (c) the counting argument in the proof of Theorem~\ref{thm:window}(a); for (d) Proposition~\ref{prop:lacunary}; Proposition~\ref{prop:kl} for the formulas in Proposition~\ref{prop:peaklimit}(e) only. Theorem~\ref{thm:window} is not used & source text: two rounds on its first version (one error in an auxiliary statement, now Proposition~\ref{prop:dyadic}(i), found and repaired); the later edits, among them Proposition~\ref{prop:dyadic}(ii) and the passage to all integers $R_j$ in (d), one round, no proof step wrong, wording repairs entered in this paper. The transcription in this paper: read line by line against the source in one further round, with a planted error, which was found; the changes made after it not re-read\\
Proposition~\ref{prop:orders} & Lemmas~\ref{lem:peaks}, \ref{lem:block}, \ref{lem:affine}, Proposition~\ref{prop:peaklimit}, Theorem~\ref{thm:main}(a); Proposition~\ref{prop:lacunary} for the sentence after it & added late; no source text in the supplement; read line by line by one AI reader of the same model family, no error found\\
Proposition~\ref{prop:peaklattice} & Proposition~\ref{prop:peaklimit}, Theorem~\ref{thm:points}, \eqref{eq:unif} & as Theorem~\ref{thm:noatom}\\
Corollary~\ref{cor:noatom} & Theorems~\ref{thm:noatom}, \ref{thm:models}, Lemmas~\ref{lem:peaks}, \ref{lem:shell}, \ref{lem:MS}, Propositions~\ref{prop:peaklimit}, \ref{prop:peaklattice}, \cite[Theorem~1]{vEL} & as Theorem~\ref{thm:noatom}; (b) in the present form: one round, on the source\\
Remark~\ref{rem:clockatom} & Lemmas~\ref{lem:peaks}, \ref{lem:shell}, Proposition~\ref{prop:peaklimit}; the last part conditional as Remark~\ref{rem:clock} & as Theorem~\ref{thm:noatom}\\
Example~\ref{ex:atom} & Lemma~\ref{lem:Gm}, proof of Proposition~\ref{prop:lacunary}, Lemma~\ref{lem:affine}; Theorem~\ref{thm:noatom} for its last sentence & as Theorem~\ref{thm:noatom}; the numbers recomputed in each round on the first version and for this paper\\
Remark~\ref{rem:clock} & Theorem~\ref{thm:window}, Lemma~\ref{lem:shell}; conditional on an upper bound that, for the cosine weight, is not in print as far as we know & text read\\
Upper bound for the Villain clock models at large $q$, quoted in Section~\ref{sec:known} & \cite[(2.21) and Appendix]{EPS79}; an inequality of Ginibre's type; \cite[Theorem~1.1, Corollary~1.3]{Par22}, whose proof we have not checked & our deduction, written out in a separate text that is not part of the supplement; one AI reading; used nowhere in this paper\\
Lemma~\ref{lem:Gm}, Proposition~\ref{prop:lacunary}, Example~\ref{ex:Y} & Lemma~\ref{lem:affine}, Theorem~\ref{thm:points}(a); local limit theorem & two rounds; the numbers recomputed independently in each; text read, the numbers recomputed again. The proof in Example~\ref{ex:Y} that the tangents differ, without numbers, was proposed later by an AI referee of another model family and checked by one AI reader\\
Proposition~\ref{prop:kl} & Theorem~\ref{thm:main}, Lemma~\ref{lem:stieltjes}, Proposition~\ref{prop:fourier} & two rounds\\
Example~\ref{ex:Qc}, Example~\ref{ex:checker}, Example~\ref{ex:axes} (first kernel) & elementary & two rounds\\
Example~\ref{ex:axes} (second kernel, and the failure of the bound of Lemma~\ref{lem:pointwise}) & elementary & one round, on this paper; later additions not re-read\\
\bottomrule
\end{longtable}}

\begin{table}[ht]
\centering\small
\begin{tabular}{p{6.2cm}p{4.4cm}p{4.4cm}}
\toprule
result & source & used in\\
\midrule
Ginibre's inequalities for $U(1)$ and $\Z_q$ & \cite[Section~2, Example~4]{Gin70}; proofs in \cite[Lemmas~E.1, E.3]{Hos26} & Proposition~\ref{prop:ginibre}\\
Pinning of a circle spin to $\Z_q$ & \cite[Lemma~E.2]{Hos26} & Proposition~\ref{prop:ginibre}\\
Chain of cosine bonds converges to the Villain weight & \cite[Lemma~E.7]{Hos26}; device in \cite{NW19,AHPS} & Propositions~\ref{prop:ginibre}, \ref{prop:second}\\
Fourier coefficients of the Villain weight & \cite[Lemma~4.2]{Hos26} & Lemma~\ref{lem:fourier}\\
No magnetisation, $q\ge17$, $K\le\Kst(q)$: first harmonic; all harmonics & \cite[Theorem~1.2(i), (i$'$)]{Hos26} & Corollary~\ref{cor:content}(c); one row of Table~\ref{tab:models}\\
Lower bound $1/(8\nrm x)$, $K\ge b_1$ & \cite[Theorems~1.2(ii), 3.19(a)]{Hos26} & Corollary~\ref{cor:content}\\
Threshold $\beta_c$: $\phi_G\ge1$ for finite $G$ and $K\ge\beta_c$; exponential decay for $K<\beta_c$ & \cite[Theorem~1, Section~6]{vEL} & Lemma~\ref{lem:shell}, Corollaries~\ref{cor:profile}, \ref{cor:noatom}\\
Clock two-point function at least that of the XY model & \cite[(1.41)]{FS81}, \cite[Proposition~E.4(f)]{Hos26} & Lemma~\ref{lem:shell}\\
Spectral theorem; theorems of Arzel\`a--Ascoli, Bernstein, Montel, Morera; Jacobi's triple product & textbooks & Section~\ref{sec:proof}; Lemma~\ref{lem:fourier}\\
Schur's product theorem; Potter's bounds, the uniform convergence theorem and Karamata's theorem for regularly varying functions & textbooks; on regular variation the book~\cite[Theorems~1.2.1, 1.5.6, 1.5.11]{BGT87} & Section~\ref{sec:axis}\\
Stieltjes inversion formula: a measure $m\ge0$ with $\int\frac{m(ds)}{1+s}<\infty$ is determined by its Stieltjes transform, and has no mass where the transform continues analytically across the cut with real values & classical; textbooks & proof of Lemma~\ref{lem:ext-unique}\\
$K_0(r)=\frac12\int_0^\infty e^{-s-r^2/(4s)}\frac{ds}s$; $K_0(r)=O(1+\log\frac1r)$ for $r\le1$ and $O(e^{-r})$ for $r\ge1$ & textbooks & Lemmas~\ref{lem:ext-W}, \ref{lem:ext-product}\\
Local limit theorem for the simple random walk; L\'evy's continuity theorem & textbooks & Appendix~\ref{app:examples}\\
\bottomrule
\end{tabular}
\caption{Results used in proofs. The other works quoted in Sections~\ref{sec:related} and~\ref{sec:known} are context and are not used in the proofs of the numbered statements; Corollary~\ref{cor:axis}(b) and Remark~\ref{rem:d3} name the preprints on which they rest.}\label{tab:lit}
\end{table}
\space%
\section{A complement: the K\"all\'en--Lehmann form of a tangent}\label{app:kl}
This appendix is used only for the spectral formulas in Proposition~\ref{prop:peaklimit}(e). It says that, off the origin and up to an additive constant, a tangent is a mixture of the two-point functions $\frac1{2\pi}K_0(\sqrt s\,\abs x)$ of free fields of mass $\sqrt s$ in the plane, where $K_0$ is the modified Bessel function. The representation is named after K\"all\'en~\cite{Kal52} and Lehmann~\cite{Leh54}: Lehmann~\cite[(8)--(10), pp.~345--346]{Leh54} writes the vacuum functions of an interacting relativistic scalar field, whose existence he assumes, as superpositions with a non-negative mass density of those of free fields, and notes (p.~345) that K\"all\'en had used representations of a similar kind. See~\cite[(1.2)]{FSS76}, where it is called well known. For Euclidean field theory~\cite[Section~1.7]{Qiu26a} refers, for the reconstruction of Osterwalder and Schrader and the spectral representation in the time direction, to~\cite{OS73,OS75} and to the book of Glimm and Jaffe~\cite{GJ87}, which we could not obtain.

\begin{proposition}\label{prop:kl}
Let $\mu=c_0\delta_0+F(\abs x)dx$ be a tangent of a kernel satisfying \textup{(K1)--(K4)}, and $\G$ its Fourier density. Let $F(\infty)=\lim_{r\to\infty}F(r)$. There is a measure $\xi\ge0$ on $(0,\infty)$ with $\int\frac{\xi(ds)}{1+s}<\infty$ such that
\[
\G(p)=c_0+\int\frac{\xi(ds)}{\abs p^2+s}\quad(p\ne0),\qquad F(r)=F(\infty)+\frac1{2\pi}\int\xi(ds)\,K_0(\sqrt s\,r)\quad(r>0).
\]
\end{proposition}
The constant $F(\infty)$ is invisible to $\G$, since \eqref{eq:33} tests functions with $\phi(0)=0$ only; for $\mu=\frac14dx$ one has $\G=0$ and $F(\infty)=\frac14$.
\begin{proof}
\emph{Step 1.} $\G$ is radial, so Lemma~\ref{lem:stieltjes} with $n=e_1$, $\kappa=0$ gives $\G(p)=b+\int_{[0,\infty)}\frac{\xi(ds)}{\abs p^2+s}$ with $b\ge0$, $\xi\geq0$ on $[0,\infty)$. We have to show $b=c_0$, $\xi(\{0\})=0$ and the formula for $F$.

\emph{Step 2.} Let $k\in C_c^\infty(\R^2)$ be radial with $\int k=0$, and let $\phi$ be the Schwartz function with $\hat\phi=k$. Then $\phi(0)=0$, $\phi=O(\abs p^2)$ at $0$ and $\int\phi=k(0)$. By \eqref{eq:33},
\begin{equation}\label{eq:KL}
c_0k(0)+\int F(\abs x)k(x)\,dx=b\,k(0)+\int_{[0,\infty)}\xi(ds)\,J_k(s),\qquad J_k(s)=\int\frac{\phi(p)\,dp}{\abs p^2+s}.
\end{equation}
Fubini's theorem applies since $\int\frac{\abs\phi}{\abs p^2+s}dp\le C_k/(1+s)$. For $s>0$, $J_k(s)=\frac1{2\pi}\int k(x)\bigl[K_0(\sqrt s\abs x)-K_0(\sqrt s)\bigr]dx$, as $\int k=0$. Since $K_0'=-K_1$ and $0<zK_1(z)\le1$, the bracket is at most $\abs{\log\abs x}$ in modulus, for all $s>0$. Letting $s\to0$, $J_k(0)=-\frac1{2\pi}\int k(x)\log\abs x\,dx$, and
\begin{equation}\label{eq:J}
\abs{J_k(s)}\le\frac1{2\pi}\int\abs{k(x)}\,\abs{\log\abs x}\,dx\qquad(s\ge0).
\end{equation}

\emph{Step 3: $b=c_0$.} Let $\eta$ be radial and smooth, $0\le\eta\le1$, $\eta(0)=1$, supported in $\abs x\le1$, $m=\int\eta$; let $\psi\ge0$ be radial and smooth with $\int\psi=1$, supported in $\frac12\le\abs x\le\frac32$. Apply \eqref{eq:KL} to $k_\epsilon(x)=\eta(x/\epsilon)-m\epsilon^2\psi(x)$, $0<\epsilon<\frac12$. Then $k_\epsilon(0)=1$ and $\int Fk_\epsilon\to0$ as $\epsilon\to0$. By \eqref{eq:J}, $J_{k_\epsilon}(s)\to0$ for every
$s\ge0$, boundedly for $s\le1$, and for $s\ge1$, $\abs{J_{k_\epsilon}(s)}\le\int_0^\infty rK_0(\sqrt sr)\,dr+mK_0(\sqrt s/2)\le C/s$. By dominated convergence $c_0=b$.

\emph{Step 4: differences.} Let $0<r<r'$, and let $k$ be the difference of two radial smooth probability densities concentrated within $\epsilon<r/2$ of the circles of radius $r$ and $r'$. Letting $\epsilon\to0$ in \eqref{eq:KL}, with \eqref{eq:J} for $s\le1$ and the bound $2K_0(\sqrt sr/2)\le C_r/(1+s)$ for $s\ge1$,
\[
F(r)-F(r')=\int_{[0,\infty)}\xi(ds)\,D(s),\qquad D(s)=\tfrac1{2\pi}\bigl[K_0(\sqrt sr)-K_0(\sqrt sr')\bigr]\ (s>0),\quad D(0)=\tfrac1{2\pi}\log\tfrac{r'}r .
\]

\emph{Step 5.} Let $r'\to\infty$. The left side increases to $F(r)-F(\infty)<\infty$. $D(s)\ge0$ is non-decreasing in $r'$ and tends to $\frac1{2\pi}K_0(\sqrt sr)$ for $s>0$ and to $+\infty$ for $s=0$. By monotone convergence $\xi(\{0\})=0$, and the formula for $F$ follows.
\end{proof}
\space%
\section{Kernels built from massive Green functions}\label{app:examples}
This appendix proves Proposition~\ref{prop:lacunary} and the statements of Examples~\ref{ex:Y} and~\ref{ex:atom}. For $0<m\le1$ let
\[
G_m(x)=\int_{[-\pi,\pi]^2}\frac{e^{ip\cdot x}}{m^2+4-2\cos p_1-2\cos p_2}\,\frac{d^2p}{(2\pi)^2},\qquad S_R(m)=\sum_{x\in\Lambda_R}G_m(x).
\]
Let $p_t$ be the heat kernel of the simple random walk $X_t$ on $\Z^2$ with rate $1$ along each edge. Then $G_m=\int_0^\infty e^{-m^2t}p_t\,dt>0$ and $\sum_xG_m(x)=m^{-2}$.

\begin{lemma}\label{lem:Gm}
\begin{itemize}
\item[(a)] $G_m/G_m(0)$ satisfies \textup{(K1)--(K5)}.
\item[(b)] If $w_k,m_k>0$ and $\sum_kw_kG_{m_k}(0)<\infty$, then $g=g_0/g_0(0)$ with $g_0=\sum_kw_kG_{m_k}$ satisfies \textup{(K1)--(K5)}.
\item[(c)] $m^{-2}\bigl(1-\frac4{(mR)^2}\bigr)\le S_R(m)\le m^{-2}$. If $mR\le1$, then $cR^2\le S_R(m)\le CR^2\bigl(1+\log\frac1{mR}\bigr)$. If $R\to\infty$ and $mR\to0$, then $S_{2R}(m)/S_R(m)\to4$. If $m\nrm x\le1$, then $G_m(x)\ge c$. Here $c,C>0$ are absolute.
\item[(d)] As $m\to0$, the probability measures $m^2\sum_zG_m(z)\delta_{mz}$ converge weakly to $\frac1{2\pi}K_0(\abs x)\,dx$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) (K1), after normalisation, and (K2) are clear, and (K3) holds since the integrand is positive at $x=0$.
\emph{Axial mirror.} Define $w(k)>0$ by $\cosh w(k)=1+\frac12(m^2+2-2\cos k)$. Integrating over $p_1$, $G_m(x)=\int_{-\pi}^\pi e^{ikx_2}\frac{e^{-w(k)\abs{x_1}}}{2\sinh w(k)}\frac{dk}{2\pi}$. For $x_{i,1}\ge0$ the point $x_i-\vartheta_{e_1}x_j$ has first coordinate $x_{i,1}+x_{j,1}$, so
\[
\sum_{i,j}c_ic_jG_m(x_i-\vartheta_{e_1}x_j)=\int\Bigl|\sum_ic_ie^{ikx_{i,2}}e^{-w(k)x_{i,1}}\Bigr|^2\frac1{2\sinh w(k)}\,\frac{dk}{2\pi}\ge0 .
\]
\emph{Bond mirror.} The first coordinate is $x_{i,1}+x_{j,1}-1\ge1$ instead, which gives the same with an additional factor $e^{w(k)}$.
\emph{Diagonal mirror.} Put $p_1=u+v$, $p_2=u-v$. This preserves the normalised measure of the torus, $p\cdot x=u(x_1+x_2)+v(x_1-x_2)$ and $\cos p_1+\cos p_2=2\cos u\cos v$. With $M=4+m^2$,
\[
\int_{-\pi}^\pi\frac{e^{ivn}}{M-4\cos u\cos v}\,\frac{dv}{2\pi}=\frac{r(u)^{\abs n}}{(M^2-16\cos^2u)^{1/2}},\qquad r(u)=\frac{4\cos u}{M+(M^2-16\cos^2u)^{1/2}},
\]
where $\abs{r(u)}<1$. Let $v_0=e_1-e_2$. For $x_i\cdot v_0\ge0$ we have $(x_i-\vartheta_{v_0}x_j)\cdot v_0=x_i\cdot v_0+x_j\cdot v_0$ and $(x_i-\vartheta_{v_0}x_j)\cdot(1,1)=(x_i-x_j)\cdot(1,1)$. So the form is $\int\abs{\sum_ic_ir(u)^{x_i\cdot v_0}e^{iu(x_{i,1}+x_{i,2})}}^2(M^2-16\cos^2u)^{-1/2}\frac{du}{2\pi}\ge0$; $r$ may be negative, but $r^{n+n'}=r^nr^{n'}$.

(b) All conditions are linear equalities or inequalities in $g$, stable under positive sums and pointwise limits, and $\abs{G_m}\le G_m(0)$.

(c) The upper bound $m^{-2}$ is clear. $m^2G_m$ is the law of $X_\tau$ at an independent exponential time $\tau$ of mean $m^{-2}$, and $\E\abs{X_\tau}^2=4\E\tau=4/m^2$; as $\nrm X>R$ implies $\abs X>R$, Chebyshev's inequality gives the lower bound. Let $mR\le1$. From $\sum_{\Lambda_R}p_t\le\min(1,CR^2/t)$ we get the upper bound, and from $\sum_{\Lambda_R}p_t\ge c$ for $t\in[R^2,2R^2]$ the lower one.
For the ratio use the local limit theorem $p_t(z)=\frac1{4\pi t}e^{-\abs z^2/4t}+O(t^{-2})$. Times $t\le MR^2$ contribute at most $CR^2(1+\log M)$ to $S_R$ and to $S_{2R}$. For $t\ge MR^2$ and $\nrm z\le2R$, $p_t(z)=\frac1{4\pi t}(1+O(1/M))$, so these times contribute $(2R+1)^2$, respectively $(4R+1)^2$, times $q\,(1+O(1/M))$ with the same $q=\frac1{4\pi}\int_{MR^2}^\infty e^{-m^2t}\frac{dt}t$, which tends
to $\infty$ as $mR\to0$. Let first $mR\to0$ and then $M\to\infty$. For the last claim consider $t\in[C\nrm x^2,2C\nrm x^2]$ for $\nrm x$ large; for the finitely many other $x$ use positivity and that $G_m$ is non-increasing in $m$.

(d) The characteristic function is $m^2/(m^2+4-2\cos(mp_1)-2\cos(mp_2))\to1/(1+\abs p^2)$, the transform of $\frac1{2\pi}K_0(\abs x)$; use L\'evy's continuity theorem.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lacunary}]
Let $u\in(s,b]$, $1<\varrho<u/s$ and $\lambda_0=\frac{2\varrho-u}{2-u}$; then $\lambda_0>\varrho$, since $\varrho>1$. Let $n_k=\lceil\lambda_0^k\rceil$ for $k\ge k_1$, with $k_1$ such that these numbers are distinct, $m_k=2^{-n_k}$ and $g_0=\sum_{k\ge k_1}m_k^{2-u}G_{m_k}$. As $G_m(0)\le C(1+\log\frac1m)$, the sum converges at $0$, and Lemma~\ref{lem:Gm}(b) applies. Let $H_k(R)=m_k^{2-u}S_R(m_k)$, so that $\chi_R=g_0(0)^{-1}\sum_kH_k(R)$. Let $R=2^n$ with $n_k\le n<n_{k+1}$. All $o(1)$ are for $k\to\infty$.

\emph{1. Sizes.} By Lemma~\ref{lem:Gm}(c), $H_k(R)=2^{un_k}(1+O(4^{-(n-n_k)}))$ and $H_k(R)\ge c2^{un_k}$; $\sum_{j<k}H_j(R)\le C2^{un_{k-1}}=o(H_k(R))$;
\[
c\,2^{2n-(2-u)n_{k+1}}\le H_{k+1}(R)\le C\,2^{2n-(2-u)n_{k+1}}(1+n_{k+1}-n);
\]
and $\sum_{j\ge k+2}H_j(R)=o(H_{k+1}(R))$, because $n_{k+2}-n_{k+1}$ is of order $\lambda_0^k$.

\emph{2. Upper bound.} $H_{k+1}(R)\le C2^{un}2^{-(2-u)(n_{k+1}-n)}(1+n_{k+1}-n)\le C'2^{un}$. So $\chi_R\le CR^u\le CR^b$ at dyadic scales, and by monotonicity at all.

\emph{3. Lower bound.} The exponents $un_k$ and $2n-(2-u)n_{k+1}$ are equal at $n^*=\frac12(un_k+(2-u)n_{k+1})=\varrho n_k+O(1)$, where their value is $un_k=\frac u\varrho n^*+O(1)$, and $\frac u\varrho>s$. For $n\le n^*$ the first is at least $sn-O(1)$. For $n\ge n^*$ the second is, as its slope $2$ exceeds $s$. So $\chi_R\ge cR^s$.

\emph{4. Exceptional scales.} Let $r(n)=H_{k+1}(2^n)/H_k(2^n)$. For $n_k+M\le n\le n_{k+1}-M$ and $k$, $M$ large, $r(n+1)/r(n)\ge3$ by Lemma~\ref{lem:Gm}(c). So for $A>1$ at most $1+2\log A/\log3$ such $n$ have $A^{-1}\le r(n)\le A$. If $r(n+1)\le A^{-1}$ then $\mathrm d_{2^n}=1+O(A^{-1}+4^{-M})+o(1)$; if $r(n)\ge A$ then $\mathrm d_{2^n}\to4$ as $A,M,k\to\infty$. So for each $\epsilon$ the number of $n\in[n_k,n_{k+1})$
with $1+\epsilon\le\mathrm d_{2^n}\le4-\epsilon$ is bounded, and there are $O(\log J)$ such blocks up to $J$. For $n_k+M\le n\le n_{k+1}-M-2$ and any value of $r(n)$, put $X=H_k(2^n)$ and $Y=H_{k+1}(2^n)$. Up to the factor $g_0(0)^{-1}$ and to errors $o(X+Y)$ as $M,k\to\infty$, $\chi_{2^n},\chi_{2^{n+1}},\chi_{2^{n+2}}$ are $X+Y$, $X+4Y$, $X+16Y$. Hence $\mathrm D_{2^n}=\frac{3Y-\frac14\cdot12Y}{X+Y}+o(1)=o(1)$. This proves (i).

\emph{5.} (ii) By 4, the maximum of $\mathrm D_{2^i}$ over $n_k+M_k\le i\le n_{k+1}-M_k-2$ tends to $0$ if $M_k\to\infty$ slowly. The ratio of the end points of these windows tends to $\lambda_0$. For $u=b$ and $\varrho\uparrow b/s$, $\lambda_0\to(2b/s-b)/(2-b)=\lambda^*$; so for given $\lambda<\lambda^*$ we can choose $\varrho$ with $\lambda_0>\lambda$. (iii) $r(n_k+M_k)\to0$ and $r(n_{k+1}-M_k)\to\infty$, as $n^*$ is at a distance of order $n_k$ from both ends. So $\mathrm d$ tends to $1$, respectively to $4$,
along these scales, and Lemma~\ref{lem:affine}(i) applies.

\emph{6. Pointwise bounds.} The upper bound is Theorem~\ref{thm:points}(a) with \eqref{eq:LU}. For the lower one choose $\varrho\le1+\frac12(u-s)$ as well. For $2^{n_k}\le\nrm x\le2^{n_{k+1}}$, Lemma~\ref{lem:Gm}(c) gives $g_0(x)\ge cm_{k+1}^{2-u}\ge c'2^{-(2\varrho-u)n_k}\ge c'\nrm x^{-(2\varrho-u)}\ge c'\nrm x^{-(2-s)}$; for the finitely many other $x\ne0$ use $g_0>0$.

\emph{7. Both at once} (the last sentence of Remark~\ref{rem:sharp}(i)). Let $1\le\lambda<\lambda^*$, take $u=b$ and $1<\varrho<b/s$ with $\lambda_0>\lambda$, and write $\chi^{(1)}$ for the box sums of $g_0$. Step~3 gives $\chi^{(1)}_R\ge cR^{b/\varrho}$, and $b/\varrho>s$. Let $g_2$ be the kernel $g_0$ of Example~\ref{ex:Y} with $B=2$ and $a=2-s$; its box sums $\chi^{(2)}_R$ are of order $R^s$, and $g_2(x)\ge c\nrm x^{-(2-s)}$ for $x\ne0$. The kernel $g=(g_0+g_2)/(g_0+g_2)(0)$ satisfies (K1)--(K5) by Lemma~\ref{lem:Gm}(b), and \eqref{eq:LU}. Its pointwise lower bound is that of $g_2$, the upper one is Theorem~\ref{thm:points}(a). The numerator of $\mathrm D_R$ is linear in the kernel, so $\mathrm D_R$ for $g$ is $(1-\zeta_R)\mathrm D^{(1)}_R+\zeta_R\mathrm D^{(2)}_R$ with $\zeta_R=\chi^{(2)}_R/(\chi^{(1)}_R+\chi^{(2)}_R)\to0$. As $\mathrm D^{(2)}$ is bounded, by Lemma~\ref{lem:block}, (ii) holds for $g$ with the same $n_j$.
\end{proof}

\begin{proof}[Proof of the statements in Example~\ref{ex:Y}]
As $G_m(0)\le C(1+\log\frac1m)$, Lemma~\ref{lem:Gm}(b) applies and gives (K1)--(K5).

\emph{Limits.} Let $c\ge1$ be an integer and $\mathcal M_j=B^{-(2-a)j}\sum_zg_0(z)\delta_{z/(cB^j)}$. With $t=k-j\ge-j$, the $k$-th term of $g_0$ contributes $B^{(2-a)t}$ times the image under $x\mapsto B^tx/c$ of the measure of Lemma~\ref{lem:Gm}(d) with $m=B^{-(j+t)}$. For fixed $t$ and $j\to\infty$ this converges weakly to the measure with density $\frac{c^2}{2\pi}B^{-at}K_0(cB^{-t}\abs y)$. The terms with $t\le-T$ have
total mass at most $\sum_{t\le-T}B^{(2-a)t}$, and by Lemma~\ref{lem:Gm}(c) the $t$-th term, $t\ge0$, gives $[-L,L]^2$ a mass at most $C_{L,c}B^{-at}(1+t\log B)$. Both bounds are summable, uniformly in $j$. So $\mathcal M_j\to\frac{c^2}{2\pi}F_B(c\abs y)dy$ vaguely. The limit has no atom and the boundary of $[-1,1]^2$ is a null set, so $\mu_{cB^j}$ converges to $\mu^{(c)}$. The relation $F_B(Br)=B^{-a}F_B(r)$ is a
shift of $t$.

\emph{Bounds.} For each $c\in\{1,\dots,B\}$, $\chi_{cB^j}/B^{(2-a)j}$ has a positive limit; as $\chi$ is non-decreasing, $cR^{2-a}\le\chi_R\le CR^{2-a}$. The upper bound for $g$ follows from Theorem~\ref{thm:points}(a). For $B^{k-1}\le\nrm x\le B^k$, $k\ge1$, Lemma~\ref{lem:Gm}(c) gives $g_0(x)\ge B^{-ka}G_{B^{-k}}(x)\ge c'B^{-ka}$, which is the lower bound.

\emph{The tangents differ.} Let $T=\log B$ and $V(y)=e^{ay}F_B(e^y)$. By \eqref{eq:FB}, $V(y)=\sum_{t\in\Z}\varphi(y-tT)$ with $\varphi(y)=e^{ay}K_0(e^y)$. So $V$ is continuous and has the period $T$, and as $\varphi$ is integrable, its Fourier coefficients are, for $n\in\Z$ and $\omega_n=2\pi n/T$,
\[
\frac1T\int_0^TV(y)e^{-i\omega_ny}dy=\frac1T\int_0^\infty r^{a-i\omega_n-1}K_0(r)\,dr=\frac{2^{a-i\omega_n-2}}T\,\Gamma\Bigl(\frac{a-i\omega_n}2\Bigr)^2\ne0 .
\]
Here $\int_0^\infty r^{z-1}K_0(r)dr=2^{z-2}\Gamma(\frac z2)^2$ for $\re z>0$, as one sees by inserting $K_0(r)=\frac12\int_0^\infty e^{-s-r^2/(4s)}\frac{ds}s$ and integrating first over $r$; and $\Gamma$ has no zeros. Suppose that $\mu^{(c)}=\mu^{(c')}$. The densities are continuous off $0$, so $F_B(cr)=C'F_B(c'r)$ for all $r>0$, with a constant $C'>0$; that is, $V(y+\log\frac c{c'})=C''V(y)$ for all $y\in\R$, with $C''>0$. The coefficients for $n=0$, which are positive, give $C''=1$; those for $n=1$ then give $e^{i\omega_1\log(c/c')}=1$, that is, $\log\frac c{c'}\in T\Z$. So $c/c'$ is an integer power of $B$.

\emph{Numbers.} $\mu^{(c)}([-2,2]^2)=\mathcal I(2c)/\mathcal I(c)$ with
\[
\mathcal I(c)=\frac1{2\pi}\int_{[-c,c]^2}F_B(\abs x)dx=\sum_{t\in\Z}B^{(2-a)t}\,h(cB^{-t}),\qquad h(\rho)=\frac4\pi\int_0^{\pi/4}\bigl(1-zK_1(z)\bigr)\,d\phi,\quad z=\frac\rho{\cos\phi},
\]
because $\int_0^zrK_0(r)dr=1-zK_1(z)$. The table was computed in ball arithmetic~\cite{Joh17}, through~\cite{pyflint}, with $0\le h\le1$ for the tail $t\to-\infty$ and $h(\rho)\le C_\nu(\sqrt2\rho)^{2-\nu}/(2-\nu)$, $C_\nu\ge\sup_{r>0}r^\nu K_0(r)$, $\nu=\frac18$, for the tail $t\to\infty$.
\end{proof}

\begin{proof}[Proof of the statements in Example~\ref{ex:atom}]
The idea is to add to the kernel of Proposition~\ref{prop:lacunary}, for each $k$, a Green function of a smaller mass $m_k'\ll m_k$ with the same total weight. At the scale $1/m_k'$ the $k$-th old term is concentrated at the origin and the new one is spread out.

Take $u\in(s,b]$, $\varrho$, $\lambda_0$, $n_k$, $m_k$ and $H_k(R)=m_k^{2-u}S_R(m_k)$ from the proof of Proposition~\ref{prop:lacunary}. Let $h_k=\lfloor\sqrt{n_k}\rfloor$, $m_k'=2^{-(n_k+h_k)}$, $H_k'(R)=2^{un_k}(m_k')^2S_R(m_k')$ and
\[
g_0=\sum_{k\ge k_1}\bigl[m_k^{2-u}G_{m_k}+2^{un_k}(m_k')^2G_{m_k'}\bigr].
\]
The new coefficients are $2^{-(2-u)n_k}4^{-h_k}$. So the series converges at $0$, and Lemma~\ref{lem:Gm}(b) applies.

\emph{The bounds \eqref{eq:LU}.} By Lemma~\ref{lem:Gm}(c), $H_k'(R)\le2^{un_k}$ always, and for $R=2^n$ with $n\le n_k$ and $a=n_k-n$
\[
H_k'(R)\le C\,2^{un_k}4^{-a}4^{-h_k}(1+a+h_k)\le C'\,2^{un_k}4^{-a}(1+a).
\]
These are the upper bounds used for $H_k$ in steps 1 and 2 of the proof of Proposition~\ref{prop:lacunary}. So the upper bound in \eqref{eq:LU} holds for the new kernel. The lower bound holds because $g_0$ has grown.

\emph{The limit.} Let $R=2^{n_k+h_k}=1/m_k'$. Then $H_k(R)=2^{un_k}(1+O(4^{-h_k}))$, and the same holds for the mass in $\Lambda_{\zeta R}$ for each fixed $\zeta>0$. So the $k$-th old term, divided by $2^{un_k}$ and rescaled by $R$, tends to $\delta_0$. The $k$-th new term, treated in the same way, is the measure of Lemma~\ref{lem:Gm}(d) with $m=1/R$ and tends to $\frac1{2\pi}K_0(\abs x)dx$. The terms with index $j<k$ have total mass $O(2^{un_{k-1}})$. With $n=n_k+h_k$, those with $j>k$ contribute to $\Lambda_R$ at most
$C\sum_{j>k}2^{un_j}4^{-(n_j-n)}(1+n_j-n)$. For $j=k+1$ the exponent of $2$, minus $un_k$, is $-(2-u)(n_{k+1}-n_k)+2h_k+O(\log n_k)\to-\infty$, and the later terms are smaller. The same holds on $\Lambda_{LR}$ for every fixed $L$. This proves the convergence with $i_k=n_k+h_k$; the normalisation is $1+\varkappa$, the mass of $\delta_0+\frac1{2\pi}K_0(\abs x)dx$ on $[-1,1]^2$.

\emph{The defect.} By Lemma~\ref{lem:affine}(ii), $\mathrm D$ of the limit is $\frac1{1+\varkappa}\int_{[-2,2]^2\setminus[-1,1]^2}\frac1{2\pi}\bigl[K_0(\abs x)-K_0(2\abs x)\bigr]dx>0$. Let $\eta$ be half of it and drop finitely many $k$. In the notation of the preceding proof $\varkappa=h(1)$, and $\mathrm D$ of the limit is $\frac1{1+\varkappa}\bigl[(h(2)-h(1))-\frac14(h(4)-h(2))\bigr]$, which gives the numbers.
\end{proof}
\space%
\end{document}